\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=25mm,headheight=14pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable,pict2e}
\usepackage[dvipsnames]{xcolor}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\hypersetup{bookmarksnumbered=true,bookmarksdepth=2,
pdftitle={Grothendieck rings of complex fusion categories: rank 9 — A partial classification},
pdfauthor={Sébastien Palcoux},
pdfsubject={Grothendieck rings of complex fusion categories},
pdfkeywords={fusion category, fusion ring, Frobenius–Perron dimension, formal codegree, universal grading}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\FPdim}{FPdim}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\sourcefile}[2]{\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/22d3a919580b1078780dec85a152053abb3dbb00/manuscripts/revised/#1}{\texttt{\small #2}}}
\newcommand{\fileindex}{\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/22d3a919580b1078780dec85a152053abb3dbb00/manuscripts/revised/verification/rank9/FILES.md}{index of all files}}
\newcommand{\proofguide}{\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/22d3a919580b1078780dec85a152053abb3dbb00/manuscripts/revised/verification/rank9/PROOFS.md}{proof index}}
\newcommand{\supplement}{\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/tree/22d3a919580b1078780dec85a152053abb3dbb00/manuscripts/revised/verification/rank9}{GitHub supplement}}
\newcommand{\reproduction}{\href{https://raw.githubusercontent.com/sebastienpalcoux/grothendieck-ring-classification/22d3a919580b1078780dec85a152053abb3dbb00/manuscripts/revised/verification/rank9-reproduction.zip}{offline archive}}
\numberwithin{equation}{section}
\usepackage{fancyhdr}
\newcommand{\topic}{Rank nine}
\allowdisplaybreaks[2]
\newcommand{\unitpart}[3]{\clearpage\renewcommand{\topic}{#2}\part{#1}\noindent #3\par}
\title{Grothendieck rings of complex fusion categories:\\rank 9\\[4pt]\large\itshape A partial classification}
\author{S\'ebastien Palcoux}
\date{\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript.\\
Complete human verification is pending.}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\begin{document}
\pdfbookmark[0]{Rank 9. A partial classification}{title}
\maketitle
\begin{abstract}
We study Grothendieck rings of complex fusion categories of rank nine up to based isomorphism. We exhibit $111$ rings, including $17$ noncommutative rings. Each has a unitary realization. Without a bound on fusion multiplicities, we classify the $73$ weakly integral rings and the $52$ rings with nontrivial universal grading. Their intersection consists of $37$ rings. Using the published census, we prove that exactly $76$ rings occur through multiplicity two. We exclude its last undecided ring and give a direct check of all the exclusions. For irrational global Frobenius--Perron dimension and trivial universal grading, we determine the case of degree nine, exclude degree seven and restrict degree eight to $115$ possible fields. The classification in general remains open.
\end{abstract}

\section{Main results}\label{sec:main}
What multiplication tables can occur among nine simple objects of a complex fusion category? For ranks two through eight the answer consists of $267$ based rings in all \cite{R2,R3,R4,R5,R6,R7,R8}. Already in rank nine, the weakly integral examples alone have fusion coefficients up to $47$. We determine this part of the classification and the entire part admitting a nontrivial grading. We do not assume a braiding, a pivotal structure or pseudo-unitarity.

Write $D=\sum_X d_X^2$ for the global Frobenius--Perron dimension, where $d_X=\FPdim X$ and $X$ runs over the simples. Write $M$ for the largest fusion coefficient. A ring is \emph{integral} if all $d_X$ are integers and \emph{weakly integral} if $D$ is an integer. We call a ring \emph{graded} if the universal grading group is nontrivial. All counts are up to based isomorphism.

\begin{theorem}\label{th:main}
In rank nine there are exactly $73$ weakly integral Grothendieck rings of complex fusion categories and exactly $52$ graded ones. Their union consists of $88$ rings. Of the $37$ in the intersection, ten are integral and $27$ are strictly weakly integral.
\end{theorem}

\begin{theorem}\label{th:exist}
The $111$ rings of Table~\ref{tab:catalogue} are pairwise nonisomorphic and each has a unitary realization. Of these, $94$ are commutative and $17$ are noncommutative.
\end{theorem}

\paragraph{The two classifications.}
Theorem~\ref{th:46} gives $46$ integral rings, ten of them graded. Theorem~\ref{th:27} gives $27$ further weakly integral rings. The square classes of $d_X^2$ give a nontrivial grading of each \cite{GN}. The remaining $15$ graded rings have irrational $D$ by Theorem~\ref{th:52}. Thus $46+27+15=88$, proving Theorem~\ref{th:main}. For Theorem~\ref{th:exist} we add $23$ examples with irrational $D$ and trivial grading. Section~\ref{sec:models} explains how to verify the constructions and distinguish their rings. This lower bound is independent of the completeness of the searches for exclusions.

\paragraph{The bounded classification.}
The census \cite{Census} contains $2\,225$ based rings of rank nine with $M\le2$. The earlier exclusions \cite{Atlas,Atlas9,Front} decide all but one of the cases outside the realized list. We prove in Section~\ref{sec:r137} that the remaining ring cannot occur. The proof uses integrality of the number of columns of each type in the center and a mixed Verlinde coefficient.

\begin{corollary}[Using the published census]\label{cor:bounded}
Exactly $76$ rank-nine Grothendieck rings of complex fusion categories have $M\le2$. They are rows $1$ to $76$ of Table~\ref{tab:catalogue}.
\end{corollary}

Section~\ref{sec:bounded} gives the deduction from the previous exclusions. Section~\ref{sec:direct} gives a second proof directly from the tensors. Six tests leave only ten cases to discuss. Among the $76$ rings there are $30$ integral, $25$ strictly weakly integral and ten graded of irrational $D$. Thus the overlap with Theorem~\ref{th:main} is $65$ and the two results account for $88+76-65=99$ rings. The other twelve examples lie beyond both classifications.

\paragraph{Methods.}
Frobenius divisibility \cite{BPS} applies both to the category and to module categories. In the integral problem it restricts dimensions before any search for multiplication tables. We use character orthogonality on the orbits of the lines, then induction to the center to test the surviving tables. For a faithful grading, the same divisibility applied to a homogeneous component as a module over the neutral component bounds the possible sizes of its simples.

In the ungraded case we compare the two quotient orders of the sphericalization. Local integrality \cite{LI} constrains their formal codegrees even when no positive structure is known. For example, Theorem~\ref{th:three} applies in every rank at least five with irrational $D$. If three ramifies in $\Q(D)$ and either order has a scalar character of formal codegree three, a Galois conjugate is pseudo-unitary. The only rank-nine example is row~\hyperlink{K9-A29}{101}, from the order-three extension of $\mathrm{SU}(3)_9$.

\paragraph{Constructions beyond the census.}
Among the $35$ rows with $M>2$, the same input can give quite different rings. The degree-six action of $S_5$ gives rows~\hyperlink{K9-M26}{79} and~\hyperlink{K9-M27}{80} according to the twist. Figure~\ref{fig:subfactor} gives the principal graph for the first. An outer automorphism of $\mathrm{SL}_2(5)$ gives row~\hyperlink{K9-I2-2}{82} (Section~\ref{sec:intmodels}). In dimension $40$ a dihedral extension and a change of the odd products give two noncommutative rings, rows~\hyperlink{K9-W5}{84} and~\hyperlink{K9-W8}{85} (Section~\ref{sec:d40models}).

The Klein near-group category gives four rings with Ising, rows~\hyperlink{K9-Q1}{91}--\hyperlink{K9-Q4}{94}, and two with half-$E_6$, rows~\hyperlink{K9-E60}{98} and~\hyperlink{K9-E61}{99}. In the latter pair the two resolutions of a fixed point are self-dual in one ring and dual to one another in the other (Sections~\ref{sec:qmodels} and~\ref{sec:diagonalmodels}). Two different triality transpositions give row~\hyperlink{K9-Q30}{95} (Section~\ref{sec:qmodels}). An involution of the conformal embedding $(A_3)_8\subset(D_{10})_1$ gives row~\hyperlink{K9-Spin9}{97} (Section~\ref{sec:spinmodel}).

\paragraph{Reading the proofs.}
Sections~\ref{sec:simple}--\ref{sec:gradedQ} prove Theorem~\ref{th:main} independently of the census. The last exclusion in Section~\ref{sec:r137} can be read directly after Section~\ref{sec:scope}. For irrational $D$ and trivial grading, Table~\ref{tab:remaining} and Section~\ref{sec:open} give the remaining cases by degree and number of invertibles. The \hyperlink{contents.0}{contents} follow the two tables.

\paragraph{Data and proofs.}
The \supplement{} \cite{R9data} gives the exact tensors, dimensions and finite checks. See the \proofguide{}, the \fileindex{} and the \reproduction{} (Section~\ref{sec:replay}). Row numbers in Table~\ref{tab:catalogue} link to the \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html}{rank-nine Atlas}.
\clearpage
\renewcommand{\topic}{Catalogue of realized rings}
\section{Catalogue of realized rings}\label{sec:models}
Table~\ref{tab:catalogue} lists each based ring once. We divide the table into three panels by $M$ and use four disjoint classes. The last class gives examples in the open part of the problem.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}\toprule
Class & $M=1$ & $M=2$ & $M\ge3$ & Total & Noncomm.\\\midrule
Integral & 15 & 15 & 16 & 46 & 10\\
Strictly weakly integral & 17 & 8 & 2 & 27 & 4\\
Irrational $D$, graded & 4 & 6 & 5 & 15 & 0\\
Irrational $D$, ungraded & 4 & 7 & 12 & 23 & 3\\\midrule
All rows & 40 & 36 & 35 & 111 & 17\\\bottomrule
\end{tabular*}
\end{center}

The row number links to the model, its exact dimensions and its multiplication table. The Atlas column links to the earlier profile $\mathrm{R9}\_a\_b$, abbreviated $a,b$, when $M\le 2$. An asterisk marks a noncommutative ring. We give $D$ when it is rational and $k=[\Q(D):\Q]$ otherwise. The numbers $g,u,s$ count invertible simples, universal grading components and self-dual simples. Within each multiplicity we sort by the four classes above, then by $k$, $D$, decreasing $g$ and the identifier in the \sourcefile{verification/rank9/concordance.tsv}{concordance.tsv}.

\paragraph{Reading the model references.}
A section or theorem number refers to this paper. A bracketed citation gives a source for the model or its ingredients. We write $H$ for half-$E_6$, $P$ for $\mathrm{PSU}(2)_5$ and $\mathrm{PSU}(2)_j$ for the even part of $\mathrm{SU}(2)_j$. A swap means equivariantization by interchange of the factors.

For integral models, $\mathrm T(d,i)$ and $\mathrm P(d,i)$ denote GAP's transitive and primitive permutation groups. With a coordinate tuple in brackets they denote the equivariant matrix category for that permutation action and twist (Section~\ref{sec:gt}). The linked action numbers give the choices of cocycles. For the group models see \sourcefile{verification/rank9/results/groups.tsv}{results/groups.tsv}. The \proofguide{} relates each row to its construction and to the local labels used in the proofs.

\begin{proof}[Proof of Theorem~\ref{th:exist}]
For each row take the construction in the indicated section, using the identifications and permanence results of Section~\ref{sec:construction}. The computation in \sourcefile{verification/rank9/checks/model_rules.py}{checks/model\_rules.py} gives the passage from the basis of the construction to that of the catalogue, including the choices of action or twist. The resulting maps and tensor hashes are in \sourcefile{verification/rank9/results/construction-maps.json}{results/construction-maps.json}. All these models can be chosen unitary by Lemma~\ref{lem:unitary} and the unitary inputs specified there.

For distinctness, attach to each basis element its unit and self-duality flags, the trace of its left multiplication and the multiset of the sorted rows of this matrix. A based isomorphism has to match these data. In \sourcefile{verification/rank9/checks/summary.py}{checks/summary.py} we try all remaining bijections fixing the unit and compare all $9^3$ coefficients. No two rows agree up to such a bijection. Comparing the tensors with their transposes in the first two indices gives the last column of the summary above.
\end{proof}

\refstepcounter{figure}\label{fig:subfactor}
\pdfbookmark[2]{A 3-supertransitive model for row 79}{model79}
\noindent\textbf{A $3$-supertransitive model for row~\hyperlink{K9-M26}{79}.}
Let $G=\mathrm{PGL}_2(5)$ act on the six points of $\mathbb P^1(\mathbb F_5)$ and let $H=C_5\rtimes C_4$ fix a point. For an outer action on a $\mathrm{II}_1$ factor $R$, the classical inclusion $R\rtimes H\subset R\rtimes G$ has index six. Its principal even part is the category of $H$-biequivariant bundles on $G$, equivalently $G$-equivariant matrices on $(G/H)^2$ by descent. This is the untwisted action $\mathrm P(6,2)$ of Section~\ref{sec:gt}.

\smallskip
\noindent\begin{minipage}[c]{.56\linewidth}
\small
The odd vertices are the four characters of $C_4$ inflated to $H$ and the irreducible of degree four. Each has its diagonal even neighbour. Off the diagonal the stabilizer is $C_4$. Each of its four characters joins its inflation and the degree-four vertex, since the latter restricts to the regular representation \cite[\S\S2.3, 4]{IzSub}. The first branch is at depth three.
\end{minipage}\hfill
\begin{minipage}[c]{.425\linewidth}
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(180,74)
\thinlines
\put(16,37){\line(1,0){66}}
\put(82,37){\line(1,1){30}}
\put(82,37){\line(3,1){30}}
\put(82,37){\line(3,-1){30}}
\put(82,37){\line(1,-1){30}}
\multiput(112,27)(0,20){3}{\line(1,0){52}}
\put(6,37){\makebox(0,0){$\ast$}}
\multiput(16,37)(44,0){2}{\circle*{6}}
\multiput(112,7)(0,20){4}{\circle*{6}}
\multiput(164,27)(0,20){3}{\circle*{6}}
\multiput(38,37)(44,0){2}{\color{white}\circle*{6}}
\multiput(38,37)(44,0){2}{\circle{6}}
\multiput(138,27)(0,20){3}{\color{white}\circle*{6}}
\multiput(138,27)(0,20){3}{\circle{6}}
\end{picture}\par
\footnotesize\textbf{Figure \thefigure.} Principal graph of row 79.\\
The root is marked $\ast$. Filled vertices are even.
\end{minipage}
\clearpage
\refstepcounter{table}\label{tab:catalogue}
\pdfbookmark[2]{Table 1, multiplicity one}{models-panel-1}
\noindent\textbf{Table \thetable\quad Multiplicity one}\hfill\textit{40 realized rings}\par\smallskip
{\small\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.16}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrlrrrllr@{}}\toprule
No. & $M$ & $D$ or $k$ & $g$ & $u$ & $s$ & Model or construction & Model reference & Atlas\\\midrule
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-I3-1}{\hypertarget{K9-I3-1}{1}} & 1 & 9 & 9 & 9 & 1 & $\Rep(C_9)$ & Thm.~\ref{th:46}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_141}{1,141}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-I3-2}{\hypertarget{K9-I3-2}{2}} & 1 & 9 & 9 & 9 & 1 & $\Rep(C_3^2)$ & Thm.~\ref{th:46}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_142}{1,142}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-I3-3}{\hypertarget{K9-I3-3}{3}} & 1 & 18 & 6 & 3 & 3 & $\Rep(\mathrm{SmallGroup}(18,3))$ & Thm.~\ref{th:46}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_132}{1,132}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-I2-3}{\hypertarget{K9-I2-3}{4}} & 1 & 24 & 4 & 2 & 7 & $\mathrm{T}(12,12)[0,1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/extra-twists.json}{A102} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_47}{1,47}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-I2-4}{\hypertarget{K9-I2-4}{5}} & 1 & 24 & 4 & 2 & 5 & $\mathrm{T}(12,13)[0,1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/extra-twists.json}{A103} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_98}{1,98}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-I2-5}{\hypertarget{K9-I2-5}{6}} & 1 & 24 & 4 & 2 & 9 & $\Rep(\mathrm{SmallGroup}(24,4))$ & Thm.~\ref{th:46}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_1}{1,1}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-I2-6}{\hypertarget{K9-I2-6}{7}} & 1 & 24 & 4 & 2 & 7 & $\Rep(\mathrm{SmallGroup}(24,8))$ & Thm.~\ref{th:46}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_63}{1,63}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-I3-5}{\hypertarget{K9-I3-5}{8}}$^*$ & 1 & 24 & 4 & 3 & 5 & $\mathrm{T}(6,6)[1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/extra-twists.json}{A105} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_117}{1,117}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-M38}{\hypertarget{K9-M38}{9}}$^*$ & 1 & 24 & 4 & 1 & 7 & $\mathrm{T}(12,8)[0,0]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A16} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_72}{1,72}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-M39}{\hypertarget{K9-M39}{10}}$^*$ & 1 & 24 & 4 & 1 & 5 & $\mathrm{T}(12,8)[0,1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A16} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_92}{1,92}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-G7}{\hypertarget{K9-G7}{11}} & 1 & 30 & 2 & 1 & 9 & $\Rep(\mathrm{SmallGroup}(30,3))$ & Thm.~\ref{th:46}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_40}{1,40}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L316}{\hypertarget{K9-L316}{12}} & 1 & 36 & 4 & 1 & 9 & $\Rep(\mathrm{SmallGroup}(36,10))$ & Thm.~\ref{th:46}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_13}{1,13}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L308}{\hypertarget{K9-L308}{13}} & 1 & 48 & 4 & 1 & 9 & $\mathrm{T}(6,11)[0,1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_12}{1,12}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L312}{\hypertarget{K9-L312}{14}} & 1 & 48 & 4 & 1 & 5 & $\mathrm{T}(6,11)[1,1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_108}{1,108}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L315}{\hypertarget{K9-L315}{15}} & 1 & 72 & 4 & 1 & 9 & $\Rep(\mathrm{SmallGroup}(72,40))$ & Thm.~\ref{th:46}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_16}{1,16}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W17}{\hypertarget{K9-W17}{16}}$^*$ & 1 & 12 & 6 & 6 & 5 & Ising pullback along $S_3\to C_2$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_111}{1,111}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W18}{\hypertarget{K9-W18}{17}} & 1 & 12 & 6 & 6 & 3 & $\mathrm{Vec}(C_3)\boxtimes\mathrm{Ising}$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_131}{1,131}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W103}{\hypertarget{K9-W103}{18}} & 1 & 16 & 8 & 2 & 9 & $\mathrm{TY}(C_2^3)$ & \cite[Thm.~3.2]{TY}, \S\ref{sec:changes} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_18}{1,18}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W104}{\hypertarget{K9-W104}{19}} & 1 & 16 & 8 & 2 & 5 & $\mathrm{TY}(C_4\times C_2)$ & \cite[Thm.~3.2]{TY}, \S\ref{sec:changes} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_94}{1,94}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W105}{\hypertarget{K9-W105}{20}} & 1 & 16 & 8 & 2 & 3 & $\mathrm{TY}(C_8)$ & \cite[Thm.~3.2]{TY}, \S\ref{sec:changes} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_128}{1,128}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W1}{\hypertarget{K9-W1}{21}} & 1 & 16 & 4 & 4 & 9 & Ising square & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_8}{1,8}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W2}{\hypertarget{K9-W2}{22}} & 1 & 16 & 4 & 4 & 7 & Ising square, first parity twist & \S\ref{sec:changes}, \cite[Thm.~1.3]{ENOHomotopy} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_57}{1,57}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W3}{\hypertarget{K9-W3}{23}}$^*$ & 1 & 16 & 4 & 4 & 5 & Cyclic part of the Ising swap product & \S\ref{sec:changes}, Thm.~\ref{th:27} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_102}{1,102}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W4}{\hypertarget{K9-W4}{24}} & 1 & 16 & 4 & 4 & 5 & Ising square, total parity twist & \S\ref{sec:changes}, \cite[Thm.~1.3]{ENOHomotopy} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_103}{1,103}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W19}{\hypertarget{K9-W19}{25}} & 1 & 24 & 4 & 2 & 9 & $\mathrm{Ising}\boxtimes\Rep(S_3)$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_9}{1,9}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W20}{\hypertarget{K9-W20}{26}} & 1 & 24 & 4 & 2 & 7 & Odd-product twist of no.~\hyperlink{K9-W19}{25} & \S\ref{sec:changes}, \cite[Thm.~1.3]{ENOHomotopy} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_58}{1,58}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W45}{\hypertarget{K9-W45}{27}} & 1 & 32 & 4 & 2 & 9 & Ising swap & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_10}{1,10}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W46}{\hypertarget{K9-W46}{28}} & 1 & 32 & 4 & 2 & 7 & Odd-product twist of no.~\hyperlink{K9-W45}{27} & \S\ref{sec:changes}, \cite[Thm.~1.3]{ENOHomotopy} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_67}{1,67}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W51}{\hypertarget{K9-W51}{29}} & 1 & 32 & 4 & 2 & 7 & $\mathrm{TY}(C_8)$, multiplier 3, parity 0 & \S\ref{sec:cyclicmodels}, \cite[Prop.~4.8]{GNN} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_60}{1,60}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W52}{\hypertarget{K9-W52}{30}} & 1 & 32 & 4 & 2 & 5 & $\mathrm{TY}(C_8)$, multiplier 3, parity 1 & \S\ref{sec:cyclicmodels}, \cite[Prop.~4.8]{GNN} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_107}{1,107}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W65}{\hypertarget{K9-W65}{31}} & 1 & 44 & 2 & 2 & 9 & $\mathrm{SO}(11)_2$ & \S\ref{sec:affine}, \cite[\S7.3]{NRW} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_36}{1,36}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W66}{\hypertarget{K9-W66}{32}} & 1 & 44 & 2 & 2 & 7 & Odd-product twist of no.~\hyperlink{K9-W65}{31} & \S\ref{sec:changes}, \cite[Thm.~1.3]{ENOHomotopy} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_70}{1,70}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q5}{\hypertarget{K9-Q5}{33}} & 1 & $k=2$ & 2 & 2 & 9 & $\mathrm{SU}(2)_8$ & \S\ref{sec:affine}, \cite[\S7.3]{NRW} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_22}{1,22}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q6}{\hypertarget{K9-Q6}{34}} & 1 & $k=2$ & 2 & 2 & 5 & Odd-product twist of no.~\hyperlink{K9-Q5}{33} & \S\ref{sec:changes}, \cite[Thm.~1.3]{ENOHomotopy} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_104}{1,104}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-C2}{\hypertarget{K9-C2}{35}} & 1 & $k=3$ & 3 & 3 & 3 & $\mathrm{Vec}(C_3)\boxtimes P$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_136}{1,136}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q7}{\hypertarget{K9-Q7}{36}} & 1 & $k=3$ & 2 & 2 & 9 & $\mathrm{Ising}\boxtimes P$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_34}{1,34}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-S3P}{\hypertarget{K9-S3P}{37}} & 1 & $k=3$ & 2 & 1 & 9 & $\Rep(S_3)\boxtimes P$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_35}{1,35}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-PP}{\hypertarget{K9-PP}{38}} & 1 & $k=3$ & 1 & 1 & 9 & $P\boxtimes P$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_45}{1,45}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-PSU16}{\hypertarget{K9-PSU16}{39}} & 1 & $k=3$ & 2 & 1 & 9 & $\mathrm{PSU}(2)_{16}$ & \S\ref{sec:affine}, \cite[Thm.~5.5]{Tener} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_26}{1,26}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-PSU17}{\hypertarget{K9-PSU17}{40}} & 1 & $k=9$ & 1 & 1 & 9 & $\mathrm{PSU}(2)_{17}$ & Thm.~\ref{th:full}, \S\ref{sec:affine} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_1_44}{1,44}\\ 
\bottomrule\end{tabular*}\par}
\smallskip
{\footnotesize\noindent Row numbers link to the catalogue. An asterisk marks a noncommutative ring.
$g,u,s$ count invertible simples, grading components and self-dual simples.
The Atlas entry $a,b$ links to the profile $\mathrm{R9}\_a\_b$.
\par}
\clearpage
\phantomsection
\pdfbookmark[2]{Table 1, maximum multiplicity two}{models-panel-2}
\noindent\textbf{Table \thetable\quad Maximum multiplicity two}\hfill\textit{36 realized rings}\par\smallskip
{\small\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.16}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrlrrrllr@{}}\toprule
No. & $M$ & $D$ or $k$ & $g$ & $u$ & $s$ & Model or construction & Model reference & Atlas\\\midrule
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-M30}{\hypertarget{K9-M30}{41}}$^*$ & 2 & 24 & 8 & 1 & 7 & $\mathrm{T}(6,7)[0]$ or $\mathrm{T}(6,8)[0]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A1}, \sourcefile{verification/rank9/results/twists.json}{A2} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1016}{2,1016}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-M31}{\hypertarget{K9-M31}{42}}$^*$ & 2 & 24 & 8 & 1 & 3 & $\mathrm{T}(6,8)[1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A2} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1979}{2,1979}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L450}{\hypertarget{K9-L450}{43}} & 2 & 48 & 4 & 1 & 9 & $\mathrm{T}(12,22)[1,0,0]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A19} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_392}{2,392}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L451}{\hypertarget{K9-L451}{44}} & 2 & 48 & 4 & 1 & 7 & $\mathrm{T}(12,22)[1,0,1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A19} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1246}{2,1246}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-G9}{\hypertarget{K9-G9}{45}} & 2 & 57 & 3 & 1 & 1 & $\Rep(\mathrm{SmallGroup}(57,1))$ & Prop.~\ref{prop:free3}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_2083}{2,2083}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L706}{\hypertarget{K9-L706}{46}} & 2 & 72 & 2 & 1 & 9 & $\Rep(\mathrm{SmallGroup}(72,15))$ & Thm.~\ref{th:46}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_812}{2,812}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L707}{\hypertarget{K9-L707}{47}} & 2 & 72 & 2 & 1 & 7 & $\mathrm{T}(12,44)[0,1,0,1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A21} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1396}{2,1396}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L708}{\hypertarget{K9-L708}{48}} & 2 & 72 & 2 & 1 & 9 & $\Rep(\mathrm{SmallGroup}(72,43))$ & Thm.~\ref{th:46}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_813}{2,813}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L709}{\hypertarget{K9-L709}{49}} & 2 & 72 & 2 & 1 & 7 & $\mathrm{T}(12,44)[0,1,0,0]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A21} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1397}{2,1397}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L211}{\hypertarget{K9-L211}{50}} & 2 & 96 & 3 & 1 & 5 & $\mathrm{T}(8,32)[0,0,0,0,0,1,1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A7} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1857}{2,1857}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L212}{\hypertarget{K9-L212}{51}} & 2 & 96 & 3 & 1 & 3 & $\mathrm{T}(8,32)[0,0,0,0,0,0,1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A7} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_2029}{2,2029}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L298}{\hypertarget{K9-L298}{52}} & 2 & 120 & 4 & 1 & 9 & $\mathrm{P}(10,2)[1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A15} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_92}{2,92}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-M37}{\hypertarget{K9-M37}{53}}$^*$ & 2 & 168 & 2 & 1 & 7 & $\mathrm{P}(7,5)[0]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A6} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1557}{2,1557}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L118}{\hypertarget{K9-L118}{54}} & 2 & 336 & 2 & 1 & 9 & $\Rep(\mathrm{SmallGroup}(336,208))$ & Thm.~\ref{th:46}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_369}{2,369}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-G21}{\hypertarget{K9-G21}{55}} & 2 & 504 & 1 & 1 & 9 & $\Rep(\mathrm{SmallGroup}(504,156))$ & Thm.~\ref{th:46}, \cite{SmallClass} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_936}{2,936}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W49}{\hypertarget{K9-W49}{56}} & 2 & 32 & 4 & 2 & 9 & Moore--Read, inversion & \S\ref{sec:cyclicmodels}, \cite{Atlas9} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_389}{2,389}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W50}{\hypertarget{K9-W50}{57}} & 2 & 32 & 4 & 2 & 7 & Moore--Read, mixed action & \S\ref{sec:cyclicmodels}, \cite{Atlas9} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1254}{2,1254}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W21}{\hypertarget{K9-W21}{58}} & 2 & 36 & 2 & 2 & 9 & Cyclic $C_9$ construction, parity $0$ & \S\ref{sec:cyclicmodels}, \cite[Prop.~4.1]{GNN} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_746}{2,746}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W22}{\hypertarget{K9-W22}{59}} & 2 & 36 & 2 & 2 & 7 & Cyclic $C_9$ construction, parity $1$ & \S\ref{sec:cyclicmodels}, \cite[Prop.~4.1]{GNN} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1209}{2,1209}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W23}{\hypertarget{K9-W23}{60}} & 2 & 36 & 2 & 2 & 9 & Inversion on $\mathrm{TY}(C_3)\boxtimes\mathrm{Vec}_{C_3}$, parity $0$ & \S\ref{sec:cyclicmodels}, \cite[Prop.~4.8]{GNN} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_748}{2,748}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W24}{\hypertarget{K9-W24}{61}} & 2 & 36 & 2 & 2 & 7 & Inversion on $\mathrm{TY}(C_3)\boxtimes\mathrm{Vec}_{C_3}$, parity $1$ & \S\ref{sec:cyclicmodels}, \cite[Prop.~4.8]{GNN} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1211}{2,1211}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W108}{\hypertarget{K9-W108}{62}} & 2 & 40 & 4 & 2 & 9 & Klein action on $\mathrm{TY}(C_5)$ & \S\ref{sec:hopf20}, \cite{Atlas9} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_21}{2,21}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W109}{\hypertarget{K9-W109}{63}} & 2 & 40 & 4 & 2 & 7 & Davydov--Runkel over Gelaki $A_1$ & \S\ref{sec:hopf20}, \cite[Cor.~3.19]{DR} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_965}{2,965}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-C1}{\hypertarget{K9-C1}{64}} & 2 & $k=2$ & 6 & 3 & 3 & $H\boxtimes\mathrm{Vec}(C_3)$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_2020}{2,2020}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q19}{\hypertarget{K9-Q19}{65}} & 2 & $k=2$ & 4 & 2 & 9 & $H\boxtimes\mathrm{Ising}$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_71}{2,71}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q20}{\hypertarget{K9-Q20}{66}} & 2 & $k=2$ & 4 & 2 & 7 & Odd-product twist of no.~\hyperlink{K9-Q19}{65} & \S\ref{sec:changes}, \cite[Thm.~1.3]{ENOHomotopy} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1218}{2,1218}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q21}{\hypertarget{K9-Q21}{67}} & 2 & $k=2$ & 4 & 2 & 9 & Central shear on $H\boxtimes\mathrm{Vec}(C_2)$, $+$ & \S\ref{sec:fermions}, \cite[\S7]{ALW} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_96}{2,96}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q22}{\hypertarget{K9-Q22}{68}} & 2 & $k=2$ & 4 & 2 & 7 & Central shear on $H\boxtimes\mathrm{Vec}(C_2)$, $-$ & \S\ref{sec:fermions}, \cite[\S7]{ALW} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1266}{2,1266}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q14}{\hypertarget{K9-Q14}{69}} & 2 & $k=2$ & 2 & 2 & 9 & Ising and $\mathrm{PSU}(2)_{10}$, quotient & \S\ref{sec:changes}, \S\ref{sec:qmodels} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_515}{2,515}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-HS3}{\hypertarget{K9-HS3}{70}} & 2 & $k=2$ & 4 & 1 & 9 & $H\boxtimes\Rep(S_3)$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_79}{2,79}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-FibS3}{\hypertarget{K9-FibS3}{71}} & 2 & $k=2$ & 2 & 1 & 7 & $\mathrm{Fib}^{\boxtimes2}$ with $S_3$ via swap & \S\ref{sec:changes}, \cite[Thm.~1.1]{R2} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1373}{2,1373}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-SwapF}{\hypertarget{K9-SwapF}{72}} & 2 & $k=2$ & 4 & 1 & 3 & Swap of the fermion quotient & \S\ref{sec:fermions}, \cite{Atlas9} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1983}{2,1983}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Orb18}{\hypertarget{K9-Orb18}{73}}$^*$ & 2 & $k=2$ & 6 & 1 & 5 & $C_3$-orbifold of $\mathrm{NG}(C_{18},18)$ & \S\ref{sec:ngcert}, \cite[Thm.~12.5]{IzOrb} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1848}{2,1848}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-AH3}{\hypertarget{K9-AH3}{74}}$^*$ & 2 & $k=2$ & 2 & 1 & 7 & Asaeda--Haagerup $\mathcal{AH}_3$ & \S\ref{sec:ah}, \cite[Table~3]{AH} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1372}{2,1372}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-D16}{\hypertarget{K9-D16}{75}} & 2 & $k=4$ & 1 & 1 & 7 & $\operatorname{Ad}(D_{16})$ at level $28$ & \S\ref{sec:affine}, \cite[\S7]{KO} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_1374}{2,1374}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-HP}{\hypertarget{K9-HP}{76}} & 2 & $k=6$ & 2 & 1 & 9 & $H\boxtimes P$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3} & \href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/case.html?id=R9_2_499}{2,499}\\ 
\bottomrule\end{tabular*}\par}
\smallskip
{\footnotesize\noindent Row numbers link to the catalogue. An asterisk marks a noncommutative ring.
$g,u,s$ count invertible simples, grading components and self-dual simples.
The Atlas entry $a,b$ links to the profile $\mathrm{R9}\_a\_b$.
\par}
\clearpage
\phantomsection
\pdfbookmark[2]{Table 1, maximum multiplicity at least three}{models-panel-3}
\noindent\textbf{Table \thetable\quad Maximum multiplicity at least three}\hfill\textit{35 realized rings}\par\smallskip
{\small\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.16}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrlrrrll@{}}\toprule
No. & $M$ & $D$ or $k$ & $g$ & $u$ & $s$ & Model or construction & Model reference\\\midrule
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L447}{\hypertarget{K9-L447}{77}} & 3 & 60 & 4 & 1 & 5 & $\Rep(\mathrm{SmallGroup}(60,7))$ & Thm.~\ref{th:46}, \cite{SmallClass}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L476}{\hypertarget{K9-L476}{78}} & 3 & 114 & 6 & 1 & 5 & $\Rep(\mathrm{SmallGroup}(114,1))$ & Thm.~\ref{th:46}, \cite{SmallClass}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-M26}{\hypertarget{K9-M26}{79}}$^*$ & 3 & 120 & 4 & 1 & 7 & $\mathrm{P}(6,2)[0]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A4}, Fig.~\ref{fig:subfactor}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-M27}{\hypertarget{K9-M27}{80}}$^*$ & 3 & 120 & 4 & 1 & 3 & $\mathrm{P}(6,2)[1]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A4}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-I2-1}{\hypertarget{K9-I2-1}{81}} & 3 & 120 & 1 & 2 & 9 & $\Rep(\mathrm{SL}_2(5))$ & Thm.~\ref{th:46}, \cite{SmallClass}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-I2-2}{\hypertarget{K9-I2-2}{82}}$^*$ & 3 & 120 & 1 & 2 & 7 & Outer twist of $\Rep(\mathrm{SL}_2(5))$ & \S\ref{sec:intmodels}, Thm.~\ref{th:46}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-G23}{\hypertarget{K9-G23}{83}} & 3 & 1092 & 1 & 1 & 9 & $\Rep(\mathrm{PrimitiveGroup}(14,1))$ & Thm.~\ref{th:46}, \cite{SmallClass}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W5}{\hypertarget{K9-W5}{84}}$^*$ & 3 & 40 & 4 & 2 & 7 & Dihedral extension, square one & \S\ref{sec:d40models}, \cite[Thm.~6.1]{EG}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-W8}{\hypertarget{K9-W8}{85}}$^*$ & 3 & 40 & 4 & 2 & 3 & Dihedral extension, square involution & \S\ref{sec:d40models}, \cite[Thm.~6.1]{EG}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Swap9}{\hypertarget{K9-Swap9}{86}} & 3 & $k=2$ & 4 & 1 & 9 & Swap of $H\boxtimes H$ & Thm.~\ref{th:swap}, \S\ref{sec:changes}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-AH2}{\hypertarget{K9-AH2}{87}}$^*$ & 3 & $k=2$ & 2 & 1 & 7 & Asaeda--Haagerup $\mathcal{AH}_2$ & \S\ref{sec:ah}, \cite[Table~2]{AH}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-G24}{\hypertarget{K9-G24}{88}} & 3 & $k=2$ & 1 & 1 & 9 & $G_{2,4}$ or $F_{4,3}$ & \S\ref{sec:affine}, \cite[\S7.3]{NRW}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-SwapP}{\hypertarget{K9-SwapP}{89}} & 3 & $k=3$ & 2 & 1 & 9 & Swap of $P\boxtimes P$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L306}{\hypertarget{K9-L306}{90}} & 4 & 144 & 4 & 1 & 7 & $\Rep(\mathrm{SmallGroup}(144,182))$ & Thm.~\ref{th:46}, \cite{SmallClass}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q1}{\hypertarget{K9-Q1}{91}} & 4 & $k=2$ & 4 & 2 & 9 & Klein near-group and Ising, $+,0$ & \S\ref{sec:qmodels}, \cite[Lem.~4.10]{EM}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q2}{\hypertarget{K9-Q2}{92}} & 4 & $k=2$ & 4 & 2 & 7 & Klein near-group and Ising, $+,1$ & \S\ref{sec:qmodels}, \cite[Lem.~4.10]{EM}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q3}{\hypertarget{K9-Q3}{93}} & 4 & $k=2$ & 4 & 2 & 7 & Klein near-group and Ising, $+,2$ & \S\ref{sec:qmodels}, \cite[Lem.~4.10]{EM}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q4}{\hypertarget{K9-Q4}{94}} & 4 & $k=2$ & 4 & 2 & 5 & Klein near-group and Ising, $+,3$ & \S\ref{sec:qmodels}, \cite[Lem.~4.10]{EM}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Q30}{\hypertarget{K9-Q30}{95}} & 4 & $k=3$ & 1 & 2 & 9 & Triality over $\operatorname{Ad}(D_{10})$ & \S\ref{sec:qmodels}, \cite[\S6.1]{EM}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-HH}{\hypertarget{K9-HH}{96}} & 4 & $k=2$ & 4 & 1 & 9 & $H\boxtimes H$ & \S\ref{sec:changes}, \cite[Thm.~1.1]{R3}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-Spin9}{\hypertarget{K9-Spin9}{97}} & 4 & $k=2$ & 4 & 1 & 7 & Diagram action at $A_{3,8}\subset D_{10,1}$ & \S\ref{sec:spinmodel}, \cite[\S20.4]{R6}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-E60}{\hypertarget{K9-E60}{98}} & 4 & $k=4$ & 4 & 1 & 9 & Diagonal fermions, self-dual split & \S\ref{sec:diagonalmodels}, \S\ref{sec:qmodels}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-E61}{\hypertarget{K9-E61}{99}} & 4 & $k=4$ & 4 & 1 & 7 & Diagonal fermions, dual split & \S\ref{sec:diagonalmodels}, \S\ref{sec:qmodels}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-P104}{\hypertarget{K9-P104}{100}} & 5 & 960 & 1 & 1 & 9 & $\Rep(\mathrm{SmallGroup}(960,11357))$ & Thm.~\ref{th:46}, \cite{SmallClass}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-A29}{\hypertarget{K9-A29}{101}} & 5 & $k=2$ & 1 & 1 & 7 & Local modules of $\mathrm{SU}(3)_9$ by $C_3$ & \S\ref{sec:threechar}, \cite[Ex.~6.24]{LI}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L478}{\hypertarget{K9-L478}{102}} & 7 & 72 & 8 & 1 & 3 & $\Rep(\mathrm{SmallGroup}(72,39))$ & Thm.~\ref{th:46}, \cite{SmallClass}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-G18}{\hypertarget{K9-G18}{103}} & 8 & 192 & 3 & 1 & 7 & $\Rep(\mathrm{SmallGroup}(192,1023))$ & Prop.~\ref{prop:free3}, \cite{SmallClass}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-NG42}{\hypertarget{K9-NG42}{104}} & 8 & $k=2$ & 8 & 1 & 5 & $\mathrm{NG}(C_4\times C_2,8)$ & \S\ref{sec:ngcert}, \cite[Table~2]{EvG}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-NG8}{\hypertarget{K9-NG8}{105}} & 8 & $k=2$ & 8 & 1 & 3 & $\mathrm{NG}(C_8,8)$ & \S\ref{sec:ngcert}, \cite[Table~2]{EvG}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-P107}{\hypertarget{K9-P107}{106}} & 9 & 360 & 1 & 1 & 9 & $\mathrm{P}(6,3)[0,0]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A5}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-M20}{\hypertarget{K9-M20}{107}}$^*$ & 10 & 168 & 6 & 1 & 7 & $\mathrm{T}(14,10)[0]$ & \S\ref{sec:gt}, \sourcefile{verification/rank9/results/twists.json}{A24}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L199}{\hypertarget{K9-L199}{108}} & 12 & 1176 & 3 & 1 & 5 & $\Rep(\mathrm{PrimitiveGroup}(49,18))$ & Thm.~\ref{th:46}, \cite{SmallClass}\\ 
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-E96}{\hypertarget{K9-E96}{109}} & 12 & $k=4$ & 4 & 1 & 7 & Quartic Ising, Clifford action & Thm.~\ref{th:quartic9}, \cite[Prop.~41.1]{R6C}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-G26}{\hypertarget{K9-G26}{110}} & 17 & 2520 & 1 & 1 & 7 & $\Rep(A_7)$ & Thm.~\ref{th:46}, \cite{SmallClass}\\ 
\addlinespace[2.5pt]
\href{https://sebastienpalcoux.github.io/grothendieck-ring-classification/rank9.html?id=K9-L163}{\hypertarget{K9-L163}{111}} & 47 & 2352 & 2 & 1 & 9 & $\Rep(\mathrm{PrimitiveGroup}(49,25))$ & Thm.~\ref{th:46}, \cite{SmallClass}\\ 
\bottomrule\end{tabular*}\par}
\smallskip
{\footnotesize\noindent Row numbers link to the catalogue. An asterisk marks a noncommutative ring.
$g,u,s$ count invertible simples, grading components and self-dual simples.
These rows lie beyond the published census through multiplicity two.
\par}
\clearpage
\renewcommand{\topic}{The cases still open}
\section{Restrictions on additional rings}\label{sec:boundary}
By Theorem~\ref{th:main} any additional ring has irrational $D$ and trivial universal grading. It must have $M\ge3$ by Corollary~\ref{cor:bounded}. With $g$ and $k$ as in Section~\ref{sec:models}, Table~\ref{tab:remaining} lists all pairs still to consider. Its third column counts \emph{known} examples in each pair, including those already settled by more specific arguments. A zero leaves the entire existence question open for that pair. In the rows with $g=2$ we count fixed points of multiplication by the nontrivial invertible object.

\medskip
\refstepcounter{table}\label{tab:remaining}
\noindent\textbf{Table \thetable\quad Where a further ring could occur}\par\smallskip
{\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.22}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrllr@{}}
\toprule
$g$&$k$& Known & Table~\ref{tab:catalogue} rows & Further possibilities & See\\\midrule
1 & 2 & 2 & \hyperlink{K9-G24}{88}, \hyperlink{K9-A29}{101} & Quadratic dimension field & \S\ref{sec:open}\\
1 & 3 & 1 & \hyperlink{K9-PP}{38} & Cubic dimension field & \S\ref{sec:open}\\
1 & 4 & 1 & \hyperlink{K9-D16}{75} & Quartic dimension field & \S\ref{sec:open}\\
1 & 5 & 0 & \textemdash & Simple rings only & \S\ref{sec:five}\\
1 & 6 & 0 & \textemdash & Simple and nonpointed cases & \S\ref{sec:sixdeg}\\
1 & 8 & 0 & \textemdash & Simple, even norm, 115 fields & \S\ref{sec:octicfields}\\
\addlinespace[3pt]
2 & 2 & 3 & \hyperlink{K9-FibS3}{71}, \hyperlink{K9-AH3}{74}, \hyperlink{K9-AH2}{87} & One, three or five fixed points & \S\ref{sec:lifts}\\
2 & 3 & 3 & \hyperlink{K9-S3P}{37}, \hyperlink{K9-PSU16}{39}, \hyperlink{K9-SwapP}{89} & One, three or five fixed points & \S\ref{sec:lifts}\\
2 & 4 & 0 & \textemdash & One, three or five fixed points & \S\ref{sec:lifts}\\
2 & 5 & 0 & \textemdash & One or three fixed points & \S\ref{sec:five}\\
2 & 6 & 1 & \hyperlink{K9-HP}{76} & Three fixed points & \S\ref{sec:sixdeg}\\
\addlinespace[3pt]
3 & 2 & 0 & \textemdash & Order-three action in rank eleven & \S\ref{sec:grid}\\
\addlinespace[3pt]
4 & 2 & 5 & \hyperlink{K9-HS3}{70}, \hyperlink{K9-SwapF}{72}, \hyperlink{K9-Swap9}{86}, \hyperlink{K9-HH}{96}, \hyperlink{K9-Spin9}{97} & Two moving pairs and one fixed point & \S\ref{sec:fourtwo}\\
4 & 4 & 3 & \hyperlink{K9-E60}{98}, \hyperlink{K9-E61}{99}, \hyperlink{K9-E96}{109} & Distinct stabilizers, two negative signs & \S\ref{sec:proper}\\
\bottomrule\end{tabular*}\par}
\medskip

The $19$ examples in this table together with rows~\hyperlink{K9-PSU17}{40}, \hyperlink{K9-Orb18}{73}, \hyperlink{K9-NG42}{104} and~\hyperlink{K9-NG8}{105} give all $23$ examples in class~A. Theorem~\ref{th:full} identifies the unique ring in degree nine. Theorem~\ref{th:septic} excludes degree seven. In degree eight the norm of $D$ must be even and at most $115$ fields remain, or $62$ in the presence of a pseudo-unitary conjugate (Theorems~\ref{thm:octicodd} and~\ref{th:octfields}). Bounding the fields leaves the possible values of $D$ in each field to be determined.

There is a separate distinction between a finite list of fields and a finite list of rings. In degree six, in the presence of a proper nonpointed subcategory, Theorem~\ref{th:sixdeg} proves finiteness of the rings but leaves their enumeration open. In degree five Theorem~\ref{th:five} excludes every such subcategory.

Section~\ref{sec:open} proves that these fourteen pairs suffice. Any further noncommutative ring must have $g\le2$ and $2\le k\le4$. No finiteness statement for all rank-nine rings follows from these restrictions. In particular the value $47$ in row~\hyperlink{K9-L163}{111} is the largest coefficient exhibited here. We have no general upper bound for $M$.
\clearpage
\renewcommand{\topic}{Contents}
\pdfbookmark[0]{Contents}{contents}
\begingroup\small\tableofcontents\endgroup
\unitpart{Tools and constructions}{Tools and constructions}{We fix the two orders used in the obstruction arguments. We then describe the constructions that occur in several parts of the catalogue.}
\section{Rings, dimensions and the two orders}\label{sec:scope}
For simples $X_i$ in a complex fusion category $\mathcal C$, let
$N_{ij}^h=\dim\Hom(X_h,X_i\otimes X_j)$. We identify two tensors when a single bijection of their bases preserves the unit and all these coefficients. Duality gives a based isomorphism to the opposite ring. In the verification files the indices start at zero, with $X_0=1$. We use the row convention $(L_i)_{jh}=N_{ij}^h$, so $L_iL_j=\sum_h N_{ji}^h L_h$ and $L_{i^*}=L_i^t$.

A \emph{line} is an invertible simple. A \emph{proper subring} here means a nontrivial proper fusion subring spanned by simples. It determines a fusion subcategory in every realization. A ring is \emph{simple} if there is no such subring and \emph{perfect} if its only line is the unit. We call a ring graded if its universal grading group $U(\mathcal C)$ is nontrivial. The subring generated by the supports of $X_i X_i^*$ is the adjoint subring, the neutral component of this grading. The distinct supports of its products with individual simples give the components \cite{GN}.

\paragraph{Lower ranks.}
We use the classifications in \cite{R2,R3,R4,R5,R6,R7,R8}. Their counts in ranks two through eight are
\[
                       2,\ 5,\ 15,\ 17,\ 61,\ 33,\ 134 .
\]
The file \sourcefile{verification/rank9/input/lower.json}{input/lower.json} is indexed by rank and local identifier. The program \sourcefile{verification/rank9/checks/lower.py}{checks/lower.py} reconstructs the first two ranks from the stated rules and compares the others in their original bases with the cited catalogues. It derives the integral list and the inputs for the graded search. In particular, no condition from the rank-nine census enters these lists. When a realization has a proper subcategory we test the based ring of the latter against the corresponding list. To pass a categorical property from the list to a subcategory we need it for \emph{every} categorification of that ring. The distinction matters already in rank six, as we will see in Section~\ref{sec:gradedQ}.

\subsection{Notation and hypotheses on dimensions}
Write $d_X=\FPdim X$, $D=\sum d_X^2$, $K=\Q(D)$ and $k=[K:\Q]$. The intrinsic global dimension is denoted by $E=\sum_X |X|^2$, where $|X|^2$ is the squared norm. A positive conjugate means a Galois conjugate category with $E=D$, equipped with its positive spherical structure. Conjugation of the category leaves the based multiplication unchanged.

\paragraph{Frobenius divisibility.}
Write $\overline{\Z}$ for the algebraic integers and $|X|$ for the positive square root of the squared norm. Burciu, Palcoux and Shen \cite[Theorems 1.1, 1.2 and Proposition 9.1]{BPS} give, without any pivotality assumption,
\[
     E/|X|\in\overline{\Z},\qquad
     \dim(\mathcal C_{\rm ad})/|X|\in\overline{\Z}.
\]
In a positive conjugate these become $D/d_X,\ D/(|U(\mathcal C)|d_X)\in\overline{\Z}$. The distinction between intrinsic and Perron dimensions is essential before passage to such a conjugate. An integral or weakly integral category is already pseudo-unitary \cite[Proposition 8.24]{ENO}. For an indecomposable finite semisimple module category over a pseudo-unitary fusion category of dimension $N$, normalize its simple Perron dimensions by $\sum_i d_i^2=N$. The module assertion gives $N/d_i\in\overline{\Z}$. In particular if $N$ and $d_i^2$ are integers then $d_i^2\mid N^2$. We will use this before enumerating the actions on grading components.

\paragraph{The two orders.}
We recall \cite[\S\S5.7--5.9]{LI} and \cite[\S2]{R7}. In the sphericalization choose one lift of each simple, with the other obtained by multiplication by the sign $\epsilon$. Quotient by $\epsilon=+1$ for the ordinary ring and by $\epsilon=-1$ for the signed order. In the latter the lifted dimensions $e_X$ satisfy $e_X^2=|X|^2$ and the structure constants are signed differences, bounded in absolute value by the ordinary ones and congruent to them modulo two. The based trace $\tau$ reads the unit coefficient. Over $\C$ it has the expansion
\[
       \tau=\sum_V \frac{\operatorname{tr}_V}{f_V},\qquad
       \sum_V \frac{m_V}{f_V}=1,\qquad
       \sum_V m_V^2=9,\qquad m_V=\dim V.
\]
Here $f_V$ is the formal codegree in the quotient convention. The character degrees are $1^9$, $1^5,2$ or $1,2,2$ because of the dimension character. A scalar orbit of size $k$ thus leaves only $9-k$ positions counted with squared degrees. With irrational $D$ there are at most five such scalar positions in a noncommutative algebra.

Use $I$ for right adjoint induction to the center and $F$ for forgetting. In a positive category the central label $A_V$ over the unit has twist one, dimension $D/f_V$ and multiplicity $m_V$. In the sphericalization the two quotients together index these labels, with dimensions $E/f_V$, since upstairs the global dimension and the codegrees both double. We use the normalized modular matrix $S$ and twists $T$. For a cyclotomic automorphism $\sigma$, forget the translate of the vacuum. The resulting simultaneous induction unit for $\sigma$ acts on each quotient module by $f_V/\sigma(f_V)$, by \cite[Lemma 2.1]{R7}. In particular it has ordinary dimension $D/\sigma D$, even when the category has no known spherical structure. We use $J$ locally for the central sign when working in this double cover. Symbols for individual simples, group elements and parameters are local to each calculation.

\paragraph{Field and local restrictions.}
By \cite[Propositions 5.19 and 5.20]{LI} all quotient codegrees lie in the totally real abelian field $K$. If the universal grading is trivial, the ordinary and signed dimension characters both generate exactly $K$. In particular $D$ occurs only once as an ordinary codegree in this case. A fusion subcategory of rank $b<9$ has simple Perron field degree at most $\min(b,9-b)$. Indeed its action both on itself and on its complement contains the Perron character, hence all its conjugates since the matrices are integral. Likewise, every homogeneous component contains the Perron character for the action of the neutral component. The latter has dimension $D/|U(\mathcal C)|$, so $k|U(\mathcal C)|\le9$. In particular the grading is trivial for $k\ge5$.

In the signed order the complementary modules are those outside the orbit of $e$. If their codegrees are rational and either $k\le3$ or $D$ is a unit at a dyadic place, \cite[Proposition 5.19]{LI} gives a positive conjugate. In degree two it suffices instead that $\Tr_{K/\Q}(1/D)\le\Tr_{K/\Q}(1/E)$. With trivial grading and odd norm of $D$, \cite[Theorem 3.2]{R7} gives sphericality and gives a positive conjugate in particular when $k>9-k$.

For a nontrivial character $\eta$ of $\Gal(K/\Q)$, let $c_\eta$ be its conductor and put $\mathcal F_\eta(x)=\sum_\sigma\eta(\sigma)\sigma x$. With trivial grading the Fourier estimates of \cite[Lemma 6.19 and Theorem 6.20]{LI} give
\[
 \bigl|\mathcal F_\eta(1/D)\bigr|^2
     \le\frac{\min(2,\gcd(c_\eta,4))}{c_\eta},
 \qquad
 \bigl|\mathcal F_\eta(1/D)\bigr|^2\le 1/c_\eta
             \quad\text{in a positive conjugate}.
\]
Indeed, in the two-order estimate write $P,Q$ for the ordinary and signed sums, respectively, of $|\mathcal F_\eta(1/f_V)|^2/k$ over simple modules. The Perron orbit alone contributes $|\mathcal F_\eta(1/D)|^2$ to $P$. Use $c_\eta(2P+Q)\le4$ and $c_\eta P\le\gcd(c_\eta,4)$. In the positive case use the spherical estimate with $(l,m)=(1,0)$. We also use joint bounds for $S$ and $ST^2S$ when both the codegrees and the second indicators are available.
\section{Realizations and how to identify them}\label{sec:construction}

A construction must give a fusion category and identify its based ring. We explain the identifications separately from the searches for exclusions. In particular none of the existence arguments requires completeness of the census. We give the arguments here that recur or that otherwise require looking up several files. The integral group and action constructions are treated in Sections~\ref{sec:gt} and~\ref{sec:gradeI}. We give the remaining constructions with the corresponding structural results. The proof index in \cite{R9data} specifies these references for each row.

\subsection{Unitary structures}\label{sec:unitary}
For every example we can choose a unitary model. We record the permanence results used for this assertion, which concerns existence. No assumption on the unitarity of an unknown category is made anywhere in the classification.

\begin{lemma}\label{lem:unitary}
For complex fusion categories, unitarizability passes to fusion subcategories, Deligne products, Morita duals, equivariantizations, and finite group extensions. This also applies to modules for a connected separable commutative central algebra.
\end{lemma}
\begin{proof}
Restriction and products are immediate, taking replete subcategories. A semisimple indecomposable module category over a unitary fusion category is represented by a $Q$-system \cite[Corollary 3.8]{CGGH}. The dual is therefore unitarizable via bimodules. For the central algebra use the fully faithful tensor functor from right modules to bimodules given by the central left action. For an action of a finite group replace the tensor autoequivalences up to tensor isomorphism by unitary ones and transport the coherence maps. These maps are then unitary by \cite[Theorems 1 and 2]{Reutter}. Equivariant structures can be made unitary by averaging the inner products.

For extensions, we check the complete unitarity hypothesis of \cite[Definition 5.13 and Theorem 5.17]{GHR}. A unitarizable fusion category has a unique unitary structure up to unitary equivalence \cite[Theorem 1]{Reutter}. Any semisimple module category is unitarizable by the $Q$-system result, applied to each indecomposable summand. A module equivalence can then be made unitary up to isomorphism by \cite[Theorem 8]{Reutter}. Two such choices are unitarily isomorphic by taking the unitary part of a module isomorphism, since its positive part also intertwines the unitary module constraints. These arguments apply also to the product with the reverse category, so both hypotheses of the extension theorem hold.
\end{proof}

For affine categories at positive integral level use \cite[Theorem 5.5]{Tener}. For the Ising and half-$E_6$ categories take the usual unitary models. The latter is the even part of the $E_6$ subfactor, with its central fermion as in \cite[\S7]{ALW}. For the Clifford example use the unitary realization of \cite[Theorem 22.1]{R6} and the action of \cite[\S41.2, Proposition 41.1]{R6C}. The conformal model uses \cite[\S20.4]{R6}. The near-group models with eight lines and the order-three orbifold use the exact parameters in Section~\ref{sec:ngcert}. The lemma also applies to the graded modifications, quotients and extensions below. In particular one need not infer unitarity from formal dimensions.

\subsection{Products, actions and changes of multiplication}\label{sec:changes}
Write $\mathcal H$ for half-$E_6$, $\mathcal P_5$ for the even subcategory at $\mathrm{SU}(2)_5$ and $\mathcal I$ for Ising. The five rank-three rings have models
\[
    \mathrm{Vec}_{C_3},\quad\Rep(S_3),\quad \mathcal I,\quad
    \mathcal H,\quad\mathcal P_5 .
\]
All fifteen unordered Deligne products and all five equivariantizations of equal squares by factor interchange occur in Table~\ref{tab:catalogue}. Some admit other descriptions in the table. The product tensors are Kronecker products.

For a $C_2$-action an orbit of size two gives a single simple with underlying sum. A fixed simple gives two lifts distinguished by a sign. At a free output orbit use its ordinary multiplicity at one representative after forgetting. At a fixed output the multiplicity is half the sum of the ordinary dimension of the Hom space and the trace of the involution on it, with the three chosen signs included. This trace vanishes if either input is free, since the summands are exchanged. In the swap construction the ordinary multiplicity at a fixed triple is $(N_{ij}^k)^2$, and the trace before the signs is $N_{ij}^k$, by interchanging the two Hom factors. For the $S_3$-action on the Fibonacci square through the swap, first equivariantize by the trivially acting $C_3$. The resulting factor $\Rep(C_3)$ is then acted on by inversion, simultaneously with the swap. This gives \texttt{R9\_2\_1373}.

For a $C_2$-graded category and a central line $h$ of order two in degree zero we will use the modification that replaces $XY$ by $hXY$ on two odd inputs. The central structure and $h^2\simeq 1$ give the bimodule equivalences for this change. In extension terminology the value at the odd pair is a normalized two-cocycle in the central lines of the neutral category, since this line is invariant. The last pentagon obstruction is scalar and $H^4(C_2,\C^\times)=0$ \cite[Theorem 1.3]{ENOHomotopy}. In cases where the line is initially only central in the neutral category we verify this invariance separately. The following are the choices for the small products. The Ising fermion is $\psi$.
\[
\begin{array}{c|l|l|l}
 &\text{initial category}&\text{parity}&h\\\hline
 W2&\mathcal I\boxtimes\mathcal I&\text{first}&1\boxtimes\psi\\
 W4&\mathcal I\boxtimes\mathcal I&\text{total}&\psi\boxtimes\psi\\
 W20&\mathcal I\boxtimes\Rep(S_3)&\text{first}&1\boxtimes\mathrm{sgn}\\
 W46&(\mathcal I\boxtimes\mathcal I)^{C_2}&\text{total}&(\psi,\psi)_+\\
 W66&\mathrm{SO}(11)_2&\text{spin}&\text{nontrivial line}\\
 Q6&\mathrm{SU}(2)_8&\text{label modulo two}&V_8\\
 Q20&\mathcal H\boxtimes\mathcal I&\text{second}&\text{first fermion}
\end{array}
\]
The plus structure on the diagonal in $W46$ is the ordinary swap identification. For $W3$ restrict the crossed product of the Ising square by the swap to the cyclic subgroup generated by $((1,0),\mathrm{swap})$ of $C_2^2\rtimes C_2$. For $W17$ take the full subcategory of $\mathcal I\boxtimes\mathrm{Vec}_{S_3}$ where the parity and permutation sign agree. The three order-eight Tambara--Yamagami examples use the three abelian groups with the standard symmetric pairing on cyclic factors \cite{TY}. In $Q14$ take modules for the diagonal fermion algebra $1+(\psi,V_{10})$ in the product of Ising with the even part at level ten. The diagonal boson acts freely, since the fixed weight five is absent. The multiplicity of an output orbit is the sum of the two multiplicities by free module adjunction.

\subsection{The affine checks}\label{sec:affine}
For $\mathrm{SU}(2)_k$ one uses $V_iV_j=\sum V_a$ for $a=|i-j|,|i-j|+2,\ldots,\min(i+j,2k-i-j)$. The even parts at levels sixteen and seventeen already have rank nine. For the modular examples compare \cite[\S7.3]{NRW}. We also use the affine categories $B_5$ at level two, $G_2$ at level four and $F_4$ at level three. The last two give a single based ring with $D=240+96\sqrt6$. In the Sage ordering of \sourcefile{verification/rank9/checks/affine.py}{checks/affine.py} a permutation from the former to the latter, in image notation, is
\[
                  (0,1,2,7,6,8,3,5,4).
\]
The check \sourcefile{verification/rank9/checks/affine_again.py}{checks/affine\_again.py} computes the tensors separately from Cartan matrices and the Weyl sum in \cite[(2.4)]{Gannon}, followed by Verlinde. The scalar on the Weyl sum cancels from the fusion matrices. For the local-module cases we fix the positive vacuum normalization.

Here are details for resolving fixed weights. For the simple currents of order $p=2$ at $\mathrm{SU}(2)_{16},\mathrm{SU}(2)_{28}$ and $p=3$ at $\mathrm{SU}(3)_9$, the local weights have just one fixed weight $f$, respectively $8,14,(3,3)$. Each free orbit gives one simple and $f$ gives $p$ simples, all restricting to $f$. For the first two cases take the even labels and pair $j$ with $k-j$ \cite{KO}. For the third take
\[
              (0,0),\ (4,1),\ (2,2),\ (1,1),\ (3,0),\ (0,3)
\]
as representatives of free orbits for the cyclic rotation of affine coordinates \cite[Example 6.24]{LI}. Let $S$ be the original normalized matrix and $S'$ its counterpart on local modules. The branching matrix intertwines the modular matrices \cite[(1.1)]{Gannon}. Therefore for free representatives $a,b$ and split labels $f_i$,
\[
 S'_{ab}=p S_{ab},\qquad S'_{af_i}=S_{af},\qquad
 S'_{f_i f_j}=\frac{S_{ff}}p+\frac{\xi}{t^3}\Big(\delta_{ij}-\frac1p\Big).
\]
Indeed the branching relation determines the sum on the split block. On differences the twist is the scalar $t=\theta_f$, and $(S'T')^3=\xi S'^2$ gives $S'=\xi/t^3$ there, where $T'$ denotes unshifted twists and $\xi=\exp(2\pi\mathrm i c/8)$ at central charge $c$. The anomaly is unchanged by the branching relation. The three scalars are respectively $1,-\mathrm i,1$. The program verifies the intertwining identities and evaluates all products exactly. This recovers the neutral part for $Q30$, the even $D_{16}$ ring and $A29$. The latter has one dual pair, over $(3,0),(0,3)$.

\subsection{The Asaeda--Haagerup rings}\label{sec:ah}
Use the two even parts $\mathcal{AH}_2,\mathcal{AH}_3$ of \cite[\S4.3, Tables 2 and 3]{AH}. The line and one more object generate their complexified rings. We spell out a correction when using Table 3 of the cited preprint. In its notation,
\[
 \Pi=\mu+\beta\mu+\nu,\qquad
 \Psi=\xi+\beta\xi+\xi\beta+\beta\xi\beta,\qquad
             \mu^2=1+\Psi+2\Pi .
\]
The coefficients of $\Pi,\Psi$ are interchanged in that entry. Indeed put $B=\xi^2-1-\xi$ and $C=\xi\beta\xi-\beta\xi\beta$. Then $B=\mu+\nu$ and $C=\mu+\beta\mu$, whence $2\nu=B+\beta B-C$. The row of $\xi$ and multiplication by $\beta$ now give the matrices for both $\nu$ and $\mu$ without using the disputed product. Squaring the latter gives the displayed formula. As a check, with $d=4+\sqrt{17}$, the dimensions of $\Pi,\Psi$ are $3d-1,2d+2$, and $1+(2d+2)+2(3d-1)=d^2$. This agrees with the full tensor used in \cite{Atlas9}. The two even parts have the same $D$ and different maximum multiplicities.

\subsection{The cyclic and split orbits}\label{sec:cyclicmodels}
Here are the constructions for $W21$--$W24$ and $W49$--$W52$, with details of the descent for $W50$. They realize the corresponding examples in \cite{Atlas9}. We take the right half-braiding convention $c_g(X):gX\to Xg$.

In a Tambara--Yamagami category on $C_n$ take the standard pairing and the positive choice of $1/\sqrt n$. An orthogonal automorphism acts on the skeleton by relabeling, including the summands of the square of the nonline $m$ \cite[Proposition 4.8]{GNN}. A monoidal involution preserving parity may have its square coherence multiplied by the parity character. This gives another action since the character is invariant. For $W51,W52$ take multiplication by three on $C_8$. For $W23,W24$ use the product of the category on $C_3$ with $\mathrm{Vec}_{C_3}$ and invert both groups. In each pair, take the ordinary and then the changed coherence. On the fixed odd simple the second choice gives equivariant structures with square $-1$. Thus the trace for two such inputs and a fixed even output changes sign.

For the other four constructions put $\zeta=\exp(2\pi\mathrm i/n)$ and use the pointed factor $\mathrm{Vec}_{C_n}^{\Omega}$ with
\[
 \Omega(a,b,c)=\zeta^{p a\lfloor(b+c)/n\rfloor},\qquad
 J(a,b)=\zeta^{-p a[\,b>0\,]},\qquad 0\le a,b,c<n .
\]
Here $J$ is the tensorator for inversion, from the product of the images to the image of the product. Its coboundary in this convention is
$J(a,b)J(a+b,c)/(J(b,c)J(a,b+c))=\Omega(-a,-b,-c)/\Omega(a,b,c)$
and its product with the pullback under inversion is one.

\paragraph{A cyclic group of nine lines.}
For $W21,W22$ take $(n,p)=(9,3)$ and tensor with the Tambara--Yamagami category on $C_3$. In the latter choose the central line $z$ over the generator with half-braidings $\omega^b$ at $b$ and $\omega$ at $m$, where $\omega=\zeta^3$. These are the inverse-orientation formulas of \cite[\S4.1, Proposition 4.1]{GNN}. Its central cube is the unit. In the pointed factor take the lift of $3$ with half-braiding $\zeta^{2a}$ at $a$. Its central cube has exponent $6a+3a$. The product $g=(z,3)$ has trivial self-braiding and the restricted associator is trivial. Take modules for the regular algebra on $\langle g\rangle$. All orbits are free, yielding
\[
 u^9=1,\quad uX_r=X_ru=X_{r+1},\quad
 X_rX_s=\sum_{j=0}^2 u^{r+s+3j}\quad(r,s\in C_3).
\]
Inversion on both factors transports the lift of $3$ to its inverse with exponent $4a$, and sends $z$ to $z^2$. Its tensorator restricts trivially to the algebra, so the action descends. Use both parity choices as above, with $X_r\mapsto X_{-r}$. The trace at $X_0X_0\to 1$ before the change is one, from the channel $mm\to 0$ of charge zero.

\paragraph{The two Moore--Read actions.}
In $\mathcal I\boxtimes\mathrm{Vec}_{C_{16}}^\Omega$, with $p=2$, take the parity subcategory $\mathcal B$ of pairs $(i,a)$ for which $a$ is odd exactly at the Ising nonline. Write $i=0,1,2$ for the unit, fermion and nonline. The central lift of $g=(1,8)$ has half-braiding exponent
\[
             \beta(i,a)=7a+e_i\pmod {16},\qquad (e_0,e_1,e_2)=(0,8,12).
\]
This uses the Ising central fermion. The pointed central square has exponent $14a+2a$. The self-braiding is one. Use modules for $1+g$ to get a category $\mathcal D$ of dimension sixteen. The action of $g$ on simples is free. Taking representatives $(0,2a),(2,2r+1)$ gives
\[
 u^8=1,\qquad uX_r=X_ru=X_{r+1},\qquad
 X_rX_s=u^{r+s+1}+u^{r+s+5}\quad(r,s\in C_4).
\]
For $W49$, inversion on the pointed factor with the preceding tensorator preserves the central algebra and descends with $u\mapsto u^{-1}$ and $X_r\mapsto X_{-r-1}$.

For $W50$ use a different functor on $\mathcal B$,
\[
  F(i,a)=(i+a/2\bmod 2,\,3a)\quad(i=0,1),\qquad
  F(2,a)=(2,3a).
\]
We give explicit phases for the action. Write $X=(i,a),Y=(j,b)$ and let $\ell$ be the Ising label in a channel $Z\subset XY$. Put $a=2r+\epsilon$, $b=2s+\delta$ with $\epsilon,\delta=0,1$. Use $\zeta=\exp(2\pi\mathrm i/16)$. On this channel the tensorator $F(X)F(Y)\to F(XY)$ is $\zeta^J$, where
\[
\begin{split}
 J(X,Y,Z)&=-6a\lfloor 3b/16\rfloor+8L,\\
 L&=\epsilon\left(\binom{s+1}{2}+(1-\delta)rs\right)+
 \begin{cases} is &\epsilon=0,\\
   j(r+s+1)&(\epsilon,\delta)=(1,0),\\
   \ell(s+1)&(\epsilon,\delta)=(1,1).
 \end{cases}
\end{split}
\]

Here is a check of the tensorator. Take its coboundary as for inversion above, keeping the intermediate channels. The first term gives the change of pointed associator by the carry formula. For three inputs of charges $a,b,2t+\nu$ let the third Ising label be $k$, the output $h$ and the two intermediate labels $u,v$, in left and right bracketing. Modulo two the coboundary of $L$ vanishes except in the following parities, where it is
\[
 \begin{array}{c|l}
 010& it+rk+rt\\
 101& j(r+s+t+1)+sh+s(r+s+t+1)\\
 111& u(s+t+1)+v(r+s+1)+(r+s+1)(s+t+1).
 \end{array}
\]
These are precisely the changes of the Ising associator signs $ik,jh,uv$ respectively, by the Tambara--Yamagami formulas. The modulus $1/\sqrt2$ in the last case is unchanged. Also $Fg=g$, $J(g,g,\mathbf1)=0$ and $J(g,X,gX)-J(X,g,gX)=\beta(FX)-\beta(X)$ modulo sixteen. Thus the identity on $1+g$ transports the central algebra, giving $u\mapsto u^{-1}$ and $X_r\mapsto X_{3r+1}$ after descent.

The square on labels is $KX=g^\epsilon X$. Give $K$ the tensorator moving $g^\delta$ to the left across $X$ by the inverse half-braiding, then multiplying the powers of $g$. Its exponent $A$ and the change of $L$ are given by
\[
 \begin{array}{c|rrrr}
 (\epsilon,\delta)&00&01&10&11\\ \hline
 A+2a\delta[b\ge8]&0&-7a-8i&8j&-7a-12+8(\ell+1)\\
 L+L\circ F\pmod2&rs&i+rs+r&j+rs+s&\ell+rs+1 .
 \end{array}
\]
Indeed the pointed associator in the crossing contributes $-2a\delta[b\ge8]$. The remaining terms in the first row come from $-\delta\beta(X)$ and the Ising signs just used. Set $q(a)=3a^2+(4a+2)\epsilon$ modulo $32$. Since $\lfloor9b/16\rfloor=s+\delta[b\ge8]$, the four columns give
\[
   2(J+J\circ F-A)=q(a)+q(b)-q(a+b)\pmod {32}.
\]
Hence $\exp(2\pi\mathrm i q(a)/32)$ gives a monoidal comparison $F^2\to K$, trivial on the algebra. On free modules let $\tau_X:gX\to X$ be the identification given by multiplication, writing the algebra on the left. The tensorator of $K$ makes $\tau_X^\epsilon$ monoidal, where $\tau_X^0=1_X$. By the inverse tensorator of $F$ one has $F(\tau_X)=\zeta^{-J(g,X,gX)}\tau_{FX}=(-1)^r\tau_{FX}$. Since $q(3a)-q(a)=16\epsilon r\bmod32$, the resulting square identification $\eta:F^2\to\mathrm{Id}_{\mathcal D}$ satisfies $F\eta=\eta F$.

In both actions only $1,u^4$ are fixed. Their lifts square to one, for $W50$ since $q(8)=0$ and $J((0,8),(0,8),\mathbf1)=0$. This determines both tensors by the orbit and trace formula. File \sourcefile{verification/rank9/checks/descent.py}{checks/descent.py} checks all $640$ channels and $18\,432$ associator entries. A separate solution by elimination in \sourcefile{verification/rank9/checks/coherence.py}{checks/coherence.py} gives \sourcefile{verification/rank9/results/cover.json}{results/cover.json}.

\subsection{Two rank-one odd components}\label{sec:hopf20}
In $W108,W109$ the even category has dimension twenty. There is just one odd simple $M$. The products $XM=MX=d_XM$ and $M^2=\sum d_X X$ over the even simples are forced by reciprocity. We recall both constructions from \cite{Atlas9}.

For $W108$ act on the Tambara--Yamagami category on $C_5$ by $C_2^2$ through inversion in the first coordinate. Modify the compositors at $(a,b),(c,d)$ by parity to the power $bc$. This is a normalized cocycle. On the nonline the twisted stabilizer algebra has two anticommuting involutions, hence is $M_2(\C)$. On the lines the equivariantization is $\Rep(D_{10}\times C_2)$, with the dihedral group of order ten. This gives the first model.

For $W109$ use the twenty-dimensional Hopf algebra $A_1$ in the construction of \cite[Proposition 2.2.4]{AN}, in the following coordinates. With $a,c\in C_5$ and $e,b,f,d\in C_2$, put
\begin{align*}
 B(a,e,b)B(c,f,d)&=[e=f](-1)^{ebd} B(a+(-1)^b c,e,b+d),\\
 \Delta B(a,e,b)&=\sum_{s=0}^1 B(a,s,b)\otimes B((-1)^s a,e-s,b),\\
 B(a,e,b)^*&=(-1)^{eb}B(-(-1)^b a,e,b).
\end{align*}
The unit is the sum of $B(0,e,0)$, the counit is $[e=0]$ and the antipode replaces $-(-1)^b a$ in the last formula by $-(-1)^{b+e}a$. The Haar functional $h(B(a,e,b))=[a=b=0]/2$ is positive, with orthogonal basis of equal norms. For the root $\zeta_5=\exp(2\pi\mathrm i/5)$ use the symmetric Hopf pairing
\[
  P(B(a,e,b),B(c,f,d))=[e=d][f=b]\zeta_5^{ac}\mathrm i^{bd}.
\]
The inverse matrix is $\overline P/5$. Take this as the copairing $\gamma$ in \cite[Corollary 3.19]{DR}. In ordinary vector-space notation the two copairing identities on inversion are
\[
  (\Delta\otimes1)\gamma=\gamma_{13}\gamma_{23},\qquad
  (1\otimes\Delta)\gamma=\gamma_{12}\gamma_{13}.
\]
They follow from the Hopf pairing identities and are checked directly. This uses the copairing in the associator. The map out of the dual with its reversed operations in \cite[(2.28)]{DR} includes an antipode, which cancels the inverse antipode in that formula. The antipode is involutive and adjoint to itself for $P$. The distinguished line is trivial, and $\lambda=\sqrt{20}\,h$ satisfies $(\lambda\otimes\lambda)(1\otimes S)\gamma=1$. Thus the symmetry and normalization conditions hold. The construction and rigidity in \cite[Theorem 2.5 and \S3.6]{DR} give a $C_2$-extension of the representation category with odd part equivalent to vector spaces.

For each $e$ there are two characters of degree one, supported at $e$, with values $(-1)^{sb}\mathrm i^{eb}$ for $s=0,1$. The other two at $e$ are two-dimensional with values $[b=0](\zeta_5^{ja}+\zeta_5^{-ja})$ for $j=1,2$. Indeed the generator of order five has two opposite weights and the other generator exchanges them with square $(-1)^e$. These representations exhaust dimension twenty. File \sourcefile{verification/rank9/checks/hopf20.py}{checks/hopf20.py} verifies the Hopf identities, pairing and all character products by exact arithmetic. In particular the lines form a cyclic group of order four, distinguishing the two cases.

\subsection{Two central-fermion constructions}\label{sec:fermions}
Write $1,f,x$ for the objects of $\mathcal H$, with $x^2=1+f+2x$. We need a shear and a swap from the earlier constructions in \cite{Atlas9}. We include the signs since either a missing crossing or changing a coherence can change the based ring.

\paragraph{The shear.}
On $\mathcal H\boxtimes\mathrm{Vec}_{C_2}$ set $F(X,h)=(f^h X,h)$. Use the central fermion to move $f^k$ past $X$ to the left in the tensorator, then multiply the powers of $f$. This is monoidal by the half-braiding equations. In the square of the functor the crossing of two fermions contributes $(-1)^{hk}$. Both $\eta_{X,h}=(\pm\mathrm i)^h$ give monoidal square identifications with $F\eta=\eta F$.

Let $p$ be the sign line, and take the trivial lifts $f,a$ of $f,x$ in degree zero. In degree one there is one free orbit $Y$ over the lines and two lifts $b,pb$ of $x$. The lines form $\langle f,p\rangle=C_2^2$. We have $fa=af=a$ and $fb=bf=pb$. For the latter identity the left product acquires the crossing $-1$. On the right use $u:fx\to x$ and $v=u c_x^{-1}:xf\to x$, where $c$ is the fermion half-braiding. Naturality at $u$ and $c_f=-1$ give $v(u\otimes1)=-u(1\otimes v)$. Forgetting and translating by the lines now gives
\begin{align*}
 a^2&=1+f+2a,& Y^2&=(1+p)(1+f),\\
 aY&=(1+p)b,& bY&=(1+p)a,\\
 ab&=Y+(1+p)b,& b^2&=p^t(1+pf)+(1+p)a .
\end{align*}
The products are symmetric. Changing the square coherence multiplies an equivariant structure on $b$ by $\mathrm i$, reversing the sign on its pairing into the unit. Thus both $t=0,1$ occur, giving $Q21,Q22$.

\paragraph{Ordinary swap on a quotient.}
Use two copies of the same $\mathcal H$ and take modules for $A=1+(f,f)$. The free images of $(f,1),(x,1),(1,x)$ are $g,a,a'$. The resolutions of $(x,x)$ are $u,v$, exchanged by duality for this choice of fermions \cite[Chapter 6]{R6old}. They are exchanged by $g$. We have
\[
 aa'=u+v,\quad au=av=a'+u+v,\quad
 u^2=v^2=g+a+a'+u+v,\quad uv=1+a+a'+u+v .
\]
These also follow from the split calculation below with both factors $\mathcal H$. The ordinary swap acts on $A$ by identity on the two summands. It interchanges $a,a'$ and preserves both resolutions, since the two module actions are opposite signs of the same tensor square.

Equivariantize. The sign is $p$, and a lift $t$ of $g$ has $t^2=p$. To see this take components in degrees $(f,1),(1,f)$ of the free module, with the swap exchanging them. The four coefficients of its balanced multiplication to $A$ have signs $(+,+,-,-)$ in row order. Indeed right multiplication exchanges the components, while left multiplication has the extra crossing with one fermion. Simultaneous exchange therefore negates the product. The lift is central, since both $(f,1),(1,f)$ centralize the algebra, their free images agree in the center, and all nonzero identifications of the underlying simples are proportional. The object $X$ over $a+a'$ is fixed by $t$. For a lift $Y$ of $u$, write $G=\sum_{j=0}^3 t^j$ and $V=GY$. The rules are
\[
         X^2=G+2X+V,\qquad XY=YX=X+V,\qquad
         Y^2=t+X+(t^2+t^3)Y .
\]
Indeed the last product first has exponents $a,b,c$ in place of $1,2,3$, with $a,c$ odd and $b$ even, by forgetting. Reciprocity gives $b+c=a\bmod 4$ and replacing $Y$ by $t^rY$ normalizes the exponents. This gives \texttt{R9\_2\_1983}.

\subsection{Resolving a single fixed point}\label{sec:split}
The following identification avoids using an exhaustive search even for the two diagonal products of Section~\ref{sec:lifts}. Use the Klein near-group category $\mathcal B$ of Section~\ref{sec:gradedQ}, with nonline $Z$ and $Z^2=\sum_{j\in C_2^2}j+4Z$. Write $f$ for the chosen central fermion of $\mathcal B$. Tensor with $\mathcal I$ or $\mathcal H$ with fermion $h$ and nonline $X$. Take modules for $1+(h,f)$ and write $F$ for induction. Only $(X,Z)$ is fixed. Its image $S$ is the sum of the two resolutions $A,B$. Let $e=A-B$ and put $e^*=\varepsilon e$. The dual action has one-dimensional negative space $\C e$ and the positive space has basis the seven free images and $S$.

Multiplication by a free image on $\C e$ is an integral character $\lambda$. The left and right multipliers agree by cyclicity of the coefficient of the unit, since $[e^2:1]=2\varepsilon$. Thus $S$ also has the same multiplier from either side. In the product ring the characters on $h$ and $f$ agree by induction. If $h$ acts by one, $X$ must act by a root of $z^2=2$ or $z^2=2+2z$, impossible in $\Z$. Thus both lines act by $-1$, and both $X,Z$ by zero. The two choices for the other Klein generators are interchanged by relabeling. Hence $Se=0$. For a set of free orbit representatives $L$,
\[
                  e^2=2\varepsilon\sum_{a\in L}\lambda(Fa)\,Fa.
\]
Indeed $e^2$ is invariant, and pairing with $Fa$ and $S$ gives the formula. This determines all products since the positive part is given by induction. The same proof for $\mathcal H\boxtimes\mathcal H$ gives the preceding formulas. For the Ising product, the four possible modifications of the odd square by neutral lines yield the four distinct rings $Q1$--$Q4$ starting from either sign. For the half-$E_6$ product the two signs give $E60,E61$. Their categorical occurrence is established in Sections~\ref{sec:gradedQ} and~\ref{sec:lifts}.

All transports in this section are checked in \sourcefile{verification/rank9/checks/model_rules.py}{checks/model\_rules.py}. The permutations and model tensor digests are recorded in \sourcefile{verification/rank9/results/construction-maps.json}{results/construction-maps.json}. For a model that also occurs in the bounded list, \sourcefile{verification/rank9/history/model-sources.tsv}{history/model-sources.tsv} gives the old proof, the precise record and the earlier model basis. The old and new constructions need only have isomorphic based rings.
\section{When the cyclic group of lines fixes the exterior}\label{sec:fixed}
Suppose a cyclic group $H=C_a$ of lines, $a>1$, fixes every simple class outside $H$ on the left. Write $r$ for the rank and suppose $r-a\ge2$. There can be no additional lines and duality gives right fixation. The order-three case leads to an action on a category of rank nineteen, for which pointedness is no longer forced.

\begin{proposition}\label{prop:free3}
In rank nine, for $a=2$ there is exactly the ring of the dihedral group of order $30$. For $a=3$ there are exactly two rings. They have dimensions $57$ and $192$. Their models are the representation categories of $C_{19}\rtimes C_3$ with faithful action and of $\operatorname{Heis}(\mathbb F_4)\rtimes C_3$ with the action below. For $a=4$ there is no ring, and for $a=6$ the only one is $\Rep(C_{19}\rtimes C_6)$ with faithful action.
\end{proposition}

\begin{proof}
\textit{Descent.}
By \cite[Theorem 3.9]{R7} the category is weakly integral, so work in its canonical positive spherical structure. We explain the lift, following \cite[Lemma 10.3]{R8}. Write $g$ for a generator, $v=I(1)$ and $w=I(g)$. Adjunction gives
\[
 \|v\|^2=\|w\|^2=r,\qquad (v,w)=r-a.
\]
The pointed associator on $H$ is trivial in cohomology, since any fixed simple defines a one-simple module category over it. Each nonidentity character of $H$ extends by zero on the exterior (all lines in any exterior product have equal multiplicity), with an induction label of dimension $D/a$. None of these labels occurs in $w$. Indeed one would use the entire twist-one dimension of $w$ by \cite[Lemma 3.8]{R7}, giving $(v,w)=1$. Remove their $a-1$ copies and the vacuum from $v$ to get $v_0$. Then
\[
 \|w-v_0\|^2=a,\qquad \dim v_0=D/a-1 .
\]
By the same lemma each twist in $\mu_a$ occurs with dimension mass $D/a$ in $w$. Each nonidentity twist therefore contributes at least one integral square to $\|w-v_0\|^2$. The part of $w-v_0$ of twist one has dimension one and hence contributes at least one more square. These bounds are equalities. The twist-one difference is a single positive line over $g$. A further central line over $1$ would be in $v_0$, since $D/a>1$, hence also in $w$, which is impossible. Our lift therefore has order $a$. Its twist is trivial, as is the twist of each power by the quadratic identity on invertibles. This yields a Tannakian lift of $H$. In the de-equivariantization $\mathcal E$ the dual cyclic action is free on nonunit classes. Indeed a nontrivial stabilizer is cyclic and yields several equivariant simples permuted transitively by characters. Thus
\[
 \operatorname{rank}\mathcal E=1+a(r-a).
\]
The action of a generator on the based algebra has trace one. A fixed matrix block contributes $|\operatorname{tr}U|^2\ge0$ by innerness and finite order. All conjugate Perron characters give fixed scalar blocks, so all dimensions downstairs are integers.

\paragraph{The free-orbit indicator.}
For $a=p$ prime, put $M=\FPdim(\mathcal E)$, so $D=pM$ and $M\equiv1\bmod p$. A free orbit of $Y$ gives $X_Y$ of dimension $p d_Y$. Repeating the lift calculation at every generator shows that each label in $v_0$ contains all lines equally often on forgetting. Its dimension is divisible by $p$, hence its formal codegree divides $M$. For $(m,M)=1$, the formula following \cite[Proposition 5.13]{LI} gives scalar one on these blocks for the central indicator class $\nu_m$. Consequently $\nu_m-1$ is a multiple of the regular element plus a combination of lines with coefficient sum zero. Indeed the other simple factors are the Perron character and the $p-1$ nonidentity characters of the line group. The corresponding ideals are spanned by the regular element and by the augmentation ideal of the group algebra, respectively. On the lines the indicator is $\mathbf1_{h^m=1}$. Summing on these $p$ coordinates shows that the coefficient of the regular element in $\nu_m-1$ is $(\gcd(m,p)-1)/p$. Thus
\begin{equation}\label{eq:freeind}
 \nu_m(X_Y)=(\gcd(m,p)-1)d_Y.
\end{equation}
The same argument applies to the equivariantization of a coherent $C_p$-action free on nonunit classes, provided there are at least two such orbits. Every simple in those orbits induces a simple of dimension $p d_Y$ fixed by all character lines. If there is just one such orbit, the trace argument still gives integrality and the common nonunit dimension divides one by $YY^*$.

In particular a free involution forces pointedness by $|\nu_2|\le1$. For $a$ even apply this argument to the order-two subgroup of the acting group (see also \cite[Lemma 5.4]{R7}). A fixed-point-free involution inverts a finite group, since $x\mapsto x^{-1}t(x)$ is bijective. The group is therefore abelian. At $a=2,4,6$ its order is $15,21,19$, respectively. These groups are cyclic. At $21$ the subgroup of order three prevents a free action of order four. At $15$ and $19$ the free actions are unique up to changing generators. The exterior products are the convolution of orbit sums, with the coefficient at the identity distributed according to rigidity among the lines. This gives the claimed group models by the ordinary action on characters.

\paragraph{The threshold at nineteen.}
Let $p=3$. For a nonunit $Y$ put $U=tY$, $V=t^2Y$, and $d=d_Y$. Formula \eqref{eq:freeind} gives $\nu_3(X_Y)=2d$. In the invariant part of
\[
  \bigoplus_{i,j,k\in\mathbb Z/3}
   \Hom(1,t^iY\otimes t^jY\otimes t^kY)
\]
each orbit of triples under translation is identified by projection with a single summand. Only three orbits are stable under pivotal rotation. The constant triple contributes $\nu_3^{\mathcal E}(Y)=0$ by $(3,M)=1$ and the coprime formula. On that orbit projection to the $(0,0,0)$ summand intertwines the two rotations, since the canonical spherical structure is preserved. The other two stable orbits, represented by $(0,1,2)$ and $(0,2,1)$, have contributions of absolute value at most their respective multiplicities $[YU:V^*]$ and $[YV:U^*]$. Indeed the rotation has order three. Both multiplicities are at most $d$ by dimension. Equality of the trace forces
\[
                    YU=dV^*,\qquad YV=dU^*.
\]
Now $d^2=\|YU\|^2=\langle Y^*Y,UU^*\rangle$. Both vectors have multiplicity at most $d_Z$ at $Z$, and dimension $d^2$. Equality implies that both are the regular element on the same support. The two equalities give $Y^*Y=UU^*=VV^*$. Translating the last equality by $t$ gives $VV^*=YY^*$ and hence $t$-invariance. The support is a subcategory since it consists of the simples $Z$ with $YZ=d_ZY$.

If $\mathcal E$ is pointed we get order $19$, as required. Otherwise take $Y$ of smallest dimension $d>1$. Its support above is pointed, on a group $K$ of order $d^2$ since each simple there has dimension smaller than $d$. We have $d^2\equiv1\bmod3$ and $d^2+3\le19$, leaving $d=2,4$.

We use an elementary stabilizer argument. The left action of $K$ on $Y$ trivializes its pointed associator. The one-simple module structures form a torsor for $H^2(K,\C^\times)$. If the ones on $Y$ and $U$ agree, both are left modules over the same twisted regular algebra $B$ of dimension $d^2$. Then $Y^*\otimes_B U$ has dimension one. Indeed the balancing idempotent is an average over $K$, and closing either strand at a nonidentity term gives a morphism between that line and the unit. Only the identity contributes. This relative tensor product is a summand of $Y^*U$ and is a line. Thus $U$ belongs to the right orbit of $Y$ under all lines. This orbit is $t$-stable and has size prime to three, since the group of all lines has size $1\bmod3$. This contradicts freeness. For $d=2$, necessarily $K=C_2^2$ and the torsor has size two, so the action fixes it pointwise, a contradiction.

For $d=4$ all remaining classes are $Y,U,V$. Duality commutes with their three-cycle and hence fixes them. The group $K$ fixes all three on both sides, and $Y^2=\sum_{k\in K}k$. Thus $K$ is abelian by the Tambara--Yamagami theorem \cite{TY}. The order-three action is free on the successive elementary quotients of its $2$-power filtration, by coprimality. Their ranks are even. This leaves $C_4^2$ and $C_2^4$. For $C_4^2$, the multiplier group is cyclic of order four. The action on its torsor is affine with linear part of order dividing three, hence trivial linear part. The translation is also trivial. This contradicts the stabilizer argument again.

For $C_2^4$ the action makes $K$ a two-dimensional space over $\mathbb F_4$, uniquely up to isomorphism. The rules just proved give $YU=4V$ and its translates, also in reverse order. All products downstairs and the cyclic action are determined. Passing to orbit sums and using rigidity for the lines gives just one based ring upstairs, of dimensions $1^3,3^5,12$.

For existence take the group with product
\[
 (x,y,z)(x',y',z')=(x+x',y+y',z+z'+xy')
 \quad\text{over }\mathbb F_4 .
\]
A generator acts by $(x,y,z)\mapsto(\omega x,\omega y,\omega^2z)$ with $\omega$ of order three. There are four central classes and one class over each nonzero $(x,y)$. Only the identity class is fixed, so the character table gives the same assertion on irreducibles. The group has sixteen linear characters. By the sum of squares and divisibility its other three irreducibles have degree four. Equivariantization of its representation category realizes the ring.
\end{proof}
\unitpart{The integral classification}{The integral classification}{We reduce the problem to finite lists of integer data. The reductions come before enumeration of products, so no upper bound on fusion multiplicities is imposed.}
\section{Odd dimension and the simple case}\label{sec:simple}
We record two reductions that do not require the orbit or module calculations.

\subsection{Odd dimension}
The only odd-dimensional examples are the two pointed rings and the nontrivial semidirect-product ring of dimension $57$. Indeed odd integral $D$ forces integrality of the category by the dimension grading \cite{GN}. Apply \cite[Lemma 5.2]{R7}, which in turn uses \cite[Theorem 1.8]{ABDP}. The algebra is commutative, only the unit is self-dual, and dimensions are odd integers. Duality on the character basis also has trace one, so all non-Perron characters pair. For one dimension $a_i$ and one codegree $f_i$ per pair, sorted independently,
\[
 D=1+2\sum_{i=1}^4 a_i^2\equiv9\bmod16,\qquad
 1=\frac1D+2\sum_{i=1}^4\frac1{f_i}.
\]
The number $g=1+2\#\{i:a_i=1\}$ divides $D$, each $a_i$ divides $D$ by \cite{BPS}, and $g\le f_i\mid D$ since lines have character values of modulus one and the center is integral. A codegree three forces $g=3$. Indeed by averaging squared moduli over the Galois conjugates each nonzero algebraic integer costs at least one. Only one nonunit dual pair can contribute. Orthogonality gives $1+a_i(z+\bar z)=0$, so the rational algebraic integer $-1/a_i$ forces $a_i=1$.

At remaining mass $u$ with $t$ pairs the next odd codegree satisfies $2<uf\le2t+1$, and finally the remaining mass is $1/D$. In \sourcefile{verification/rank9/checks/odd.py}{checks/odd.py} the $115$ spectra reduce to $33$ by the congruence, then $43$ joint dimension and spectrum choices and $19$ after the small-character tests. There are eleven dimension types at
\[
                  9,57,105,1785,3081,6105,1631721.
\]
Apart from $9$ they are squarefree, so the categories are group-theoretical by \cite[Corollary 1.2]{Cube}.

Here are details of the last step. Write the category as $\mathcal C(G,\omega,H,\psi)$ with $|G|=D$. All subgroups have cyclic Sylow subgroups, hence trivial multiplier by restriction and transfer. The double-coset rule for group-theoretical categories \cite{EGNO} gives
$g=|N_G(H):H|\,|H_{\mathrm{ab}}|$. A squarefree group is solvable, by applying the normal complement theorem at the smallest prime and inducting. Its cyclic Fitting subgroup contains its centralizer, so the quotient by it embeds in an abelian automorphism group. Thus $A=G'$ is cyclic. In particular $g>1$, since $H=1$ gives a pointed ring and every nontrivial solvable group has nontrivial abelianization. In every surviving nonpointed type with $g>1$ it is a prime $p$. Thus $H$ is self-normalizing with abelianization of order $p$. Since $HA$ is normal, conjugacy of Hall subgroups in $HA$ gives $G=HA N_G(H)=HA$. Hence $G/A=C_p$, $H\cap A=H'$ and $G=A\rtimes C_p$. The action on every prime factor of $A$ is nontrivial by $A=G'$. The subgroup $H'$ is characteristic in the cyclic group $A$, hence normal in $G$. For $x\notin H$, the subgroup $H\cap xHx^{-1}$ contains $H'$ and is proper in $H$ by self-normalization. It must therefore equal $H'$. The double-coset degrees are consequently $p$, and $p\mid q-1$ for every prime $q\mid D/p$. Only $57$ remains. There $H=C_3$ and the exterior orbits are fixed by the lines, so Proposition~\ref{prop:free3} gives uniqueness.

\subsection{Simple integral rings}
There are exactly three in this case, the rings of
\[
 \operatorname{PSL}_2(8),\quad \operatorname{PSL}_2(13),\quad A_7,
 \qquad D=504,\ 1092,\ 2520.
\]
The degrees for $A_7$ are $1,6,10,10,14,14,15,21,35$.
For the braided case we use the same structural inputs as \cite[Proposition 19.3]{R8}. A simple nonpointed integral category with a braiding is modular or a representation category \cite[Corollary 5.4]{LPRinterp}. The former case is excluded by \cite[Corollary B]{BDPrank}. In the latter case use the simple groups with nine classes \cite{Landauer,SmallClass}. A pointed simple ring cannot have rank nine.

If the category admits no braiding, its center is simple by \cite[Theorem 5.1]{LPRinterp}. Also $D\ge352800$ by \cite[Theorem 2.1(iii)]{BDP} and \cite[Proposition 9.11]{ENOW}. It will suffice even to use the weaker bound $D\ge5400$ of \cite[proof of Proposition 19.3]{R8}. The ungraded matrix search of Section~\ref{sec:matrix} includes the simple case without any hypothesis on the center and yields no such model. We give an independent scalar calculation here. It uses the prime-denominator bounds of \cite[Theorem 5.15 and Corollary 6.16]{BDPrank} as in \cite[\S19]{R8}. In particular $f\ge4$ away from the vacuum, there is at most one five and at most two sevens, and any such prime occurs in $D$ to exponent one. Also $D/f\ge6$, since a nontrivial simple of prime-power dimension in the simple modular center is excluded by the same simple-center results. Indeed the dimension of the center is $D^2$, so the denominator of the induction label of dimension $D/f$ is exactly $f$. Every nonunit label generates this simple center, so \cite[Lemma 3.1]{BDPrank} applies. All the labels in $I(1)$ have twist one, which is why the bounds on the neutral part of the prime packets apply.

Use \eqref{eq:fold} with $q=1$, eight weights one, and with $1/6$ in place of $1/2$ in the mass bounds. The codegree-four rows are rational by \cite[Lemma 19.2]{R8}. Indeed the nonzero support off the unit has size at most three by norm averaging. Two conjugate rows on at most two exterior coordinates would fill the orthogonal complement of the restricted dimension row, whose projection at the unit cannot equal $1/2$. With three coordinates all entries are roots of unity. A nonreal pair $z,\bar z$ would have $2+z^2+\bar z^2=0$, so the remaining entry must cancel the unit by itself against the dimensions, impossible. Split the fours into singletons even for the discriminant test.

For every non-Perron scalar row $x$, $|x_i|<d_i$ off the unit, since equality would put all summands of $X_iX_i^*$ in its equality kernel, hence the whole simple ring. Thus in the last unique-codegree test the squared norm of the difference divided by $Q^2$ is at least eight. In the Gram recursion, while any packet remains to be added, the projections of the unit and of each simple coordinate onto the complement of the assigned rows satisfy strict Cauchy--Schwarz. Proportionality would force the ratio given by dimension on the pending packet as well.

The programs \sourcefile{verification/rank9/tools/simple_setup.py}{simple\_setup.py} and \sourcefile{verification/rank9/tools/simple_finish.py}{simple\_finish.py} give
\[
\begin{array}{lr}
 \text{mass lists with the small-prime restrictions}&2009967\\
 \text{discriminant test}&119891\\
 \text{last-row test}&104598\\
 \text{Gram completions}&782459\\
 \text{positive dimensions, divisibility, strict bounds and trace}&64\\
 \text{pair integrality}&50\\
 \text{triple test}&10
\end{array}
\]
The last ten choices have $D\le34440$, so the stronger dimension bound already suffices. We give the direct elimination, which works with the weaker input. In each of these ten a single product $X_iX_i^*$ fails. For every singleton row $x$ and the dimension row solve
$\sum_{j>0}n_j x_j=x_i^2-1$ simultaneously with $0\le n_j\le\min(d_i,d_j)$ integral. There is no solution, taking an eight in the seven cases of dimension $5544$, a fourteen in the two cases of dimension $28560$ and an $84$ at $34440$. The exact failed equations are recoverable from \sourcefile{verification/rank9/results/simple-last.json}{results/simple-last.json}. This larger search avoids the dyadic partition tests of the earlier calculation.
\section{Integral rings with trivial universal grading}\label{sec:fold}

We will call these rings ungraded for brevity. We work up to based-ring isomorphism. Every integral category here is pseudo-unitary. Write $D$ for its dimension, $d_X$ for the dimension of $X$, and $\tau$ for the coefficient of $1$. We use the following inputs throughout.
\begin{itemize}
\item The formal codegree $f_V$ is taken with respect to $\tau$, so
$\tau=\sum_V\operatorname{Tr}_V/f_V$. The corresponding simple in $I(1)$ has dimension $D/f_V$ and multiplicity $\dim V$. Since the center is integral, $f_V\mid D$. The only label of dimension one in $I(1)$ is the vacuum, by trivial universal grading. A codegree two forces the cyclic all-fixed case of Proposition~\ref{prop:free3}, by \cite[Proposition 5.5]{R7}. Indeed the reciprocal sum leaves room for just one such character, necessarily scalar and rational. The squared norm of its row is two. Orthogonality with dimension gives the row $1-g$ for a line $g$, and the primitive idempotent $(1-g)/2$ shows $g^2=1$ and $gX=X=Xg$ off these two lines.
\item $d_X\mid D$ by \cite{BPS}, and the dimension of every fusion subcategory divides $D$. A proper subring spanned by simples must be on the lower-rank lists. We use the $85$ integral tables through rank eight in \sourcefile{verification/rank9/input/integral.json}{input/integral.json}. These filters are necessary even for subrings having no information about the associator.
\item For the fold and the matrix enumeration we omit odd $D$. Section~\ref{sec:simple} treats odd dimension and the commutative simple case.
\end{itemize}

\subsection{One quotient for every proper subring}
Assume commutativity. Let $B$ be a fusion subring of dimension $q>1$, with regular idempotent $e=q^{-1}\sum_{X\in B}d_XX$. Split the exterior into indecomposable $B$-components $U_i$, $1\le i\le b$, and write $d_X=v_X d_i$ on each component with $v$ primitive positive integral. Put
\[
 w_i=\sum_{X\in U_i}v_X^2,\qquad E_i=w_i^{-1}\sum_{X\in U_i}v_XX,\qquad s_i=q/w_i.
\]
Perron projection gives $eX=v_X E_i$. The matrix of $qe$ is integral, hence $w_i\mid q$ by primitivity. Also $q\mid w_i d_i^2$ by \cite[Lemma 7.1]{R8} at the unit of the dual category. The image of the integral ring has basis $e,E_i$ by B\'ezout. The structure constants in this basis are nonnegative integers. Write $\bar i$ for the dual component. The coefficient of $e$ in $E_i E_j$ is $s_i\delta_{\bar i j}$.

The characters of this algebra are precisely those restricting to dimension on $B$. List their codegrees besides $D$ as $f_1\le\cdots\le f_b$. The rows on $E_i$ satisfy
\begin{equation}\label{eq:fold}
 \frac1D+\sum_h\frac1{f_h}=\frac1q,\quad
 \langle x,y\rangle_w=f_x\delta_{xy}-q,\quad
 D=q+\sum_i w_i d_i^2,\qquad q<f_h\le D/2 .
\end{equation}
Here the Hermitian bracket uses weights $w_i$, and the Perron row is included in the bracket. These formulas follow by orthogonality and by evaluating $\tau(e)$. The strict lower bound follows also from the mass equation.

For a nontrivial group of lines we take all lines as $B$. Now $q$ is their number and $w_i$ are ordinary orbit lengths partitioning $9-q$. We treat the all-fixed cases $q=2,3$ in Proposition~\ref{prop:free3}, leaving the fifteen profiles in \sourcefile{verification/rank9/input/line-shapes.txt}{input/line-shapes.txt}. For $q=5,7$ all exterior objects are fixed, so $D\equiv q\bmod q^2$. For $q=2$, $w=(1,1,1,1,1,2)$ the negative summand has basis $1,P$ modulo $g=-1$, with $P$ representing the pair. As at the beginning of \cite[\S17]{R8}, $P^2=\pm1$ there. Indeed the possible linear term vanishes by the star if $P^*=-P$. For $P^*=P$ the two roots of $x^2=1+cx$ have rational squares by the codegrees, so $c\ne0$ would force them to be rational integral units, impossible. Thus both negative codegrees are four and reduction modulo two gives an odd pair dimension (the fixed dimensions are even).

We can omit spectra beginning with $q+1,q(q+1)+1$ for the last profile and for $q=4,b=5$. The two rows are singletons by the mass remaining and are therefore rational integral. The first uses one fixed object $X$ with value $-1$ and $d_X=q$. The second has value $q$ there and uses just one more fixed object $Y$, necessarily of dimension $q(q+1)$. The span of $e,E_X,E_Y$ is a subalgebra, being spanned by $e$ and two primitive idempotents. Positivity lifts it to a fusion subring of dimension $q(q+1)(q(q+1)+1)$ and rank $q+2$. Neither $(4,42)$ nor $(6,420)$ occurs.

\subsection{A finite enumeration at arbitrary height}
For residual mass $a/c$ in lowest terms and $t$ codegrees left, the next $f$ satisfies
$1<af/c\le t+1/2$. For the last, put $L=\lcm(q,f_1,\ldots,f_{b-1})$. Then
\[
 j=af-c,\qquad j\mid c,\quad 2j\le c,\qquad
 D=cf/j,\quad L\mid D,\quad c\mid L .
\]
One may enumerate either divisors $j$ or multiples $f$ of $L/\gcd(L,c)$. This explains the terminating recursion in \sourcefile{verification/rank9/tools/foldmass.cpp}{foldmass.cpp}. Here $j\mid c$ follows from $f\mid D$, whence $D/f=c/j$ and $L/c$ divides $f$. For an independent enumeration in \sourcefile{verification/rank9/checks/mass_again.cpp}{checks/mass\_again.cpp}, keep the remainder in the form $R/L$ and write $D=QL$, $v=D/f$. Then
\[
 RQ=1+v,\qquad (Q,v)=1,\qquad v\mid L,\qquad f=LQ/v .
\]
If $f\ge f_0>L/R$, one has $v\le L/(R f_0-L)$. Thus one may enumerate divisors of $L$ within this bound and require $R\mid v+1$. The two programs agree on every surviving tuple for all four calculations, including repetitions.

The following reductions control the largest heights.

\begin{enumerate}
\item Up to a square, the absolute discriminant of the quotient is
$D\prod f_h/(q\prod w_i)$ by taking determinants in \eqref{eq:fold}. Remove every prime dividing a repeated $f_h$. What remains has even valuations. Indeed a nontrivial number field factor has repeated codegree. At a prime away from that codegree, the corresponding character idempotents in the original based ring have integral coefficients locally. Inertia fixes them because they are congruent to their inertia translates, whereas distinct orthogonal idempotents cannot be congruent (a nonzero idempotent cannot reduce to zero). This proves the ramification assertion. The discriminant of any order differs from the field product discriminant by a square.
\item If the last codegree is unique, its row $x$ is rational. Inversion in a nonidentity column, and in the identity column, gives $d_i-x_i\equiv0\bmod Q$ for $Q=D/L$, since $D/f\equiv-1\bmod Q$. Thus
\[
 \sum w_i((d_i-x_i)/Q)^2=(D+f)/Q^2=aj(L/c)^2.
\]
If this is one, the exceptional component is a single object of dimension $L$ by orthogonality with $d$. The rest form the equality kernel of $x$, hence a rank-eight fusion subring. Its dimension $D-L^2$ is at most $720$ by the lower list.
\end{enumerate}

Group rows of equal codegree into packets of size $m$. The sum $y$ on each is integral by Galois invariance and satisfies
\[
 \langle y,y'\rangle_w=mf\delta_{yy'}-qmm',
 \qquad d=-\sum_y(D/f)y .
\]
Use the packet index in the Kronecker symbol. In \sourcefile{verification/rank9/tools/foldgram.cpp}{foldgram.cpp} we solve these Gram equations in order of $mf$, modulo column signs and permutations of like weights. Pivot the linear equations against earlier rows, bound each free coordinate by the residual squared norm and solve the last quadratic exactly. A column must have positive residual norm until the Perron row is added. The final signs are fixed by positivity of $d$. We check divisibility, $|y_i|\le md_i$, the nonnegative regular trace $d_i+\sum y_i$ of multiplication by $E_i$, and the two subrings given by $y_i=md_i$ and $|y_i|=md_i$, including $B$ in both. For the second, equality means that all the characters in the packet attain the same sign of the dimension. Every summand of a product then attains the product sign by positivity. The first test has only positive signs.

For $l$ the lcm of repeated codegrees, subtract the Perron and singleton row contributions from the column orthogonality and triple formulas. The remaining pair sum times $l$ is integral by Galois invariance. For triples include also $\gcd(w_i,w_j,w_k)$ to clear the denominators of the complete sum, as justified below.

\subsection{From packets to multiplication}\label{sec:third}
For each compatible duality, use the symmetric tensor
\[
 T_{ijk}=q\tau(E_iE_jE_k)=s_k[E_iE_j:E_{\bar k}].
\]
It is divisible by $\lcm(s_i,s_j,s_k)$ and bounded by $q\min(d_i,d_j,d_k)$. Indeed the coefficient at an object $Z$ in $XY$ is bounded by $d_Z$ by rigidity and dimensions. Project $XY$ by $e$, sum with the weights $v_Z$ and divide by $v_Xv_Y\ge1$. Symmetry supplies the other bounds. The complete triple character sum with weights $1/f$ equals $T/q$.

For one packet let $u=y/m$ and
$H_{ij}=\sum_{x}(x_i-u_i)\overline{(x_j-u_j)}$.
The sum of $H/f$ over unresolved packets is known, namely
\[
 V_{ij}=\delta_{ij}/w_i-d_i d_j/D-\sum_y y_i y_j/(m f).
\]
For one unresolved packet this determines $H$. With two, in all instances used here one is double. The difference of its two characters is $\lambda v$ for a primitive integer vector $v$ since all Galois conjugates of the difference agree up to sign. Thus $\lambda$ is an algebraic integer and $\lambda^2=\pm2f/n$ with $n=\sum w_i v_i^2\mid2f$. Enumerate $v$ orthogonal to the known rows, up to sign, with $v_i^2\le 2fV_{ii}$, the required star sign, and $\lambda^2v_i^2\equiv y_i^2\bmod4$ by integrality of the character products. Subtract $vv^t/n$ from $V$ to isolate the other packet. In all cases $mu_i u_j+H_{ij}$ is integral.

The packet contribution to the triple, before division by $f$, is
\begin{equation}\label{eq:third}
 m u_i u_j u_k+u_iH_{j\bar k}+u_jH_{k\bar i}+u_kH_{i\bar j}+R_{ijk}.
\end{equation}
The centered cubic $R$ vanishes for $m\le2$ and otherwise has absolute value at most $\sqrt{H_{ii}H_{jj}H_{kk}}$ by Cauchy--Schwarz. This often determines the integer triple uniquely. For fixed $i,j$, solve also the linear dimension and packet trace equations for $E_i E_j$ using the known pair sums. Intersect the slices under triple symmetry and simultaneous duality. Test the traces of $E_i$ and, for large searches, $E_iE_i^*$ against the known row sums and squared norms. Test associativity exactly. This is \sourcefile{verification/rank9/tools/fold.py}{fold.py}.

With $B$ pointed one more filter precedes the triple search. On each odd-codegree row the second indicator class evaluates to one \cite[Proposition 5.13]{LI}. Sum over the packet and use the possible indicator totals on each orbit. A pair of distinct dual orbits contributes zero. On a self-dual orbit the fixed points solve $2x=c$ in the orbit group, so odd size gives one sign and even size gives an even sum between the extreme sizes. For a singleton the pointed associator is trivialized by its action, and all self-dual lines have positive sign. These bounds may keep superfluous possibilities.

Finally choose the abelian group of lines $G$, subgroups $H_i$ of index $w_i$ with $H_i=H_{\bar i}$, and representatives with duality $t\mapsto c_i-t$ on $G/H_i$. Paired shifts can be taken zero, self-dual shifts modulo doubles. The original triple on three such orbits depends only on the sum of the representatives in $G/(H_i+H_j+H_k)$, by moving lines between factors. If its size is $z$, the $z$ nonnegative entries sum to $zT_{ijk}/q$ by averaging. Enumerate the compositions, impose duality and test associativity. The resulting counts for the fifteen profiles combined are
\[
\begin{array}{lr}
 \text{codegree lists after the mass filters}&548398\\
 \text{Gram packets with dimension data}&2955\\
 \text{quotient tables retained}&392\\
 \text{distinct based rings after lifting}&1166\\
 \text{with trivial universal grading}&1165\\
 \text{also passing the proper-subring tests}&722 .
\end{array}
\]
The largest $D$ at the first stage is $4227127106789448810600$. No floating point comparison is used as a rejection criterion. The quotient method avoids a search up to an arbitrarily chosen dimension or multiplicity.
\subsection{Proper perfect subcategories}\label{sec:perfect}
Suppose the ring is commutative with only the trivial line, and choose a minimal nontrivial proper subcategory $B$. By the lower-rank lists its ring is that of $A_5,\operatorname{PSL}_2(7),A_6$ or $\operatorname{PSL}_2(11)$, with $q=60,168,360,660$. The two other integral perfect rank-eight tables contain the representation ring of $A_5$. Two distinct minimal choices would have trivial intersection and yield at least $25$ different simple products by rigidity, impossible.

The one-point component matrices are $d_b$. On two points the other character $\lambda$ is rational by taking traces and the matrices are
$\lambda_b I+(d_b-\lambda_b)vv^t/(v^tv)$.
Use $v^tv\mid\gcd_b(d_b-\lambda_b)$. On three or four points the three-dimensional character of $A_5$ or $\operatorname{PSL}_2(7)$ generates the rational algebra. Its characteristic polynomial in the regular representation is respectively
\[
 (t-3)(t+1)t(t^2-t-1),\qquad (t-3)(t+1)t(t-1)(t^2+t+2).
\]
Since every simple of $B$ is a polynomial in the generator, the undirected graph of its matrix is connected on each component. On a component of length $l$ this nonnegative integral matrix is normal, has simple Perron root $3$ and squared Frobenius norm at most $9+3(l-1)$. Enumerate it modulo simultaneous permutation and recover the other matrices by polynomial interpolation. The resulting weights, with repetitions, are
\[
\begin{array}{r|rrrr}
 q\backslash l&1&2&3&4\\\hline
 60&1&2&3,6&4,10,12,15\\
 168&1&2,2&3,6,6&\\
 360&1&2,2&&\\
 660&1&&&
\end{array}
\]
In the weight-ten case the primitive vector is $(1,2,1,2)$ in the lexicographically first ordering of the generator matrix. Sorting the diagonal as an additional ordering condition would lose that case.

\paragraph{All singleton components, $r=9-\operatorname{rank} B\ge3$.}
Here $B$ is tensor equivalent to $\Rep G$ for $G=A_5$ or $\operatorname{PSL}_2(7)$ by \cite[Proposition 16.3 and Theorem 16.1]{R6}, as in \cite[\S19]{R8}. We need the singleton argument there also for an exterior of length four. Every exterior $W$ satisfies $q\mid d_W^2$, hence $q/2\mid d_W$. For this $W$, the dual category of its one-object right $B$-module has projection functors $L_Z$ obtained by left tensoring with $Z$ and projecting back. At a line $T$ of the dual, \cite[Lemma 7.1]{R8} says $\sum_Z d_Z[L_Z:T]=d_W^2/q$. The terms from $B$ sum to $q/e$ on the image of the left action, of dimension $e$, and to zero elsewhere. In fact $q\mid d_W$. Otherwise $d_W$ is an odd multiple of $q/2$ and the identity at the unit of the dual gives
$q/e\equiv q/4\bmod q/2$, since every exterior term vanishes modulo $q/2$. The alternative $q/e=3q/4$ is impossible, so $e=4$. The dual has more than four lines, by the one-object module calculation in \cite[\S19]{R8}. Briefly, the corresponding subgroup of $G$ has square order and a projective category of rank one, hence is trivial or Klein. The normalizer of a Klein subgroup has order at least twelve and preserves its multiplier. A line outside the image then contradicts the same mass identity. Set $n=D/q$. Thus $n\equiv1\bmod q$ and $n\ge1+rq$.

Every proper nontrivial subcategory equals $B$ since the lower-rank tables containing $B$ properly in the perfect case have nonsingleton exterior action. A character of codegree three extends by zero from $B$. As in the singleton argument of \cite[\S19]{R8}, the center is not simple by \cite[Theorem 5.15]{BDPrank}, applied to the label of denominator three. Take a nontrivial central subcategory of dimension at most $D$ using centralizers. Full forgetful image would give a braiding and hence a fully faithful lift of $B$. Otherwise its image is $B$, since a simple central object over copies of the unit comes from an irreducible representation of the universal grading group, here trivial.

A fully faithful lift gives a Tannakian $\Rep G$ by \cite[Corollary 5.4]{LPRinterp} and \cite[Corollary B]{BDPrank}. In its de-equivariantization of odd dimension $n$, every nonunit orbit must have stabilizer with just one irreducible projective representation, by the singleton hypothesis. The quotient dimensions are rational and hence integral. A stabilizer of order four gives dimension $2d_W/q$, impossible in odd dimension by \cite{BPS}. Thus the action is free off the unit. Already two distinct involutions give a contradiction, since each must act by inversion by \eqref{eq:freeind}. This step also covers $r=4$.

Without full faithfulness a nonvacuum induction label occurs in the central subcategory by adjunction. Every such label over $B$ has character restricting to dimension on $B$. Indeed, if $F A_i\in B$, then $S_{A_i,A_j}=d_{A_i}/f_j$ on the $r+1$ extensions $j$ of dimension on $B$. Since $\sum_j 1/f_j=1/q$, the unit column norm gives $d_{A_i}\le q\sqrt{1+r}$ by Cauchy--Schwarz \cite[\S18]{R8}. All other characters are extended by zero, with codegrees at most eight. This would give $d_{A_i}\ge D/8>q\sqrt{1+r}$. The label therefore centralizes itself and generates a Tannakian category. The permutation argument recalled in Section~\ref{sec:actions} gives a faithful transitive group of degree $n$, stabilizer of order at most $q$ and at most $r$ nontrivial suborbits. The diagonal is exactly $B$, as it is proper with nontrivial image. In fact the degree is $D/q$ by the dimension of the diagonal. Each nontrivial suborbit has length at most the order of the point stabilizer. Hence $1+rq\le n\le1+rq$, so its order is $q$ and every such length is $q$. The stabilizer is perfect since its representation category has no nontrivial lines.
For $241$ the Sylow $241$-subgroup is normal. For $505=5\cdot101$ the Sylow $101$-subgroup is normal since its count divides $840$ and is one modulo $101$. In both cases this normal subgroup of prime order acts freely by faithfulness and transitivity. It commutes with the perfect point stabilizer, so other points are fixed by that stabilizer, contrary to every nontrivial suborbit having length $q$.

\paragraph{Connected exterior.}
If $b=1$ put $k=w_1d_1^2/q$. The extra row gives $f=q+q/k$ and $x_1=-q/(w_1d_1)\in\Z$. Thus $k\mid q$ and $k\le d_1$. Its induction label of dimension $k$ contains the unit, so forgets into $B$. The case $k=1$ would give nontrivial grading. The label centralizes itself. The generated Tannakian category gives a doubly transitive action of degree $k+1$ since only two induction labels have character restricting to dimension on $B$. The stabilizer is nontrivial and its representations embed in the simple $B$, hence fill $B$. Equivalently this is the connected-exterior argument of \cite[\S19]{R8}.

To obtain the lists of $k$, take each weight $w$ of length $9-\operatorname{rank} B$ and each positive integer $a$ with $wa\mid q$ and $q\mid wa^2$. Keep $k=wa^2/q>1$. This gives
\[
\begin{array}{c|l}
60&4,5,6,15\\
168&7,14,28,56\\
360&5,10,20,40,45,90,180,360\\
660&165,660 .
\end{array}
\]
Checking the primitive groups of the indicated degrees and orders $q(k+1)$, with perfect stabilizer, in \sourcefile{verification/rank9/tools/perfectgroups.g}{perfectgroups.g} leaves
\[
 (A_6,A_5),\quad (2^4\rtimes A_5,A_5),\quad
 (\operatorname{AGL}_3(2),\operatorname{PSL}_2(7)),\quad
 (A_7,\operatorname{PSL}_2(7)).
\]
For the second and fourth actions there are respectively three and one free orbits of the two-point stabilizer on other points. Every such orbit contributes the product of the three fiber degrees to an exterior triple coefficient, by restriction to the trivial group. The fourth has fiber degrees at least two since the subdegree is $14$ and the primitive scale is $28$. These give lower bounds three and eight, respectively.

\paragraph{Lifting.}
Run the quotient procedure for the remaining profiles with the stated connected restrictions. In \sourcefile{verification/rank9/tools/perfect_mass.py}{perfect\_mass.py} weights beyond nine use a single character with code $48+w$. For each exterior action choose the assignment of components among equal weights, then each duality preserving dimensions, packet data and the action. These determine all products involving an object of $B$ and all coefficients supported there. On exterior triples $[X,Y,Z]=\tau(XYZ)$ impose
\[
 [bX,Y,Z]=[X,bY,Z],\qquad
 \sum_{Z\in U_k}v_Z [X,Y,Z^*]=v_Xv_Y [E_i E_j:E_k]
\]
for $b\in B,X\in U_i,Y\in U_j$. Use the usual bounds, solve the integral linear system in its box and test associativity. The implementation in \sourcefile{verification/rank9/tools/perfect_lift.py}{perfect\_lift.py} gives $262$ distinct tables, of which $214$ pass the proper-subring tests.
\subsection{The matrix block via an alternating three-form}\label{sec:matrix}

There are two possible noncommutative complex algebras. A matrix codegree $b$ of a two-dimensional representation has $D/b\ge3$. Indeed two copies of the unit occur in the forgetful image of the induction label, and no nontrivial label forgets solely to copies of the unit. In $\C\oplus M_2(\C)^{\oplus2}$ we would have $1/D+2/a+2/b=1$ with $3\le a\le b$ and $D\ge12$ (the category cannot be pointed). Thus $a\le4$. At $4$, $b\ge5$ gives $D\le10$. At $3$, $b>6$ and $D\ge3b$ force $b=7,D=21$. In this last case the number of lines would be a proper divisor of $21$ and at least five, hence seven. The remaining squared dimensions cannot sum to fourteen. This leaves $\C^5\oplus M_2(\C)$.

Take a star representation $X_i\mapsto M_i$ for the matrix block of codegree $b$. Write $t_i=\tr M_i$ and let $f_j$ be the four other scalar codegrees besides $D$. The matrix trace is integral on the based ring, since the unique degree-two representation is Galois invariant and its traces are algebraic integers. The mass equation is
\[
 1/D+2/b+\sum_{j=1}^4 1/f_j=1 .
\]
The sum of four reciprocals with denominators at least three and total below one is at most $155/156$. To verify this, from remainder $u$ and $s$ slots search sorted denominators in
$1/u<f\le s/(u-1/156)$ to test for a smaller positive remainder. Equality is attained at $3,3,4,13$. Thus $b\le364$. Use the last-slot recursion of Section~\ref{sec:fold} for fixed $b$, including $b$ in $L$. For the discriminant test use $D\prod f_j$ modulo squares and primes of repeated scalar codegrees. Indeed the trace form on the central simple factor has square absolute determinant up to rational change of basis. Over a splitting field this is matrix trace pairing scaled by $1/b$ in dimension four. Equivalently the quaternion basis $1,i,j,ij$ gives it directly. The trace pairing of the whole based ring has determinant $\pm1$.

The integral row $t$ has entry two on the unit and squared norm $2b$. It can therefore be included as a size-two packet in the Gram search, separately from the scalar packets. Weight its contribution to the ordinary regular trace by two. For the equality kernels use that $\|M_i\|\le d_i$ since the regular star representation contains this block and $X_iX_i^*$ has Perron root $d_i^2$. Thus $|t_i|=2d_i$ forces $M_i=\pm d_i I$. Require at least one identical pair of columns on the packet rows, since otherwise duality would be trivial. For pair and triple denominator tests include $b$ in the lcm, as all trace values of products in the matrix block are rational integers. The search leaves $1419$ mass lists and then $285$ packet systems. In these systems there is at most one repeated scalar packet, of size at most three.

\begin{lemma}[The commutator norm]\label{lem:comm}
On the nonunit coordinates form the alternating tensor
\[
 C_{ijk}=\tau((X_iX_j-X_jX_i)X_k),\qquad
 Q_{ij}=\sum_{h<l} C_{ihl}C_{jhl}.
\]
Then $C$ is integral and decomposable,
\[
 \sum_{i<j<k}C_{ijk}^2=2b,\qquad Q^2=2bQ,\qquad
 L_{ij}:=\tr(M_iM_j^*)=(Q_{ij}+t_i t_j)/2 .
\]
The contraction of $C$ by any scalar character row (using the dual row where appropriate) or by $t$ is zero.
\end{lemma}
\begin{proof}
Cyclicity makes the tensor alternating. Only the traceless part of the matrix factor contributes. For the Hilbert--Schmidt product take the three Pauli matrices divided by $\sqrt2$ as orthonormal basis $P_h$. The matrix
$U_{ih}=\tr(M_iP_h)/\sqrt b$ has orthonormal columns by the trace identity for $\tau(XX^*)$. Its columns are orthogonal to all scalar rows and to $t$. The unit row is zero. Since $\tr([P_1,P_2]P_3)=\mathrm i\sqrt2$ in the usual orientation,
\[
 C_{ijk}=\mathrm i\sqrt{2b}\det U_{\{i,j,k\}}.
\]
Cauchy--Binet gives the norm and $Q=2bUU^*$. Restoring scalar matrix parts gives the asserted Gram formula. The coefficients of $C$ are real integers directly from the definition.
\end{proof}

The lemma requires a single matrix block. Its proof does not use integrality of the simple dimensions. In the integral search it gives the following inverse procedure, implemented by \sourcefile{verification/rank9/tools/matrix.py}{matrix.py}.

\begin{enumerate}
\item On the eight nonunit coordinates take the common kernel of $d,t$ and the scalar packet sums. Its dimension is $3,4$ or $5$. Take a rational basis with identity submatrix on free coordinates. In its third exterior power the coordinates of $C$ are integral on those free triples. Range over the corresponding positive definite ellipsoid of squared norm $2b$ by rational completion of squares. Test integrality in the full lattice and the identities for $Q,L$. The overall sign is immaterial since duality identifies a based ring with its opposite. When reducing dualities by permutations of repeated columns we keep all three-forms in the chosen coordinates, up to this overall sign.
\item Subtract $L/b$ and the singleton projections from the identity. This gives the remaining scalar pair Gram matrix divided by its codegree, if any. In a double scalar packet the parity relation for squares involves $\sum x_i^2$, which can differ from $\sum|x_i|^2$ for a dual pair.
\item Choose a compatible duality with $C_{\bar i\bar j\bar k}=-C_{ijk}$. Compute the symmetric part of $\tau(X_iX_jX_k)$ by \eqref{eq:third}. For the matrix packet use $u_i=t_i/2$ and $H_{ij}=L_{ij}-t_i t_j/2$, with zero symmetric centered cubic since every traceless two-by-two matrix has trace of its cube zero. Add $C_{ijk}/2$ for the oriented product. For a scalar packet of size three bound the remaining centered term as before, and impose all linear identities from tracing each pair product on each packet. Use $0\le\tau(X_iX_jX_k)\le\min(d_i,d_j,d_k)$ in both orientations.
\item Assemble the integer tensors and test dimensions, traces, associativity, grading and proper subrings. We get $54$ distinct ungraded rings and $40$ after the subring test. All five known noncommutative integral ungraded examples of multiplicity at most two are recovered.
\end{enumerate}
\section{Induction and two local rotations}\label{sec:induction}
The following tests use local integrality in a form that keeps the interaction of different ordinary blocks. They apply also with a matrix factor. They generalize the implementation in \cite[\S5]{R7}. All assertions in this section are necessary conditions. A surviving solution is never used as a realization.

\paragraph{Ordinary characters.}
Work in an integral category, and write $F$ for forgetting and $I$ for induction. We normalize the center's $S$ to be unitary. For an irreducible representation $V$ of dimension $n_V$, write $\varphi_V$ for the scalar on central elements, so $\operatorname{Tr}_V=n_V\varphi_V$ there. With $A_V$ the associated induction label, we use
\[
 S_{Z,A_V}=\varphi_V(FZ)/f_V,\qquad
 (ST^p S)_{Z,A_V}=\varphi_V(\boldsymbol\nu_p^Z)/f_V
\]
by \cite[(5.1) and (5.13)]{LI}. Here $\boldsymbol\nu_p^Z$ has coefficients the generalized indicators with insertion $Z$. First retrieve the actual rational packets. In the center of the based algebra take a separating rational element, checking that the squarefree degree of its regular characteristic polynomial equals the center dimension. Factor over $\Q$. For a factor of degree $m_i$ and multiplicity $n_i^2$, construct the spectral projection by the Chinese remainder identity. The Casimir $\sum_X L_XL_X^t$ acts on its image by $n_i f_i$ and the trace there divided by $n_i$ gives the sum $w_i$ of the $m_i$ irreducible traces. Check $f_i\mid D$, and separate the vacuum. This uses only polynomial arithmetic in \sourcefile{verification/rank9/tools/characters.py}{characters.py}.

Let $E_i$ be the sum of the $m_i$ induction labels, and put
\[
 u_i=D/f_i,\quad a_i=m_i u_i,\quad R_i=FE_i,\quad
 A_{ij}=D\langle E_j,S E_i\rangle,\qquad M=D\operatorname{diag}(m_i).
\]
Every $E_i$ is fixed by the full upper triangular subgroup. Indeed twists are one and the diagonal acts by the Galois permutations of the labels with positive signs in the integral case. On numbering the vacuum first the equations are
\begin{align*}
 R_0&=1,\quad R_i(1)=m_i n_i,\quad R_i\ge0,\quad
 \sum_i n_i R_i(X)=\tr L_X,\\
 A_{ij}&=\frac{u_j}{n_j}\, w_j\cdot R_i=A_{ji}\in\lcm(a_i,a_j)\Z,
 &D R_i&=\sum_j(A_{ij}/m_j)w_j,\\
 A_{i0}&=a_i,\quad An=Mn,\quad |A_{ij}|\le a_i a_j,
 &2\sum_j A_{ij}^2/m_j&\le D(Dm_i+A_{ii}).
\end{align*}
Here the central $\varphi_V(R_i)$ is constant on the orbit and integral, since it is an eigenvalue of an integral multiplication matrix and is rational. For rationality, symmetry of $S$ expresses it also as a rational multiple of $w_i\cdot F A_V$. Inversion gives the displayed expansion (the orbit sums are self-dual). The norm inequality follows from $STS$ on $E_i$, in which induction labels contribute $\sum_j A_{ij}^2/(m_j D^2)$, the other terms at most the remaining squared norm. We also have $M+2A\succeq0$ by the invariant-space spectral bound of \cite[Lemma 3.11]{R7}. For $X\ne1$ apply the first indicator to $I(X)$ to obtain
\[
 2\sum_i u_i R_i(X)\le Dd_X .
\]
For a line of order $h$ fixing a simple, replace the right side by $2D/h$ by \cite[Lemma 3.8]{R7}.

\paragraph{Idempotents at several places.}
For a subset $J$ of orbits the rational central idempotent
$e_J=\sum_{j\in J}w_j/f_j$ has denominator
\[
 c_J=D/\gcd\big(D,(\sum_{j\in J}u_jw_j(X))_X\big).
\]
If $p\nmid c_J$, the vector $h_J=\sum_{j\in J}n_j E_j$ is fixed by the entire local factor at $p$. Indeed the integral central idempotent separates the decomposition columns and the ranks of reduced lattices give $h_J$ as the sum of these columns weighted by residue simple degrees. Apply local invariance \cite[Theorem 5.11]{LI}. By prime support \cite[Corollary 5.12]{LI}, $E_i$ is similarly fixed away from $f_i$. Hence
\begin{equation}\label{eq:localmask}
 (c_J,f_i)=1\ \Longrightarrow\
 \sum_{j\in J} n_j A_{ij}=D m_i n_i\mathbf1_{i\in J}.
\end{equation}
In fact, in the matrix coefficient of the product of local factors each factor acts trivially on one of the two arguments. The same reasoning gives vanishing between distinct orbits of coprime codegrees for $S$ and for either rotation. In the code, for any integer $r$ we take the atoms of all such subsets with $(c_J,r)=1$. Boolean combinations again satisfy this condition since these are central idempotents. This is effective even where individual codegrees have many common prime factors.

\paragraph{Rotations.}
For $p=2,3$ set $b=p-1$ and
\[
 B^{(p)}_{ij}=bD\,\Re\langle E_j,ST^pS E_i\rangle,\qquad
 Y_i=b\,\Re\boldsymbol\nu_p^{E_i},\qquad c_i(X)=[X^p:R_i]_{\rm ip}.
\]
Here $[\ ,\ ]_{\rm ip}$ denotes the ordinary inner product of multiplicity vectors. On the insertion spaces the rotation has order dividing $p$, so
\[
 Y_i(X)\in\{-c_i(X),-c_i(X)+p,\ldots,b c_i(X)\},\qquad
 Y_i(1)=b m_i n_i.
\]
This is $p$ times the fixed-space dimension minus the total dimension. Centrality and symmetry give
\[
 B^{(p)}_{ij}=\frac{u_j}{n_j} w_j\cdot Y_i\in\lcm(a_i,a_j)\Z,
 \qquad DY_i=\sum_j(B^{(p)}_{ij}/m_j)w_j,\qquad B^{(p)}n=bMn .
\]
To justify the integer step, the value of $\varphi_V$ on $\boldsymbol\nu_p^{E_i}$ agrees for $V$ and its dual since charge conjugation commutes with the modular representation and $E_i$ is self-dual. Taking real parts therefore commutes with this evaluation. By symmetry, its scaled real part equals a rational multiple of $w_i\cdot (b\Re\boldsymbol\nu_p^{A_V})$, rational by the same rotation formula. Thus it is integral and constant on the orbit. For $p\mid f_j$ we have also $p u_j\mid B^{(p)}_{ij}$, and symmetrically for $i$. Indeed the congruence of \cite[Proposition 5.13]{LI} implies reduction to zero at the place over $p$ for the scalar rotation values. Their scaled real sums are rational integers, so are divisible by $p$. This uses the scalar on the matrix factor, avoiding any division by a nonunit matrix degree modulo $p$.

For every $J$ integral at $p$ as above,
\begin{equation}\label{eq:Bmask}
 \sum_{j\in J} n_j B^{(p)}_{ij}=b\sum_{j\in J} n_j A_{ij}.
\end{equation}
Indeed the twists on the support of $S h_J$ have order prime to $p$. Apply \cite[Proposition 5.13]{LI} with column $h_J$ and insertion $E_i$, using rationality. By inversion this gives $\sum_{j\in J} n_j Y_j=b\sum_{j\in J} n_j R_j$. Thus for the vector $R=\sum_{j\in J}n_jR_j$ one may require
\[
 [X^p:R]_{\rm ip}\ge R(X),\qquad [X^p:R]_{\rm ip}\equiv R(X)\pmod p
\]
even before solving for $B^{(p)}$. The same applies to a single row when $p\nmid f_j$. For a line $g$ of order $p$ fixing a simple, $Y_i(g)=b w_i(g)$ since $T^p I(g)=I(g)$. Indeed $\nu_p^{E_i}(g)$ is the pairing of $S E_i$ with $T^p I(g)$, and $I(g)=\sum_Z [FZ:g] Z$. Use $\sum_Z S_{Z,A_V}[FZ:g]=\operatorname{Tr}_V(g)$ by \cite[(5.2)]{LI}. For $p=3$ and a fixing involution $g$ use $Y_i(g)=2R_i(g)$ since $T^3 I(g)=T I(g)$.

\paragraph{Joint inequalities.}
Write $V=B^{(2)}$, $U=B^{(3)}/2$. The three-moment lemma \cite[Lemma 3.11]{R7} gives, for both signs,
\[
 -\tfrac12(M+\epsilon V)\preceq U+\epsilon A\preceq M+\epsilon V,
 \qquad -7A\preceq 2M+2V+U,\qquad 5A\preceq 2M+2V+U .
\]
The full invariant-space operators have joint spectrum inside the convex hull of
\[
 (1,1,1),\ (-1/2,1,-1/2),\ (-1/3,-1/3,1),\
 (1/6,-1/3,-1/2),\ (0,-1,0).
\]
In particular each line below gives $0\preceq X\preceq cM$ by evaluation at the five vertices.
\[
\begin{array}{c|ccc}
 X&M-V&M-2A+V&M+4A+V\\ c&2&3&6\\\hline
\end{array}
\]
\[
\begin{array}{c|cccc}
 X&2M-2U&M+2U&8M-18A+10U&8M+18A-2U\\ c&3&3&27&24
\end{array}
\]
Thus $cX-XM^{-1}X\succeq0$. On already chosen rows this is an exact test on the principal submatrix. It allows early rejection while $V$ and $U$ are still being constructed separately. No simultaneous diagonalization of the smaller compressed matrices is assumed.

\paragraph{Algorithm and counts.}
In \sourcefile{verification/rank9/tools/induction.py}{induction.py} equal columns on the $w_i$ have equal coefficients on every $R_i,Y_i$ by inversion. Build rows either on these grouped columns or on the entries of the symmetric matrix, selecting the easier box of integers by a pivot estimate. For the latter use the entry steps above, the bounds $|B^{(p)}_{ij}|\le bD\sqrt{m_i m_j}$ and $\sum_j (B^{(p)}_{ij})^2/m_j\le b^2D^2m_i$. Check both descriptions exactly. The first stage yields
\[
\begin{array}{l|rrrr}
 &\text{proper subrings}&\text{codegrees}& A\text{ admitted}&
 \text{choices of } A\\\hline
 \text{lines (L)}&722&363&120&719\\
 \text{proper perfect (P)}&214&42&18&304\\
 \text{matrix (M)}&40&39&23&35
\end{array}
\]
We need rotations only on a subset after the group tests below. As a check, running both rotations on all $39$ matrix tables gives $16$ failures at $A$, ten at the second rotation and two at the joint inequalities, leaving eleven.
\section{Recovering a finite action from the induced rows}\label{sec:actions}
Saturation of selected entries in the induction matrix can force the entire category to come from a transitive permutation group. We give the argument before applying it to the surviving matrices.

\begin{proposition}\label{prop:perm}
For a feasible matrix $A$ arising from a category let
\[
 L=\{i:A_{ii}=a_i^2\},\qquad
 J=\{j\in L:A_{ij}=a_i a_j\text{ for all }i\in L\}.
\]
Let $B$ be generated by the supports of the $R_j$ for $j\in J$, let $q=\dim B$ and $m=\sum_{j\in J}n_j a_j$. There is a faithful transitive permutation group $G$ of degree $s\ge m$ with point stabilizer $H$ satisfying $\Rep H\simeq B$ and $qs\le D$. If $J=L$ then $s=m$. If $qm=D$, then $s=m$ and the category is an equivariantization of the category of matrix units on this $G$-set. In either case where $s=m$, the permutation rank is $\sum_{j\in J}m_j n_j^2$.
\end{proposition}
\begin{proof}
Saturation of the positive dimension bound on $S$ gives termwise equality in the trace of monodromy. Hence the labels in $J$ centralize one another, including across each orbit. They generate a symmetric category with trivial twists, a Tannakian $\Rep G$. Their direct sum is a faithful representation. Apply the central function-algebra construction of \cite[\S7]{R8} (the Karoubian version of \cite[Theorem 4.18 and Proposition 4.19]{DGNO}). It gives a connected multifusion category with a transitive action on the $s$ unit summands. Connectedness follows because the central function algebra has only one morphism from the unit in the center. A disconnected component would supply an additional sum of unit projections commuting with both actions. Let $a$ be the common dimension of a diagonal corner. With the normalization $d_X^2=\FPdim(XX^*)$ for a corner simple, each corner has squared dimension sum $a$ and the dimension of an equivariant object is its common row sum \cite[\S7.3]{R8}. A simple in an orbit of size $l$, carrying a projective representation of degree $e$ of the stabilizer, gives dimension $l e d_X/s$. Summing the squares over these representations replaces $e^2$ by $|G|/l$. Thus a union of $t$ ordered point pairs which is invariant under $G$ contributes $t a |G|/s^2$, and $D=a|G|$. Objects supported on the simple unit summands give a fully faithful $\Rep H$ upstairs. Forgetting the Tannakian representations into the source is restriction from $G$ to $H$ inside this subcategory. A faithful sum restricts faithfully, so its support generates all of $\Rep H$.

The permutation module $\C[G/H]$ contains the generating labels with multiplicities $[FA_V:1]=\dim V$ by Frobenius reciprocity. Thus the action is faithful, $s\ge m$ and $qs\le D$. Conversely every constituent is an induction label. The Tannakian subcategory is closed under the Galois permutations of central labels in this integral situation, as can be checked by centralizing its centralizer. The saturated $S$ entries are rational, signs are positive and dimensions invariant, so these equations persist. Thus all constituents occur in whole orbits belonging to $L$. In particular every constituent has its whole orbit in $L$, so $J=L$ gives equality. When $s=m$ the permutation rank follows by the character norm. When $qm=D$ every diagonal corner is $\mathrm{Vec}$ and every pair of corners is linked by one invertible matrix unit. The multifusion category is the ordinary matrix category (choose a link to one base corner for each point).
\end{proof}

The initial construction and the dimension calculation work for \emph{any} collection of induction labels which centralize one another and themselves. The permutation representation then contains each chosen label with its prescribed multiplicity. Equality of the degree with their total contribution requires a separate argument in that formulation.

\paragraph{Full actions.}
Suppose $qm=D$. The ordered-pair orbits, or orbitals, are precisely the components under left tensoring with $B$, and also under right tensoring. Indeed over $(x,y)$ the fiber is a projective representation of the pair stabilizer $K$, and restriction from $H$ contains every ordinary irreducible of $K$ in some restriction. This connects the projective simples with the same multiplier by tensoring. On an orbital of subdegree $v=|H:K|$ the simple dimensions are $v$ times the projective degrees. Thus
\[
 v=\sum_{i\text{ on orbital}}d_i^2/q,\qquad v\mid q,\quad v\mid d_i,\qquad r_i=d_i/v .
\]
Let $p_{ab}^c$ count the intermediate points $z$ with $(x,z)$ in orbital $a$ and $(z,y)$ in $b$, for $(x,y)$ in $c$. Forgetting to matrices gives the identities
\[
 \sum_{k\in c}N_{ij}^k r_k=p_{ab}^c r_i r_j\quad(i\in a,\ j\in b).
\]
For each free $K$-orbit of such intermediate points we also have a contribution $r_i r_j r_k$ to $N_{ij}^k$, since the triple stabilizer is trivial. The rank of a projective character table is at most the ordinary rank, and if it includes a line the multiplier is trivial in cohomology. Compare also the restriction of the permutation character to $H$, namely $\sum_{j\in J} n_j R_j$. Its values are positive integral and only the identity fixes every point. Finally a fusion subcategory containing $B$ corresponds to a $G$-invariant equivalence relation since supports are unions of orbitals closed under composition and reversal. Thus the action is primitive precisely when there is no proper intermediate subring.

In \sourcefile{verification/rank9/tools/actions.py}{actions.py} we compute these invariants for every $A$. There are $157$ full action records from $130$ tables before group matching. Search the primitive group library, and for imprimitive actions of degree at most $31$ the transitive library. At degree $36$ the order is $360$ and the stabilizer has order ten with dihedral character degrees. In each small group of that order of the ambient group, fix a Sylow five and adjoin every inverting involution in its normalizer. Retain core-free subgroups up to normalizer conjugacy and form the coset actions. Match the complete based ring of $H$ and permutation character up to simultaneous relabeling, and the orbital constants and subdegrees up to orbital relabeling. There are $36$ candidate actions and $84$ matches on $58$ distinct tables. The codes are \sourcefile{verification/rank9/tools/gactions.g}{gactions.g} and \sourcefile{verification/rank9/tools/match_actions.py}{match\_actions.py}.

The only larger imprimitive request is P46 with stabilizer $A_5$ of order $60$ and subdegrees $1,5,60$. A proper block consists of six points. Its setwise stabilizer of order $360$ acts faithfully on it, since the kernel lies normally in the simple point stabilizer, which acts transitively on the other five points. This gives $A_6$, simple. The kernel of the action on the eleven blocks is therefore trivial or this whole subgroup. In the latter case a point stabilizer fixes every block setwise, incompatible with the orbit of length $60$. In the former case one needs a transitive group on eleven points of order $3960$. The primitive library gives only $11,22,55,110,660$ as orders dividing $3960$ in degree eleven.

\paragraph{Partial actions.}
For the cases requiring this argument both $L$ and $J$ consist of the vacuum and one singleton scalar label. We therefore have a doubly transitive action with $s=m$. The candidates are
\[
\begin{array}{c|r r|l}
 &q&m&\text{result of the stabilizer test}\\\hline
 \mathrm{L675}&24&9&\mathrm{SL}_2(3)\text{ has seven irreducibles, need five}\\
 \mathrm{L165,L166}&24&13&\text{none}\\
 \mathrm{L457}&5&6&\text{none}\\
 \mathrm{M20}&12&7&\text{none for this partial action}\\
 \mathrm{P46}&60&11&A_5
\end{array}
\]
See \sourcefile{verification/rank9/tools/partial.g}{partial.g}. M20 has a different full model. For P46 the diagonal subcategory has dimension $3960/11=360$. It must contain $B$ and, besides it, three objects of dimension ten each, since the last simple has dimension $60$. It is an $A_5$-equivariantization of a fusion category of dimension six. A fixed nonunit simple would give at least four objects by the ordinary and spin character degrees of $A_5$. An orbit of size greater than one must use at least five simples, hence exactly five lines. Neither group of order six admits an automorphism of order five. This disposes of P46.

For the other partial actions we use the rotation test or give a model. The code \sourcefile{verification/rank9/tools/remaining.py}{remaining.py} checks the L and M tables that still require consideration, with four partial exclusions done separately. We use a test failure only if \emph{every} applicable solution fails it. Taking the union of the possible permutation matches before testing rotation feasibility is a relaxation.
\subsection{All multiplication constraints on the matrix category}\label{sec:gt}

A matching group action need not realize the proposed products. We determine which twists work and obtain models independent of the multiplicity-two classification.

Let $\Omega$ be the point set. An action functor on $\mathrm{Vec}_{\Omega\times\Omega}$ permutes the matrix units. Any tensor structure on that functor differs from the permutation structure by scalars on triples of compatible indices. The pentagon makes them a cocycle of the pair groupoid, hence a coboundary by inserting a base point. A monoidal natural automorphism of a permutation functor has scalars $b_x/b_y$ on the units $e_{xy}$. Thus the remaining multiplication constraints of a weak action are classified by
\[
 H^2(G,T),\qquad T=(\mathbb R/\Z)^\Omega/(\mathbb R/\Z).
\]
Indeed the cocycle identity is the action coherence identity, and changing the chosen isomorphisms gives the usual coboundary. Moduli of nonzero complex scalars can be dropped by averaging their logarithms. We fix the permutation action and allow repetitions.

Use right permutations and the left module $(g b)(x)=b(xg)$. An additive two-cocycle $\alpha$ determines multipliers
$A_{xy}(g,h)=\alpha(g,h)_x-\alpha(g,h)_y$. Put $r=(x,y)$. Use transport operators with multiplication
\[
 U_r(g)\,U_{rg}(h)=\exp(2\pi\mathrm i A_r(g,h))\,U_r(gh).
\]
The additive identity $A_{xz}+A_{zy}=A_{xy}$ gives the ordinary tensor rule on compatible fibers. On a representative pair the fiber category consists of the projective representations of its stabilizer $K$ with this multiplier.

\paragraph{Only a few primary parts matter.}
Suppose $p$ divides no off-diagonal pair stabilizer. A $p$-primary cohomology class may be represented by a cocycle of $p$-power order, by divisibility of the torus. All its off-diagonal restrictions are coboundaries with $p$-primary trivializations, by averaging. On the diagonal the multiplier vanishes. After trivialization the effect at an intermediate point is a one-dimensional $p$-power character of the triple stabilizer, trivial whenever some pair is off-diagonal. If all points agree there is no effect either. Therefore the based ring is unchanged. In the actions requiring tests here only $2$ and sometimes $3$ need be considered.

Let $P$ be Sylow at such a prime. Transfer of all classes on $P$ covers the $p$-primary part on $G$, since transfer after restriction multiplies by $[G:P]$. For left coset representatives $s$ of $G/P$ choose $t,u$ with $gt=sa$ and $hu=tb$, $a,b\in P$. For a cocycle $z$ on $P$ use
\[
                 \alpha(g,h)=\sum_s s\cdot z(a,b).
\]
This is the usual cochain transfer (the identity follows by chaining three such substitutions). Enumeration of this possibly redundant set suffices.

\paragraph{Computing generators.}
In \sourcefile{verification/rank9/tools/hap.g}{hap.g}, HAP \cite{HAP} gives a free resolution of $\Z$ over $\Z P$ through degree three. The script \sourcefile{verification/rank9/tools/sylow.py}{sylow.py} checks the differentials and contraction identities over $\Z$ through degree two. Let $r_i$ be the free ranks, $r_0=1$, $t$ the number of $P$-orbits and $s=|\Omega|$. In coordinates on $T$ given by differences from a base point, the cochain differential out of degree two has rational rank
\[
 (s-1)(r_2-r_1+1)-(t-1),
\]
by exactness in positive degrees on real vector spaces. Write $A$ for this integral differential and $B$ for the preceding one. On tori the image of $B$ is the identity component of $\ker A$, since the image is connected and the quotient is killed by $|P|$ by transfer. The product of the nonzero elementary factors of $A$ is therefore the order of $H^2(P,T)$.

To find generators, work modulo $p|P|$, choosing pivots of least $p$-valuation and using unit scalings and row and column additions. For each nonunit nonzero pivot $h$ take the corresponding change-of-basis column divided by $h$. We certify this list directly. In \sourcefile{verification/rank9/checks/torus.py}{checks/torus.py} compute the integral Smith form of $A$. Check each proposed generator lies in $\ker A$. The zero rows of an integral Hermite reduction of $B$ give integral characters annihilating its image. Evaluate them on all combinations with coefficients modulo the respective $h$. The values distinguish as many classes as the Smith form requires in all $29$ calculations for the $18$ actions here and the three additional actions in Section~\ref{sec:gradeI}.

For a degree-two cochain $z$ and contraction $s_i$ the inhomogeneous representative is obtained from
\[
 w(g)=s_0([g]),\qquad
 z\big(s_1(g w(h)-w(gh)+w(g))\big).
\]
Check normalization and the cocycle identity on generators in the first variable, sufficient by $\delta^2=0$. To test the classes again, if a combination $X=\delta b$ then $b(ga)=b(g)+g b(a)-X(g,a)$ on generator edges. Follow a spanning tree, then eliminate the generator values by integral row operations. The resulting congruences distinguish all combinations in \sourcefile{verification/rank9/checks/group_models.py}{checks/group\_models.py}. Transfer all combinations.

\paragraph{Product algorithm.}
In \sourcefile{verification/rank9/tools/gtchars.g}{gtchars.g} record the ordinary characters and, when needed, the characters on a section of a Schur cover on which its central involution acts by minus one. The only noncyclic off-diagonal stabilizers needing a nontrivial cover here have multiplier of order two. For each actual multiplier on a representative pair $r$ solve $\delta\beta=A_r-c$ using either the ordinary section $c=0$ or the recorded cover cocycle. Enumerate the possible values on generators by their orders, extend along words and check every pair. At $ru$ and an element $t$ fixing that pair, set $k=utu^{-1}$. Relative to the recorded character at $k$ the phase in additive notation is
\[
             \beta(k)+A_r(u,t)-A_r(k,u).
\]
Indeed this follows by comparing the products $ut$ and $ku$ in the transport formula. For every output pair take one intermediate point in each orbit of its stabilizer. Frobenius reciprocity gives the inner product on the triple stabilizer of the two transported input characters multiplied together against the output. Sum these inner products. They are integers, so we can take the rational Galois average term by term. A root of order $l$ contributes $\mu(l)/\phi(l)$. This avoids numerical cyclotomic arithmetic. The implementation \sourcefile{verification/rank9/tools/gt.py}{gt.py} checks the resulting tables including dimensions and associativity, and the model comparison uses the entire tensor.

A second calculation \sourcefile{verification/rank9/checks/convolution.py}{checks/convolution.py} changes the coset representatives, solves for $\beta$ by integral Hermite form and uses fixed points. For each $g$ let $M_i(g)$ have entries $\tr U_{xy}^i(g)$ for $x,y$ fixed by $g$, taking zeros off the support of simple $i$. Then
\[
                  M_i(g)M_j(g)=\sum_k N_{ij}^k M_k(g)
\]
since the other intermediate points contribute zero trace. Evaluate the roots of unity in a prime field of order greater than $|G|$, checking the required orders. The equations at representative pairs and stabilizer elements have full column rank in each rank-nine case. They recover $N_{ij}^k$ uniquely since $0\le N_{ij}^k\le d_i d_j\le |G|$. Of $1\,366$ parameter choices for the $21$ actions, $887$ give rank nine. The two calculations agree for each choice up to based isomorphism.

\paragraph{Checking existence from permutations.}
Existence needs no cohomology enumeration. The file \sourcefile{verification/rank9/results/group-models.json.gz}{results/group-models.json.gz} gives permutations, characters and Sylow cocycles, including the graded examples below. Check the cocycle identities, transfer, compute products and compare tensors.

To check the characters, including ordinary representation rings, take a factor set $c$ with values $\pm1$ and write $[x][y]=c(x,y)[xy]$ in the twisted group algebra of the finite group $K$. For each proposed character $\chi$ test centrality and idempotence of
\[
       \frac{\chi(1)}{|K|}\sum_{x\in K}\overline{\chi(x)}[x].
\]
Because $c$ is real one may conjugate the entire test. Count conjugacy classes of $x$ for which $c(x,y)=c(y,x)$ on $C_K(x)$. This is the center dimension, since commuting with each basis element transports the coefficients with signs and consistency on a class is exactly this condition. The nonzero idempotents sum to one and their number equals that dimension. Thus they are the primitive central idempotents. Left multiplication has trace $\chi(1)^2$ on the regular algebra at the displayed idempotent, proving the proposed irreducible degree. Its coefficients recover the character by the trace pairing. All these tests in \sourcefile{verification/rank9/checks/group_models.py}{checks/group\_models.py} take place over exact cyclotomic rings.

\paragraph{Decisive actions.}
Use $\mathrm P(s,i)$ for \texttt{PrimitiveGroup} and $\mathrm T(s,i)$ for \texttt{TransitiveGroup} in GAP. Here are the cases where the twist analysis supplies an exclusion, and the extra noncommutative action of degree fourteen. The column headed by $\#$ counts coefficient tuples before transfer identifications.
\[
\begin{array}{r|c|r|r|l|l}
 \text{action}&\text{GAP}&|G|&\#&\text{rank-nine outputs}&\text{excluded here}\\\hline
 4&\mathrm P(6,2)&120&2&\mathrm{M26,M27}&\mathrm{L220}\\
 5&\mathrm P(6,3)&360&6&\mathrm{P107}&\mathrm{P106}\\
 7&\mathrm T(8,32)&96&512&\mathrm{L211,L212}&\mathrm{M21}\\
 10&\mathrm P(8,3)&1344&128&\varnothing&\mathrm{P154,169,189,204}\\
 24&\mathrm T(14,10)&168&2&\mathrm{M20}&\\
 26&\mathrm T(15,10)&120&2&\varnothing&\mathrm{L410}\\
 27&\mathrm P(15,2)&360&6&\varnothing&\mathrm{L679,L681}\\
 28&\mathrm P(15,1)&2520&6&\varnothing&\mathrm{P135,P136}\\
 29&\mathrm P(16,15)&960&512&\mathrm{P104}&\mathrm{P105}\\
 30&\mathrm P(16,13)&1920&64&\varnothing&\mathrm{L143,L144}
\end{array}
\]
Thus the $S_5$ action of degree six really gives two different rings of dimension $120$, one untwisted and one with a nonzero class. The analogous degree-six $A_6$ calculation gives just one rank-nine ring. See \sourcefile{verification/rank9/results/twists.json}{results/twists.json} for generator orders, coefficient witnesses and full tensors. Additional actions $1,2,3,6,15,16,19,21$ in the same file independently supply all further required models not given by an ordinary representation ring.
\subsection{A short obstruction at dimension 336}\label{sec:336}
Table L121 is the Atlas exclusion \texttt{R9\_2\_1465}, under the zero-based map $(0,5,3,1,2,7,8,4,6)$ from the L121 basis to the Atlas basis. Its self-duality differs from that of L118, the group model $\Rep(\operatorname{PGL}_2(7))$. Here is a short independent certificate inspired by the joint-center method in \cite{Atlas}. It needs no bound on twists and only two moments.

For a simple central object $Z$ let $v=(u,g,a,b,c)^t$ be the multiplicities in $FZ$ summed respectively over the unit, the other line, the three sixes, the two eights and the two sevens. Put $z=u+g+6a+8b+7c$. From the induction Gram matrix $\sum_X L_XL_X^t$ of this commutative ring, grouping its rows and columns as indicated gives
\[
 \sum_Z vv^t=G=
 \begin{pmatrix}9&1&19&16&12\\1&9&19&16&12\\19&19&341&282&244\\
 16&16&282&264&220\\12&12&244&220&208\end{pmatrix}.
\]
Thus $v^tG^{-1}v\le1$ and $v_iv_j\le G_{ij}$. Also $z\mid336$ by modular integrality, since $(336/z)^2$ is a rational algebraic integer. We have $u=0,1$, and $u=1$ requires $z\in\{1,21,28,42,48,56\}$ by the codegrees. Define
\[
 P(v)=-u(23a+3b+7c)+g(16g-29a+17b)+(a-b)(18a-8b+5c).
\]
Every such vector satisfies
\[
 P(v)+z\begin{cases}
 a-b+g&u=1,\\
 a-b-g&u=0,\ g>0,\\
 -|a-b|&u=g=0
 \end{cases}\ \ge0.
\]
For a direct check take $0\le (u,g,a,b,c)\le(1,3,18,16,14)$ componentwise, require $z>0$ and the listed divisibilities and inequalities. This gives $103$ vectors. The test in \sourcefile{verification/rank9/checks/l121.py}{checks/l121.py} uses the integer adjugate and determinant.

The term in cases is a lower bound for
$g\Re\theta_Z+(a-b)\Re\theta_Z^2$.
Indeed a label over the unit has twist one, and every label over the other line has twist squaring to one since the line fixes a simple. Summing the $P$ terms gives $334$ from $G$. The first indicator of the line is zero. Exactly one six and both eights are self-dual. Each occurs with odd multiplicity in some $XX^*$, as the tensor shows, and therefore has positive second indicator. Indeed the canonical pairing on $XX^*$ is symmetric for the pivotal transpose. A simple constituent of negative sign would carry a nondegenerate alternating form on its multiplicity space and occur with even multiplicity. Thus the sum of the twist terms weighted by $z$ is $336(0+1-2)=-336$ by the center indicator formula. This forces $0\le334-336$, a contradiction.

\paragraph{Accounting.}
For the three computed families every table is assigned the first applicable reason in \sourcefile{verification/rank9/results/coverage.tsv}{results/coverage.tsv}. In particular the line, perfect and matrix computations leave respectively $20,2,8$ models. The entries in the following table are disjoint.
\[
\begin{array}{l|rrr}
 &\mathrm L&\mathrm P&\mathrm M\\\hline
 \text{input}&722&214&40\\
 \text{codegree failure}&359&172&1\\
 \text{induction failure}&243&24&16\\
 \text{rotation failure}&28&0&1\\
 \text{action failure, including partial}&65&8&13\\
 \text{twist failure}&6&8&1\\
 \text{dimension 336 certificate}&1&0&0\\\hline
 \text{models}&20&2&8
\end{array}
\]
The all-fixed $C_6$ ring is included in L, so it must not be added again. The three omitted $C_2,C_3$ fixed models and the three simple group rings in the separate calculation give $36$ in all. Of these $28$ are commutative and $8$ are noncommutative. Exactly $22$ have all coefficients at most two.
\section{Graded integral rings}\label{sec:gradeI}

\subsection{Prime quotients}
A nontrivial grading has a cyclic quotient of prime order $p$ since a group of order at most nine is solvable. The neutral part $B$ has rank $n$ and dimension $N=D/p$, and all components have this dimension. For $p$ odd, $n$ is odd by duality. A neutral part of rank one forces the category pointed of rank $p$. A singleton component forces an integral neutral ring by the dimension character on its one-dimensional module. At $p=5,7$ some nonneutral component must be a singleton for $n\ge3$. The only relevant ranks are $3,5$ and the integral neutral dimensions are
\[
 3,6\quad\text{and}\quad 5,8,14,20,21,24,60 .
\]
None is square, excluding these primes for integral rings.

For $C_2$ use $m=9-n$ exterior objects. For $C_3$ use $m=(9-n)/2$ on each nontrivial component, matched by duality. Let $a$ be a nondecreasing vector of positive integers for the exterior dimensions. More generally for the order-two dimension grading in Section~\ref{sec:weak} use $a\sqrt s$ with common squarefree $s$. For integral rings $s=1$. The tests applied first are
\begin{equation}\label{eq:module}
 N=s\sum_i a_i^2,\qquad s a_i^2\mid N^2,\qquad
 M_x a=d_x a,\quad M_{x^*}=M_x^t,\qquad
 \sum_{x\in B} d_x M_x=saa^t .
\end{equation}
Here $M_x$ is the left action in one component. The divisibility is normalized module divisibility \cite{BPS}, and the last identity is Perron projection. The analogous module test can be imposed on each subring, with the restricted regular element on each component. Its diagonal at $i$ gives the squared normalized dimension there and therefore divides the squared dimension of the subring.

\paragraph{Finite reconstruction.}
In \sourcefile{verification/rank9/extension/strict.py}{extension/strict.py} enumerate the rows of each nonnegative integral $M_x$ by its right and left dimension equations and the entrywise upper bound $d_x M_x\le saa^t$. Choose generators to span the rational algebra using the unit, the known regular element, the chosen generators and products. For each assignment of generator matrices use multiplication and linearity to recover the whole module. Check transpose duality and all neutral products. In the two-component case try every exterior duality preserving dimensions. It determines the right action and every product of two exterior objects by rigidity. In the three-component case independently enumerate both left actions. For positive-degree objects set $C_{ijk}=[X_iX_j:X_k^*]$. It is cyclic and $\sum_k C_{ijk}a_k=a_i a_j$. Enumerate these rows by integer composition and use duality for the reverse components. Check full associativity and identify equal tables under permutations. No neutral-center pairing test is used to discard an extension.

We give a second enumeration in \sourcefile{verification/rank9/checks/extensions.py}{checks/extensions.py}. It assigns actions on the original basis instead of spanning by words. Generate all integral rows satisfying the weighted row sum and impose the column sums and transpose conditions. The entry bound $d_x$ follows by applying the norm bound to $M_x^t M_x$, whose positive eigenvector $a$ has eigenvalue $d_x^2$. In each product or regular-element equation subtract the assigned terms. A negative remainder is impossible. If only one matrix is still unknown, the equation forces it, with a divisibility check. Otherwise branch on all admissible matrices for the next simple. For $C_3$ fill the orbits of cyclic triples directly. The resulting marked tensors agree in both calculations after neutral automorphisms and dimension-preserving changes of exterior bases, allowing interchange of the two nonidentity degrees for $C_3$. The same comparison applies to the strictly weakly integral calculation.

In the integral $C_2$ run there are $23$ dimension choices, $16$ after divisibility and $11$ admitting extensions. There are $22$ marked tensors. For $C_3$ there are $10$ dimension choices, nine after divisibility and $11$ marked tensors. The marking \textup{I3-6} duplicates \textup{I2-10}, and six distinct tensors have a forbidden proper subring. For each of the remaining $26$ apply Section~\ref{sec:induction}, retaining \emph{all} codegrees equal to $D$, with the positive row as vacuum. The output in \sourcefile{verification/rank9/results/graded-raw.tsv}{results/graded-raw.tsv} has six failures at induction, seven at the second rotation and two at the joint test. This leaves eleven candidates.

\subsection{The last singleton at dimension 72}\label{sec:72}
The ring I2-21 has dimensions $1,1,2,2,2,2,3,3,6$. We use only its multiplication and the following consequence of the induction equations.

For this candidate all induction labels are singleton scalar packets with dimensions
\[
                1,1,2,8,8,8,8,18,18 .
\]
For all $158$ possible compressed $S$ matrices the first three labels saturate their entire three-by-three submatrix. Their forgetful images are $1,1,1+g$ with $g$ the other line. This small invariant of the calculation is checked in \sourcefile{verification/rank9/tools/integral_final.py}{integral\_final.py}.

Take the Tannakian category generated by just these three labels, as in Proposition~\ref{prop:perm}. The point stabilizer has order two. The permutation character contains the three labels once each and any further constituent has dimension at least eight and multiplicity one. With $t$ further constituents we would have degree at least $4+8t$ and permutation rank $3+t$. Subdegrees are at most two with one equal to one, giving $4+8t\le 1+2(2+t)$, so $t=0$. The group has order eight and acts faithfully on four points, hence is a Sylow two-subgroup of $S_4$, the dihedral group acting on the vertices of a square.

The diagonal corner has dimension $72/8=9$, hence is pointed by the prime-square theorem \cite{ENO}. Let $V$ be its group of order nine. The point stabilizer $H=C_2$ acts by inversion on $V$ because every fixed line yields two lines upstairs since its stabilizer is cyclic, and the unit already gives both. On the three orbitals of subdegrees $1,1,2$ the sums of squared dimensions upstairs are $18,18,36$. The diagonal accounts for the two lines and the four twos. The other two orbitals account respectively for the two threes and the six. Each neighboring corner has rank one since the pair stabilizer is trivial and only one simple lies over this orbital. The opposite corner also has rank one. Indeed a free orbit of two corner simples under $H$ would give an upstairs dimension twice a corner dimension. A corner dimension is the square root of the dimension of the product with its dual, hence an algebraic integer, whereas $3/2$ is not. A fixed simple gives two lifts and uses both slots.

Fix a vertex $x$ and its two neighbors $y,z$. The two rank-one left modules $\mathcal D_{xy}$ and $\mathcal D_{xz}$ over $\mathcal D_{xx}$ are inequivalent. Otherwise their category of module functors would have rank nine by invertibility of the linking bimodule. By composition this functor category is equivalent to the opposite corner between $y,z$, of rank one. Equivalently one may use the module description of a connected multifusion category \cite[Chapter 7]{EGNO}.

But a rank-one module trivializes the associator on $V$. The set of such module classes is a torsor for $H^2(V,\C^\times)$, trivial or cyclic of order three. The automorphism of the diagonal corner carries the two neighbor classes to each other. Its linear action on the torsor comes from inversion on $V$, hence is the identity on alternating bicharacters. A translation of order dividing two is trivial. This contradiction excludes I2-21.

\subsection{Ten graded integral models}\label{sec:intmodels}
The labels I2 and I3 refer to the indices in the respective lists \sourcefile{verification/rank9/extension/data/integral2_9.json}{integral2\_9.json} and \sourcefile{verification/rank9/extension/data/integral3_9.json}{integral3\_9.json}. A G number refers to \sourcefile{verification/rank9/results/groups.tsv}{results/groups.tsv} and an A number to an action.
\[
\begin{array}{l|r|l}
 \text{labels}&D&\text{models}\\\hline
 \mathrm{I2\text{-}1,2}&120&\Rep(\mathrm{SL}_2(5)),\ \text{its outer graded twist}\\
 \mathrm{I2\text{-}3,4}&24&\mathrm A102,\mathrm A103\text{ with parameters }(0,1)\\
 \mathrm{I2\text{-}5,6}&24&\mathrm G5,\mathrm G6\\
 \mathrm{I3\text{-}1,2}&9&\Rep(C_9),\Rep(C_3^2)\\
 \mathrm{I3\text{-}3}&18&\mathrm G3\\
 \mathrm{I3\text{-}5}&24&\mathrm A105\text{ with parameter }1
\end{array}
\]
The three actions are $\mathrm T(12,12),\mathrm T(12,13),\mathrm T(6,6)$ respectively. Their equivariantized multiplication is verified by the same calculation as in Section~\ref{sec:gt}. For the outer graded twist take conjugation by $\left(\begin{smallmatrix}0&1\\2&0\end{smallmatrix}\right)$ over $\mathbb F_5$. Its square is scalar and its determinant nonsquare. It preserves parity given by the central involution. For a homogeneous $X$ of parity $i$ use $X\otimes t^i(Y)$ as the new product, the diagonal subcategory of the crossed product. The outer automorphism exchanges the two threes on the $A_5$ quotient (it exchanges the classes of five-cycles), so acts by the unique corresponding permutation on the based ring. In the supplied ordering this exchanges the two threes and the two twos. Enumerating the dimension-preserving permutations verifies uniqueness and identifies the parity components by the universal grading. The resulting rule is I2-2 by direct comparison in \sourcefile{verification/rank9/tools/extra.py}{extra.py}.

\begin{theorem}[Integral classification]\label{th:46}
The rank-nine integral Grothendieck rings of complex fusion categories have $46$ based isomorphism classes. Of these $36$ are commutative, ten are noncommutative, ten have nontrivial universal grading and three are simple. The ordinary representation rings of finite groups account for $24$ classes. All $46$ have explicit models.
\end{theorem}
For the $26$ groups in the nine-class list \cite{SmallClass}, the program \sourcefile{verification/rank9/tools/group9.g}{tools/group9.g} computes the products of irreducibles. We check them from permutation generators and class values in \sourcefile{verification/rank9/checks/group_models.py}{checks/group\_models.py}. Only the pairs $4,5$ and $18,19$ in \sourcefile{verification/rank9/results/groups.tsv}{results/groups.tsv} repeat a based ring. The tensors are in \sourcefile{verification/rank9/results/integral46.json}{results/integral46.json}. Of the $46$ rings, $30$ have $M\le2$. The largest coefficient is $47$ in dimension $2352$ and the largest dimension is $2520$.
\unitpart{Nontrivial grading and weak integrality}{Nontrivial grading and weak integrality}{The neutral components are known from lower ranks. We distinguish the classifications of graded extensions with a chosen grading and of their underlying based rings.}
\section{Strictly weakly integral rings}\label{sec:weak}
\begin{theorem}[Strictly weakly integral count]\label{th:27}
There are $27$ rank-nine strictly weakly integral rings, of which four are noncommutative. Together with Theorem~\ref{th:46} this gives $73$ weakly integral rings, $59$ commutative and $14$ noncommutative.
\end{theorem}

\paragraph{Only two dimension components.}
For integral $D$, the square classes of $d_X^2$ form the canonical elementary abelian dimension grading \cite{GN}. Its neutral subcategory is integral. With common component dimension $N$ a singleton outside the neutral part forces the square class of $N$, hence there is at most one. Order eight is impossible by the rank count. For order four the neutral rank is at most four, with
$N\in\{1,2,3,4,6,10,12\}$. Three distinct nontrivial square classes among divisors require $6,10$ or $12$. At $12$ the ranks for classes $2,3,6$ are at least $3,1,2$ already, besides neutral rank four. At $6$ or $10$ there is necessarily a singleton of class $N$, since the class $N$ occurs and its sum of squares is one. The neutral category is group-theoretical by squarefree dimension \cite[Corollary 1.2]{Cube}. By \cite[Lemma 3.3]{R8} there must be two representation subcategories of orders $h,l$ at least the largest neutral simple dimension, with $Nhl$ a square. In either dihedral ring the only possibilities are $2,N$ by its fusion subrings. None works.

\paragraph{The two-character vacuum.}
Use \eqref{eq:module} for $s>1$ squarefree and the same exact extension algorithm. In rank nine there are $101$ profiles, $87$ passing divisibility, $66$ yielding extensions and $137$ marked associative tables. Isomorphisms preserve this canonical grading. We test all $137$, with the second enumeration described in Section~\ref{sec:gradeI}.

Here is why the entire calculation of Section~\ref{sec:induction} is still available. Each $A_V$ has dimension $D/f_V$, all of whose algebraic conjugates are positive since they arise from other codegrees and $D$ is rational. Its dimension squared is integral in the weakly integral center, so $D/f_V$ itself is an integer. Moreover $f_V$ is an algebraic integer, giving $f_V\mid D$. The forgetful images $FA_V$ are supported on the neutral component by their integral dimensions. Galois permutes the induction labels with no signs by the normalized $S$ identity at the vacuum, which can now move. The Perron orbit has two members, with the two choices of sign on $\sqrt s$. Its induction sum is sent to $2\cdot1$, and in the notation there
\[
   m_0=2,\quad n_0=u_0=1,\quad w_0=2d|_{\rm neutral}
   \text{ extended by zero},\qquad A_{0j}=2a_j.
\]
The inversion, local idempotent and rotation formulas are unchanged. In particular the second rotation is tested on \emph{all} objects, including the odd part. Only the restriction vectors $R_i$ are required to vanish there. The code sets the size bounds on their odd coordinates to zero. In these coordinates $\sum_i n_iR_i=\tr L_X=0$ also follows from the grading.

The resulting counts in \sourcefile{verification/rank9/tools/weak.py}{weak.py} are
\[
\begin{array}{r|rrrr}
 \text{rank}&\text{associative}& A\text{ admitted}&\text{both rotations and joint test}&\text{realized}\\\hline
3&1&1&1&1\\
4&2&1&1&1\\
5&4&2&2&2\\
6&17&8&8&8\\
7&24&12&5&5\\
8&49&22&9&7\\
9&137&65&28&27
\end{array}
\]
The lower-rank tests include a full tensor comparison to every known strictly weakly integral model in the lower lists. At rank nine seven further tables fail already at the second rotation and thirty at the joint test after the $A$ stage. This resolves, in particular, the singleton proposals with neutral rings of dimensions $120,660,720$ without determining their possible tensor structures.

\subsection{Dimension forty and the relative sign}\label{sec:d40models}
The four tables W5--W8 have integral part consisting of four cyclic lines $\langle h\rangle=C_4$ and one four $X$, with $X^2=\sum h^i+3X$. On the four odd objects of dimension $\sqrt5$ both line actions are regular, and we can write
\[
 hY_i=Y_{i+1},\quad Y_i h=Y_{i+\epsilon},\quad
 \epsilon=1\ \text{or}\ -1.
\]
Both actions of $X$ on the odd part are all-ones matrices. The local tests exclude W6, and leave W5, W7, W8. Only W7 among the latter has $\epsilon=1$.

\paragraph{Why inversion is forced.}
We use the corank-one action argument in \cite[Lemma 7.5]{R8} and adapt the cyclic dualization of \cite[Lemma 9.1]{Wang} from order three to order four. Apply the former to the integral part, with $N=4,d=4,n=1,k=4$ in its notation. In the notation of that lemma $s^2\mid |L|\mid n^2=1$. This forces a sharply doubly transitive action of degree five with diagonal corners of dimension one. The group is $C_5\rtimes C_4$ with faithful action, by the normal Sylow five and the faithful transitive action of a point stabilizer on four points. The diagonal subcategory is the category of the four lines. The regular algebra $A=\bigoplus_{i=0}^3 h^i$ there is the function algebra on a free orbit of the stabilizer. Passing to $A$-bimodules makes the even category pointed with this same group, possibly with an associator. Indeed refining each point by its regular fiber identifies the refined set with a free transitive group set. The diagonal action on pairs is free, and the orbitals multiply by the group rule. The character lines of the dual cyclic subgroup give a complement.

On the odd part the stabilizer of a chosen base object under the two $C_4$ actions is generated by $(-\epsilon,1)$. Its multiplier is trivializable since it is cyclic. Thus the odd bimodules again consist of four simples of dimension $\sqrt5$. Tensoring on the left by a character bimodule twists the left action by its inverse, and on the right twists the right action by the character. On that stabilizer generator these factors have exponents $\epsilon$ and $1$, so the relative sign is unchanged.

Each new odd simple has left and right stabilizer $C_5$ by its squared dimension. The adjoint part is exactly $\mathrm{Vec}_{C_5}$, with associator trivialized by a singleton. The universal grading has order eight, with even subgroup $C_4$ and singleton odd components. In the Brauer--Picard group of $\mathrm{Vec}_{C_5}$, identified with the isometries of the hyperbolic plane on $C_5\oplus\widehat C_5$, the rotations act faithfully by diagonal matrices, since they conjugate $C_5$ faithfully. A singleton component gives an antidiagonal isometry, since a diagonal isometry gives a regular module. Conjugating therefore inverts the even subgroup. This proves $\epsilon=-1$ and excludes W7.

\paragraph{Both realizations.}
Take the dihedral action of order eight on the hyperbolic plane over $\mathbb F_5$, generated by $r=\operatorname{diag}(2,3)$ and coordinate interchange $s$. By Etingof's extension theorem \cite[Appendix, Theorem 6.1(i)]{EG}, applicable to the elementary abelian group $C_5$, it gives an extension of $\mathrm{Vec}_{C_5}$. The rotation degrees are pointed with group $C_5\rtimes C_4$ and each reflection degree has one object of dimension $\sqrt5$. Choose a complement $C_4$ in the even part. An inflated three-cocycle on the grading group can trivialize the restriction to this complement. Indeed restriction $H^3(D_8,\C^\times)\to H^3(C_4,\C^\times)$ is onto since in integral degree four the second Chern class of the complex plane representation of the dihedral group restricts to the product of weights $1,-1$, a generator. Take bimodules over the regular algebra of the complement. The even double cosets give four lines and one four. The free left and right rotations on the four odd objects give the four odd bimodules with sign $-1$ by the stabilizer calculation.

Inversion makes duality a translation on the $Y_i$, by zero or two. Thus the products are
\[
                Y_iY_j=h^{i-j+t}+X,\qquad t=0,2 .
\]
Both occur. The character $r\mapsto-1,\ s\mapsto1$ is a central line over the unit in the original graded category. Under the Morita equivalence it gives a central lift of $h^2$ since its restriction to the complement twists the regular bimodule by the square character. Multiplying the product of two odd objects by this lift changes $t$ by two. For this elementary graded twist the associator uses the central structure to move the chosen line between the factors. The normalized two-cocycle in the group of central lines has its only nontrivial entry on the odd pair. After choosing the square trivialization the remaining pentagon defect is scalar and is removable since $H^4(C_2,\C^\times)=0$, as in the extension obstruction theory \cite{ENOHomotopy}. The two rules are checked against W5 and W8 in \sourcefile{verification/rank9/tools/weak_finish.py}{weak\_finish.py}.

\paragraph{The other twenty-five realizations.}
The constructions in Section~\ref{sec:construction} give the following twenty-five rings. The file \sourcefile{verification/rank9/checks/model_rules.py}{checks/model\_rules.py} constructs the multiplication from these formulas and verifies the identifications. The proof index also links the earlier realizations in \cite{Atlas9}.
\[
\begin{array}{r|l|l}
 D&\text{W indices}&\text{construction family}\\\hline
12&17,18&\text{Ising with }C_3\\
16&1\text{--}4&\text{two Ising factors and graded modifications}\\
16&103\text{--}105&\text{Tambara--Yamagami on the abelian groups of order eight}\\
24&19,20&\text{Ising with }\Rep(S_3)\text{ and the sign twist}\\
32&45,46,49,50,51,52&\text{order-two equivariantizations and twists}\\
36&21\text{--}24&\text{cyclic and elementary generalized Tambara--Yamagami models}\\
40&108,109&\text{the two rank-one odd extensions}\\
44&65,66&\mathrm{SO}(11)_2\text{ and its graded twist}
\end{array}
\]
This finishes the proof of Theorem~\ref{th:27}.
\section{Grading at irrational global dimension}\label{sec:gradedQ}
\begin{theorem}[Nontrivial universal grading]\label{th:52}
There are fifteen rank-nine Grothendieck rings of irrational global Frobenius--Perron dimension with nontrivial universal grading. They are commutative. In total there are $10+27+15=52$ graded rings, of which six are noncommutative.
\end{theorem}
We enumerate extensions of the lower-rank rings. In eleven cases we will need to compare two copies of the induction labels in the neutral center. The comparison works uniformly for all categorifications of a given neutral ring.

\subsection{The raw list}
Use a prime cyclic grading as in Section~\ref{sec:gradeI}. An exterior singleton forces integral neutral dimensions, hence integral $D$. Since the neutral rank is at least two, $p\ge5$ would require rank at least $2+2(p-1)>9$. For $p=2$ let $m,n$ be the exterior and neutral ranks, and let $\alpha$ be the Brauer--Picard action of the odd component on the neutral center. Write $I$ here for neutral induction. Then
\begin{equation}\label{eq:oddsize}
 m=\langle I(1),\alpha I(1)\rangle\le\|I(1)\|^2=n .
\end{equation}
Indeed, induction of the unit to the full center is supported over the identity degree and has squared norm $m+n$. There the center is the equivariantization of the neutral center \cite{GNN}. Each fixed central simple of unit multiplicity $a$ upon restriction gives two labels with that multiplicity, since $H^2(C_2,\C^\times)=0$. An exchanged pair of multiplicities $a,b$ gives one of multiplicity $a+b$. Subtract the neutral squared norm $n$ to obtain the formula. This argument also works for matrix factors.

For $p=3$ duality identifies the two exterior bases, each of size $m=(9-n)/2$. Thus $n=5,6,7$ at order two and $n=3,5$ at order three. Take all neutral tables of irrational total dimension from \cite{R3,R5,R6,R7}. Let $L$ be the sum of the neutral based matrices. It is symmetric and strictly positive by rigidity. Its largest eigenvalue generates the field of the simple dimensions. Indeed, the eigenvector normalized to be one at the unit has its coordinates in the eigenvalue field. Denote the irreducible polynomial of this eigenvalue by $f$ and its degree by $t$.

\paragraph{Reconstruction from one sum.}
On an exterior component write $M_x$ for the matrices of the left action and $S_0=\sum_x M_x$. This is again symmetric and strictly positive, since $ZY^*$ has a neutral constituent for every $Y,Z$ in that component. The dimension vector gives the same largest eigenvalue. The polynomial $f$ therefore occurs once in the characteristic polynomial of $S_0$, and $t\le m$. Every other irreducible factor occurs for $L$ by the regular representation. For each remaining degree $m-t\in\{0,1,2\}$ take all such products of factors, allowing repetition away from $f$.

Enumerate symmetric positive-entry integral matrices $S_0$ with each specified polynomial, up to simultaneous permutations. The trace bounds the nondecreasing diagonal and the trace of the square fixes the sum of the squares above the diagonal. Check the remaining coefficients. In the rational regular space $\ker f(L)$ the action of $x$ is a polynomial $p_x(L)$ of degree less than $t$. Indeed this space is the Perron orbit, with eigenvalues $d_x$ and its conjugates for $x$. The same polynomials apply on $\ker f(S_0)$. Thus for a rational basis matrix $W$ of this kernel require
\[
 M_xW=M_x^tW=p_x(S_0)W,\qquad 0\le M_x\le S_0-I\quad (x\ne1).
\]
Row reduction leaves at most two free entries per row. Enumerate them in the indicated bounds and check the forced entries. Require $M_{x^*}=M_x^t$, the sum $S_0$ and all neutral products. The counts of sums up to permutations, accumulated over the neutral tables, are $101,7$ at orders two and three. Restoring the exterior orderings gives $263,18$ labeled actions respectively.

Complete as in Section~\ref{sec:gradeI}, allowing all exterior involutions at order two. At order three run through both left actions in all relative orderings. For the cyclic triples use
\[
 \sum_k[X_i X_j:X_k^*]^2=\langle X_i^*X_i,X_jX_j^*\rangle ,
\]
whose right hand side is determined by the two actions. Assign one nonnegative integer per cyclic orbit, subtracting its squared contribution from the row norms. Check associativity and identify tables under changes of bases, including exchange of the two exterior degrees. This argument in \sourcefile{verification/rank9/checks/irrational_again.py}{checks/irrational\_again.py} gives $62$ order-two tables and four order-three tables.

\paragraph{A second enumeration.}
The identifiers $Q1$--$Q62$ and $C1$--$C4$ refer to the order of \sourcefile{verification/rank9/extension/irrational.py}{extension/irrational.py}. It reconstructs the actions starting with a single simple generating the Perron field. When $m-t\le1$ all remaining characters are rational and scalar, so every action matrix is symmetric. The possible extra integer eigenvalue is separated from the Perron conjugates of the chosen generator because its minimal polynomial has degree $t>1$. When $m-t=2$, outside the two near-group rings on four lines, a self-dual simple with squarefree regular characteristic polynomial generates the algebra, as checked on the list. In the near-group cases the nonline matrix satisfies $B^2=4B+\sum_g M_g$. Its eigenvalues on line invariants are $2\pm2\sqrt2$, each once by Perron simplicity and conjugacy. It vanishes on their orthogonal complement by symmetry. One tries all permutations for the lines. The two enumerations agree table by table. All $66$ tensors are inequivalent even after forgetting the marking.

\subsection{Passing to a positive conjugate}
The neutral categories of ranks three, five and seven have positive conjugates by \cite[Theorem 1.1]{R3}, \cite[Theorem 1.1]{R5} and \cite[Theorem 1.1]{R7}. Since the intrinsic and Perron dimensions of the whole category are both the corresponding neutral dimensions times the grading order, the same holds for any extension of them, by equality in Perron domination \cite[Proposition 8.23]{ENO}. For rank six the same argument works except for the possibilities of \cite[Theorem 13.1]{R6}. Only $(2,97)$ and $(2,124)$ occur here. We settle these without assuming sphericality of the extension.

In the sphericalization, choose on the neutral ring the section given by its spherical structure. On the odd part choose one lift per simple. Modulo the relation identifying the other lift with its negative, the action of the section is a rational integral representation (with the right matrix convention) of dimension three. Its matrices are congruent to the unsigned ones modulo two. The spherical dimension vector on the odd lifts is nonzero and gives the dimension character of the section as a constituent.
\begin{itemize}
\item For $Q29$, over $(2,124)$, this character has codegree nine and belongs to a cubic orbit. It fills the representation. At object $1$ in zero-based indexing, the trace on this orbit is zero, whereas the exterior action has trace three. This eliminates $Q29$ since its neutral categorification never has a positive conjugate.
\item For $Q25$--$Q28$, over $(2,97)$, the exceptional codegree is twelve with a two-element orbit. At the self-dual object $2$ the two values are $-1,-1$. On the remaining rational character the value is $1$ or $-1$. Thus the squared Frobenius norm of this signed symmetric action is three. All four unsigned actions have seven odd entries, a contradiction.
\end{itemize}
To check the values, \sourcefile{verification/rank9/checks/irr_structural.py}{checks/irr\_structural.py} constructs the rational central projectors of Section~\ref{sec:induction}. In the first case the trace of the first nonunit matrix on the unique codegree-nine projector is zero. In the second, the second nonunit matrix plus the identity annihilates the codegree-twelve projector. Its two rational characters take opposite signs on that object. Thus it suffices to work in a positive conjugate in every remaining case.

\subsection{A small rational induction test}
The induction tests below concern only commutative rings, so here we give the scalar version. Use the notation of Section~\ref{sec:induction} but replace the scaling $D$ by a positive integer $c$. Given an actual Galois orbit $i$ put
\[
 e_i=\sum_{\chi\in i}\frac{\chi}{f_\chi},\qquad
 w_i=\sum_{\chi\in i}\chi,\quad m_i=|i|,\qquad
 \ell_i=\max\{l\ge1:f_\chi/l\text{ is an algebraic integer}\}.
\]
The first vector is the rational central idempotent in the simple basis, unchanged by duality. As in Section~\ref{sec:induction}, $E_i$ is the sum of the corresponding induction labels. It is fixed by the upper triangular subgroup. The diagonal permutes the labels by Galois conjugacy without signs by \cite[(5.1), (5.2)]{LI} and the twist is one. This also holds when the vacuum moves. For a minimal polynomial $\sum_{j=0}^d b_j t^{d-j}$ of $f_\chi$ take the largest $l$ with $l^j\mid b_j$ for every $j$. Use for $c$ a common multiple of these $\ell_i$ and of the idempotent denominators. Define $A_{ij}=c\langle E_j,S E_i\rangle$ and $V_{ij}=c\langle E_j,ST^2S E_i\rangle$, with $M=c\operatorname{diag}(m_i)$.

Both matrices obey the same tests for their rows $H_i$, with corresponding multiplicity or trace vector $x_i=FE_i$ or $\boldsymbol\nu_2^{E_i}$, as follows.
\begin{align}
 H_{ij}&=c e_j\cdot x_i=H_{ji}\in
 \lcm(c m_i/\ell_i,c m_j/\ell_j)\Z,\qquad
 c x_i=\sum_j(H_{ij}/m_j)w_j,\label{eq:irrstep}\\
 \sum_j H_{ij}&=c m_i,\qquad
 \sum_j H_{ij}^2/m_j\le c^2 m_i. \nonumber
\end{align}
Indeed $\chi(x_i)/f_\chi$ is constant rational on orbit $j$. For each $\chi$ transfer to the opposite side by symmetry of the modular matrix or the inserted indicator matrix. This gives $e_i$ evaluated on a single forgotten induction object or on its second indicator class, integral vectors in both cases. The rational value times $f_\chi$ is integral, giving the indicated step. Inversion uses the ordinary trace pairing. The sum follows from the invariance of $I(1)$, and the norm bound is orthogonal projection.

For $A$, require $x_i\ge0$ integral and
\[
 A_{i0}=c m_0 e_i(1),\qquad
 2\sum_j A_{ij}^2/m_j\le c(c m_i+A_{ii}),\qquad M+2A\succeq0.
\]
The first equation follows by evaluating at the vacuum in orbit zero and using constancy across that orbit. For $V$, require integral $x_i(X)$ in the step-two progression from $-b$ to $b$, $b=\langle X^2,FE_i\rangle$. These are just the norm and rotation arguments of Section~\ref{sec:induction}. This small subset of the equations for $A$ already excludes
\[
 Q8\text{--}Q13,\quad Q37\text{--}Q43,\quad Q52,Q53,Q58,Q60,Q61,\quad C3,C4.
\]
The certificate \sourcefile{verification/rank9/checks/paired.py}{checks/paired.py} enumerates the strictly upper triangular entries by the indicated steps, symmetry and $|H_{ij}|\le c\sqrt{m_i m_j}$. At each completed row the row sum forces the diagonal. Inversion checks the entries in the simple basis. Positive semidefiniteness is checked on all principal minors.

\subsection{Two copies in the neutral center}
Here is the extension obstruction. Work in the neutral center and let $\alpha$ act on its simples by the braided autoequivalence induced by the odd component. It is an involution and preserves the ribbon structure by positivity. Thus it commutes with $S,T$, duality and the upper triangular operators. For the eleven cases tested here the neutral algebra is commutative and the left and right actions on the odd component coincide. Let $h_i$ record occurrence of the orbit $i$ in that action.
\begin{lemma}\label{lem:pairedcenter}
In these cases $h_i=0,1$. If $h_i=1$ then $\alpha$ fixes each label of $E_i$. Otherwise its translate misses all the induction labels of the unit.
\end{lemma}
\begin{proof}
Put $K_{xy}=\tr(M_x M_y^t)$ on the odd component. The center pairing, as in \cite[Lemma 6.1]{Wang}, is
$K_{xy}=\langle I(x),\alpha I(y)\rangle$. Indeed, the neutral component of the relative center is the neutral category's ordinary center. Equivariantization on that component gives two copies of each fixed restriction and one sum per exchanged pair. The full induction Gram on neutral objects is therefore $G+K$ with $G$ the neutral Gram. Applying $S$ on the two sides gives the pairing of the vectors with coefficients $\chi(x),\chi(y)$ on the induction labels. But the multiplicity decomposition of the module gives $K$ as a sum of the matrices $\overline{\chi(x)}\chi(y)$ weighted by the multiplicities. These outer products, including products between distinct characters, are linearly independent since the character table is invertible. The permutation submatrix on induction labels is therefore diagonal. Read the $h_i$ off the unit row $K_{0x}=\sum_i h_i w_i(x)$.
\end{proof}
Take $P,W$ in place of $A,V$ with $\alpha E_i$ inserted on the source side only. Both are symmetric since $\alpha$ is an involution commuting with the operators. They obey \eqref{eq:irrstep} with $x_i=F\alpha E_i,\boldsymbol\nu_2^{\alpha E_i}$ respectively. For the rationality argument, transfer $\alpha$ onto the single label after using symmetry. The new row sums are $c m_i h_i$, and rows $i$ with $h_i=1$ are unchanged. The squared norm bound and entry progressions apply unchanged with the new restriction. Finally the vectors $(E_i+\alpha E_i)/\sqrt2$ are upper triangular invariants. Applying Section~\ref{sec:induction} to them gives
\[
 c\operatorname{diag}\big(m_i(1+h_i)\big)+V+W+k(A+P)\succeq0
                   \qquad (k=-2,4).
\]
These two inequalities suffice. Here are the counts per tensor in \sourcefile{verification/rank9/checks/paired.py}{checks/paired.py}. Columns count successive partial assignments, before imposing the last two inequalities.
\[
\begin{array}{l|rrrr|r}
  & A & A,P & A,P,V & A,P,V,W & \text{pass}\\\hline
 Q23,Q24&2&0&0&0&0\\
 Q25\text{--}Q28&2&2&8&4&0\\
 Q54,Q55&1&2&4&3&0\\
 Q56,Q57&1&2&4&4&0\\
 Q59&1&4&12&5&0\\\hline
 Q1&4&2&26&10&2\\
 Q14&2&4&32&36&3\\
 Q19&1&1&6&1&1
\end{array}
\]
The last three rows are controls. In particular the exclusions on the Asaeda--Haagerup ring use no uniqueness assertion for categories with that ring. A second calculation, \sourcefile{verification/rank9/checks/paired_again.py}{checks/paired\_again.py}, starts in the simple basis. By \eqref{eq:irrstep} and Cauchy--Schwarz, $x_i(X)^2\le m_i\sum_j w_j(X)^2/m_j$. Enumerate these coordinates on independent columns of $(w_j(X))_{j,X}$ and invert to recover each row. This gives the same twenty ordinary exclusions and all the counts above.

\subsection{The remaining exclusions}
For $Q15$--$Q18$, $Q31$--$Q36$, $Q44$--$Q51$ the neutral ring has four lines forming the Klein group and two nonlines. The three neutral types are respectively $R'(2),R'(4),R(6,4)$ of \cite[Theorem 17.2]{R6}. In each type the two lines interchanging the nonlines have second indicator $-1$ in a positive conjugate. This is $A=0$ in the proof there, paragraph \emph{Equality and the second rotation}. The identity and the nonidentity stabilizer contribute $+1$ each. But any involution permuting three odd labels has a fixed point. This trivializes its pointed associator and forces second indicator $+1$.

For $Q62$ the neutral category has the exceptional noncommutative rank-seven ring. Now use \cite[Theorem 8.1]{NC7}, valid for every complex categorification. In a positive conjugate the unique twist-one label of dimension $D_{\rm neutral}/4$ has unit multiplicity two. Indeed, the seven twist-one labels have distinct dimensions by the restriction table there. In its notation the label $B$ has column $(2,7,2,1)$, and $\FPdim(FB)=135+60\sqrt5$. The program \sourcefile{verification/rank9/checks/irr_structural.py}{checks/irr\_structural.py} checks these comparisons and the preceding fixed points directly. In particular the label of multiplicity two is fixed by $\alpha$. Its contribution alone to \eqref{eq:oddsize} is four, exceeding the odd rank two.

\subsection{Fifteen models}\label{sec:qmodels}
For $Q5,Q6$ use $\mathrm{SU}(2)_8$ and its odd-product modification by label eight. For $Q7$ use Ising times $\mathrm{PSU}(2)_5$. For $Q14$ take the diagonal fermion quotient of Ising times $\operatorname{Ad}(\mathrm{SU}(2)_{10})$. For $Q19$--$Q22$ use half-$E_6$ times Ising, its fermionic twist and the two order-two equivariantizations of Section~\ref{sec:fermions}. Finally $C1,C2$ are the products of the two irrational rank-three models with $\mathrm{Vec}_{C_3}$. The construction rules of Section~\ref{sec:construction} and the earlier model tensors in \cite{Atlas9} give the same ten identifications.

\paragraph{Four Klein cases.}
Start with $\mathcal P=\operatorname{Ad}(\mathrm{SU}(2)_6)$. The tensor autoequivalence interchanging the two nonlines has order two in the autoequivalence group by \cite[Lemma 4.10]{EM}. It gives an order-two action since the only monoidal automorphism of the identity is trivial, by trivial universal grading. The line $g$ of $\mathcal P$ has a unique central lift, a fermion from the braiding. This lift is preserved, and the isomorphism to its translate can be scaled to satisfy the order-two condition.

Equivariantization gives a rank-five near-group category $\mathcal B$ with four lines and one nonline of dimension $2+2\sqrt2$. Indeed the fixed lines each split in two, and the pair of nonlines gives one simple. Both lifts of $g$ are central with self-braiding $-1$, since the crossings are equivariant. The line of the sign representation is central with trivial self-braiding. All four central lifts have trivial double braiding with each other. The line group is Klein. To see this without assuming that the equivariant lift has square one, if the group were cyclic of order four a generator $f$ would lie over $g$. The left-right commutation bicharacter at the unique nonline is nondegenerate by \cite[Lemma 6.1(1)]{R8}, since $d=2+2\sqrt2$ is irrational and $d^2=4+4d$. Choose the right identification $Yf\to Y$ by first crossing to $fY$ and then applying the left one. Naturality and the half-braiding equation identify the diagonal commutation scalar with the self-braiding of $f$ up to inversion. Thus at $(f,f)$ it must be a primitive fourth root, whereas it is $-1$. This proves the assertion.

Choose either line $f$ over $g$. Take all modules for the central boson algebra $1+(f,\psi)$ in $\mathcal B\boxtimes\mathrm{Ising}$, where $\psi$ is the Ising fermion. The even part is $\mathcal B$ by free induction with the Ising unit. On the odd part the four lines paired with the Ising nonline give two free orbits. The fixed simple splits in two, by adjunction and the triviality of projective multipliers of $C_2$. Thus the odd dimensions are $\sqrt2,\sqrt2,2+\sqrt2,2+\sqrt2$. The calculation of Section~\ref{sec:split} identifies the result with one of $Q1$--$Q4$.

Each neutral line is fixed as a central lift by the resulting Brauer--Picard action. Indeed the odd action of the four lines is faithful and the same on the left and right, as the four tables show. The actions of a central line on the left and its translate on the right agree. The lift in $\mathcal B$ is unique by trivial universal grading. Consequently one can multiply the odd-odd product by any of these lines \cite[Theorem 1.3]{ENOHomotopy}, as in \cite{R8}. Use the normalized two-cocycle taking that value at the odd pair and $H^4(C_2,\C^\times)=0$. The lines exchange the two pairs independently, giving all four dualities. The code checks the four tensors directly under this operation.

\paragraph{Two different transpositions.}
For $Q30$ take $\mathcal B=\operatorname{Ad}(D_{10})$, the modular category of local modules of the order-two simple-current algebra at $\mathrm{SU}(2)_{16}$, with ring $(2,140)$ of \cite{R6}. Its center is the product with its reverse. By \cite[Lemmas 4.7, 5.3 and \S6.1]{EM} the two copies of $S_3$ independently permute the three labels of common dimension in their respective factors. Use a different transposition in each factor. The diagonal induction of the unit meets its translate in exactly three summands, since the relative permutation is a three-cycle on six labels. Use \eqref{eq:oddsize}, or equivalently the rank of the corresponding invertible bimodule. This gives an involutive Brauer--Picard element with odd rank three. There are no nontrivial central invertibles, and the final obstruction is in $H^4(C_2,\C^\times)=0$. Thus a graded extension exists by \cite{ENOHomotopy}. It gives $Q30$, the sole table in our list with this neutral part.

Here is also a direct identification, independent of the list. Each of the three labels permuted by triality has dimension $\alpha=1+2\cos(\pi/9)$ and is self-dual. Its matrix $M$ on the three odd objects is symmetric with eigenvalue $\alpha$, of irreducible polynomial $t^3-3t^2+1$. Thus $\tr M=3$, $\tr(M^2)=9$ and $\det M=-1$. The only possibility up to permutation is
\[
            M=\begin{pmatrix}0&0&1\\0&1&1\\1&1&2\end{pmatrix}.
\]
Indeed diagonals $(3,0,0)$ and $(1,1,1)$ give singular matrices. With diagonals $(0,1,2)$ the off-diagonal graph is a path and the determinant fixes its middle vertex. The $\Q$-span of the three odd dimensions is stable under $\alpha$, hence has dimension three. Therefore two objects of equal dimension have identical action on the odd part, on both sides, and the odd simples are self-dual. The three matrices are all $M$ and the two remaining nonunit neutral matrices are $M^2-M$ and $M^2-M-1$, by the even rules. Reciprocity determines the odd products. This gives the tensor in \sourcefile{verification/rank9/checks/model_rules.py}{checks/model\_rules.py}.

This proves Theorem~\ref{th:52}. The irrational branch gives $20$ ordinary induction exclusions, $11$ paired exclusions, $18$ line exclusions, one signed trace exclusion, one by the rank-seven center and $15$ realizations. See \sourcefile{verification/rank9/results/irr-dispositions.tsv}{irr-dispositions.tsv} and \sourcefile{verification/rank9/results/graded52.json}{graded52.json} in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/tree/22d3a919580b1078780dec85a152053abb3dbb00/manuscripts/revised/verification/rank9/results}{\texttt{\small results}}.

\subsection{A check by universal components}
When two different prime cyclic quotients occur, the same unmarked answer can appear several times. For example, the four components of an Ising square can be grouped into two components in three ways. Here are the counts after identifying the unmarked tensors. The first number in the profile is the rank of the adjoint subring. Other components are displayed in decreasing order of rank. A power denotes repetition, and the order of the universal grading group is $u$. This is a check on the distinction between the dimension grading and the universal grading.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}clrrrrr@{}}
\toprule
$u$ & Component ranks & I & W & Q & Total & Noncomm.\\\midrule
2 & $5,4$       & 2 & 2 & 6 & 10 & 3\\
  & $6,3$       & 4 & 6 & 7 & 17 & 0\\
  & $7,2$       & 0 & 8 & 0 & 8 & 0\\
  & $8,1$       & 0 & 5 & 0 & 5 & 0\\
3 & $3,3,3$     & 1 & 0 & 2 & 3 & 0\\
  & $5,2,2$     & 1 & 0 & 0 & 1 & 1\\
4 & $4,2,2,1$   & 0 & 4 & 0 & 4 & 1\\
6 & $2,2,2,1,1,1$ & 0 & 2 & 0 & 2 & 1\\
9 & $1^9$       & 2 & 0 & 0 & 2 & 0\\\midrule
 & All & 10 & 27 & 15 & 52 & 6\\\bottomrule
\end{tabular}
\end{center}
For an independent calculation on any of the supplied tensors, close the support of $\sum_X XX^*$ under product, and take the supports of this subring times individual basis elements. The resulting distinct sets are the universal components. In particular the last two order-two rows account for thirteen strictly weakly integral rings, while a nontrivial grading at irrational global dimension always has order two or three in this rank.
\unitpart{Orbit degree and the two orders}{Orbit degree and the two orders}{From here on the main problem is irrational global Frobenius--Perron dimension with trivial universal grading. Section~\ref{sec:three} also applies in higher rank.}
\section{The full orbit}\label{sec:full}
\begin{theorem}\label{th:full}
In degree nine the sole ring is $\operatorname{Ad}(\mathrm{SU}(2)_{17})$.
\end{theorem}
The argument begins in any odd rank $r$ with global Perron field $K=\Q(D)$ of degree $r$. The positive character identifies the rational algebra with $K$, so all simples are self-dual. Put $G=\Gal(K/\Q)$, $p=1/D$, $p_g=g(p)$, $A=\sum_i\Z d_i$ and $h=[\mathcal O_K:A]$. Character orthogonality gives
\[
 \tau(x)=\operatorname{Tr}_{K/\Q}(px),\quad \tau(d_id_j)=\delta_{ij},
 \quad \sum p_g=1,\qquad N(D)=\Delta_K h^2 .
\]
Here $\Delta_K$ denotes the discriminant. Even before spherical descent we have the simultaneous induction units $U_g=D/g(D)\in A^\times$ by \cite[Lemma 2.1]{R7} applied to the ordinary quotient of the sphericalization.

\begin{lemma}[Parity in full odd degree]\label{lem:parity}
The norm of $D$ is odd.
\end{lemma}
\begin{proof}
At any prime $\mathfrak p$ above two, take $u$ in its decomposition group lifting residue Frobenius, also in the ramified case. The cocycle identity $U_g g(U_u)=U_u u(U_g)$ uses commutativity of $G$. Hence
\[
 D U_u \tau(U_u^{-1})=
   \sum_g U_u U_g/g(U_u)=
   \sum_g U_g^2/u(U_g)\equiv r\pmod{\mathfrak p}.
\]
All denominators on the right are units and $\tau(U_u^{-1})$ is integral. Thus $D$ is a unit there.
\end{proof}

The quotient has no other characters. In particular the grading is trivial, since the codegree $D$ occurs only once, and \cite[Theorem 3.2]{R7} gives a positive conjugate. Here and below we use the coprime rotation formula as follows. The norm being odd, the twists in the center have odd order by categorical Cauchy \cite{Cauchy}. For the vacuum column in \cite[Proposition 5.13, (5.14)]{LI} the second indicator class at the character $g$ thus has value $p_{g\sigma}/p_g$, with $\sigma$ the inverse Frobenius at two. The class has squared length $r$, since all $r$ simples are self-dual. Use character orthogonality. For $r=9$ this gives
\[
 \sigma\ne1,\qquad \sum_g p_{g\sigma}^2/p_g=9,\qquad
 \left|\sum_g\eta(g)p_g\right|\le 1/\sqrt{c_\eta}\quad(\eta\ne1)
\]
with $c_\eta$ the character conductor, the last inequality by \cite[Theorem 6.20]{LI}. The Frobenius orientation matters. If $F$ denotes the arithmetic Frobenius, the moment tested in the field is $\operatorname{Tr}(p^2/F(p))$.

\paragraph{Bounding fields and indices.}
For $S_j$ the sum of the $j$ smallest entries, Fourier inversion gives lower bounds
\[
 b_j=\min_{\substack{|T|=j\\1\in T}}\frac1{9}
   \left(j-\sum_{\eta\ne1}\frac{|\sum_{g\in T}\eta(g)|}{\sqrt{c_\eta}}\right).
\]
Translation of $T$ is harmless. With $v=S_2$, the moment gives $\sum_{g\in T}p_{g\sigma}\le 3\sqrt v$ for the two minimizing positions $T$. If they are adjacent under $\sigma$, a consecutive triple has sum at most $v+3\sqrt v$. Otherwise the two successors are distinct new entries, so $S_4\le v+3\sqrt v$. For an order-three $\sigma$ the triple is a coset and has mass at least $(1-2/\sqrt a)/3$ for $a$ the least conductor. Also $S_2\le S_1+3\sqrt{S_1}$. Invert in succession to improve $b_2$ and $b_1$. Use $b_0=0,b_9=1$. For each set of parameters the increments $b_j-b_{j-1}$ are verified to be positive. After sorting them in increasing order, any initial sum of length $j$ is at most $b_j$, hence at most $S_j$. The two totals are one. Thus majorization and the conductor-discriminant formula give
\[
 h^2\left(\prod_{\eta\ne1}c_\eta\right)\prod_{j=1}^9 (b_j-b_{j-1})\le 1.
\]
A lower bound for a conductor can replace the conductor both in the Fourier inequalities and in the discriminant factor. We keep the resulting $b_j$ even if the actual conductors are larger. The directed bounds in \sourcefile{verification/rank9/checks/fieldbounds.py}{checks/fieldbounds.py} give
\[
\begin{array}{c|cc|r|l}
G&a&c& h\le&h\text{ tested}\\\hline
 C_9&19&19&1312&1,19,361\\
 &9&27&467&1,3,9,27,81,243\\\hline
 C_3^2&7&9&2798&1,27,343,729\\
 &7&13&349&1,343\\
 &7&19,31,37,43&92,19,10,6&1\\
 &9&13&53&1,27\\
 &9&19&15&1
\end{array}
\]

For the cyclic group the conductors are $a$ twice and $c$ six times. A local factor of order nine needs $27$ or a prime $1\bmod9$, retaining $9$ or that prime on cubing. Outside the first two rows the conductors dominate $(37,37),(19,63)$ or $(9,189)$, each giving $h<1$ with the generic triple bound $b_3$. For $19,27$ the class of two generates modulo signs. Use this generator for the consecutive triple.
For $C_3^2$ choose the largest local factor $c$ and an independent inertia factor $a<c$. Each is nine or a prime $1\bmod3$. Four conjugate pairs have conductors at least $a,c,ac,ac$ in a suitable basis. The cutoffs $(7,61),(9,31),(13,19)$ give $h<1$. Every additional factor $q$ multiplies the discriminant lower bound by $q^6$. At $(7,9)$ no smaller factor remains, at $(7,13)$ the extra factor is at least nine and elsewhere even $7^3$ exceeds the bound on $h$. This leaves the composita of the two unique cubic fields.

The ideal $(D)$ is invariant. At unramified primes the norm exponent is a multiple of nine, hence so is the index exponent. Odd norm and $3^9>2798$ remove all such factors. At inertia three the index exponent is a multiple of three. This proves the index lists.

\paragraph{Unit enumeration.}
In the 22 cases the invariant ideal of norm $N=\Delta_Kh^2$ is unique. File \sourcefile{verification/rank9/history/unit-bases.json}{history/unit-bases.json} gives a totally positive generator $d$ and units $\epsilon_j$ for $1\le j\le8$. The program \sourcefile{verification/rank9/checks/full9.py}{checks/full9.py} certifies the fields and ideals and checks that the units generate modulo torsion by determinant one in absolute value in a certified unit basis. Their signs and those of $-1$ span all sign patterns. Thus every totally positive unit is a square, and
\[
 D=d\prod_j\epsilon_j^{2n_j},\qquad
 0<\log g(D)\le\log N \quad(g\in G),
\]
since the positive reciprocals sum to one.

We give a short search by linear inequalities. For $s=10^{10}$ take integer approximations $A_{gj},b_g,L$ to $-2s\log|g(\epsilon_j)|,s\log g(d),s\log N$ respectively, with errors less than one verified by intervals. Write $q$ for the maximum absolute row sum of the inverse of the first eight rows of $A$. Then
\[
 \|n\|_\infty\le q(\|b\|_\infty+L+2+8\|n\|_\infty).
\]
In every case $8q<1$ and this gives $\|n\|_\infty<10^4$. Hence $An\le b+80001$ coordinatewise.

In \sourcefile{verification/rank9/checks/unit_simplex.py}{checks/unit\_simplex.py} enumerate the integer vectors in this box satisfying the nine inequalities. To bound the next coordinate form nonnegative integer combinations cancelling the columns still to come. With $j$ such columns we use the subsets of at most $j+1$ rows on which the cancellation equations have a one-dimensional kernel with positive generator. Each inequality used for projection is necessary. At the last coordinate we impose all nine original inequalities. Test trace, degree and moment by rational polynomial arithmetic.
\[
\begin{array}{l|r}
\text{integer vectors tested}&11\,457\\
\text{trace one}&663\\
\text{degree nine}&657\\
\text{inverse moment nine}&36\\
\text{Galois orbits}&4
\end{array}
\]
A separate ellipsoid enumeration in \sourcefile{verification/rank9/checks/full9.py}{checks/full9.py} recovers the same characteristic polynomials of $D$ for all trace-one reciprocals, including multiplicities. See \sourcefile{verification/rank9/checks/README.md}{checks/README.md} for the bound.

The field and index bounds and the polynomial for each surviving orbit are given in \sourcefile{verification/rank9/results/full-bounds.json}{results/full-bounds.json} and \sourcefile{verification/rank9/results/full-orbit.json}{results/full-orbit.json}. Three orbits lie at conductor $63$. Their $\operatorname{Tr}(p^2)$ are $5/21,149/441,247/567$, each exceeding the Parseval bound $(1+2/7+2/9+4/63)/9=11/63$. At conductor $19$ we obtain $h=1$ and $p=(2-2\cos(2\pi/19))/19$ up to conjugacy. The adjoint level-seventeen ring has precisely this reciprocal dimension by the sine formula, and hence the same maximal order and based trace pairing. Two orthonormal integral bases of the same lattice differ by signed permutation. Indeed the norm of the dimension in the adjoint example is $19^8$, the field discriminant, so its index is also one. In each case the least of the nine reciprocals is selected by the Perron embedding, as every other dimension character has coordinatewise modulus bounded by the Perron dimensions. The nine conjugates are distinct. Thus the embeddings agree and positivity fixes the signs. \hfill$\square$
\section{A seven-dimensional orbit}\label{sec:septic}
\begin{theorem}\label{th:septic}
There is no rank-nine complex fusion category with $[\Q(D):\Q]=7$.
\end{theorem}
This extends the prime-degree analysis of \cite[\S8]{R7}. In particular the sphericality step below uses the two different spectra before identifying them. The last obstruction uses the second and third rotations together.

\subsection{The two orders}
The Perron field and the field of signed dimensions contain $K=\Q(D)$. They both equal $K$ by the cost in rank. Both orders are commutative, with two additional scalar characters each. Their codegrees are rational integers, since they belong to $K$ by simultaneous induction and have at most two conjugates. Write
\[
 p_i=i(1/D),\quad q_i=i(1/E),\quad s=\sum p_i,\quad t=\sum q_i,\quad \alpha=E/D .
\]
Here $E$ is the categorical dimension, and $i$ runs through $\Gal(K/\Q)$. We use \cite[Lemmas 2.1, 2.4 and 2.7]{R7} in the following forms. All codegrees divide $E$, $\alpha$ is totally positive integral, $2/3\le s\le t$ by the ordinary mass bound and simultaneous induction, and for $H=D,E$
\begin{equation}\label{eq:sevenindex}
 H/i(H)\in A_H^\times,\qquad N(H)=c^6[\mathcal O_K:A_H]^2\det\operatorname{Gram}(M_H).
\end{equation}
Here $A_H,M_H$ are image and kernel of the corresponding dimension character. Each nontrivial Fourier character has the same conductor $c$, a product of distinct primes $1\bmod 7$ with a possible factor $49$. The Gram determinant for $D$ is at least three by the maximal minors argument of \cite[Lemma 2.8]{R7}.

In each quotient both extra codegrees are at least five. Indeed, for a label $B$ of codegree $f$, in each sector the entries $2fS_{B,Y}$ on the induction labels sum to $f$ with squared norm at most $f^2$. The seven dimension entries are one on the signed side and a common positive integer on the ordinary side, by the folded calculation of \cite[\S2.2]{R7}. Indeed the two complementary rows are rational or quadratic and their character fields meet the degree-seven field trivially. Thus $f\ge4$ by Cauchy--Schwarz on the remaining pair. At four, the seven entries are all one and the two remaining entries sum to $-3$ with squared norm at most nine, so their real parts are nonpositive. But in $S_{B,B^*}=\sum_Y\theta_Y|S_{B,Y}|^2$ the signed terms cancel in $J$-pairs, the ordinary sector has half the norm and its induction labels and translates have twist one. This gives $2\Re S_{B,B^*}\ge 2(7+9/2)/16-1>0$.

\paragraph{A short table of norm bounds.}
For $x=p,q$, $s_x=\sum x_i$, the $j$ smallest entries satisfy
\[
  7S_j(x)\ge j s_x-L_j/\sqrt c,\qquad
 (L_1,\ldots,L_7)=(6,6.990,8.486,8.486,6.990,6,0).
\]
Indeed \cite[Theorem 6.20]{LI} bounds each nontrivial Fourier coefficient by $1/\sqrt c$. For a pair the absolute multipliers sum to $4\sum_{i=1}^3\cos(i\pi/7)$ and for a triple use Cauchy--Schwarz to obtain $\sqrt{72}$. The table assumes $c,s_x$ at least the displayed values and $S_1(x)\ge b_1$. Each further $b_j$ is a lower bound for $S_j$. With $b_0=0$ we bound $N(H)/c^6$ by $1/(c^6\prod_j(b_j-b_{j-1}))$ as in Section~\ref{sec:full}.
\[
\begin{array}{r|c|r|l|r}
 c&s_x&10^9 b_1&10^4(b_2,\ldots,b_7)&N(H)/c^6<\\\hline
 113&2/3&10^7&965,1716,2669,3822,4907,6666&1\\
 43&2/3&170000&381,1008,1960,3239,4407,6666&1.3\\
 43&2/3&100&381,1008,1960,3239,4407,6666&2062\\
 29&2/3&3000&50,605,1558,2907,4122,6666&5100\\
 29&2/3&1000&50,605,1558,2907,4122,6666&15300\\
 29&9/10&500000&717,1605,2891,4574,6122,9000&.56\\
 29&3/4&4&288,963,2034,3502,4836,7500&387000
\end{array}
\]
When $b_7<s_x$ we can decrease the largest entry bound in the comparison vector by using $b_7-b_6$ as its last increment. Formally, first increase that increment by $s_x-b_7$ and sort as in Section~\ref{sec:full}, then use the smaller product as a lower bound. At $c\ge113$ the singleton bound implies the first line, impossible. This leaves $29,43,49,71$, all inert at two. For each, $2$ has nontrivial image in the order-seven quotient of the group of units modulo $c$.

\paragraph{Odd norm.}
Here \cite[Theorem 3.2]{R7} gives a positive conjugate. The inverse Frobenius $\sigma$ at two is nontrivial. With $p_0=1/D$ minimal we have $p_\sigma/p_0=\sum_X d_X\nu_2(X)$ by \cite[Proposition 5.13]{LI}. Separate the unit and apply Cauchy--Schwarz on the other eight terms. This gives
\[
 S_2(p)\le p_0+p_\sigma\le2p_0+\sqrt{8p_0}.
\]
At $c\ge43$ this forces $p_0>.00017$, contradicting the table and \eqref{eq:sevenindex}. At $29$ it gives $p_0>.000003$. The invariant ideal $(D)$ now has no unramified factors except possibly a single rational factor three, since $5^7,3^{14}>5100$. Each complementary codegree, at least five and dividing $D$, is therefore divisible by $29$. Thus $s>.9$, which gives $p_0>.0005$ and the contradiction in line six.

\subsection{Descent at even norm}
For $H=D,E$ write $v=v_2(H)>0$. In the inert field, reduction of $A_H$ is $\mathbb F_2$. Otherwise the seven dimension characters would have distinct reductions, leaving a singleton geometric block of nonintegral reciprocal mass. Thus the index is divisible by $2^6$ and $7v\ge12$. The units in \eqref{eq:sevenindex} have residue one, so $2^v/H\equiv1\bmod 2$ and $v_2(\operatorname{Tr}(1/H))=-v$. These are the inert-prime observations of \cite[Lemma 8.1]{R7}.

Let $e=v_2(E)\ge d=v_2(D)\ge2$. Of the two signed complementary codegrees $f,g$ exactly one has valuation $e$ by divisibility and $t=1-1/f-1/g$. Put $v_2(f)=e$, $v_2(g)=h<e$. The rows are then rational and integral. The absolute discriminant $N(E)fg$ is a square since the signed algebra is $K\times\Q^2$ with square field discriminant. Hence $h$ is even.
At $c=29$ we have $t\ge3/4$. Indeed $f\ge8$, and $g\ge9$ suffices. The only smaller possibilities are five and seven, inert primes. An inert prime $\ell$ with valuation one on a rational row forces a partner with the same reduction, totally ramified and with maximal projection, by \cite[Proposition 6.1 and Lemma 6.2]{LI}, in the form of \cite[Lemma L5]{R7}. The only possible partner is the other rational row. Thus $\ell^2\mid f+g$ by the squared norm of the row difference. In particular $g=5,7$ forces $f\ge4g$.

Choose a conjugate maximizing $E$, so $q_0=1/E$ is minimal. For either $H$, $2^{14}\mid N(H)$, so $N(H)/c^6$ is a multiple of $2^{14}$ by \eqref{eq:sevenindex}. The table gives $\min x_i<10^{-6}$. Suppose there is no positive conjugate. Then $\alpha_0=E/D<1$, and $z=\alpha/2^{e-d}$ is totally positive integral with $z\equiv1\bmod2$. There is at least one conjugate of $z$ above one, by its nonzero integral norm and $z_0<1$. None equals one. Dropping the factors below one in absolute value and applying AM--GM to the $j$ conjugates above one gives
\[
 128\le |N(z-1)|<\left((\operatorname{Tr}z-j)/j\right)^j,\qquad 1\le j\le6.
\]
Hence $\operatorname{Tr}\alpha\ge18$, since $(17-j)^j<128j^j$ for $1\le j\le6$. In increasing order of the other six $q_i$, lower bounds for $q_i/t$ and upper bounds for the corresponding initial sums of $p_i/t$ are
\[
\begin{array}{c|rrrrrr}
q_i/t &.03847&.06420&.09042&.11676&.12898&.16666\\
\sum_{a=1}^i p_a/t&.35509&.53296&.72873&.87159&.96153&1
\end{array}
\]
by $t\sqrt c\ge.75\sqrt{29}$, $q_0/t<.000002$ and $s\le t$. For example the first line uses $(S_{i+1}(q)-q_0)/(it)$ and the second uses the Fourier bound for a subset of size $i$ with the plus sign. Use $\alpha_0<1$. On the other six terms divide the increments of the second line by the corresponding entries of the first. Summing by parts gives $\operatorname{Tr}\alpha=\sum_i p_i/q_i<17.32$, a contradiction. We can now take $E=D$, $t=s$, and apply the conditions on $f,g$ in the ordinary ring. All characters are real, hence every simple is self-dual.

\subsection{Two rational rows}
Use the positive center, $V=ST^2S$, $U=ST^3S$, and $P_i$ for the seven vacuum translates. Write $Q$ for the expectation of $V$ on their normalized sum. Set
\[
 u=1/f,\quad v=1/g,\quad x=u+v,\quad L=s^2+7(u^2+v^2).
\]
By \cite[Lemma 7.1]{R7} we have $x\le2(1-L)$ and
\begin{equation}\label{eq:septQ}
 1\ge Q\ge1-4x+2x^2/(1-L),\quad
 2s+Q\ge3-6x+2x/(2-9x/2)>2.066 .
\end{equation}
The last numerical lower bound follows by minimizing at $x=(2-\sqrt{2/3})/(9/2)$. For $2S+V$, the nonconstant Fourier bounds are the maximum of $|2+\xi|,|-1+\xi|,1$ divided by $\sqrt c$ for $\xi=\eta(2)$, by \cite[Theorem 6.20]{LI}. As $\xi$ runs through the three pairs of primitive seventh roots, the maxima before division are bounded above by $2.738,2.028,1.950$. Thus
\[
  2s+Q\le7(2/D+3/\sqrt D)+13.432/\sqrt c ,
\]
since $|V_{00}|\le3/\sqrt D$ by Cauchy--Schwarz. For $c\ge43$ the table forces $D>10^7$, contradicting \eqref{eq:septQ}. At $29$ we have $N(D)/29^6\ge2^{14}\cdot29$. Indeed $d\ge3$ suffices, and at $d=2$ the divisor $f$ has an odd prime factor, supplying at least $29$ even at the ramified prime. The final line of the table gives $D>2.5\cdot10^8$, hence
\begin{equation}\label{eq:seven2498}
                         2s+Q<2.498.
\end{equation}

Let $A,B$ be the labels of $f,g$ respectively. For the two blocks on $A,B$ put
\[
 C=S|_{A,B}=\begin{pmatrix}1-7u-X&X\\ X&1-7v-X\end{pmatrix},\qquad
 W=V|_{A,B}=\begin{pmatrix}1-7a-Y&Y\\Y&1-7b-Y\end{pmatrix}.
\]
Indeed the induction sum is invariant, and the entries to the vacuum orbit are $(u,v)$ and $(a,b)=(\chi_A(\nu_2)/f,\chi_B(\nu_2)/g)$, repeated seven times by rationality. Thus $Q=1-a-b$. With $w=(u,v)^t$, $w'=(a,b)^t$, use
\begin{equation}\label{eq:sevenblocks}
\begin{aligned}
 I+C&\succeq2(C^2+7ww^t),& I&\succeq W^2+7w'w'^t,\\
 I+W-2C&\succeq0,& I+2C&\succeq0 .
\end{aligned}
\end{equation}
The first is the twist-one contribution to the Gram sum with weights $1+\Re\theta$, the second is unitarity. For the last two use the trivial diagonal type, since the rational rows are fixed. In the local shell formula of \cite[\S6]{LI}, the compressed pair $(S,V)$ has eigenvalues $(l,h')t'$ where $(l,h')$ is $(1,1),(-1/2,1),(0,-1)$ or $(0,0)$ at two, and $t'\in[-1/3,1]$ is the product of $1,-1/p,0$ at odd primes. The two linear inequalities hold on each pair.

By the inserted-indicator formula and \cite[Corollary 5.12 and Proposition 5.13]{LI}, $X,Y\in\gcd(f,g)^{-1}\Z$ with absolute value at most one, $fa$ and $fY$ are even, and similarly for $g$ even. At odd $g$ instead $gb=1$ and $Y=X$. For even $g$ the two rows agree modulo two. Indeed the seven dimension characters have one residue, the reciprocal mass $s$ is nonintegral there, and a singleton extra row is impossible. Taking the dot product of half the row difference with the indicator signs gives
\[
                  fa-gb\equiv(f+g)/2\pmod4
\]
by comparison with its squared length. Explicitly $\delta=(\chi_A-\chi_B)/2$ is integral, so $\sum_X\delta(X)\nu_2(X)\equiv\sum_X\delta(X)^2=(f+g)/4\bmod 2$.

These tests have a short finite domain. If $m=\min(f,g)\ge20$ then $x\le.1$, violating \eqref{eq:seven2498} by \eqref{eq:septQ}. For $5\le m\le19$, $m\ne7$, write $y=1/\max(f,g)$ and $x=1/m+y$. On $0\le y\le1/4096$,
\[
 (3-6x-2.498)(2x-x^2-7(m^{-2}+y^2))+2x^2>0 .
\]
For each $m$ the constant term exceeds the sum of the absolute negative contributions at the right endpoint. At $m=7$ necessarily $g=7$, $b=1/7$ and $Y=X$. The last two inequalities of \eqref{eq:sevenblocks} give $a\le2/f+X/7$, $X\le1/2$. Hence $2s+Q\ge2.5-4/f$, which likewise bounds $f$ by $4096$.

The exact rational loop \sourcefile{verification/rank9/checks/septic.py}{checks/septic.py} uses the valuation conditions, $s\ge.75$, \eqref{eq:septQ} and \eqref{eq:seven2498} to leave $2809$ pairs. The inert-prime partner rule leaves $179$. For each take the allowed integers $fa,gb$ with $|a|,|b|\le1/\sqrt7$ and the grid above for $X,Y$. The first three inequalities of \eqref{eq:sevenblocks} and the congruences leave $40$ tuples. Of these, $38$ have $f=8$, $a=1/4$, $Y=b=0$ and $gX\ne1$. The column $Ve_A$ then has seven entries $1/4$ and the entry $-3/4$ at $A$, exhausting its norm. The $B$ entry of $SVe_A$ is $7/(4g)-3X/4$, yet $SV=S^2T^2S$ gives $X$ there.

This would force $gX=1$, which never holds here ($X=0,1/4$ and $g\ge36$). Thus only
\[
 (f,g,fa,gb)=(8,9,0,1),(16,9,2,1),\qquad X=Y=0
\]
remain.

\subsection{Closing the two cases by third rotation}
All six $p_i$ other than $1/D$ exceed $.03$ by the pair bound and $s\ge55/72$. As $72\mid D$ we have
\[
               D>72^7\,29^6\cdot.03^6>4\cdot10^{12}.
\]
Put $R=\Re U_{00}$ and $Z$ equal to the real part of the expectation of $U$ on the normalized vacuum orbit sum. By the prime-support and coprime rotation formulas \cite[Corollary 5.12 and Proposition 5.13]{LI}, $U_{A,P_i}=1/f$ and $U_{A,B}=0$. Also $U_{B,P_i}=\chi_B(\nu_3)/9$ is independent of $i$ by the insertion formula, since we can lift field automorphisms to fix $\Q(\zeta_3)$. For $\gamma=\Re\chi_B(\nu_3)$, Proposition 5.13 of \cite{LI} gives $\chi_B(\nu_3)^3\equiv0\bmod3$. Thus $\chi_B(\nu_3)\in(1-\zeta_3)\Z[\zeta_3]$ and $\gamma\in(3/2)\Z$. The induction sum gives $|1-7\gamma/9|\le1$. Therefore $\gamma=0,3/2$ and $Z\ge1-1/f-1/6$.

Take the vacuum Fourier compressions of $3S+2V+U$ as in \cite[\S8]{R7}. On a nonconstant mode write $\xi=\eta(2)$, so $\eta(3)=\xi^5$ since $2^5\equiv3\bmod29$. The three-rotation lemma \cite[Lemma 7.5]{R7} bounds the modulus times $\sqrt{29}$ by the maximum of one and
\[
 \left|(3k+\xi^5)l+2kh'\xi\right|,\qquad
 k=1,-1/3,\qquad(l,h')=(1,1),(-1/2,1),(0,-1),(0,0).
\]
For the pairs with arguments $\pm2j\pi/7$, $j=1,2,3$, upper bounds are $4.068,2.902,3.646$. All trigonometric bounds here use rational intervals for the three roots of $8z^3+4z^2-4z-1$, checked in the same file. The entries on $P_i,P_j$ are translates by $ij$ of the vacuum entry, again lifting to fix $\Q(\zeta_3)$ for $U$. Indeed the inserted-indicator expression uses only $\Q(\zeta_3)$ coefficients for an induction insertion of twist one. A lift fixing this field permutes the character index and symmetry handles the other index. Thus Fourier inversion gives
\[
  7R\ge3s+2Q+Z-3.944-7(3/D+6/\sqrt D),\qquad R>.118
\]
in both cases.

For any simple $X$, using all nine induction labels and characters $\rho_i$,
\[
  \Re\sum_i U_{0i}\rho_i(X)=\Re\nu_3(X)
       \le N_{XX}^X=\sum_i\rho_i(X)^3/f_i .
\]
Every nonvacuum codegree is less than $1/.03$. By $\sum_i\rho_i(X)^2/f_i=1$ and unitarity, the contributions off the vacuum have modulus less than six in each formula. Hence
\[
                 d_X^3/D-.118d_X+12\ge0 .
\]
With $H=\sqrt{.116D}$ this convex polynomial is negative at both $\sqrt H$ and $H$. Indeed $H>600000$, $\sqrt H>700$, so on division by the argument the positive terms total at most $.116/H+12/700$ or $.116+12/600000$ at the respective endpoints. The simples of dimension below $\sqrt H$ are closed under tensor products and summands, since their pairwise products have dimension below $H$ and there are no simple dimensions in $[\sqrt H,H]$. They cannot exhaust the category since $9H<D$.

Every nonunit generates. Indeed if $d_X$ is rational then $sd_X^2\le1$ by column orthogonality, so $X$ is invertible. A nontrivial line is an involution with at most two transpositions on the basis since its seven dimension eigenvalues are one. One transposition gives a single negative row, supported on that pair and of norm squared two. Two would force both rational rows to vanish off the transpositions and have opposite entries within each pair, contradicting the odd norm squared nine. Here any joint eigenrow with eigenvalue $-1$ on a line has opposite values along its transpositions and vanishes on its fixed points. Thus every nonunit dimension has degree seven. Multiplication by such an object on a proper subcategory containing it and on its nonempty complement would require at least seven labels in each, by rigidity and the Perron eigenvectors.

Consequently all eight nonunit dimensions exceed $H$. Write $d_X=H+y_X$ there. The integral row $\chi_A$ has nonunit entries of absolute value at most three and odd sum by $f-1$ odd. Orthogonality to the Perron row gives $3\sum y_X\ge H-1$. This contradicts $D>8H^2+2H(H-1)/3>D$. The rational bounds throughout the proof, including the trace and the final two rotations, are checked in \sourcefile{verification/rank9/checks/septic.py}{checks/septic.py}. \hfill$\square$
\section{One character outside an octic field}\label{sec:octic}
\subsection{Odd norm}
\begin{theorem}\label{thm:octicodd}
If $[\Q(D):\Q]=8$ in rank nine, then $N_K(D)$ is even.
\end{theorem}
Let $K=\Q(D)$. The two rational algebras are $K\times\Q$, with all simples self-dual. Write $(H,h)=(D,f),(E,g)$ and $I_H$ for the projected index. We have $h\ge6$ by \cite[Proposition 2.5]{R7} with $m=8$ and
\[
 N(H)=h\Delta I_H^2,\qquad \beta=H/h\in\mathcal O_K,\qquad
 \prod_i(X-i(\beta))\equiv(X+8)^8\bmod h
\]
with $\Delta=\operatorname{disc}K$. Indeed the integral kernel is generated by the rational character row of squared length $h$, primitive since its unit entry is one. Thus \cite[Lemma 2.4]{R7} gives the norm formula, and projection to the last coordinate defines a map of the image order to $\Z/h$ since the kernel row has coordinates $(0,h)$. The Casimir minus the eight simultaneous induction units gives $(\beta,h-8)$, and division by the units gives the same integral lifts of all conjugates with rational coordinate $h-8$. Reading the last coordinate modulo $h$ thus gives the claimed polynomial congruence, as in the sextic argument of \cite[\S8.2]{R7}. Applying this to the ratios $H/i(H)$ gives polynomial $(X-1)^8$ modulo $h$, hence residue one at every prime over $h$.

Suppose $N(D)$ odd and take a positive conjugate by \cite[Theorem 3.2]{R7}. Put $p_i=i(1/D)$, $s=1-1/f$. The conductor is odd and squarefree with all local character orders powers of two. For any odd prime $\ell\mid f$ the norm congruence gives $v_\ell(N(D))=8v_\ell(f)$. Consequently $v_\ell(f)\equiv v_\ell(\Delta)\bmod2$. An odd discriminant valuation needs inertia of order eight, hence $\ell\equiv1\bmod8$. Thus $f\ge9$, and in a noncyclic field $f$ is a square.

Write $B=\sum_{\eta\ne1}1/c_\eta$ with $c_\eta$ the conductor of $\eta$. For inverse Frobenius $\sigma$ at two,
\[
 \sum_i p_{i\sigma}^2/p_i=9-1/f,\quad
 8S_j(p)\ge js-\sqrt{B j(8-j)},\quad
 8(p_i+p_{i\sigma})\ge2s-\sum_{\eta\ne1}|1+\eta(2)|/\sqrt{c_\eta}.
\]
These follow as in Section~\ref{sec:full}, with the fixed rational character contributing $1/f$ to the indicator norm by the same coprime formula. The subset bound uses $\sum_{\eta\ne1}|\sum_{i\in T}\eta(i)|^2=j(8-j)$ for $|T|=j$. In particular $\sigma\ne1$. If $v$ is the mass of any subset, its union with its translate has mass at most $v+3\sqrt v$. A positive lower bound $b$ on the union therefore gives $v\ge b^2/(9+2b)$ by squaring if $v<b$.

\paragraph{Noncyclic fields.}
We use the conductor estimates from the odd octic argument of \cite[\S20.1]{R8}. Here $B<.48$ and the pair loss at $\sigma$ is less than $1.72$. To recall the estimates, in $C_2^3$ take the seven least odd positive fundamental discriminants above one, $5,13,17,21,29,33,37$. In $C_4\times C_2$ there are three quadratic characters with reciprocal sum below $.293$ and two pairs of quartics with common square. The only possible odd quartic conductors below $35$ are $15,17$, each with a single pair and different squares. The case $15,35$ has quadratic conductors $5,21,105$. Indeed with five present the other two quadratic conductors have the form $d,5d$ with $d\ge13$ prime to five, and $1/5+1/13+1/65<.293$. Without five use $13,17,21$. Thus the $15,35$ pair gives $B<.48$ by substitution, as do $.293+2/17+2/35$ and $.293+2/15+2/39$ in the remaining cases. At an involution only three characters contribute. At $\sigma$ their conductors are at least $17$ since the quadratic ones split at two and a quartic at $15$ is nontrivial there. At order four the loss is at most $2/\sqrt{17}+2\sqrt2(1/\sqrt{15}+1/\sqrt{35})$.

The conductor and square-root estimates, including the three lists of partial sums below, are also checked in \sourcefile{verification/rank9/checks/octic_bounds.py}{checks/octic\_bounds.py}. Every adjacent pair therefore has mass above $.0072$. For the two or three smallest positions either they contain such a pair or the union with their translate has size four or six. Using the union bound and the estimates for $S_4,S_6$, the following are lower bounds for the eight partial sums.
\[
       .0000057,\ .001,\ .0072,\ .098,\ .22,\ .366,\ .548,\ .888 .
\]
The increment product gives $N(D)<2.85\cdot10^{14}$. Yet $\Delta>8\cdot10^8$ by the seven least discriminants in the elementary case and $5\cdot13\cdot65\cdot15^2\cdot35^2$ otherwise. For the latter, with $5$ present the other two quadratic conductors have product at least $13\cdot65$, and without it $13\cdot17\cdot21>5\cdot13\cdot65$. A prime of $f$ contributes at least $3^{12}$ to $N(D)/\Delta$, since at three inertia has order at most two and elsewhere use $5^{16-6}$. This contradicts the upper bound.

\paragraph{Cyclic fields.}
The quadratic, quartic and faithful conductors $a,b,c$ satisfy $a\mid b\mid c$ and a prime $1\bmod8$ occurs in all three. Unless $c=17$ we have $c\ge85$, since local characters of order eight at $41,73$ are odd and multiplying the one at $17$ by the character at three changes parity. Thus $B\le3/17+4/85<.224$ and successive bounds
\[
     .000033,\ .017,\ .104,\ .207,\ .326,\ .461,\ .621,\ .888
\]
give $N(D)<3\cdot10^{11}$, contradicting $9\cdot17^3\cdot85^4\le N(D)$.

At $17$ we cannot have $f=9$, since $N(\beta)=17^7 I_D^2/f^7$ would be a unit nonsquare at three and congruent to $8^8$ modulo three. Thus $f\ge17$. Here $\sigma$ has order four, the adjacent pair loss is $(2+4\sqrt2)/\sqrt{17}$, and $B=7/17$. For $S_2$ use that the union with the translate has at least three positions. The bounds
\[
    .0000011,\ .000196,\ .042,\ .149,\ .277,\ .428,\ .611,\ .941
\]
give $N(D)<9\cdot10^{14}$. Since $f^8\mid N(D)$ we have $f<75$. If $17\nmid f$ then $f\ge25$ is square and $25^8\cdot17^7\le N(D)$, impossible. The remaining prime exponents outside $17$ are even, leaving $f=17$. Now $N(D)=(17n)^8$ by invariance, with $n=1,3$ by the bound. Since $n^8\equiv8^8\bmod17$ we have $n=1$.

Finally $y=17/D$ is integral of trace $16$, with $\operatorname{Tr}(y^2)\le(16^2+7\cdot17)/8$ by Parseval. Write $y=-\sum v_j(\zeta_{17}^j+\zeta_{17}^{-j})$, $1\le j\le8$, in the integral period basis with trace Gram matrix $17I-2J$. Thus $\sum v_j=16$ and $17\sum v_j^2-512\le375/8$, forcing all $v_j=2$. This contradicts degree eight. \hfill$\square$
\subsection{A finite list of octic fields}\label{sec:octicfields}
\begin{theorem}\label{th:octfields}
In degree eight the field $K$ belongs to the list in \sourcefile{verification/rank9/results/octic-fields.json}{results/octic-fields.json}. The list consists of $115$ fields, all of conductor at most $2280$. If there is a pseudo-unitary conjugate, the list reduces to $62$ fields. Neither assertion bounds the possible dimensions in a given field.
\end{theorem}
We give the argument and finite test. The first step gives a bound on a generating set of characters with no field enumeration. This uses both quotient orders and is independent of Theorem~\ref{thm:octicodd}.

\paragraph{The three columns.}
Transport to maximize $E$, so $q_0=1/E$ is the minimum of the conjugates of $q=1/E$. Put $p=1/D$, so $p_0\le q_0$. In the signed order let $z$ be the sum of the lifts with positive second indicator. All the simples are self-dual, including the lifts since their signed dimensions are nonzero. Write $e$ for the signed dimension character. Put
\[
 y=e(z)/E,\quad s=\Tr p=1-1/f,\quad t=\Tr q=1-1/g,
 \quad Q=\Tr y=1-\tau/g ,
\]
where $\tau$ is the signed rational character evaluated at $z$. In particular $\tau\equiv g\bmod2$ by summing squares modulo two. Orthogonality applied to $z-1$ gives $|y_0-q_0|\le\sqrt{8q_0}$. The constant coefficient estimate of \cite[Proposition 6.22]{LI} gives
\[
   1\ge Q\ge 2|t-8/9|+7/9,\qquad
   t+Q\ge3(s^2+8/f^2)-1,\qquad
   2s+t+Q\ge 4-8/f+27/f^2\ge92/27 .
\]
The last minimum is over positive real $f$. The ordinary Perron induction class in the signed order has coordinates $(E/D,r)$ with $r$ a positive integer. Its unit coefficient gives $s+r/g=1$, hence $g=rf$ as in \cite[\S8.2]{R7}.

For a nontrivial character $\eta$ write $c$ for its conductor and $\lambda=\eta(2)$ if $c$ is odd. We use the following bounds on $\sqrt c$ times the absolute value of the Fourier coefficient, for nonnegative $A,B,C$. They follow from \cite[Theorem 6.20 and Corollary 6.21]{LI}, just as for the sextic argument of \cite[\S8.2]{R7}.
\[
\begin{array}{c|cc}
 & c\text{ odd}&c\text{ even}\\\hline
 p&1&\sqrt2\\
 q&1&2\\
 Ap+Bq+Cy&\mathcal H(A,|B+\lambda C|,\max(|B-\lambda C|,C))&
 \mathcal H(\sqrt2 A,0,2\max(B,C))
\end{array}
\]
Here
\[
       \mathcal H(x,l,w)=\max_{0\le h\le1}
          \{x\sqrt h+lh+w(1-h)\}.
\]
In the odd case the $h$ of that corollary is at least $c|\widehat p|^2$. In the even case use $h=c|\widehat p|^2/2$ and the joint bound on the other two coefficients. The maximum is $x+l$ if $x\ge2(w-l)$ and $w+x^2/(4(w-l))$ otherwise.

\paragraph{Generating the field.}
Suppose the characters with conductor less than $4096$ do not generate the character group. They lie in a subgroup $H$ of order four. The eight embeddings come in four pairs, the cosets of the annihilator of $H$. Put $b_\eta$ equal to the bound on $|\widehat{2p+q+y}|$ just obtained, including division by $\sqrt c$. For the three nontrivial members of $H$ we have
\[
                         \sum b_\eta <2.9 .
\]
Here are details of this small estimate. At even $c$ use $3/\sqrt c$. At odd $c$ use $4/\sqrt c$, improved to $2.5/\sqrt c$ at $\lambda=-1$ and $(2+\sqrt2)/\sqrt c$ at $\lambda=\pm\mathrm i$. For quadratic characters all bounds are below $.697$ except possibly at $5,8,12,17$, by the positive fundamental discriminants up to 36. The four exceptional quadratic characters are independent. The two largest bounds are $2.5/\sqrt5,3/\sqrt8$, proving the claim for elementary $H$. For cyclic $H$ the quartic conductor is at least 15. At 15 the square has conductor five and $\lambda=\pm\mathrm i$ on the quartics. At 16 the square has conductor eight. At 17 the quartics have $\lambda=-1$. There is no quartic of conductor 18 or 19. At 20 use the even bound, and beyond it use $4/\sqrt{21}$ for each of the pair. These small checks use only the groups of units modulo the conductors.

Each of the other four terms is at most $4/64$. Inverting at the identity now yields
\begin{equation}\label{eq:octfieldgap}
            8(4q_0+\sqrt{8q_0})\ge92/27-2.9-16/64>.257 .
\end{equation}

We obtain a contradiction from the norm of $E$. Order its reciprocal conjugates $q_{(1)}\le\cdots\le q_{(8)}$. Among the first $2j-1$ there are $j$ positions in distinct pairs. For such a set $T$ the sum of $|\sum_{i\in T}\eta(i)|^2$ over $\eta$ outside $H$ is $8j-4j=4j$. Their loss in the inversion for $8\sum_T q_i$ is thus at most $8\sqrt j/64$. Within $H$ the three nontrivial bounds on $|\widehat q|$ are at most
\[
                   2/\sqrt8,\quad 2/\sqrt{12},\quad 1/2
\]
after decreasing rearrangement. This follows from the same small conductors. For $j=2$ the loss within $H$ is at most $\sqrt2$. Indeed for an involution difference there is just one doubled term. At order four there are two factors $\sqrt2$ on quartic characters and each bound is at most $1/2$. For $j=3$ use the sum of all three bounds, since the omitted position gives a factor of modulus one. For $j=4$ the loss vanishes. Hence
\[
 q_{(2j-1)}\ge\frac{5j/6-L_j-8\sqrt j/64}{8j},\qquad
 (L_2,L_3,L_4)=(\sqrt2,2/\sqrt8+2/\sqrt{12}+1/2,0).
\]
The three lower bounds exceed $.00472,.0207,.096$ respectively. The conductor-discriminant formula gives $\Delta\ge5\cdot8\cdot12\cdot4096^4$. Therefore
\[
 E^2\ge N(E)\prod_{i=3}^8 q_{(i)}
     \ge 6\Delta\, (.00472\cdot .0207\cdot .096)^2 >8400^2,
\]
contrary to \eqref{eq:octfieldgap}. This proves the generating bound.

\paragraph{Norm bounds for the finite computation.}
At any odd prime $\ell\mid h$, the polynomial congruence at the start of this section gives $v_\ell(N(H))=8v_\ell(h)$, now using $(H,h)$ again for either dimension and its rational codegree. Thus odd valuation of $h$ at an odd prime requires inertia of order eight, and $\ell\equiv1\bmod8$. In particular $f=8,9$ or $f\ge16$. The same holds for $g$.

Write $a$ for the dyadic inertia order. If $f=8$, then $a=8$ or $v_2(\Delta)$ is odd. Indeed $v_2(N(D))=3+v_2(\Delta)+2v_2(I_D)$ and $8/a$ divides $v_2(N(D))$ by invariance of the ideal. For either $h$ divisible by eight we have
\[
                  N(H)\ge 2^{16+8/a}\Delta .
\]
Indeed let $d$ be the exponent of the different at two, in integral local normalization. The element $\beta=H/h$ has the same valuation $m$ at all dyadic primes. As $\Tr(1/\beta)=h-1$ is odd, $m\ge d-a+1$ by the inverse different. Otherwise $1/\beta$ would lie locally in $2\mathfrak D^{-1}$ everywhere above two, where $\mathfrak D$ denotes the different, forcing an even trace. Also $v_2(\Delta)=8d/a$. Use $v_2(N(H))=8v_2(h)+8m/a$ and the index formula at all other primes.

If $f=9$, dyadic transfer \cite[Theorem 5.15]{LI} gives $g=9$. In fact the signed row of codegree nine must be the rational one, or a signed dimension label has codegree nine. In the latter case all eight have codegree nine, hence the remaining one does too by their reciprocal sum. We have $N(H)\ge3^{12}\Delta$, since $v_3(\Delta)\le4$. At $f\ge16$ use $N(H)\ge16\Delta$ in the cyclic case. In the noncyclic case use $N(H)\ge3^{12}\Delta$. Indeed for a power of two at least $16$ the preceding dyadic bound gains an additional factor $2^8$, since $v_2(h)\ge4$. Any odd prime divisor now has even valuation in $h$, and $v_\ell(\Delta)\le6$, with the sharper bound four at three.

\paragraph{Enumeration and final tests.}
We describe \sourcefile{verification/rank9/checks/octic_again.py}{checks/octic\_again.py}. All the following bounds are necessary.
\begin{enumerate}
\item Enumerate the primitive even characters of order dividing eight and conductor below $4096$. Use a primitive root at each odd prime and $-1,5$ at two. The odd part of the conductor is squarefree and the dyadic part divides $32$. The $7535$ characters of order greater than one give $1247,1580,782$ cyclic groups of orders $2,4,8$ respectively.
\item For $C_8$ take one such cyclic group. For $C_4\times C_2$ use a quartic and an independent quadratic, or two quartics with the same square. For $C_2^3$ choose the least conductor outside the subgroup already generated at each of three steps. A quadratic conductor determines its character.
\item Put $W=(16\Delta)^{1/8}$. By the norm bounds $p_0,q_0\le1/W$. Fourier inversion at the identity and \eqref{eq:octfieldgap} with the actual losses give
\[
  7/8\le 8/W+\sum_{\eta\ne1}|\widehat p|,\qquad
  92/27\le 26/\sqrt W+\sum_{\eta\ne1}b_\eta\quad(W\ge100).
\]
Indeed $8(4q_0+\sqrt{8q_0})\le26\sqrt{q_0}$ for $q_0\le.01$. Use the bounds above on $\widehat p$ and $b_\eta\le4/\sqrt c$ for odd $c$, $3/\sqrt c$ for even $c$. At an incomplete elementary basis, bound each missing term by $\sqrt{2/c_0}$ or $4/\sqrt{c_0}$ respectively, with $c_0$ the next conductor, and use $c_0$ as a lower bound in the discriminant. Both tests can only strengthen as $c_0$ increases. This leaves $110,8013,11077$ groups, in that order of types.
\item For each of the three ranges of $f$ above, bound each initial sum of the sorted $p$ and $q$ by Fourier inversion, maximizing the loss over every subset of that size. Use $s,t\ge7/8,8/9,15/16$ respectively. Take the lower convex envelope of these bounds including the origin and multiply its increments as in Section~\ref{sec:full}. Test against the corresponding lower bounds on $N(D),N(E)$.
\item Finally use
\[
 A s+B t+C Q-\sum_{\eta\ne1}|\widehat{Ap+Bq+Cy}|
        \le 8\big((A+B+C)q_0+C\sqrt{8q_0}\big).
\]
In the first range use $(t,Q)=(7/8,1)$ or $(t,Q)\ge(15/16,7/8)$ coordinatewise. In the second both equal $8/9$. These assertions follow from $g/f\in\Z$, parity of $\tau$ and the constant coefficient bounds. In the third use $Q\ge2t-1$. Take $(B,C)=(1,1),(2,1),(1,2),(2,3),(3,2),(1,0),(0,1)$ and $A=0,\ldots,4\max(B,C)$. For the additional positive test put $q=p$, $B=0$ and use the single-order bound on $\sqrt c|\widehat{Ap+Cy}|$,
\[
  \begin{cases}
     \max(|A+\lambda C|,|-A/2+\lambda C|,C)&\text{odd }c,\\
     \max(A,2C)&\text{even }c ,
  \end{cases}
\]
from \cite[Theorem 6.20]{LI} in the single spherical category. In the first range $Q=1$ for this test. Solve each inequality for a lower bound on $\sqrt{q_0}$, add $j q_0$ to the list of lower bounds for size $j$ on the signed side and repeat the norm test.
\end{enumerate}
All square-root bounds in the implementation round outwards using integer square roots. To see how the norm test is used, interpolate the lower bounds by their greatest convex minorant, fixing the origin. Its successive increments are nonnegative. The true partial sums dominate this polygon. Increasing its last increment to match the true total preserves this property and can only increase the comparison product. Thus the original product is a lower bound. A zero increment simply gives no test.

For a separate calculation \sourcefile{verification/rank9/checks/octic.py}{checks/octic.py} first uses sums over distinct pairs to reduce to $782,2989,567$ groups. It finds an upper bound on $q_0$ by bisection and gives the same final list. In \sourcefile{verification/rank9/checks/octic_bounds.py}{checks/octic\_bounds.py} we count the primitive characters again, conductor by conductor. For order dividing $d=1,2,4,8$, multiply $\gcd(d,n)$ over the cyclic factors of the unit group of orders $n$, divide by two if an odd character occurs, and subtract the previously counted lifts from proper divisors. Take successive differences to get exact order. This gives the same numbers at each conductor. The small conductors and the inequalities used before the enumeration are also checked there. The final counts by group are
\[
\begin{array}{c|rrr|r}
 & C_8&C_4\times C_2&C_2^3&\text{total}\\\hline
 \text{general}&6&78&31&115\\
 \text{additional positive test}&2&42&18&62
\end{array}
\]
Taking the least common multiple of the seven conductors for each field gives the stated maximum. The list records the character subgroups themselves, so fields of equal conductor remain distinguishable. For each field \sourcefile{verification/rank9/checks/octic_polynomials.py}{checks/octic\_polynomials.py} computes the kernel on units, constructs its fixed field by cyclotomy and verifies its degree, signature, conductor and discriminant. See \sourcefile{verification/rank9/results/octic-polynomials.json}{results/octic-polynomials.json} for the defining polynomials. This proves Theorem~\ref{th:octfields}.\hfill$\square$
\section{A descent obstruction from the prime support}\label{sec:primegap}
The next argument uses the two orders together. It gives a short exclusion of the largest possible ordinary matrix orbit even when sphericality is unknown.

\begin{lemma}\label{lem:primegap}
Let the signed dimension field equal $K=\Q(D)$ of degree $k>1$, let the complementary signed codegrees be rational and the complementary evaluations of $L$ be rational, where $L$ is the forgotten ordinary Perron label in the signed order. Put $\alpha=E/D$. At each prime $\ell\mid N_K(E)$ there is a nonidentity $h\in G=\Gal(K/\Q)$ with
\[
           \alpha-h(\alpha)\equiv0\pmod{\mathfrak p}
                     \quad\text{at every }\mathfrak p\mid\ell.
\]
In prime degree $k$, if $\alpha$ is nonrational then for any $h\ne1$
\[
             |N_K(\alpha-h(\alpha))|\ \ge\
                \prod_{\ell\mid N(E)}\ell^{k/e_\ell}
\]
where $e_\ell$ is the ramification index.
\end{lemma}
\begin{proof}
The simultaneous integral classes of \cite[Lemma 2.1]{R7} have coordinates $i(\alpha)$ on the signed dimension character as $i$ varies, with fixed scalar values on each extra module. Fix a place over $\ell$. If the translated lists $(ji(\alpha))_{i\in G}$ were all distinct in residue, no such list would be constant. A dimension position would be isolated from every other position including all complements by these integral classes. More explicitly, for each other position subtract its evaluation from a separating class, normalize by the unit at the desired position and multiply. Over local splitting integers this gives the primitive scalar idempotent. Its unit coefficient $1/j(E)$ is nonintegral, a contradiction since $(E)$ is invariant. Thus the residue list has a nontrivial period, giving the congruence at all places. In prime degree every nontrivial period generates the group.
\end{proof}

\begin{theorem}\label{thm:nc5}
A noncommutative rank-nine Grothendieck ring has $[\Q(D):\Q]\le4$. At degree five the signed order is also commutative.
\end{theorem}
\begin{proof}
A matrix block needs four positions. At degree five each dimension field is $K$, a cyclic quintic. Any matrix block has size two and is the sole complementary module with rational integral codegree. In the signed order this would give, for its induction label $B$ of codegree $b$,
\[
                 2bS_{BB}=b-5/2
\]
by the signed induction row sum and the five simultaneous entries $2bS_{B,P_i}=1$. This is impossible since the left side is a central character of an integral element. Here the multiplicity of $B$ is two, so the row sum is $5/b+2(2S_{BB})=2$. This parity argument occurs in cubic degree in \cite[proof of Theorem 9.2]{R7}.

Suppose the ordinary order has this block, denoted by $B,b$ from now on. There can be no positive conjugate, as a spherical section identifies the orders. By odd norm descent $N(D)$ is even, and all four remaining signed scalar codegrees $g_j$ are even by dyadic transfer \cite[Theorem 5.15]{LI}, since no ordinary scalar codegree is a dyadic unit. The complementary signed codegrees are rational since they lie in a quintic field but have at most four conjugates. The ordinary commutators are even since the signed quotient is commutative and the two tables agree modulo two. In Lemma~\ref{lem:comm}, every nonzero triple needs another triple through each edge by contraction with positive dimension. Thus $2b\ge4\cdot4$ and $b$ is even.

\paragraph{A forced partition of five.}
Set $p_i=i(1/D),q_i=i(1/E)$, $s=1-2/b$, $t=1-\sum_j1/g_j$. Let $A_j$ be the supplementary signed labels, $r_j=\chi_j(L)$. These are positive integers, since the characters have field degree at most four and $r_j=g_j\FPdim(FA_j)/D\in K$. The unit coefficient of $L$ gives $\sum_j r_j/g_j=2/b$. The five folded entries from $A_j$ to the ordinary Perron translates are $r_j/g_j$, so the remaining entry gives
\[
   \chi_B(FA_j)=b/2-\kappa_j,\qquad
   \kappa_j=\frac{5b r_j}{2g_j},\qquad
   \chi_j(FB)=\frac{g_j-5r_j}2 .
\]
These equalities use $2S_{B,A_j}=\chi_B(FA_j)/b=\chi_j(FB)/g_j$ with $B$ of multiplicity two in its sector. Both evaluations are integral by rationality. Hence the four $\kappa_j$ are positive integers summing to five, necessarily $1,1,1,2$. Also every $r_j$ is even. Thus $t\ge1-1/b\ge7/8$, and for $\kappa_j=1$ the divisor $g_j$ of $E$ is a multiple of $5b$, at least $40$.

\paragraph{Only one small reciprocal.}
Maximize $E$ by Galois transport, so $q_0=1/E$ is minimal and $\alpha_0=p_0/q_0<1$. For the common conductor $c\ge11$ the Fourier estimates of \cite[Theorem 6.20]{LI} give
\[
    p_i\le(1+4/\sqrt c)/5<.442,\qquad
    S_2(q)\ge(2t-2\sqrt{5/c})/5>.08 .
\]
In particular all other $q_i$ exceed $.04$. Because $N(E)\ge40^5$, the product gives $q_0<1/(40^5\cdot.04^4)<.005$, hence each other $q_i>.075$. The singleton bound $5q_0\ge t-4/\sqrt c$ now forces $c=11$, the next possibility being $25$. All conjugates of $\alpha$ lie in $(0,6)$. Yet at two and five the field is unramified, and both primes divide $N(E)$. Since the positive integral $\alpha$ with $\alpha_0<1$ is nonrational, Lemma~\ref{lem:primegap} gives $10^5\le|N(\alpha-h\alpha)|<6^5$. This proves the assertion. For the small inequalities here see also \sourcefile{verification/rank9/checks/octic_bounds.py}{checks/octic\_bounds.py}.
\end{proof}
\section{Removing sphericality at a ramified codegree three}\label{sec:three}
\begin{theorem}\label{th:three}
Let $\mathcal C$ be a complex fusion category of rank at least five, with irrational global Frobenius--Perron dimension $D$. Suppose that three ramifies in $\Q(D)$ and that either quotient order of the sphericalization has a scalar character of formal codegree three. Then a Galois conjugate of $\mathcal C$ is pseudo-unitary. In particular the lists in \cite[Theorem 6.18]{LI} apply, and the only ranks are five, six and nine. In rank nine there is a unique based ring, that of the local modules for the order-three simple-current extension of $\mathrm{SU}(3)_9$.
\end{theorem}

The argument for rank at least eight needs no lower-rank result except at one rank-three subring. In ranks five through seven sphericality is already known by Theorem 1.1 in each of \cite{R5,R6,R7}, so \cite[Theorems 6.13 and 6.18]{LI} apply. The proof combines the hyperbolic planes of \cite[Theorem 6.15]{LI}, a unit argument of \cite[\S100.3]{R8} and a compression using the central sign. The two orders interact in the compression even if they have different codegrees. We give the details because the absence of a sphericality assumption matters for the rank-nine problem.

\subsection{Notation and inputs}
Suppose there is no pseudo-unitary conjugate and the rank is at least eight. By \cite[Theorem 6.13 and Proposition 5.19]{LI}, both dimension characters generate the same real quadratic field $K=\Q(D)$ containing all quotient codegrees. Write $c$ for its discriminant and $E$ for the global dimension from the signed character. Use a prime on elements for conjugation. Transport the category by a field automorphism if necessary so that $E\ge E^\prime$. This preserves the based ring and $D$. Then $\alpha=E/D$ is a totally positive algebraic integer with $\alpha<1$. There must be an irrational signed codegree outside the signed dimension pair.

Let $u>1$ generate the totally positive units. For every quotient codegree $F$, $F/F'$ is a unit, and $E/F$ is integral by induction. By \cite[Theorem 6.15]{LI} all supplementary irrational codegrees have valuation less than one at three. They cannot be units there, since local fixation of the induction label would imply inertia fixation of the codegree by \cite[Corollary 5.12]{LI}. Here valuations are normalized by $v_3(3)=1$. Thus their valuations are $1/2$, and their ratios with their conjugates reduce to $-1$ at three, since a uniformizer $\sqrt c$ changes sign under conjugation and the residue extension is trivial. In particular $u\equiv-1$ and their exponents are odd. On the dimension pairs both valuations are one. Write
\[
     D/D'=u^n,\qquad E/E'=u^e,\qquad n>e\ge0,\qquad n,e\ \text{even}.
\]
Indeed the ratios reduce to one, and $\alpha'>1$ gives the strict inequality. Put $v=-u$. The norm-one units congruent to one at three are exactly the powers of $v$. Write $z(H)=(H-1)/(H+1)$.

Here and throughout the proof we use the normalized modular matrix $S$ of the center of the sphericalization. Write $C$ for the local Weyl element at three, $T_3$ for its local twist operator, $J$ for translation by the central sign, and $L=SJS^{-1}$. Denote the two blocks of \cite[Theorem 6.15]{LI} by $+$ for the ordinary order and $-$ for the signed order. Recall the following data from that theorem and its proof.
\begin{itemize}
\item Each block is a plane over $\mathbb F_3$ with distinguished origin. In the signed basis $\beta_Y e_Y$, $\beta_Y=\pm1$, the local matrices are
\[
 C_{(r,t),(r',t')}=3^{-1}\omega^{-rt'-r't},\qquad
 (T_3)_{(r,t)}=\omega^{rt},\qquad \omega=\exp(2\pi i/3).
\]
All its twists are of three-power order, so these are also the actual twists. On the two blocks $L$ acts by the respective signs. Translation by $J$ takes their union off itself and multiplies twists by the corresponding sign.
\item For an isotropic pair through $(1,0)$ take the dimension orbit of the corresponding quotient order, and orient the other pairs through $(0,1),(1,1),(1,-1)$ as convenient. The values
$k_Y=\beta_Y/(6S_{0,Y})$
on each pair are conjugate. They are algebraic integers dividing $E/3$ and congruent to one at three. Their ratios with their conjugates are units, since $36k_Y^2$ are formal codegrees in the center and hence have invariant ideals. With $k_0,k_1,k_2,k_3$ one value from each pair and $F=D,E$ respectively we have
\[
 k_0=F/3,\qquad
 \Tr(1/k_1)=1-\Tr(1/k_0),\qquad
 \Tr(1/k_2)=\Tr(1/k_3)=-1.
\]
Put $\Delta_i=1/k_i-1/k_i'$. Then $\{\Delta_2^2,\Delta_3^2\}=\{(\Delta_0+\Delta_1)^2,(\Delta_0-\Delta_1)^2\}$. In particular $\Delta_i$ for $i=2,3$ equals $z(v^j)$ for some integer $j$, since $k_i/k_i'=-1-k_i$.
\end{itemize}

\subsection{A compression between the two planes}
On each plane let $x,y,p_+,p_-$ be the unit differences of opposite vectors in the signed basis, in the order just specified. With the orientations in the plane matrix put
$\ell_\epsilon=(x+\epsilon y)/\sqrt2$ for $\epsilon=\pm1$. On $\ell_\epsilon,p_\epsilon$ the matrix of $C$ is
\[
      \frac{-\mathrm i\epsilon}{\sqrt3}
          \begin{pmatrix}1&\sqrt2\\\sqrt2&-1\end{pmatrix}.
\]
The two summands are inequivalent irreducibles for the local action since the nontrivial $T_3$ eigenvalues distinguish them. Consequently the compression between any two such planes of the complementary Weyl element $C^{-1}S$ is scalar on corresponding summands and zero between unlike ones. This is the plane calculation of \cite[proof of Theorem 6.18]{LI}, applied also between blocks.

The global diagonal character on the differences is the quadratic character of $K$. Indeed diagonal matrices preserve each block since they fix its rational origin, and preserve the odd space under $C^2$. Their component at three acts on the block by the identity or $C^2$ according to reduction modulo three. Their other components commute with the local action. Thus their scalars on both summands are determined by their action on $x$, the normalized difference of the two dimension labels. This proves the claim. Also $J$ commutes with the diagonals. It commutes with the even upper and lower unipotents by the identities for $J,L$ in \cite[proof of Theorem 6.13]{LI}. They generate the diagonals with parameter one modulo four by triangular factorization, and charge conjugation supplies $-1$.

Fix $\epsilon$ and write $\ell_o,\ell_s$ for $\ell_\epsilon$ on the ordinary and signed plane. Let
\[
      A_o=6\langle\ell_o,S\ell_s\rangle,\qquad
      A_s=6\langle\ell_s,S\ell_s\rangle .
\]
In the two choices of $\epsilon$ the moduli of $A_o$ are $|\Delta_2|,|\Delta_3|$ of the ordinary plane, and those of $A_s$ the corresponding signed values. Indeed apply $S$ to $x$ on the signed block, the difference of the vacuum and its conjugate. At a primitive pair its component along $p_\epsilon$ has modulus $|\Delta_i|/6$ by the formula for $k_Y$. On the source $x=(\ell_++\ell_-)/\sqrt2$, and in the $\epsilon$-summand the primitive entry of the local matrix is $\sqrt2$ times its first diagonal entry. Thus the modulus is that of the corresponding $\ell_\epsilon$ entry of $S$. The entries are real by the same formula, with a possible orientation sign.

Now take the orthonormal vectors $\ell_s,(\ell_o-J\ell_o)/\sqrt2$. Both have twist one and the same quadratic diagonal character. Since $SJ=LS$, the compression of $6S$ is
\[
              \begin{pmatrix} A_s&\sqrt2 A_o\\ \sqrt2 A_o&0\end{pmatrix}.
\]
Here $L$ is negative on the signed plane and positive on both the ordinary plane and its $J$-translate. The two-dimensional span lies in the fixed space of the upper unipotent. Applying \cite[Lemma 6.17]{LI} to each unit vector in this span bounds the norm of the compression by $6/\sqrt c$. In particular
\begin{equation}\label{eq:twoplane}
                2|A_o|^2+\frac6{\sqrt c}|A_s|\le\frac{36}c .
\end{equation}
One $A_o$ is nonzero since $D\ne D'$. Every nonzero $|z(v^j)|$ is at least $z(u^2)$. Odd exponents give modulus greater than one, and for nonzero even exponents the minimum occurs at $j=\pm2$. Moreover $\Tr(u)\ge4$ by its reduction and $z(u^2)^2=1-4/\Tr(u)^2\ge3/4$. Thus $c\le24$. The possibilities divisible by three are $12,21,24$. At $21$ the generator $(5+\sqrt{21})/2$ reduces to one. At $24$ the generator $5+2\sqrt6$ gives $z(u^2)^2=24/25$. Both are impossible. Hence
\[
       c=12,\qquad u=2+\sqrt3,\qquad
       A_o A_s\ne0\ \Longrightarrow\
                  |A_o|=|A_s|=\sqrt3/2 .
\]
The last assertion is equality in \eqref{eq:twoplane}.

\subsection{Why the signed global dimension is rational}
We include the unit calculation, adapting \cite[\S100.3]{R8}. Its use here does not require simplicity or commutativity of either order. Assume $e>0$, so $n\ge4$. Put
\[
 s=\Tr(1/D),\quad t=\Tr(1/E),\quad X=u^e,\quad b_0=3t,\quad Y=k_1/k_1'
\]
with $k_1$ from the signed plane. The ordinary term of the simultaneous Fourier inequality $c(2P+Q)\le4$ in \cite[Theorem 6.20]{LI} gives $c\,s^2 z(u^n)^2\le 2$, since $|1/D-1/D^\prime|=s z(u^n)$. Thus $s<.42$, using $z(u^4)=4\sqrt3/7$. Since $\alpha'/\alpha=u^{n-e}$, one has $(\alpha')^2=N(\alpha)u^{n-e}\ge u^2$ and
\[
           0<b_0=\frac{3s(1+u^{-e})}{\alpha'(1+u^{-n})}<.37 .
\]
The difference identities on that plane give, after orientation,
\[
    2 b_0 z(X)=z(A)-z(B),\qquad
    2(1-b_0)z(Y)=z(A)+z(B)
\]
where $Y=v^r,A=v^a,B=v^b$. Indeed $\Delta_0=-b_0 z(X)$ and $\Delta_1=-(1-b_0)z(Y)$, and changing the choice on either primitive pair inverts its unit. Both primitive differences must be nonzero of the same sign since $0<2b_0 z(X)<.74<\sqrt3/2$. Invert $Y$ and exchange the two inverted primitive units if needed to take $a,b,r>0$. By \eqref{eq:twoplane} one of the two positive values is $\sqrt3/2$. The smaller one must be $z(B)$, hence $b=2$. Also $E/3=(1+X)/b_0$ and $k_1=(1+Y)/(1-b_0)$ by the traces.

Elimination gives
\[
   YXB+YX-YA-Y-XB+A-ABX+AB=0 .
\]
The corresponding polynomial in $v$ vanishes identically. It has a double zero at one and coefficient absolute sum at most eight. A nonzero multiple of $v^2+4v+1$ with this double zero would have an integral quotient $Q$ with coefficient absolute sum at least four, since both its positive and negative parts have the same mass and first moment. Multiplication by $v^2+4v+1$ gives norm strictly greater than $2\|Q\|_1$, by the extreme coefficients. Thus
\[
     \{r+e+b,r+e,a,a+b\}=\{r+a,r,e+b,a+b+e\}
\]
as multisets. The first exponent matches $r+a$ or $a+b+e$. Cancelling common terms, using $a\ne b$, gives $r=a=e$ or $a=e+b,\ r=e+2b$.

In the first case $2=b<e$. Put $m=e+b$ and $d=\gcd(m,2e)$. Integrality of
$k_1=(X^2-1)(B+1)/(XB-1)$
implies $(u^m-1)/(u^d-1)\mid u^b+1$ by the Euclidean algorithm on the exponents. But $d\mid e-b$ and the absolute norm of the quotient exceeds $u^{m-d}\ge u^{2b}>N(u^b+1)$.

In the second case $m=e+2$ and
$E/3=(1+u^m)(1+u^{-2})$.
Let $H=1+u^m$ and $W$ be the integral class in the signed order with scalar $F/F'$ on every module of codegree $F$, as in \cite[proof of Proposition 5.19]{LI}. For the unit coefficient $\tau$, reduce
\[
              E\tau\big((1+W^m)(W-1)(W-u^{-e})\big)
\]
modulo $H$. The expression vanishes modulo $H$ since $H\mid E$ and $W$ is integral. In the character expansion the weights after multiplication by $E$ are integral. Rational codegrees and the conjugate signed dimension row contribute zero. All supplementary irrational ratios have odd exponents, so their first factor vanishes modulo $H$. The dimension row gives $H\mid 2(u^e-1)(u^e-u^{-e})$ since $u^{em}\equiv1\bmod H$, so $H\mid2(u^{2e}-1)^2$. If $\mathfrak a=(H,u^{2e}-1)$, then $(H)$ divides $(2)\mathfrak a^2$. The common divisor divides $u^4-1$ by applying the Euclidean algorithm to $u^{2m}-1,u^{2e}-1$ and using $\gcd(e,2)=2$. When $4\mid m$ it therefore divides two, giving $H\mid8$, impossible since $N(H)\ge196$. When $m\equiv2\bmod4$ it divides $1+u^2$. With $x=u^2>13$ and $m\ge6$ we would have
\[
              x^3<N(H)\le4(x+2+x^{-1})^2<x^3 .
\]
This proves $e=0$.

\subsection{The two remaining signed dimensions}
Write $E=3k$ with $k\in\Z$ and $k\equiv1\bmod3$. The trace weights give $k>1$ (here $k$ is local notation). On the signed plane $\Delta_0=0$, so the two $|A_s|$ agree. If both vanish, $k_1=2k/(k-2)$ is integral, hence $k=4$. Otherwise both are $\sqrt3/2$ by \eqref{eq:twoplane}. Orient $Y=v^r$ with $r>0$ and write $A=u^2$. The trace and difference equations give
\[
 (1-2/k) z(Y)=z(A),\qquad
 k=\frac{(Y-1)(A+1)}{Y-A},\qquad
 \frac{k}{k_1}=\frac{A-1}{Y-A}\in\mathcal O_K .
\]
Thus $|N(v^{r-2}-1)|\le12$, giving $r=1,3,4$ and respectively $k=4,12,16$. Indeed $r=2$ is impossible by the first equality, and $r\ge5$ gives absolute norm at least $u^3+u^{-3}-2>12$. The middle value is excluded modulo three.

Let $\lambda^-$ be the rational signed three-row. Write the signed dimensions as $a_i+b_i\sqrt3$ with integral coefficients. By the decomposition column at three they satisfy $a_i\equiv\lambda^-_i\bmod3$. The signed dimension character has two distinct conjugates even when its codegree $E$ is rational. These rows are orthogonal, so
\[
             \sum a_i^2=E/2,\quad
             \sum b_i^2=E/6,\quad \sum a_i b_i=0 .
\]
There are exactly three nonzero values of $\lambda^-$, each of modulus one. At $E=12$ the first sum is exhausted by the unit and two other positions with absolute coefficients one and two. There are at most two more positions by the second sum. Hence $E=48$.

Now the first sum is $24$. The two nonunit coefficients on the support of $\lambda^-$ must again have absolute values one and two, leaving two further positions of absolute value three. This follows by writing $23$ as two nonmultiples of three squared plus a multiple of nine. Multiplying the entries on the support by the signs of $\lambda^-$, orthogonality to this character makes the three signed pairs $(a_i,b_i)$ equal to
\[
                 (1,0),\quad (1,b),\quad(-2,-b)
\]
in suitable order. Change signs at the two further positions to write $(3,r),(3,s)$. All other positions are $(0,t_i)$ with $t_i\ne0$. Thus
\[
         b+r+s=0,\qquad 2b^2+r^2+s^2+\sum t_i^2=8 .
\]
At rank nine there are four $t_i$. If $b=0$, their squared sum must be $8$ or $6$, impossible as it is four modulo three in this range. If $|b|=1$, the only possible $r^2+s^2\le2$ is one, leaving five, also impossible. This already proves descent in rank nine.

\subsection{The consequence in arbitrary rank}
For completeness consider the remaining ranks at least eight. Since $k=16$ both signed primitive differences are nonzero. Every nonzero $|A_o|$ is therefore $\sqrt3/2$. It follows that on the ordinary plane
\[
      |\Delta_0|\in\{\sqrt3/2,\sqrt3/4\}.
\]
Here $D=3a u^j$ with $j=n/2>0$ and $a$ a positive integer dividing $16$, since $D/3$ is integral and divides $E/3$. Thus $(u^j-u^{-j})/a$ equals one of the two numbers displayed. For $j\ge3$ the numerator exceeds $16\sqrt3/2$. Checking $j=1,2$ and using $a(-1)^j\equiv1\bmod3$ gives
\[
                         D=24u\quad\text{or}\quad D=48u^2 .
\]

Write the ordinary dimensions as $A_i+B_i\sqrt3$, with both coefficients nonnegative by Perron domination. The ordinary three-row $\lambda$ has the same support as the signed one by dyadic matching \cite[Theorem 5.15]{LI}. Their reductions agree and their entries are zero or signs. On its nonunit support we must have $\lambda_X=1,\lambda_Y=-1$ up to naming, by orthogonality to dimensions. Thus $d_Y=1+d_X$. Also $A_i\equiv\lambda_i\bmod3$. At $D=24u$ the three sums of $A_i^2,B_i^2,A_iB_i$ are $24,8,12$. Hence $A_X=1,A_Y=2$, and two other $A_i$ equal three. For their second coefficients $r,s$ and $t=B_X=B_Y$, we have $r+s+t=4$. Then $2t^2+r^2+s^2\ge7$, leaving room for at most one more simple.

At $D=48u^2$ the sums are $168,56,96$. No nonunit dimension is rational since $D'<3.5$ and a nonunit line would force a dimension two also. No $A_i$ is zero by the same bound. Write $a=A_X$, $t=B_X=B_Y$. Comparing the first sum and applying Cauchy on the complement gives
\[
 a\equiv1\bmod3,\quad
 (96-(2a+1)t)^2\le (167-a^2-(a+1)^2)(56-2t^2).
\]
For $a=1,4,7$ this leaves respectively $t=1,3,4$. Write $z_i=A_i/3$ on the remaining positions. The Gram triples for $z,B$ are
\[
       (18,54,31),\qquad (14,38,23),\qquad (6,24,12)
\]
in the order of the two norms squared and the inner product. The last requires six ones at rank at least eight, hence rank nine. The middle has determinant three. But two nonproportional positive integral columns of length at least five have at least four nonzero two-row minors, by partitioning the rows by their ratios and counting pairs from distinct parts. This contradicts Cauchy--Binet. In the first case $\|B-2z\|^2=2$ and $\langle z,B-2z\rangle=-5$. Thus two positions have negative unit differences and $z$ entries summing to five. By $\|z\|^2=18$ and length at least five these entries are two and three with five further ones. The rank is ten.

\paragraph{The rank-ten alternative.}
Here $d_X=1+\sqrt3$, $d_Y=2+\sqrt3$. The other seven nonunit dimensions are
\[
       3+2\sqrt3\ \text{(five times)},\qquad
       d_Z=6+3\sqrt3,\qquad 9+5\sqrt3 .
\]
Compare dimensions and $\lambda$ on $X^2$. Since $X$ is self-dual by uniqueness of its dimension, either $X^2=1+X+Y$ or $X^2=1+W$ with $d_W=3+2\sqrt3$. In the first case $XY$ contains $X$ once, and its $\lambda$ value forces two $Y$'s, exhausting the product. Then $Y^2=1+2X+2Y$ by reciprocity and dimension. This contradicts the rank-three list in \cite[Theorem 1.1]{R3}.

Assume $X^2=1+W$. Choose signs of lifts so that $\lambda^-=\lambda$ on the common support. Write $x,y$ for the two signed dimensions. We have $y=1+x$ and
\[
             x=a+b\sqrt3,\qquad a=1\ \text{or}\ -2 .
\]
Indeed both assignments of the nonunit coefficients in the signed calculation are possible at this stage. With five remaining nonzero $t_i$ we have $|b|\le1$, and if $|b|=1$ then $r^2+s^2\le1$. The signed lift of $X$ is self-dual, so $x^2-1$ is the signed dimension of $W$ up to sign. At $|b|=1$ it is $3+2b\sqrt3$ or $6-4b\sqrt3$, both impossible by the bounds on the two positions of constant term $\pm3$. If $b=0$ and $a=1$, it vanishes, also impossible.

It remains to treat $x=-2$, $y=-1$. The signed dimension of $W$ has absolute value three. We use only left multiplication by $X$, whose matrix is symmetric. In $XW$ the coefficient of $X$ is one by $X^2$, and the coefficient of $Y$ is one by $\lambda$. This leaves dimension $6+3\sqrt3$, necessarily $Z$. Thus
\[
                         XW=X+Y+Z,\qquad XY=Y+W .
\]
The second identity follows by reciprocity, $\lambda$ and dimension. In the signed version of the first identity the left side has absolute value six, so the signed dimension of $Z$ is rational of absolute value at least three, hence exactly three. This uses both off-support positions of nonzero constant term.

Now $XZ$ contains $W$ once and contains none of $1,X,Y$. Its signed constant term has absolute value six, so $Z$ must occur as well. Since $d_Xd_Z=15+9\sqrt3$, it occurs once and there are two further summands, counted with multiplicity, of dimension $3+2\sqrt3$, both different from $W$. Call one $W'$. Reciprocity gives $Z$ in $XW'$. Its complement there has dimension $3+2\sqrt3$ and contains none of $1,X,Y,W$, by the products already known. The complement is therefore a simple with zero signed constant term. This is impossible, since $x=-2$ and the signed dimension of $W'$ also has zero constant term, whereas the single copy of $Z$ contributes $\pm3$. This proves descent in every rank.

For a separate finite check, \sourcefile{verification/rank9/checks/three_descent.py}{checks/three\_descent.py} first enumerates the three Gram triples. In rank ten it forms all symmetric nonnegative integral matrices for multiplication by $X$ with the required unit row, Perron vector and three-row, omitting the rank-three subring case. The $80$ labelled possibilities and $378$ signed assignments give no compatible signed product even allowing the signs in each row independently.

\subsection{From the dimensions to one multiplication table}\label{sec:threechar}
By \cite[Theorem 6.18 and the modularity argument in its proof]{LI} the rank-nine example is modular after transport to a positive conjugate. Put $w=3+2\sqrt3$, $R=1+2w$, $H=2+2w$. Besides $1,X,Y$ of dimensions $1,R,H$, the six remaining objects $W_i$ have dimension $w$. The character $\lambda=(1,1,-1,0,\ldots,0)$ has codegree three. In the proof there the central isotropic label $U$ has dimension $D/(3\cdot16)=u^2=R$ and twist one. The forgetful equivalence sends it to $X$, hence $\theta_X=1$.

We determine the character table directly. Compare dimensions and $\lambda$ on products, using $w^2=3+6w$. With $\Sigma=\sum_i W_i$ this gives
\[
\begin{array}{lll}
 X^2=1+4X+4Y+2\Sigma,&XY=4X+5Y+2\Sigma,&Y^2=1+5X+5Y+2\Sigma.
\end{array}
\]
After subtracting the known unit term, the constant coefficient in the basis $1,w$ gives $[X]+2[Y]$ in the notation of multiplicities. The character $\lambda$ gives the difference $[X]-[Y]$. Applying this to $XW_i$ and $YW_i$ gives two copies each of $X,Y$, hence the displayed coefficients of $W_i$ by reciprocity. For $W_iW_j$ we obtain $1+Y$ and four $W$ terms if $j=i^*$, and $X+Y$ and two $W$ terms otherwise, counting multiplicities.

Balancing at $X,X$ and $Y,Y$ gives, with $\eta=\theta_Y$ and $t_i=\theta_{W_i}$,
\[
             2w\sum t_i=-4(R+\eta H),\qquad 1+\eta+\eta^2=0.
\]
Indeed the character at $X$ is the conjugate dimension character, the one at $Y$ is $\lambda$, by modular codegrees $D/d_i^2$ (equal to $D^\prime,3,16$ on $X,Y,W_i$). The two balancing equations have left sides $1,-H\eta^2$ and right sides $1+4R+4\eta H+2w\sum t_i$, $1+5R+5\eta H+2w\sum t_i$. Use the balancing convention evaluating the double braiding on the product, dualizing the row index if necessary. Thus up to complex conjugation $\sum t_i=-2+4\mathrm i$. Average this equality over the Galois group fixing $\mathrm i$. The average of any root of unity has the sum of the absolute values of its real and imaginary parts at most one. For a dyadic part of order greater than four it is zero, and otherwise it is a fourth root times $\mu(m)/\varphi(m)$ for odd part $m$. Equality requires $m=1$. Consequently exactly two twists are $-1$ and the other four are $\mathrm i$.

Let $A,B$ index respectively the two negative twists and the four twists $\mathrm i$. Both sets are closed under duality. Denote by $r_{ij}$ the total multiplicity on $A$ in $W_iW_j$ and put $\delta=[j=i^*]$. For the character $\chi_i$ given by the $W_i$ column we have
\[
 \chi_i(X)=-1,\qquad \chi_i(Y)=0,\qquad
 t_i t_j\chi_i(W_j)=1-2\delta-r_{ij}+\mathrm i(2\delta-r_{ij}).
\]
The first two equalities follow by symmetry. The last is balancing, since $(R+\eta H)/w=1-2\mathrm i$.

Now $\chi_{i^*}(W_j)=\overline{\chi_i(W_j)}$. For indices in different sets the displayed formula gives $r_{ij}+\mathrm i(1-r_{ij})$ for $\chi_i(W_j)$, so $r_{ij}=1$. In the same set $t_it_j$ is real. Comparing the real and imaginary parts with $e=[j=i]$ gives
\[
 r_{i^*j}-r_{ij}=2(\delta-e),\qquad
 r_{i^*j}+r_{ij}=2(\delta+e),\qquad r_{ij}=2e.
\]

If both members $i,j$ of $A$ were self-dual, then $\chi_i(W_iW_j)=(-3)\cdot1$. But $W_iW_j$ consists of $X+Y$ and two terms from $B$, giving $-1+2=1$. Thus $A$ is a dual pair. If $i\in B$ were not self-dual, then $W_i^2$ would consist of $X+Y$ and two terms from $A$. This would give $(1+2\mathrm i)^2=1$, again impossible.

This specifies all nine characters, hence every product. The check \sourcefile{verification/rank9/checks/three_characters.py}{checks/three\_characters.py} recovers the tensor by character orthogonality. Independently, \sourcefile{verification/rank9/extension/f3.py}{extension/f3.py} enumerates the associative tables before balancing and \sourcefile{verification/rank9/checks/three.py}{checks/three.py} tests their characters. Existence follows from \cite[Example 6.24]{LI}, with the full tensor identified by the local-module calculation in Section~\ref{sec:affine}. This proves Theorem~\ref{th:three}. \hfill$\square$
\unitpart{The bounded census and large subrings}{The bounded census and large subrings}{We first exclude the remaining tensor in the bounded census. We then treat all corank-one subcategories and all cases with at least five invertible simples, without imposing a multiplicity bound.}
\section[The final multiplicity-two obstruction]{A mixed Verlinde obstruction for \texorpdfstring{$\mathrm{R9}\_2\_137$}{R9-2-137}}\label{sec:r137}
\begin{theorem}\label{thm:r137}
The based ring $\mathrm{R9}\_2\_137$ is not the Grothendieck ring of any complex fusion category.
\end{theorem}
The Galois complement and the row of $B$ first appeared in the calculation \cite{Front}. That record excludes the positive Tambara--Yamagami sign and leaves a rational witness for the other sign. We use the \emph{integral} numbers of simple columns. A Gram matrix first limits the contributions to $B^2$. We then compute a diagonal and a mixed coefficient of multiplication by $B$. The argument treats both signs together, without a search over twists.

\subsection{The ring and the reduction to positive dimensions}
We use the census numbering. The lines $1,g,h,h'$ have indices $0,1,2,7$, with $h h'=g$ in the Klein group. Write $Y=X_8$, $P=\{3,6\}$, $Q=\{4,5\}$, $w=\sum_{i=3}^6 X_i$. The ring is commutative and all simples are self-dual. The stabilizer of $P$ pointwise is $\langle h'\rangle$ and that of $Q$ is $\langle h\rangle$. Other lines interchange the members of the respective pair. The lines fix $Y$, and
\[
 Y^2=1+g+h+h',\quad YX_i=\sum_{j\not\sim i}X_j,\quad
 X_i^2=1+h_i+2w,\quad X_iX_j=Y+2w\quad (i\in P,\ j\in Q)
\]
where $h_i$ is the nonidentity stabilizer and $j\not\sim i$ means that $j$ belongs to the other pair. Translation gives the remaining products. Put
\[
 d=4+3\sqrt2,\quad d^2=2+8d,\qquad D=8+4d^2=144+96\sqrt2.
\]

Suppose the ring occurs. We first justify the use of positive dimensions in the center. In the sphericalization choose the positive lift of each simple, as in \cite[\S2]{R6}. These lifts respect duality, and a positive line takes a positive lift to a positive lift. Each line occurs positively in the square of the chosen lift of $Y$ by rigidity, since it fixes that lift. Thus the chosen lift of $Y$ has dimension $2$. The two dimensions on the pairs coincide, since multiplication by $Y$ gives both inequalities $2e_P\le2e_Q$ and $2e_Q\le2e_P$. Their common value satisfies
\[
 e^2=2+me,\qquad m\in 2\Z,\qquad |m|\le8,\qquad E=8+4e^2.
\]
Both pointed summands in the square have positive sign by stabilization. The ordinary Perron character on the sphericalization has codegree $2D$, hence its induction label has dimension $E/D$ by \cite[(5.1)]{LI}. This is an algebraic integer. For $m=0$ already $16/D=1-2\sqrt2/3$ fails this test. For $m\ne0$ the quadratic number $E=16+4me$ has norm $256+32m^2$ (the discriminants $m^2+8$ are nonsquares). In a common number field of degree $n$ the norm of $E/D$ is $((256+32m^2)/2304)^{n/2}$, a positive integer. Therefore $|m|=8$ and $E$ is conjugate to $D$. Transport the category by an automorphism sending $E$ to $D$. The based ring and hence its Perron character are unchanged. We may now use the positive spherical structure by \cite[Proposition 8.23]{ENO}. This step concerns existence and makes no unitarity assumption.

\subsection{The two vacuum rows}
Use $F$ for forgetting from the center, $I$ for its adjoint, $S$ for the normalized modular matrix. For a simple column $Z$ put
\[
 v_i=[FZ:X_i],\quad x=(v_3,v_4,v_5,v_6),\qquad
 a=v_0+v_1+v_2+v_7+2v_8,\quad b=\sum x_i .
\]
Thus the central dimension is $a+bd$. The nine induction labels in $I(1)$ have multiplicity one and twist one. Their rows are $\chi(FZ)/f_\chi$ by \cite[(5.1)--(5.2)]{LI}. In the following table the last four coordinates are evaluated by the indicated linear form, and $D',d'$ denote quadratic conjugates. Set
\[
 w_1=v_6-v_3,\qquad w_2=v_5-v_4,\qquad w_3=v_4+v_5-v_3-v_6.
\]
\begin{center}
\begin{tabular}{ccccc}
\toprule
Label & $1,g,h,h'$ & $Y$ & contribution of $x$ & $f_\chi$\\
\midrule
$A_0$ & $1,1,-1,-1$ & $0$ & $0$ & $4$\\
$A_1^\pm$ & $1,-1,-1,1$ & $0$ & $\pm\sqrt2 w_1$ & $8$\\
$A_2^\pm$ & $1,-1,1,-1$ & $0$ & $\pm\sqrt2 w_2$ & $8$\\
$A_3^\pm$ & $1,1,1,1$ & $-2$ & $\pm\sqrt2 w_3$ & $16$\\
$B$ & $1,1,1,1$ & $2$ & $d'b$ & $D'$\\
$\mathbf 1$ & $1,1,1,1$ & $2$ & $db$ & $D$\\
\bottomrule
\end{tabular}
\end{center}
Substitution in the displayed products proves the table. All these rows are real, so their labels are self-dual. Since $D/D'=1+4d$, the label $B$ has $(a,b)=(1,4)$, with $v_0=1$. In particular
\[
 s_Z=S_{\mathbf1 Z}=\frac a{16}+\frac{(b-2a)\sqrt2}{48},\qquad
 t_Z=S_{BZ}=\frac a{16}-\frac{(b-2a)\sqrt2}{48}.
\]
Apply the signed modular Galois permutation for a lift of the quadratic involution \cite[Theorem II]{DLN}. The table shows that it sends $v$ to the following vector, up to a common sign,
\[
 (v_0,v_1,v_2,v_7,v_8)\ \text{unchanged},\qquad x_i\longmapsto a-x_i.
\]
Indeed the transformed evaluations of all nine independent characters give precisely the conjugated entries. For $a>0$ the sign is positive, so $0\le x_i\le a$ and $0\le b\le4a$. Complementary restrictions then have the same multiplicity. In particular $FB=1+w$. For $a=0$ one has $t_Z=-s_Z$. For $a>0$ the inverse Galois permutation gives the same involution on restriction vectors. Thus for $b<2a$ we may pair the columns with a given vector bijectively with those having the complementary vector. This does not require the permutation on labels to be an involution.

The eigenvalue $c_Z=1+t_Z/s_Z$ of multiplication by $1+B$ is an algebraic integer by the Verlinde formula. For $a>0$ it has norm relation $N(c_Z-1)=1$, and $t_Z/s_Z$ lies between $D'/D$ and $D/D'$. Writing $c_Z=u+v\sqrt2$ with $u,v\in\Z$ gives
\[
 (u-1)^2-2v^2=1,\qquad 2\le u\le18.
\]
Here the bounds follow by adding the positive ratio and its inverse. Thus the full list, including $a=0$, is
\[
\begin{array}{c|c}
\text{type}&c_Z\\\hline
 a=0&0\\
 b=2a,\ a>0&2\\
 (a,b)=(2m,m),(2m,7m),\ m>0&4\pm2\sqrt2\\
 b=0,\ 4a,\ a>0&18\pm12\sqrt2 .
\end{array}
\]
Indeed $c_Z=6a/(3a+(b-2a)\sqrt2)$ for $a>0$. For $u=2,\ldots,18$ the only solutions are $(2,0),(4,\pm2),(18,\pm12)$. In a pair the smaller $b$ has the plus sign. Call the pairs in the third row exceptional.

\subsection{The small columns}
By adjunction the Gram matrix of the multiplicities on $1,g,h,h',Y$ is
\begin{equation}\label{eq:137gram}
 \left(\sum_Z v_i v_j\right)_{i,j}=
 \begin{pmatrix}
 9&1&3&3&0\\
 1&9&3&3&0\\
 3&3&9&1&0\\
 3&3&1&9&0\\
 0&0&0&0&16
 \end{pmatrix}.
\end{equation}
This is the indicated corner of multiplication by $\sum X_i X_i^*$ on the source ring. In particular a column with $Y$ cannot contain a line. On $I(1)$ the values of $a$ are $4$ for $A_0$, $2$ for the four codegree-eight labels and $1$ otherwise, by $D/f_\chi$. The two signs at each codegree-eight pair have identical small coordinates by modular Galois symmetry. Indeed, conjugation takes one row to the other with no minus sign and hence interchanges their labels. The complement formula leaves the small coordinates unchanged. The three odd entries $1,3,3$ in the first row of \eqref{eq:137gram} therefore force $A_0$ to contain $g,h,h'$ once each, as there are only three slots besides the unit. The two codegree-eight pairs then use $h$ twice and $h'$ twice between them. Off $I(1)$ the Gram matrix on $g,h,h'$ becomes
\begin{equation}\label{eq:137res}
 \begin{pmatrix}8&2&2\\2&6&0\\2&0&6\end{pmatrix}.
\end{equation}

\begin{lemma}\label{lem:137lines}
The columns with $b=0$ are the unit and at most one other line, lying over $h$ or $h'$.
\end{lemma}
\begin{proof}
Integral central simples form a fusion subcategory here, since $b=0$ is equivalent to restriction into the subcategory on the lines and $Y$. Only the unit among these simples lies in $I(1)$, by the nine dimensions $D/f_\chi$. For any two of them $U,V$ it follows that
\[
 (FU,FV)=[F(UV^*):1]=[UV^*:\mathbf1]=\delta_{U,V}.
\]
They therefore forget to distinct simples. A lift $L$ of $g$ would have order two. As $F(LA_0)=gF(A_0)$ contains the unit, $LA_0=A_0$ by uniqueness of its dimension in $I(1)$. Its monodromy scalar with $A_0$ is $\chi_0(g)=1$, so balancing gives $\theta_L=1$. Thus $L$ generates a Tannakian subcategory (in the positive structure a line of order two with trivial twist is a boson).

De-equivariantize by this central copy of $\operatorname{Rep}(C_2)$, which projects faithfully onto the subcategory on $1,g$. The modules over $1+g$ thus form a fusion category \cite{DGNO}. Free induction $T$ is tensor, preserves Perron dimensions and satisfies
\[
 (T(X),T(Y'))=(X,Y')+(X,gY').
\] The free modules of the two free orbits of lines give two lines, and $T(Y)$ splits into two more by the endomorphism dimension two and $\FPdim T(Y)=2$. The two free orbits on the $X_i$ give two distinct self-dual simples $U,V$ of dimension $d$. These exhaust the simples by dominance, or by dimension. The new lines from $Y$ interchange $U,V$ since $T(Y)U=2V$ and $T(Y)V=2U$. In particular the action is transitive. The based ring is commutative because the tensor map from the commutative source has commutative image, the four lines commute with each other, and every line acts in the same way on either side of each of $U,V$ by these product identities. The square of $U$ is $1+\bar h+4U+4V$, where $\bar h$ is the nontrivial image of $h$. Both noninvertibles are self-dual, so the ring is $R(4,4)$ in the notation of \cite[Theorem 17.2]{R6}, excluded for either group of four lines. The realized $R'(4)$ there has a dual pair. This excludes $L$. Lifts of both $h,h'$ or a lift of $Y$ would supply $L$ by products, proving the claim.
\end{proof}

No exceptional column occurs in $I(1)$, as is seen from the dimensions. Consider its small part on a representative with $(a,b)=(2m,m)$. It occurs in both members of the pair. If it is supported on lines, \eqref{eq:137res} gives $v_h,v_{h'}\le1$, $v_hv_{h'}=0$ and $v_g\le2$. Equality $v_g=2$ would use all eight squares, leaving no way to have both off-diagonal products with $g$. Thus the only possibilities are $g+h$ and $g+h'$, each at most once. Otherwise the small part is $mY$.

\subsection{Using the square of the conjugate}
Let $L$ now denote the number of integral columns, $J=\sum m^2$ over the exceptional pairs, and $J_Y$ its part over $mY$. Count each pair once. Write $n_A=N_{BB}^A$. Orthogonality gives $\sum a^2=128$ since $s+t=a/8$. Verlinde gives
\begin{align}
 n_B&=\sum_Z t_Z^3/s_Z=\sum_Z a^2 c_Z/64-4=L/2+J/4,\label{eq:137nb}\\
 n_A&=\sum_Z \frac a8(c_Z-2)S_{AZ}
 \qquad (A=A_0,\ A_i^\pm).\label{eq:137na}
\end{align}
For the second identity subtract $s$ from $t^2/s$ before pairing with the row of $A$. For the first identity expand $(a/8-s)^3/s$ and use $\sum st=0$. Subtract the contribution at $c=2$ from each summand to absorb the $-4$. The two values of $c-2$ then add to $32$ on the pair over an integral column ($a=1$) and to $4$ on an exceptional pair ($a=2m$).

Write $\chi_A(FZ)=t_A\pm\sqrt2 w_i$ for $A_i^\pm$, where $t_A$ uses the small coordinates only. For $A_0$ omit the second term. In \eqref{eq:137na} each integral column paired with its complement contributes $4t_A/f_A$. An exceptional pair contributes
\[
 \frac{m}{f_A}(t_A\pm2w_i),
\]
with $w_i$ evaluated on the member with $b=m$. All other contributions vanish.

In $n_{A_1^+}+n_{A_1^-}$ each integral column gives an integer, each $mY$ gives zero, $g+h'$ gives zero and $g+h$ gives $-1/2$. Thus $g+h$ cannot occur. The second character pair excludes $g+h'$ in the same way. Hence $J=J_Y$. We get
\begin{equation}\label{eq:137total}
 n_{A_3^+}+n_{A_3^-}=L/2-J/4,\qquad
 J\le 2L,\qquad 2L+J\equiv0\pmod4 .
\end{equation}
If $L=1$, then $J=2$. Both coefficients at $A_3$ vanish by nonnegativity, so the two exceptional representatives have opposite $w_3$. They have $m=1$, and one uses $P$, the other $Q$. Then $n_{A_1^\pm}$ are $(4\pm2)/8$ in some order, impossible.

Thus $L=2$. Exchange the two orbits if needed so that $h$ lifts. Now $J=0$ gives $n_{A_3^\pm}=1/2$ individually. Therefore $J=4$, and both third coefficients vanish. Put $H_i=\sum m w_i$ on the exceptional representatives. We have $H_3=0$, so the weighted counts on $P,Q$ are both two. Thus $|H_1|,|H_2|\le2$, while
\[
 n_{A_1^\pm}=\pm H_1/4,\qquad n_{A_2^\pm}=1\pm H_2/4.
\]
Consequently $H_1=H_2=0$. Every one of the four large coordinates has weighted count one. The exceptional representatives are exactly
\[
                      Y+X_i\qquad(3\le i\le6),
\]
each once. In particular a single pair with $m=2$ is impossible.

\subsection{The last half-integer}
For $i,j\in\{2,3\}$ put $M_{ij}=\sum_{a=0}w_iw_j$, summing only the purely large columns. The full sums of $w_2^2,w_3^2$ are $16,64$ by orthogonality of the two differences of rows. The exceptional pairs already contribute $4,8$ respectively. Hence
\[
              0\le M_{22}\le12,\qquad 0\le M_{33}\le56.
\]
Let $A=A_2^+$ and $C=A_3^+$. For $R=A,C$ compute
\[
 N_{BA}^{R}=\delta_{A,R}+\sum_Z(c_Z-2)S_{AZ}S_{RZ}.
\]
For transparency, here are the correction terms, using the table.
\begin{center}
\begin{tabular}{lcc}
\toprule
Columns & $R=A$ & $R=C$\\
\midrule
Two integral pairs & $64/8^2$ & $64/(8\cdot16)$\\
Four exceptional pairs & $16/8^2$ & $0$\\
$b=2a>0$ & $0$ & $0$\\
$a=0$ & $-4M_{22}/8^2$ & $-4M_{23}/(8\cdot16)$\\
\bottomrule
\end{tabular}
\end{center}
Indeed each integral representative has both character values one. On $Y+X_i$ the two values are $\sqrt2w_2,-2+\sqrt2w_3$. The mixed exceptional sum cancels since $\sum w_2=\sum w_2w_3=0$ on these four representatives. We obtain
\[
 N_{BA}^{A}=2+\frac{4-M_{22}}{16},\qquad
 N_{BA}^{C}=\frac12-\frac{M_{23}}{32}.
\]
The first integer forces $M_{22}=4$. By Cauchy--Schwarz
\[
                   |M_{23}|\le\sqrt{M_{22}M_{33}}\le\sqrt{4\cdot56}<16.
\]
The second coefficient is strictly between zero and one. This proves Theorem~\ref{thm:r137}. \hfill$\square$

\paragraph{Verification and dependence.}
Only the exclusion of a central lift of $g$ uses the rank-six list. The argument needs no bound on the exponent or rank of the center. The standard-library check \sourcefile{verification/rank9/checks/mixed.py}{checks/mixed.py} recovers the column counts and the final contradiction. File \sourcefile{verification/rank9/checks/r137.py}{checks/r137.py} checks the products, characters, Galois action, Gram matrices and Verlinde sums. It checks the quotient products for both groups of lines and distinguishes $R(4,4)$ from $R'(4)$ in the rank-six catalogue.

\begin{corollary}\label{cor:137dual}
The obstruction also excludes $\mathrm{R9}\_2\_1607$ and $\mathrm{R9}\_2\_1976$.
\end{corollary}
\begin{proof}
These cases were excluded in \cite{Front} by an argument through a Morita dual. Here is a direct check using the same formulas as for Theorem~\ref{thm:r137}. In the above order of indices $0,\ldots,8$ use respectively the following census indices
\[
 (0,5,4,7,1,2,8,6,3),\qquad (0,8,7,1,3,4,2,6,5).
\]
Replace $X_i^2$ by $X_iX_i^*$ in the initial rules, taking duality to interchange the members of $Q$ in the first case and of both pairs in the second. The reduction to positive dimensions uses precisely $X_iX_i^*$, as does the Gram calculation. In the quotient used to exclude a lift of $g$ the two members of each pair have the same image, so the images are still self-dual.

In the character table multiply $w_j$ by $\epsilon_j$ for $j=1,2$, with $\epsilon_j=\mathrm i$ on a dual pair and $1$ otherwise. Take the Galois automorphism on $\Q(\zeta_8)$ of exponent five, negating $\sqrt2$ and fixing $\mathrm i$, and extend it to the modular field enlarged by $\zeta_8$. The complement of the restriction vector is unchanged. The two signs at each codegree-eight pair are still exchanged by this automorphism. In the Verlinde formula for $n_A$ conjugate the row of $A$. Thus only the terms involving $w_j$ acquire the factor $\overline{\epsilon_j}$, and all the pair sums are unchanged. At $L=1$ the values $(4\pm2\overline{\epsilon_1})/8$ are impossible. At $L=2$ the same bounds and integrality force $H_1=H_2=0$, in either order of the pairs.

Finally use $S_{AZ}\overline{S_{RZ}}$ in the correction terms. The diagonal is unchanged, since the exceptional columns have no line and $|\epsilon_2|=1$. The mixed exceptional contribution still cancels. We obtain
\[
             M_{22}=4,\qquad
             \left|N_{BA}^C-\tfrac12\right|
                =|\epsilon_2 M_{23}|/32<\tfrac12 .
\]
This excludes any integral value. File \sourcefile{verification/rank9/checks/r137.py}{checks/r137.py} also checks both variants, including either choice of the lifted line in the asymmetric case.
\end{proof}
\subsection{Closing the census through multiplicity two}\label{sec:bounded}
\begin{proof}[First proof of Corollary~\ref{cor:bounded}]
We use the exhaustive list \cite{Census} through multiplicity two and the prior exclusions for fusion categories over $\C$ from the fixed versions \cite{Atlas,Atlas9,Front}. Their counts before Theorem~\ref{thm:r137} are as follows.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
 & Census & Excluded previously & Realized & Undecided\\\midrule
 $M=1$ & 142 & 102 & 40 & 0\\
 $M=2$ & $2\,083$ & $2\,046$ & 36 & 1\\\midrule
 All & $2\,225$ & $2\,148$ & 76 & 1\\\bottomrule
\end{tabular}
\end{center}
The previous exclusions include the three decisions for indices $1607,1975,1976$ in \cite{Front}. Corollary~\ref{cor:137dual} and Lemma~\ref{lem:1975} give alternate arguments. For the undecided index $137$, the tensor at line $154$ of the published list is the one in Theorem~\ref{thm:r137}. This brings the exclusion count to $2\,149$. The remaining $76$ are identified with rows $1$ to $76$ by the based maps in \sourcefile{catalogues/rank9-atlas.json}{catalogues/rank9-atlas.json}, as checked in Section~\ref{sec:replay}. Theorem~\ref{th:exist} proves existence in every case.
\end{proof}
The file \sourcefile{verification/rank9/history/inherited.tsv}{history/inherited.tsv} records every prior decision, the original line number and the general categorical scope used above. The earlier exclusions are inputs to the first proof only. The proof of Theorem~\ref{thm:r137} uses neither their completeness nor a later version of the Atlas.
\subsection{A direct proof from the tensors}\label{sec:direct}
\begin{proof}[Second proof of Corollary~\ref{cor:bounded}]
Only the enumeration of based rings is needed from \cite{Census}. We give the exclusions afresh, using the classifications in Theorem~\ref{th:main}. Our input from the enumeration consists of the $2\,225$ tensors with their identifiers. In particular, one can check the count without using any recorded verdict.

\paragraph{Six tests.}
First match the $76$ models by Theorem~\ref{th:exist}. For each other tensor form the ordinary Casimir matrix
\[
       C=\sum_i L_iL_i^t=\sum_i\tr(L_i)L_i.
\]
The second equality follows by taking the coefficient of each basis element in $\sum_i X_iX_i^*$. Its eigenvalue on a simple module $V$ is $\lambda_V=m_V f_V$ by the matrix units for the trace in Section~\ref{sec:scope}. Its largest eigenvalue is $D$ by the positive dimension vector. Apply the following tests in order, recording only the first failure.
\begin{enumerate}
\item Every eigenvalue is a $d$-number. Indeed $\lambda_V/\sigma(\lambda_V)=f_V/\sigma(f_V)$ is a unit by the induction formula of Section~\ref{sec:scope} applied to $\sigma$ and $\sigma^{-1}$. For an irreducible factor
$P(t)=t^n+a_1t^{n-1}+\cdots+a_n$
of the characteristic polynomial require
\[
                     a_n^j\mid a_j^n\qquad (1\le j<n).
\]
For a root $\lambda$ of $P$, the number $a_j/\lambda^j$ is an algebraic integer by the elementary symmetric functions. Take its norm.
\item If the adjoint subring is proper, Theorem~\ref{th:main} requires a match with the graded list.
\item If $D$ is rational, it is integral and the same theorem requires a match with the weakly integral list.
\item Close subsets of the basis under products and duality. Each proper subring must occur on the corresponding list of Section~\ref{sec:scope}. The comparisons in these three tests use based isomorphism.
\item Every irreducible factor of the characteristic polynomial must split in $K=\Q(D)$ by \cite[Proposition 5.19]{LI}. Here each failure is witnessed by incompatible degrees or two different quadratic fields.
\item For $\sigma\in\Gal(K/\Q)$ interpolate $q_\sigma(\lambda)=\lambda/\sigma(\lambda)$ at the distinct roots of the characteristic polynomial. These data are Galois equivariant since $K$ is abelian. Thus the interpolant of degree less than the number of roots is rational. The simultaneous induction unit acts by this scalar on each ordinary simple module. By semisimplicity its ordinary multiplication matrix is $q_\sigma(C)$. The unit row must consist of nonnegative integers.
\end{enumerate}
The resulting counts are
\begin{center}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
& Models & $d$-number & Grading & $D\in\Z$ & Subring & Field & Unit & Left\\\midrule
$M=1$ &40&70&10&9&0&0&13&0\\
$M=2$ &36&$1\,531$&161&108&55&58&124&10\\\bottomrule
\end{tabular}
\end{center}
For each tensor \sourcefile{verification/rank9/results/direct-census.tsv}{results/direct-census.tsv} records one witness. In the last test it gives the image of $D$ in the power basis and a nonintegral rational coordinate of the unit row. All $137$ values agree by three methods, spectral projectors in \sourcefile{verification/rank9/checks/bounded_again.py}{checks/bounded\_again.py}, the Chinese remainder theorem in \sourcefile{verification/rank9/checks/bounded_witness.py}{checks/bounded\_witness.py} and the simultaneous linear equations $q_\sigma(t)\sigma(t)=t$ modulo each distinct factor in \sourcefile{verification/rank9/checks/decisions.py}{checks/decisions.py}. On a quadratic factor the nontrivial automorphism sends $t$ to the sum of the roots minus $t$. In higher degree the minimal polynomial of $D$ is the only nonlinear factor in these witnesses.

Use the last index of $\mathrm{R9}\_2\_j$ to denote a tensor. Theorem~\ref{thm:r137} and Corollary~\ref{cor:137dual} exclude $137,1607,1976$. Lemma~\ref{lem:1975} below excludes $1975$ independently of the present count. Six commutative rings remain.

\paragraph{Five quadratic cases.}
For $j=156,180,516,1276,2024$ write $K=\Q(\sqrt m)$, let a prime denote its conjugation, and let $h$ be the least common multiple of the rational formal codegrees. The grading is trivial. By Section~\ref{sec:scope} both $d$ and the signed dimension character generate $K$. Conjugate to have $E\ge E'$ and choose the lifts with $e_i>0$. Then
\[
     e_i\in\mathcal O_K,\qquad 0<e_i\le d_i,\qquad |e_i'|\le d_i.
\]
Indeed, the signed multiplication matrices are bounded entrywise in absolute value by the ordinary ones. The values are one on lines and constant on the classes generated by duality and left and right multiplication by lines. For a representative, take $e_i=(a+b\sqrt m)/2$ in $\mathcal O_K$. The two bounds are equivalent, for positive $e_i$, to $|a|+|b|\sqrt m\le2d_i$.

Form the Cartesian product of these lists. In column I impose $E=\sum_i e_i^2\ge E'$, with both $E/h$ and $E/D$ integral by the dimensions of the induction labels. In II require that the values generate $K$. In III require $E/e_i$ integral by \cite{BPS}. In IV impose
\[
            e_i e_\ell\equiv\sum_u N_{i\ell}^u e_u
                                   \pmod {2\mathcal O_K}
\]
for every pair, since signed and ordinary multiplicities agree modulo two.
\begin{center}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$j$ & $m$ & $D$ & $h$ & Product & I & II & III & IV\\\midrule
156 & 5 & $105+45\sqrt5$ &60& $233\,275$ &79&72&43&0\\
180, 1276 &17& $136+32\sqrt{17}$ &24& $103\,818$ &0&0&0&0\\
516 &3& $72+36\sqrt3$ &36& $80\,190$ &285&266&164&1\\
2024 &11& $66+18\sqrt{11}$ &12& 13 &0&0&0&0\\\bottomrule
\end{tabular}
\end{center}
The counts in the second row apply to each tensor separately. The only surviving vector is $e=d$ for $516$. These computations use \sourcefile{verification/rank9/checks/signed_five.py}{checks/signed\_five.py} and, in an integral basis, \sourcefile{verification/rank9/checks/signed_basis.py}{checks/signed\_basis.py}.

\paragraph{A central copy of $\Rep(S_3)$ for $516$.}
We give the structural argument of \cite{Atlas9}. We can now work in a positive conjugate. Put $u=1+\sqrt3$, $v=2+\sqrt3$. The dimensions in order are
\[
             1,1,u,v,v,u,2,2v,2u.
\]
The codegrees are $D,D',D/2,D'/2,18,12,9,6,4$ by the characteristic polynomial of $C$. Thus $I(1)$ has just one simple of dimension one and one simple $A$ of dimension two. All others have dimension greater than four. Since the ring is commutative the multiplicities are one. Hence $A^*=A$ and $FA=1+g$ for the nontrivial line $g$.

Now $F(A^2)=2(1+g)$. Besides the unit, $A^2$ has just one further constituent over the unit, necessarily $A$. The remaining dimension gives a central line $z$ over $g$. Thus
\[
                 A^2=1+A+z,\qquad zA=A,\qquad z^2=1,
\]
the last two identities following by forgetting and uniqueness. The double braiding of $z$ with $A$ is a scalar $b$. By the hexagon identities its value on $A^2$ is $b^2$, hence $b=b^2$ since $A$ occurs in $A^2$. Balancing gives $\theta_z=1$. Also $\theta_A=1$ by induction. All twists in the generated subcategory are therefore trivial. It is symmetric by balancing and Tannakian by positivity \cite{DGNO}. Its fusion rules identify it with $\Rep(S_3)$.

Condense $B=1+z$, the regular algebra of $\Rep(C_2)$. Its image $1+g$ is connected, giving a fusion category $\mathcal E=\mathcal C_{FB}$ of modules. Multiplication by $g$ interchanges the pairs $(0,1),(2,5),(3,4)$ and fixes $6,7,8$. Each pair gives one simple free module. At a fixed simple the free module splits in two by adjunction, each summand having the original underlying simple. Dividing underlying dimensions by two gives $1,u,v$ each three times.

Inside the local $B$-modules in the center, $\Rep(S_3)$ gives $\Rep(C_3)$ by restriction to the kernel of the sign. By \cite[Theorem 3.20]{DMNO} this is a central subcategory of $\mathcal E$. The free image of $A$ splits into its two nontrivial lines. Under forgetting, this image is twice the unit of $\mathcal E$ since $FA=1+g$. Thus both lines forget to the unit. Their half-braidings give a faithful grading by the dual of $C_3$, since a trivial action would identify the central lines with the unit.

Each component has dimension $12+6\sqrt3$. If the counts at $1,u,v$ are $a,b,c$, comparison gives $a=c$ and $b+2c=3$. The neutral component contains the unit and so has dimensions $1,u,v$. No such ring occurs in rank three \cite{R3}.

\paragraph{A conductor obstruction for $920$.}
Here is a direct argument for this folded ring, also treated in \cite{Atlas9}. Reorder the basis as $(0,1,8,2,6,4,5,3,7)$, writing it now as $Y_0,\ldots,Y_8$. Multiplication by $X=Y_1$ is tridiagonal with adjacent entries one and diagonal $(0,1,1,1,1,1,1,1,2)$. The lifts in the signed order are self-dual since the simples are self-dual and their lifted dimensions are nonzero. Choose the sign of $X$ to give diagonal entry one at position one, then the successive signs to give adjacent entries one. Write $a_i$ for the signed diagonal.

The matrix of $Y_2=X^2-X-1$ has diagonal entries $2-a_i$ at $1\le i\le7$. The ordinary entries are one, so $a_i=1$. At the last position $z=a_8\in\{-2,0,2\}$ we require $z^2-z\le2$, leaving $0,2$. For $z=0$ the characteristic polynomial of $X$ is
\[
         t(t-2)(t+1)(t^3-3t^2+1)(t^3-3t^2+3).
\]
This is impossible. The recurrence $Y_{i+1}=XY_i-Y_i-Y_{i-1}$ for $1\le i\le7$ implies that the signed dimension field is generated by the value on $X$, yet $[K:\Q]=6$ by the ordinary Casimir polynomial. For $z=2$ the recurrence gives all the ordinary products. Hence the chosen lifts are closed under products, giving a spherical structure.

The characteristic polynomial of $C$ is $(t-9)(t^2-72t+324)P(t)$, where
\[
 P(t)=t^6-648t^5+34020t^4-653184t^3+5668704t^2-22674816t+34012224
\]
is irreducible and has root $D$. In particular the codegrees $f_\pm=36\pm18\sqrt3$ belong to $K$. Let $\eta$ be the quadratic character cut out by $\Q(\sqrt3)$, of conductor twelve. The spherical estimate of \cite[Lemma 6.19 and Theorem 6.20]{LI} with $(l,m)=(1,0)$ gives
\[
 \frac16\sum_V\bigl|\mathcal F_\eta(1/f_V)\bigr|^2\le\frac1{12}.
\]
The pair $f_\pm$ alone contributes
$\frac26(3|1/f_+-1/f_-|)^2=1/9$.
This contradiction excludes $920$ and completes the proof.
\end{proof}
\section{Deleting the last multiplicity}\label{sec:corank}
\begin{proposition}\label{prop:delete}
Let $\mathcal B\subset\mathcal C$ be a corank-one fusion subcategory of a complex fusion category, with exterior simple $X$ of irrational Perron dimension $d$. Put $N=\FPdim\mathcal B$. There is a fusion category with the same subcategory and the same rules except that $[X^2:X]$ is replaced by zero. In particular, in rank nine the only possible subrings are the three abelian group rings of order eight and the two rings of dimension twenty numbered 12 and 13 in \cite[Table 1]{R8}.
\end{proposition}

\begin{proof}
For $Y$ simple in $\mathcal B$, rigidity gives $YX=XY=d_Y X$, so $d_Y$ is integral. Also $X^*=X$ and $X^2=\sum d_Y Y+m X$. By \cite[Proposition 7.2]{R8}, $m=Nk$, and $\mathcal M=\operatorname{add}(X)$ is an invertible $\mathcal B$-bimodule with square the regular bimodule. The product followed by projection onto $\mathcal B$ gives the equivalence $P:\mathcal M\boxtimes_{\mathcal B}\mathcal M\longrightarrow\mathcal B$ by internal Hom evaluation, as in \cite[proof of Lemma 7.3]{R8}.

Use these bimodules and product equivalences for a $C_2$ extension. To check the triple obstruction of \cite[Theorem 1.3 and \S7]{ENOHomotopy}, compare $P\boxtimes1$ and $1\boxtimes P$ on the triple relative product, using the unit equivalences. Insert the $\mathcal B$-channel of the first two factors, reassociate in $\mathcal C$, and project to the $\mathcal B$-channel of the last two. This is a balanced bimodule transformation. Indeed the projections to the two summands $\mathcal C=\mathcal B\oplus\mathcal M$ are bimodule projections, and the balancing diagrams follow from the associator pentagon with a $\mathcal B$ input. The transformation is nonzero since its unit-to-unit component is a duality triangle, up to nonzero normalization. Both functors are equivalences, hence simple bimodule functors since the identity of the regular bimodule corresponds to the central unit. The transformation is an isomorphism. This gives the only nontrivial associativity comparison required at the third obstruction. The comparisons involving the neutral degree are the module constraints. The remaining obstruction is scalar in $H^4(C_2,\C^\times)=0$. The resulting graded category has the claimed rules by rigidity. In particular one need not assume that the restricted associator itself obeys the final pentagon.

Apply the graded counts already proved. For nonsquare $N$ this is W103--105 or W108--109. For square $N$ there is no survivor with a singleton over eight objects in the integral case of this grading. In particular the four trials over $N=36$ were checked, including I2-21.
\end{proof}

We use a positive conjugate for the rest of this section. This is the near-integral existence reduction in \cite[Lemma 4.1]{DongNear}, also used in \cite[\S7]{R8}. In the formulas below $k$ denotes $m/N$ locally, and $m=0$ is already covered by the graded results. We use
{\small
\[
 m=Nk,\quad \Delta=N^2 k^2+4N,\quad D=N+d^2=N(2+kd),\quad
 R=\sum_{Y\in\Irr\mathcal B} d_Y\nu_2(Y),\quad \nu=\nu_2(X)\in\{1,-1\}.
\]}
With $B$ the quadratic conjugate of the central vacuum, $z=(e_0-e_B)/\sqrt2$, the two scalar compressions on $z$ are
\begin{equation}\label{eq:nearcompress}
 \langle z,Sz\rangle=-k/\sqrt\Delta,\qquad
 \langle z,ST^2Sz\rangle=(2\nu-R k)/\sqrt\Delta.
\end{equation}
Indeed these are the differences of conjugates of $1/D$ and $(R+\nu d)/D$. For the second identity use the indicator formula at the vacuum, and symmetry and Galois transport on the two-label corner as in \cite[\S8]{R8}. For a column with restriction of $\mathcal B$-dimension $a$ and exterior multiplicity $b$ one has
\begin{equation}\label{eq:nearcolumn}
 (S(e_0+e_B))_i=a/N,\qquad (Sz)_i=(2b-ka)/\sqrt{2\Delta}.
\end{equation}
The induction row formula gives both identities, even if $\mathcal B$ is noncommutative.

\section{Eight invertible simples}\label{sec:eight}
\begin{theorem}\label{thm:8lines}
The near-group ring on a group $G$ of order eight occurs over $\C$ precisely as follows.
\[
\begin{array}{c|l}
 [X^2:X]&G\\\hline
 0 & C_8,\ C_4\times C_2,\ C_2^3\\
 2 & D_8,\ Q_8\\
 7 & C_8\\
 8 & C_8,\ C_4\times C_2
\end{array}
\]
\end{theorem}
The first three lines are in the weakly integral classification. The multiplicity-two entries are M30 and M31, and the multiplicity-seven entry is the affine group on nine points. For the last line see \cite[Proposition 6 and Table 2]{EvG} for the unitary models, with exact parameters checked in Section~\ref{sec:ngcert}. A different construction is given in \cite[\S5]{RW} for $C_8$ and $C_4\times C_2$. See also \cite[\S20.3]{R6} for explicit data for the second group.

\subsection{The small conductor}
Suppose the exterior dimension is irrational and $m>0$. Proposition~\ref{prop:delete} applies, and the singleton action trivializes the pointed associator. Hence $R=|G[2]|$. Put $2k^2+1=f y^2$ with $f$ squarefree. The quadratic conductor is $c=8f$. By \cite[Lemma 6.19 and Theorem 6.20]{LI} on $2S+ST^2S$,
\begin{equation}\label{eq:8cond}
             c((2+R)k-2\nu)^2\le4\Delta=128(2k^2+1).
\end{equation}
For $k=1$ this excludes $R=8$. For $k=2$ we have $f=1$, for $k=3$ the inequality fails at $f=19$, and for $k\ge4$ the upper bound $128(2k^2+1)/(4k-2)^2$ on $c$ is strictly less than $24$. Thus besides the stated possibilities at $k=1$, squarefreeness and reduction modulo eight give
\[
                k\ge2,\qquad y^2=2k^2+1,\qquad k\ \text{even}.
\]
The scalar inequality alone leaves an infinite Pell family for $C_8$.

\subsection{Quantization of the local projection}
Write $S=WV$ for the dyadic and odd Weyl factors, $T=T_2T_{\rm odd}$, and let $P$ project onto $T_2=1$. We use the canonical lift of the center, with no scalar anomaly. The vector $z$ has dyadic diagonal character of conductor eight and is of trivial odd diagonal type. Write $E_j$ for the orthogonal projection onto the kernel invariants at level $2^j$ of the dyadic factor. Put $A=PWz$. Lemma~6.19 of \cite{LI} gives
\begin{equation}\label{eq:8level}
       \|A\|^2=\|E_3 z\|^2/8,\qquad E_3 A=A .
\end{equation}
The equality $E_3A=A$ follows also from $[W]=[W]E_3$ and commutation with $E_3$, since the diagonal type is preserved up to inversion. The second rotation is supported on $E_4-E_3$ on these fixed spaces with norm at most $1/\sqrt2$. Its scalar in \eqref{eq:nearcompress} is nonzero, so $\|A\|^2<1/8$.

Now $V$ fixes $e_0+e_B$. Its transform by $S$ has only dyadic twists, by \eqref{eq:nearcolumn} and the indicator formula on each line. Indeed for a line of order $t$ the $t$th indicator is one, forcing $t$th-root twists on its induction by positivity. Thus upper and lower odd unipotents fix the sum. Consequently $W(e_0+e_B)=S(e_0+e_B)$. We claim
\[
 W_{i0}+W_{iB}=a_i/8,\qquad
 W_{i0}-W_{iB}=\sqrt2\,j_i/8,\qquad j_i\in\Z .
\]
For the integrality assertion, Galois acts on the second column difference by the quadratic character, by the local Galois formula \cite[Lemma 2.6 and its proof]{LI} for the canonical lift. Its rational coefficient is integral away from two. The entries of $W$ have dyadic valuation at least $-4$ by \cite[Theorem 3.2]{LI}, since $v_2(D)=4$. More precisely
\[
     \sqrt2 j_i/8=2W_{i0}-a_i/8
\]
has valuation at least $-3$. Thus the rational $j_i$ are integral at two (their valuations are integers at least $-1/2$) and hence are integers. For a purely exterior label $a_i=0$, use $v_2(d)=3/2$, so that the defect $-v_2(S_{0i})$ is at most $5/2$. This gives $v_2(W_{i0})\ge-5/2$ and $j_i$ even. Symmetry gives $j_B=-j_0$.

The coordinates of $8A$ on $P$ are $j_i$. Since $VA=PSz$, \eqref{eq:nearcolumn} shows that
\[
               \sum_{T_2(i)=1} j_i^2
                 =\frac1{y^2}\sum_{T_2(i)=1}(2b_i-ka_i)^2.
\]
The sum is positive by the first scalar of \eqref{eq:nearcompress}, divisible by four since $y$ is odd, and strictly below eight. It equals four. Moreover $j_0$ is even. In fact the vacuum coordinate of $8VA$ reads
\[
        -k/y=(2V_{00}-1)j_0+\sum_{i\ne0,B;\ T_2(i)=1}V_{0i}j_i .
\]
The row $V_{0i}$ is rational and $2$-integral since the odd diagonal fixes the vacuum. The sum on the right is even locally. On the purely exterior part this follows from evenness of $j_i$. Elsewhere use a dyadic diagonal element acting nontrivially on $\sqrt2$. It permutes the $a_i>0$ positions without signs, since it fixes the nonnegative vector $S(e_0+e_B)$ (equivalently, apply the Galois formula to its rational entries). It negates the $j$ vector and sends the vacuum to $B$. Thus along a cycle with nonzero $j_i$ the entries alternate and the cycle has even length. The $V_{0i}$ alternate there as well since $V$ commutes with this element and $V_{Bi}=-V_{0i}$ off the vacuum pair. Thus $V_{0i}j_i$ is constant along each such cycle. As $k/y$ is even locally and $2V_{00}-1$ is a dyadic unit, this proves $2\mid j_0$. Two opposite even entries with squared sum at most four must vanish. Consequently
\[
     \langle A,z\rangle=0,\qquad \|A\|=1/4,\qquad \|E_3z\|=1/\sqrt2.
\]

\subsection{An off-diagonal bound at the odd primes}
Both $A$ and $E_3z$ are fixed by the odd upper unipotents and have trivial odd diagonal type. On this space the compression of $V$ is self-adjoint with spectrum in $[-1/3,1]$. Indeed on each odd factor it is $((p+1)E_0-E_1)/p$ by \cite[(6.17)]{LI}, now with the projections for that factor, and the factors commute. An off-diagonal matrix entry between orthonormal vectors therefore has absolute value at most $2/3$, by subtracting $1/3$ times the identity. By \eqref{eq:8level}, $A$ and $E_3z$ are orthogonal. Apply the bound to their normalizations to get
\[
       \frac{k}{y}
       =\frac{|\langle z,Sz\rangle|}{\|A\|\,\|E_3z\|}
       \le\frac23 .
\]
This forces $k=2,y=3$. Equality means the two diagonal entries on the unit vectors are $1/3$, since the shifted operator has norm at most $2/3$.

For $R\ge4$, the second scalar in \eqref{eq:nearcompress} has magnitude at least $1/(2\sqrt2)$. Its dyadic support and norm give the upper bound $\|(1-E_3)z\|^2/\sqrt2=1/(2\sqrt2)$. At equality the odd compression of the second rotation is isometric on $(1-E_3)z$. This is exactly the odd compression of $V$ by the unit formula of \cite[Lemma 6.19]{LI}, since the odd diagonal character is trivial. The only eigenvalue of absolute value one is $1$. We obtain
\[
             2V_{00}-1=\langle z,Vz\rangle
                  =\tfrac12\cdot\tfrac13+\tfrac12=\tfrac23 ,
\]
which gives $V_{00}=5/6$, contrary to dyadic integrality.

\subsection{The cyclic case at multiplicity sixteen}
Here $D=144+96\sqrt2$. As in Section~\ref{sec:r137}, the ratios $1+t/s$ of the vacuum rows shifted by one are $0,2,4\pm2\sqrt2,18\pm12\sqrt2$. Indeed $s=a/16+(b-a)\sqrt2/24$, $t$ is its conjugate, and $b$ is paired with $2a-b$ for $a>0$. The positive sign in that pairing follows from $s+t=a/8$. For a column with shifted ratio $4\pm2\sqrt2$ we would have $b=a/4$ or $7a/4$, hence $4\mid a$. Orthogonality of group character rows, or adjunction, gives $\sum v_i v_j=8\delta_{ij}+1$ on line coordinates. A column of mass at least four is supported on at least two distinct lines and uses multiplicity one on each. Indeed its diagonal Gram bound is nine on a single line and the mixed bound is one. For a line of order $t_0$ each $t_0$th root occurs in its induction with dimension $D/t_0$ by the indicator formula and Fourier inversion, since the indicators of powers below $t_0$ vanish. In particular the constant term in the basis $1,d$ is $16/t_0$. An exceptional column cannot contain a generator of order eight. It would have to contain all four elements of the even subgroup, including the unit. But $I(1)$ has constant terms only one and two. Thus there are no exceptional columns.

The integral central subcategory consists of lifts of lines, as follows by the inner product argument of Lemma~\ref{lem:137lines}. Its size $L$ is even, since $N_{BB}^B=L/2$ by the expansion in \eqref{eq:137nb}, unchanged since $s+t=a/8$. The involution $h$ therefore lifts. For completeness the nontrivial group characters $\chi$ have codegree eight and induction labels of dimension $D/8=2+2d$ with restriction $1+g_\chi+2X$. The vacuum and its conjugate have restrictions $1$ and $1+2X$. All $g_\chi\ne1$ are distinct by the Gram matrix. By symmetry of $S$, $\psi(g_\chi)=\chi(g_\psi)$, so the map, extended at the identity, is a group isomorphism. The character for $h$ has order two and takes value one at $h$. The central lift fixes the label for $h$, because its translate again contains the unit and $h$. Its monodromy with this label is the character value one, so balancing gives twist one. It generates a central $\operatorname{Rep}(C_2)$ mapping faithfully to the two lines in the category. Central de-equivariantization now gives four cyclic lines and two objects of dimension $d/2=4+3\sqrt2$ from the split fixed object. The two objects have equal dimension by the dual action on the two summands. If the line action on them were trivial, the cyclic fixation theorem \cite[Theorem 3.9]{R7} would give weak integrality. Otherwise the two classes are interchanged, and \cite[Theorem 17.2]{R6} excludes this dimension with cyclic line group. Indeed the dimension equation requires a coefficient sum of eight, whereas the cyclic self-dual sums there are two and four and no cyclic dual pair occurs. This finishes the proof of Theorem~\ref{thm:8lines}. \hfill$\square$

\section{Completing corank one}\label{sec:corankend}
\begin{theorem}\label{th:corank}
In rank nine every corank-one extension with irrational global Perron dimension is one of the two multiplicity-eight rings in Theorem~\ref{thm:8lines}.
\end{theorem}
\begin{proof}
The two remaining subrings in Proposition~\ref{prop:delete} have dimension twenty. Write $1,g,U,V$ for the dihedral subring, with $U,V$ of dimension two, and $t$ for a line in the other half with $t^2=1$ or $g$. They are commutative rings. The remaining simples are $gt,tU,tV$. The indicators on the lines are one when self-dual, since the exterior singleton trivializes their associator. We have $\nu_2(U)=\nu_2(V)=1$ and $\nu_2(tU)=\nu_2(tV)$. Indeed if $Y$ has a nondegenerate self-duality of sign $\epsilon$, the self-duality on $AYA^*$ obtained using the pivotal map of $A$ has the same sign. On an opposite-sign simple the induced form on its multiplicity space is alternating, hence the multiplicity is even. Use $U^2=1+g+V$ and its counterpart, then $U(tU)U=3tU+tV$. If $t^2=1$, use also $UtU=t+gt+tV$, giving $R=12$.

In the other case this leaves $R=2$ or $10$. Apply Proposition~\ref{prop:delete} and use the second-rotation test on W109. The positive structures of the two categories agree on $\mathcal B$ by uniqueness there. In the notation of Section~\ref{sec:weak}, $E_0$ is the sum of the unit and the central grading sign over the unit. Its two second indicators agree on every neutral object, since the sign crossing there is trivial. Thus $B^{(2)}_{00}=4R$, since $w_0$ and the neutral part of $Y_0$ in Section~\ref{sec:induction} are twice the dimension and indicator vectors respectively. Before the joint test, the three choices for this entry with repetitions are $24,24,40$ by \sourcefile{verification/rank9/checks/corank.py}{checks/corank.py}. Only $40$ can occur. In particular both rings have $R\ge10$.

Now $\Delta=80(5k^2+1)$. For odd $k$ the quadratic conductor is divisible by $40$, since $5k^2+1\equiv6\bmod8$. The bound $40(12k-2)^2\le4\Delta$ from $2S+ST^2S$ fails already at $k=1$ and thereafter. For even $k$ the conductor is odd and divisible by five. Applied to $ST^2S$ alone, \cite[Theorem 6.20]{LI} gives $5(10k-2)^2\le\Delta$, false for $k\ge4$. At $k=2$ the conductor is $105$ and the same test with $105$ in place of five fails. This proves the assertion.
\end{proof}

Together these arguments give the entire rank-nine list of rings with a proper rank-eight fusion subring. When the exterior dimension is rational the integral extensions are M30, M31, L478, M20, G18 and L163 by inspection of the full tensors. In the strictly weakly integral case the five extensions are W103--105, W108 and W109. All thirteen incidences are checked directly by testing the eight possible omitted simples in each catalogue row, in \sourcefile{verification/rank9/checks/summary.py}{checks/summary.py}.
\section{The fixed-object obstruction at six lines}\label{sec:sixfixed}
\begin{theorem}\label{thm:sixfixed}
If $D$ is irrational, neither five nor seven lines can occur in rank nine. With six lines the group must be cyclic and act transitively on the three other simples.
\end{theorem}

\begin{proof}
At five and seven the prime cyclic group fixes each nonline so \cite[Theorem 3.9]{R7} applies. Suppose there are six lines $G$, with $h$ of order three and $t$ of order two. If the action is transitive then the commuting right action is also transitive by duality. Any element fixing one point fixes its entire right orbit. The stabilizer of order two is therefore normal, forcing $G=C_6$. Suppose it is not transitive. In the case of a pair and a singleton the right action has the same orbits since it cannot move the unique left fixed point. All nonlines are fixed on both sides by $H=\langle h\rangle$.

\paragraph{The induction conventions.}
We recall the method in \cite[\S\S21,23]{R8} to keep the argument valid before spherical descent. In the sphericalization write $w_g$ for induction of the positive lift of a line, $P$ for the ordinary Perron label and $J$ for the central negative lift. On either character sector give a label $V$ the weight $2S_{P,V}=\FPdim(FV)/D$. The overlap of $w_1,w_g$ in each sector is the number of simples fixed by left $g$, and $\|w_g\|^2$ there is the number fixed by conjugation by $g$. For central lines in the ring, the overlap of $w_g,w_l$ counts the fixed points of $gl^{-1}$. Indeed projection onto a sector before the $S$ transform corresponds to $(1\pm J)/2$ after it. In the inner products the second term is zero by the signs of dimensions of the lifted simples, and the first is the ordinary adjunction calculation doubled. All twists on $w_g$ have order dividing $|g|$, each allowed root having total weight $1/|g|$ in either sector. This follows from the indicator formula at $P$ and $JP$ as in \cite[proof of Lemma 21.1]{R8}. Indeed \cite[Lemma 3.8 and proof of Theorem 3.9]{R7} applied upstairs gives the twist weights at $P$, and all corresponding moments vanish at $JP$, since the latter forgets to no positive lift of a line. Every line here fixes a simple. The dimension orbit of either order misses $w_g$ for $g\ne1$ as in \cite[\S23]{R8}. No negative line lifts occur in $Fw_1$.

For a one-dimensional module extending a line character by zero, its induction weight is $1/6$, by evaluating $FP$ on it. More generally the two-dimensional standard representation of $S_3$ extended by zero has weight $1/3$. Here $FP$ denotes forgetting the object $P$, which contains exactly the unit among lifted lines. The same evaluations work in both orders. Choose the positive-dimensional lifts of the nonlines. Multiplication by a positive line then has the same permutation in both orders. The line idempotents corresponding to representations absent from the exterior kill the exterior on both sides, proving the extensions by zero. The other character spaces used below come from decomposing into line types. The trivial type with all nonlines fixed has dimension four and at least two scalar dimension characters, hence is commutative. With an exchanged pair the trivial type has dimension three, the sign type dimension two. On the latter, the fixed nonline evaluates to zero and the pair to two opposite numbers $z,-z$, with distinct choices of $z$ on the two rows.

\paragraph{The nonabelian case.}
For $G=S_3$ we have $\|w_h\|^2=6$ and $(w_1,w_h)=3$ in either sector. The standard label $M$ occurs twice in $w_1$. It cannot occur in $w_h$ since it would use up the twist-one weight and supply overlap only two. If there is an exchanged pair, only three scalar labels can still contribute after removing the dimension orbit. The two other twists require two squares, so three distinct labels must each contribute once. In particular both sign labels do. The standard summand accounts for four dimensions of the algebra, and the three and two remaining positions of trivial and sign type respectively are scalar. They also contain $h^{-1}$ by conjugacy. By symmetry of the induction matrix their evaluations on $FM$ must vanish, since evaluation of their restrictions at the standard representation gives $2-1-1=0$. There is no transposition in $FM$, since its overlap would already exceed one. The absence of three-cycles and the multiplicity two of the unit in $FM$ were just proved by the overlap and weight calculations. Thus the two evaluations are $2+uz$ for one fixed integer $u$ and two distinct $z$, impossible.

If all nonlines are fixed, the commutator of left and right stabilizer actions on each of them is a bicharacter of $S_3$, trivial on $H$. To see that every nonline dimension is divisible by three, normalize the cyclic actions to make the simple a bimodule over $\sum_{l\in H}l$, and take its dimension in the bimodule category, as in \cite[\S21]{R8}. The ordinary sign label now extends by zero. If its restriction contains $h$ with multiplicity $u$, conjugacy and reduction of the dimension give
\[
              1+2u\equiv D/6\equiv1\pmod3.
\]
The three transpositions contribute a multiple of three and all nonline dimensions are multiples of three. Thus $u=0$ by the norm. There are at most two scalar labels left, and overlap three costs at least five squares, besides the two other twists. This is impossible.

\paragraph{Cyclic group with an exchanged pair.}
All fixed is again covered by \cite[Theorem 3.9]{R7}. Write $T$ for the fixed nonline and $X,X'$ for the exchanged pair, with respective dimensions $e,d,d$ (here $e$ denotes a Perron dimension). All six lines commute with the basis, on both orders. Write $n_{i,l}$ for the multiplicity of $l$ on forgetting the induction label of a row $i$ and $\delta_i$ for its character on $G$. In either sector
\[
 H_{u,l}=\sum_i\delta_i(u)n_{i,l}=H_{l,u},\qquad
 \|(w_h)_{\theta=1}\|^2=(9+2\Re H_{h,h})/3 .
\]
Here are details about the moment used at order three. In this paragraph $T$ denotes the twist operator. Write $P_\pm=S^{-1}(1\pm J)S/2$ for the sector projections. Use the bilinear transpose and $Sw_u=\sum_i\delta_i(u)e_{A_i}$ over both sectors. The signed difference of the sector sums in $H_{u,l}$ is $(Sw_u)^t Jw_l=0$, since $Sw_u$ is supported on $w_1$. Thus each is $w_u^t S w_l/2$, symmetric in the two arguments.

Both $Sw_l$ and $S^{-1}w_l$ are twist-fixed. Applying $STS=T^{-1}ST^{-1}$ to $S^{-1}w_l$ gives $STw_l=T^{-1}w_l$. In particular $Tw_l=S^{-1}T^{-1}w_l$. Hence, with Hermitian product linear in the second variable,
\[
   \langle P_\pm w_u,Tw_l\rangle
       =\tfrac12\langle (1\pm J)Sw_u,T^{-1}w_l\rangle
       =\overline{H_{u,l}} .
\]
The $J$-term vanishes by the same disjointness and the other term is supported on twist one on its first side. For $u=l=h$, taking real parts on the three cube roots gives the second identity. For mixed $u,l$ of order three use the corresponding Gram entry in place of nine.

There are four rows nontrivial on $H$, extended by zero, and two sign rows trivial on $H$, negative at $t$. The overlap of $w_1$ with $w_t$ or $w_{th}$ is one. The unique contributing row at $t$ is self-dual and hence trivial on $H$. Thus $H_{h,t}=1$, so exactly one of the three contributions at $h$ is negative on $t$. At most one contribution at $h$ can come from the four extended rows, since two use up the weight with insufficient overlap. If there were none, two contributions would have trivial line type. Only one such label is available beyond the dimension orbit. It is self-dual and would contribute two over both $h$ and $h^{-1}$, violating $(w_h,w_{h^{-1}})=3$. Therefore there is precisely one extended contribution. It is positive on $t$, since otherwise $H_{th,h}=2-\delta_i(h)$ would have modulus greater than one whereas $H_{h,th}$ is a root of unity. Consequently the three contributions are one extended row, one sign row and one row $R$ of trivial line type. This forces dimension degree two in both orders. The row $R$ is rational. Moreover $H_{h,th}$ is a primitive cube root, so the unique row over $th$ is extended.

\paragraph{Residue at three.}
Both $e,d$ vanish in residue at every prime over three. Indeed $D/6$ is integral by the extended rows, so it suffices to show this for one. If the left-right commutator on $H$ is trivial at any nonline, the bimodule argument above applies. Otherwise the coefficient of each nonline in $XX^*$ is divisible by three by the determinant argument of \cite[Lemma 6.1(2)]{R8}, and the line part has dimension three. This proves the claim.

If the row over $t$ were trivial on all lines, then $H_{t,th}=H_{th,t}=1$. The row over $th$ would therefore coincide with that over $h$, since its values at $t,h$ agree. The four extended rows would have line counts $3,3,1,1$ including the unit, by duality and the overlap counts. This contradicts their common dimension $D/6$ in residue at three. Thus the unique row over $t$ is a sign row and the four extended rows each have two lines. In particular $D/6\equiv2$ in residue.

In either sector the sign row over $t$ is rational by Galois symmetry, since $t$ is an involution with unique overlap. Indeed $Sw_t$ is rational, and modular Galois symmetry gives $\rho(D(a))^{-1}w_t=w_t$ for every unit $a$ at the level. The induction positions have positive permutation signs. Hence both sign rows are rational and \cite[Proposition 5.19]{LI} gives a positive conjugate. Work in that category. The two sign values on $X$ are now real, so $X$ is self-dual (otherwise the sign values would be purely imaginary and the two distinct sign rows would both vanish there). Their equation has the form $z^2=3+u z$ for $u\in\Z$ by evaluating $X^2$. Thus the two roots have absolute values one and three, giving codegrees eight and twenty-four. The sign row over $h$ is the same as over $h^{-1}$. Since $D/8$ vanishes in residue at three, its line count must be three, so the codegree-eight label contains $h,h^{-1}$ and the other contains $t$.

\paragraph{One extra column.}
Write $f$ for the codegree of $R$, with values $x,x,y$ on $X,X',T$. Since $\Re H_{h,h}=3/2$, the twist-one squared norm is four. The three known labels already use three squares. The last label has normalized dimension
\[
                 s=1/3-1/6-1/8-1/f=1/24-1/f>0 .
\]
It contains $h$ once. The twist-one overlap of $w_h,w_{h^{-1}}$ is
\[
        (3+2\Re H_{h,h^{-1}})/3=2
\]
by the same moment calculation. The two order-six generators have their twist-one weights exhausted. In the overlap two just computed, the sign label and $R$ use one each. Hence the extra label cannot contain $h^{-1}$, and of course it misses the unit. The only further possible line is $t$, at most once since $(w_h,w_t)=1$. Evaluating the extended character of order three on this label gives a unit, either a primitive cube root or its sum with one. The corresponding central eigenvalue therefore gives $1/(6s)\in\Z$, that is $f-24\mid96$.

The difference of the two pair coefficients in $X^2$ is $u=\pm2$. By the determinant argument the left-right commutator for $X$ on $H$ must be trivial. Thus $d/3$ is integral. Since $D/6\equiv2$ we obtain $v_3(e)=1/2$ from $e^2=D-6-2d^2$, with $v_3(3)=1$. Orthogonality $6+2dx+ey=0$ now gives $3\mid y$. The value $y=0$ would give $|x|<3$ and $f<24$. For $f=6+2x^2+y^2\le120$ the only possible positive multiples for $|y|$ are three, six and nine. None has $f-24$ a positive divisor of $96$ (subtract $6+y^2$ from $24+r$ for the twelve divisors $r$ and test for twice a square). \end{proof}
\section{Transitive action at six lines}\label{sec:six}
\begin{theorem}\label{thm:six}
At irrational global dimension there are exactly two rings with six lines. They are C1 and $\mathrm{R9}\_2\_1848$ in the lists.
\end{theorem}
\begin{proof}
Write $h,t$ for lines of orders two and three respectively, reassigning the letters from the previous section. With a self-dual base point $X$ (duality acts on three objects), the orbit consists of $X_i=t^i X$, $0\le i<3$, and $Xt=t^\epsilon X$, $\epsilon=\pm1$. Their common dimension $d$ satisfies $d^2=2+md$ with $m>0$. Take a positive conjugate by \cite[Lemma 3.4]{R6}. The commutator on $\langle h\rangle$ is nondegenerate by \cite[Lemma 6.1(1)]{R8}. Its second part gives
\[
    X^2=1+h+2\sum_{j=0}^2 a_j X_j,\quad k=\sum a_j,\quad
    d=k+\sqrt{k^2+2},\qquad D=3dL,\quad L=2\sqrt{k^2+2}.
\]
If $\epsilon=-1$ all $a_j$ are equal since $X^2$ commutes with $t$. If $\epsilon=1$ we have $a_1=a_2$ by duality. Write $s=\sum_i\nu_2(X_i)$. For $\epsilon=1$ only $X$ is self-dual, so $s=\pm1$. For $\epsilon=-1$ all three are self-dual, giving $s\in\{\pm1,\pm3\}$. The involution $h$ has positive indicator by fixation, while $t,t^{-1},th,t^{-1}h$ are not self-dual.

For the conductor $c$ of $\Q(d)$ the two scalars of \eqref{eq:nearcompress} are now $-k/(3L)$ and $2(s-k)/(3L)$, by taking the differences of the conjugates of $1/D$ and $(2+sd)/D$. Since $k^2+2$ is $2\bmod4$ or $3\bmod4$, the conductor $c$ is even. Using the larger absolute scalar combination with coefficients $(2,\pm1)$, \cite[Theorem 6.20]{LI} gives
\begin{equation}\label{eq:sixc}
                 c(k+|s-k|)^2\le36(k^2+2).
\end{equation}
At $c=8$ put $k^2+2=2u^2$ with $u$ odd and $k$ even. Here $v_2(D)=2$. In the local notation of Section~\ref{sec:eight}, the difference $W_{i0}-W_{iB}$ belongs to $(\sqrt2/4)\Z$, by the same Galois and defect argument. Indeed each entry has valuation at least $-2$ and their difference is $\sqrt2$ times a rational number integral away from two. Its rational coefficient therefore has integral valuation at least $-2$. Thus $4PWz$ has integral coordinates and squared norm at most two by \cite[Lemma 6.19]{LI}. If $a_i',b_i'$ are the total line and nonline multiplicities on a central column, we have
\[
         (4Sz)_i=\frac{2b_i'-ka_i'}{3u}.
\]
Since $V$ is unitary and commutes with $P$, the squared norm of $4PWz$ equals that of $4PSz$. In the latter sum of squares each denominator is odd and each numerator is divisible by four. It is nonzero by the first scalar, a contradiction.

For $c>8$ we have $c\ge12$. Already $12(2k-3)^2>36(k^2+2)$ for $k\ge12$. Factoring $k^2+2$ for $1\le k\le11$ in \eqref{eq:sixc}, with $3\mid k$ if $\epsilon=-1$, gives the following table. The file \sourcefile{verification/rank9/checks/large_groups.py}{checks/large\_groups.py} also checks this and the divisor test of Theorem~\ref{thm:sixfixed}.
\[
\begin{array}{c|cccc}
 k&1&2&3&5\\\hline
 c&12&24&44&12\\
 \epsilon&1&1&-1&1\\
 s&\pm1&1&3&1 .
\end{array}
\]
In the noncommutative case $a_j=1$ for every $j$, which gives the unitary isotropic order-three orbifold described in Section~\ref{sec:ngcert}.

For the commutative case, put $l=a_0-a_1=k-3a_1$. If $l=k$, the ring is a product over a rank-three near-group ring, hence $k=1$ by \cite[Theorem 1.1]{R3}. This gives the even $E_6$ category times $\mathrm{Vec}_{C_3}$. Otherwise the possibilities are $(k,l)=(2,-1),(5,2),(5,-1)$. On a nontrivial character of $\langle t\rangle$ trivial at $h$, the values on $X$ solve $x^2=2+2lx$ and the codegrees are $3(2+x^2)$. By \cite[Proposition 5.19]{LI} they belong to $\Q(d)$, leaving only $(5,-1)$. In this case the scalar bound for $2S+ST^2S$ is attained, $s=1$. But on the two rows of this fixed line type the Fourier difference for the same combination is
\[
    2\cdot\frac{-l}{3L_l}+\frac{2(s-l)}{3L_l}
      =\frac{2}{L_l}\ne0,\qquad L_l=2\sqrt{l^2+2}.
\]
Indeed $X$ is the only self-dual nonline and $h$ acts trivially. A lift of the quadratic automorphism can be chosen to fix the third roots of unity, and it exchanges the two values of $x$. The contribution of the dimension orbit alone uses the entire squared norm in \cite[Theorem 6.20]{LI}. This excludes the last case.
\end{proof}

\subsection{The result for at least five lines}
We can now remove this entire range from the remaining classification. Here are the counts from the preceding arguments, using the catalogue identifiers of Section~\ref{sec:models}. The last column counts rings admitting a proper subcategory of rank eight.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}crrrrrrr@{}}\toprule
Lines & I & W & Q & A & Total & Noncomm. & Rank-eight subring\\\midrule
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
6 & 3 & 2 & 1 & 1 & 7 & 3 & 1\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
8 & 3 & 3 & 0 & 2 & 8 & 2 & 8\\
9 & 2 & 0 & 0 & 0 & 2 & 0 & 0\\\midrule
All & 8 & 5 & 1 & 3 & 17 & 5 & 9\\\bottomrule
\end{tabular}
\end{center}
At six lines the integral entries are I3-3, L476 and M20. The strictly weakly integral ones are W17 and W18. The remaining two were identified in Theorem~\ref{thm:six}. At eight lines the integral entries are M30, M31 and L478, the strictly weakly integral ones W103--W105, and the other two NG8 and NG42. All eight have a rank-eight subring, the pointed one. At six lines M20 alone has such a subring. Thus the condition of having at least five lines and the corank-one condition give overlapping classifications. Together they cover $17+13-9=21$ rings.
\subsection{Exact near-group parameters and the orbifold}\label{sec:ngcert}
We record exact checks of the three near-group systems used here. For an abelian group $G$ of order $n$, one solution of \cite[Corollary 5, (3.2)--(3.4)]{EvG} produces a unitary near-group category of multiplicity $n$ by \cite[Proposition 1]{EvG}. For $n=8$ the systems are from \cite[Table 2]{EvG}. For $n=18$ we started from the phases of \cite[Table 3.1, $J_{18}^1,J_{18}^2$]{Bud}. We give algebraic certificates so that the equations can be checked without rounded phases or a completeness assertion about solutions.

In both calculations let $\delta=(n+\sqrt{n^2+4n})/2$, use the coordinatewise standard pairing $\langle x,y\rangle=\exp(2\pi\mathrm i\sum_j x_jy_j/n_j)$ on $\prod C_{n_j}$, and set
\[
 a(x)=\exp(-\pi\mathrm i\textstyle\sum_j x_j^2/n_j),
 \qquad b(0)=-1/\delta,\qquad a(x)b(-x)=\overline{b(x)} .
\]
For $C_8$ and $C_4\times C_2$, use $c=\exp(\pi\mathrm i/12)$ and $\exp(5\pi\mathrm i/6)$ respectively. The exact rows of \sourcefile{verification/rank9/checks/ng8.py}{checks/ng8.py} use $\zeta_{96}$ and one real square root. The program also checks the order-two line in the image of doubling used in Section~\ref{sec:lifts}.

For $C_{18}$ put $z=\exp(2\pi\mathrm i/72)$, $c=z^3$, $u=\sqrt{11}$ and
\[
 p=(u-3)\sqrt2/2,\qquad q=(-13+9\sqrt3+3u-3u\sqrt3)/2.
\]
Take the root $r\in(0,2)$ of $r^2-pr+q=0$ and let $s=-\sqrt{4-r^2}$. The root is specified uniquely since $q<0<4-2p+q$. Write
\[
 v=(1,z+z^{-1},\ldots,z^{11}+z^{-11}),\qquad w=(v,uv).
\]
For $1\le j\le8$ the four integral rows at $j$ in \sourcefile{verification/rank9/input/ng18.json}{input/ng18.json}, applied to $w/6$, give $A_j,B_j,C_j,D_j$. Set
\[
 \sqrt{18}\,b(j)=\tfrac12 z^{j^2}
       \big(A_j+rB_j+\mathrm i s(C_j+rD_j)\big),\qquad
 \sqrt{18}\,b(9)=z^9 .
\]
In particular $(A_6,B_6,C_6,D_6)=(0,1,1,0)$. To check the equations in \sourcefile{verification/rank9/checks/ng18.py}{checks/ng18.py}, reduce by
\[
 z^{24}-z^{12}+1,\quad u^2-11,\quad r^2-pr+q,\quad s^2+r^2-4
\]
using $\sqrt2=z^9+z^{-9}$ and $\sqrt3=z^6+z^{-6}$. Complex conjugation fixes $u,r,s$ and sends $z$ to $z^{-1}$. The reductions, including the cubic equations for every pair in $C_{18}^2$, are identities in the resulting rational algebra. No assertion about irreducibility of the successive quadratics is needed.

Finally $H=\{0,6,12\}$ has $H^\perp=3C_{18}\supset H$, and $a|_H=1$. In \cite[Theorem 12.5]{IzOrb} one can take $g_a=0$. The orbifold has group of lines $C_{18}/H$ and nonlines indexed by $C_{18}/H^\perp$. With $g$ generating the first quotient its rules are
\[
 g^6=1,\quad g^3X=X,\quad Xg=g^{-1}X,\quad
 X^2=1+g^3+2(X+gX+g^2X).
\]
The coefficient two is $|H^\perp/H|$. In the order $1,g,\ldots,g^5,X,gX,g^2X$ the permutation $(0,1,4,8,3,2,5,7,6)$ carries the tensor to \texttt{R9\_2\_1848}, as in \cite{Atlas9}. This proves the existence used in Theorem~\ref{thm:six}.
\unitpart{Four invertible objects}{Four invertible objects}{The principal distinctions are the left and right orbits and the commutators of the stabilizer actions. The open cases have two moving pairs and one fully fixed nonline.}
\section{Four lines and a regular orbit}\label{sec:fourregular}
\begin{lemma}[Descent on an averaged summand]\label{lem:avg3}
Let $G$ be the line group, suppose that the averages from the left and the right agree, and suppose the action by left translation on all simples has three orbits. If $D$ is irrational and quadratic, there is a positive conjugate.
\end{lemma}
\begin{proof}
On both orders the averaging idempotent cuts out a three-dimensional summand. On the signed order this follows since translation by positive lifts preserves the signs. It contains the signed dimension orbit, whose field contains $K=\Q(D)$ by \cite[Proposition 5.19]{LI}. Thus it consists of the two dimension characters and a rational character of codegree $f$.

Apply the proof of that proposition just on this summand. For the forgotten Perron label $P$ of the ordinary order in the sphericalization the sum of its coefficients on positive lines is one and it has no negative lines. Thus the unit coefficient of its product with the average is $1/|G|$. Its value in the signed dimension character is $E/D$ for signed global dimension $E$, and its value $b$ at the rational character is a positive rational algebraic integer, hence at least one. These facts use \cite[Lemmas 2.1 and 3.8]{R7} in the sphericalization. The two unit coefficients, before and after insertion of $P$, give
\[
  \Tr_K(1/E)+1/f=1/|G|=\Tr_K(1/D)+b/f .
\]
The degree-two trace criterion of the same proposition gives the result. This argument places no rationality condition on codegrees outside the summand.
\end{proof}

\begin{theorem}\label{thm:fourreg}
In rank nine with four lines, a regular orbit outside them and irrational $D$, the only based ring is $\mathrm{R9}\_2\_1983$.
\end{theorem}
\subsection{The three-dimensional calculation}
Let $Y$ be the fixed simple, $X$ a base point of the regular orbit. Use positive lifts in the signed order. The right action fixes $Y$ and is regular elsewhere by duality. Put $Xg=\sigma(g)X$, $X^*=hX$. As in \cite[\S22.3]{R8}, $\sigma^2=1$, $\sigma(h)=h$. Indeed dualize $Xg$ and then use $X^{**}=X$. Write $P=\sum a_g g$ for an element of the line ring (no longer the Perron label), $a=\sum a_g$, and $J=\sum g$. Rigidity gives
\[
 Y^2=J+mY+nJX,\quad YX=XY=nY+pJX,\quad XX^*=1+pY+PX.
\]
Indeed the $Y$ coefficient in $Y^2$ and the $X$-orbit coefficients are invariant under all translations, and the two constants on $YX$ follow by reciprocity. Commuting $XX^*$ with lines and taking duals gives, in additive indices,
\[
                 a_g=a_{g+(1-\sigma)t}=a_{h-\sigma g}.
\]
For $e=d_Y,d=d_X$ we have
\begin{equation}\label{eq:43}
 e^2=4+me+4nd,\qquad ed=ne+4pd,\qquad d^2=1+pe+ad,
 \qquad D=12+(m+4p)e+4(n+a)d .
\end{equation}
If $p=0$, then $d=n$ divides one. Thus $p>0$. The trivial line summand has dimension three. In either order the other summands come from orbits of the involution $\sigma$ on nontrivial characters of $G$. An exchanged pair gives a matrix block of size two with codegree four. Indeed the group and regular orbit give one copy of each diagonal and off-diagonal position. The idempotent for either line type has rank one in the block and unit coefficient $1/4$. For an invariant character $\chi$ the two codegrees are
\[
                  4(1+z^2),\qquad z^2=1+\lambda z,\quad
                  \lambda^2=|\chi(P)|^2=M
\]
using the corresponding signed $P$ in the signed order. Indeed $Y$ acts by zero, the value of $X$ is $z$ times a square root of $\chi(-h)$, and the calculation of \cite[\S22.3]{R8} applies. More explicitly, $X^*=hX$ makes $z$ real and the equation for $XX^*$ gives $\lambda=\sqrt{\chi(-h)}\chi(P)$, real by the reflection on $P$. In the signed order use positive lifts. The line coefficient in $XX^*$ is still one, and translation and the reflection still hold for the signed orbit coefficients. The numbers $M$ are nonnegative integers since the characters take fourth roots of unity.

The degree of $D$ is two or three. Degree two gives descent by Lemma~\ref{lem:avg3}. In degree three all these further codegrees are rational by \cite[Proposition 5.19]{LI}, since they are at most quadratic. This gives descent there too. A rational codegree on a scalar extension of $\chi$ requires $M=0$ since $M(M+4)$ cannot be a square for $M>0$. At least one nontrivial $\chi$ is invariant. In degree three its label therefore has dimension $D/8$, impossible by the constant term $12/8$ in \eqref{eq:43}. Indeed $1,e,d$ span the field and the label forgets with integral multiplicities.

\subsection{A cutoff from Frobenius divisibility and rotation}
Suppose $n>0$. Write $R$ for the remaining rational character in the trivial line summand, with values $y,r$ on $Y,X$. Set $F=4+y^2+4r^2$. Then $r,y$ are nonzero, by the determinants $-n,-16p$ of $X,Y$ in that summand, and have opposite signs by orthogonality. Put $x=1/D$, using a prime on field elements for the conjugate. We have
\[
                  x+x'=1/4-1/F,\qquad x\le1/F
\]
by the trace weight and the dimension $D/F$ of the central label. Write $B=|G[2]|\ge2$, since $Y$ trivializes the pointed associator. On the normalized vacuum difference the two rotation entries are
\[
        \gamma=x-x',\qquad
        \delta=B\gamma+\nu_2(Y)(ex-e'x')+s(dx-d'x')
\]
where $s$ is the indicator sum on the regular orbit. Therefore
\[
 |\gamma|\ge1/4-3/F,\qquad
 |\delta-B\gamma|\le\sqrt5(\sqrt{x(1-4x)}+\sqrt{x'(1-4x')})
                      \le(1+\sqrt2)\sqrt{5/F}.
\]
For the quadratic conductor $c$ the compression bounds of \cite[Lemma 6.19]{LI} give
\[
 \sqrt c(2|\gamma|+|\delta|)\le2\ (2\mid c),\quad
 \sqrt c|4\gamma+\delta|\le3\ (c\equiv5\bmod8),\quad
 \sqrt c|\delta|\le1\ (c\equiv1\bmod8).
\]
For $F\ge1600$ these all fail, using the respective minima $8,5,17$ for $c$. Indeed put $a_0=1/4-3/1600$, $b_0=.135$. The error bound is less than $b_0$ and the left sides are at least
$\sqrt8(4a_0-b_0)$, $\sqrt5(6a_0-b_0)$ and $\sqrt{17}(2a_0-b_0)$ respectively.

Here are the exact remaining steps in \sourcefile{verification/rank9/checks/fourregular.py}{checks/fourregular.py}. Put $z=n/r=-dd'\in\Z$. Since $D/d$ is integral by \cite{BPS} and $ye=-4-4rd$ by orthogonality, $d$ divides $4(y^2+4)$ in the field integers. Indeed $y^2D=4y^2+16(1+rd)^2+4y^2d^2$. Taking norms shows that $|z|$ divides $16(y^2+4)^2$. Use the bounds on $F$, these divisors and
\[
 n=rz,\quad p=y(1-z)/4,\quad a=(r^2-1-py)/r,\qquad
 m=(y^2-4-4nr)/y.
\]
Retain nonnegative integers, $p,n>0$, and nonsquare positive discriminant of $d$. Use the traces $n+a-r,m+4p-y$ of $d,e$ and norms $-z,4(z-1)$ respectively. Apply the trace and norm test for integrality in a quadratic field. The $462$ trials give $31$ with integral $D/F$. Integrality of $D/D'$, $D/e$ and $D/d$ leaves twenty. The one with $r=1,y=-1$ has $e=4+4d,F=9,D=120+132d$. Its $D/F$ does not belong to $\Z+\Z d$, the span of the simple dimensions.

The other nineteen are
\[
 (r,y,n,p,a,m)=(-1,2k,1,k,2k^2,2k),\qquad 1\le k\le19.
\]
Put $u=\sqrt{k^2+2}$. Then $d=1+k^2+ku$, $e=2(k+u)$, $D=8u^2 d$. The conductor is even, $\gamma=-k/(4u)$, $\delta=(2\nu_2(Y)-Bk)/(4u)$. Thus $c(4k-2)^2\le64(k^2+2)$, impossible from three on, and at two since $c=24$.

At $k=1$ the sum of the coefficients of $P$ is two. They cannot be uniform. Some invariant nontrivial character has $M>0$, since noninvariant Fourier entries vanish by translation. At $M=4$ the codegrees generate $\Q(\sqrt2)$ instead of lying in $\Q(\sqrt3)$. Therefore $M=2$, requiring a faithful character of $C_4$ and two adjacent entries one. This gives $\sigma=1$. By translating $X$ take $P=1+t$ for a generator $t$ of $C_4$. Duality forces $h=t$. In the tensor of $\mathrm{R9}\_2\_1983$ take $Y=7,X=5,t=2$ in zero-based indices. This is the swap equivariantization in Section~\ref{sec:fermions} (there interchange $X,Y$ and translate the regular representative by $t$), also in \cite{Atlas9}.

\subsection{A local obstruction over the affine ring}
Suppose $n=0$. Then $e=4p$ and $e$ divides four by \eqref{eq:43}. Hence $p=1,m=3$, $G=C_4$ by \cite{R5}. Now $d^2=5+ad$ with $a>0$. We prove that no such category exists, without a bound on $a$.

Pass to the Morita dual for the regular algebra of $G$. The mixed commutator on $Y$ is trivial by the odd coefficient $m=3$ and the determinant argument of \cite[Lemma 6.1(2)]{R8}. Thus there are four lines over the pointed part and sixteen over $Y$, since each cyclic action can be normalized separately. On the sixteen, left and right twisting by $\widehat G$ act jointly freely. The group of order twenty therefore has a self-normalizing cyclic subgroup of order four. A normalizer outside that subgroup would give a nontrivial joint stabilizer on one of the sixteen lines. The action of the complement on the normal Sylow subgroup $H=C_5$ is faithful, since the centralizer of a nonidentity element of $H$ in the complement would give a joint stabilizer on its double coset, so the group is the affine group on five points. On the regular orbit the joint stabilizer for the two actions is cyclic of order four. Hence there are four other bimodules, of dimension $d$ each, regularly permuted by the complement. These statements follow also by decomposing the multiplicity space at one orbit representative into projective representations of its joint stabilizer. The dimension of a bimodule is the underlying dimension divided by four.

Work in this dual, writing $t$ for a generator of the complement, $X$ for a nonline. All nonlines are fixed by $H$ on both sides. The left-right pairing on $H$ at $X$ is nondegenerate by \cite[Lemma 6.1]{R8}, since $XX^*$ contains the sum of $H$ and all exterior terms have dimension $d$. Positivity holds by Morita invariance or the common-dimension reduction. If $Xt=t^iX$, conjugation by $t^i$ on the left and by $t$ on the right preserves this pairing. The product of their two scalars on $C_5$ must be one. Thus $i=-1$ modulo four. Commutation of $XX^*$ with $t$ implies equality of the two coefficients at each pair $X,t^2X$ and $tX,t^3X$, by conjugation.

Put $a=2(A+B_0)$, with $A,B_0$ these respective coefficients and $k=2(A-B_0)$. Both coefficients are divisible by five by the same stabilizer lemma. Thus $a$ is a positive multiple of ten. We have $X^*=t^jX$ with $j$ even, by applying duality twice.

\paragraph{The principal block at five.}
Set $L=\sqrt{a^2+20}$, $T_0=\sqrt{k^2+20}$. We have $D=4Ld$ and $v_5(D)=1$. Besides the vacuum and its conjugate $B$, the induction labels in the dual are as follows.
\begin{itemize}
 \item $M$ comes from the four-dimensional representation of the affine group, extended by zero, with codegree five.
 \item $C$ comes from the two characters taking $t$ to $\pm i$, exchanged by multiplication by $X$. This is a matrix block of size two with codegree twenty.
 \item $A_\pm$ extend the sign on $t$, with values $z_\pm=(k\pm T_0)/2$ on $X$ and codegrees $2T_0(T_0\pm k)$.
\end{itemize}
These follow by restricting to lines as before and counting squares, with total $24$. For $l\ne1$ in $H$, $I(l)$ has squared norm nine and overlap four with $I(1)$, by adjunction. Lines outside $H$ have no overlap with the unit induction. The dimension $D/5=8+(4a/5)d$ gives exactly eight line summands in $FM$, of which four are the unit. Conjugacy gives all four nontrivial elements of $H$ once each, exhausting both the overlap and the twist-one weight in $I(l)$. The first twist moment in its squared norm is $-1$, the trace of $l$ in the four-dimensional representation, as in Section~\ref{sec:sixfixed} (use traces on induction labels in the positive center, where $M$ is the only shared label). Thus each of the four other fifth roots has squared multiplicity two, by the unique rational dependence among the five roots. Each two is a sum of two unit squares. They give eight more positions, each with line part $\sum_{1\ne l\in H}l$. There are no further lines on these positions by adjunction since $H$ fixes all nonlines and elements outside $H$ fix none.

Write $S=WV$ at five. The column $5S e_M$ has values
\[
          1,1,3,2,1,1\quad\text{at } 0,B,M,C,A_+,A_-
\]
and $-1$ at the eight further positions, zero elsewhere. These are the normalized traces on line parts, since the four-dimensional character vanishes outside $H$. Thus $e_M,S e_M$ have only fifth-root twists. Upper and lower unipotents away from five fix $e_M$, so $W e_M=S e_M$. By \cite[Theorem 3.2]{LI} the fourteen positions are exactly the principal block $\mathcal P$ at five, since the column includes the vacuum and $M$ has defect one. This step adapts the calculation for the symmetric group in \cite[\S21]{R8}.

\paragraph{Two differences.}
Let $E$ project to the block, $Q$ to its twist-one part of quadratic diagonal type at five. The latter projection has image spanned by
\[
                 z=e_0-e_B,\qquad w=e_{A_+}-e_{A_-}.
\]
In fact inertia exchanges both pairs since the two discriminants have valuation one. It fixes $M,C$, and the signs on induction labels are positive. The operator $EVE$ commutes with the local representation and preserves the image of $Q$.

Both vectors $\sqrt5 Wz,\sqrt5 Ww$ have integral coordinates. Indeed local Galois symmetry makes them rational. The entries are integral away from five and have valuation at least $1/2-1$ there, as in Section~\ref{sec:eight}. The operator $\sqrt5 QWQ$ on this plane is isometric by \cite[Lemma 6.19]{LI}. The entire block has level dividing five at five since $T_5^5=1$ on the block, and the same holds for lower unipotents. Equivalently the projection $E_1$ of that lemma acts by one on both vectors. Indeed level-five unipotents act trivially and their conjugates generate the kernel at five (one may use triangular factorization on each principal congruence layer). The twist-one part of the whole block is the six induction positions. The orthogonal projection of $Wz,Ww$ there already belongs to the quadratic type, its own inverse. Thus the matrix of $\sqrt5 QWQ$ on the orthogonal equal-length vectors $z,w$ is integral and isometric, hence a signed permutation.

Each of the two integral vectors has squared norm ten and contributes two on the plane. At each of the eight further positions local inertia at a nonsquare takes the twist to its inverse. It acts by a permutation without signs there, since the rational column at $M$ is constant and nonzero there. Neither vector has coordinates of non-quadratic type. Pair those eight positions by choosing a nonsquare diagonal and mapping the labels at each of two representative roots to those at the inverse roots. On a pair the coordinates are opposite. Write $j_i,l_i$ for the values on the four representatives, absorbing the signs and reordering the two vectors by the inverse of the signed permutation just found. Thus
\[
              \sum j_i^2=\sum l_i^2=4,\qquad \sum j_i l_i=0.
\]
For clarity, $QS z=-a z/(20L)-k w/(20T_0)$ by the two codegree differences, using symmetry of $S$ and inertia at five. Now $ESz=W EVEz$ and $QSz=QWQ EVEz$. Consequently at the four representatives
\[
       (S z)_i=-r_i/20,\qquad r_i=j_i\,a/L+l_i\,k/T_0.
\]
The sum of the two vacuum entries there is $4/20$, since there are four lines and $d'/D'=-d/D$. The two entries are conjugate in $\Q(d)$ by Galois symmetry at the induction labels. Their ratio is an algebraic integer by the central eigenvalue, of norm one. Adding the ratio to its inverse and subtracting two therefore gives
\[
                       \frac{4r_i^2}{16-r_i^2}\in\Z .
\]

The two orthogonal integral four-vectors are either both sign vectors or supported on two different single positions with absolute value two. In the second case, take the position of $j$. The integer is $4a^2/(3a^2+80)$, strictly between one and $4/3$ since $a\ge10$. In the first case both the sum and the difference of $a/L$ and $|k|/T_0$ occur in absolute value. If $|k|<a$, the difference is strictly between zero and one and gives an integer strictly between zero and one. Otherwise the sum gives the previous contradiction. This completes Theorem~\ref{thm:fourreg}. \hfill$\square$
\section{Four lines and at least three fixed nonlines}\label{sec:fourfixed}
\begin{theorem}\label{thm:fourfixed}
In rank nine with irrational $D$ a group of four lines cannot fix at least three nonlines.
\end{theorem}

\begin{lemma}[One moving pair]\label{lem:singlemovingpair}
Suppose that left multiplication by the lines in a fusion ring moves just two noninvertible basis elements. Right multiplication moves the same two elements. The lines act on the noninvertible basis elements in the same way on both sides.
\end{lemma}
\begin{proof}
Let $G$ be the group of lines, $n=|G|$, and $X,X'$ the pair. Its permutation character is the sum of the trivial character and a sign $\delta$. The pair moved on the right is $X^*,(X')^*$ by duality. The two transpositions commute, so the pairs coincide or are disjoint.

Suppose they are disjoint. In the complexified ring $A$ let $e$ be the idempotent for $\delta$ in $\C G$. Then $eA$ is spanned by $e,X-X'$ and $eAe=\C e$, since $X$ and $X'$ are fixed on the right. Hence $e$ is primitive, in a block of size two. Its rank there is one, so the codegree of that block is $n$ by $\tau(e)=1/n$. On the two-dimensional module the line types are $\delta$ and $1$, since $X-X'$ is nonzero and right invariant.

Use a star representation $M$ with the trivial line type first. The matrix coefficient orthogonality used in Lemma~\ref{lem:comm} gives
\[
        \sum_U |M(U)_{11}|^2=\sum_U |M(U)_{21}|^2=n .
\]
The first sum is exhausted by the lines, so every noninvertible has zero first diagonal entry. Since $X^*X$ contains each line once, its first diagonal entry is $n$. Thus $|M(X)_{21}|^2=n$, and the same holds for $X'$, contradicting the second sum. This rules out disjointness. On the common pair, duality conjugates the transposition to itself and $\delta(g^{-1})=\delta(g)$.
\end{proof}

The lemma also justifies the use of a common pair in \cite[beginning of \S23]{R8}. We now prove Theorem~\ref{thm:fourfixed}.

\subsection{Using the relative center at two different lines}
The pointed associator is trivializable by any fixed nonline. The lines are central in either order by Lemma~\ref{lem:singlemovingpair} and commutativity of $G$, since there is at most one pair to exchange. The lifted assertion follows by positivity of the chosen dimensions. We use the two sectors and notation of Section~\ref{sec:sixfixed}. Here are details of the identities from \cite[\S23]{R8} used below, including the small extension to matrix summands. For either sector, $m_i$ denotes the degree of an irreducible representation $i$, $n_{i,g}=[FA_i:g]$ for its induction label, and $\delta_i$ is its scalar line character. With $q_i$ the Perron weight there,
\[
 \sum_{\delta_i=\delta}m_i q_i=\tfrac14,\qquad
 M_{\delta,g}=\sum_{\delta_i=\delta}m_i n_{i,g},\quad
 H_{u,g}=\sum_\delta\delta(u)M_{\delta,g}=H_{g,u}.
\]
The $M_{\delta,g}$ agree on the two sectors. The Gram entries $L_{g,l}$ count fixed points of $gl^{-1}$, and at involutions
\[
           ((w_g)_{\theta=1},(w_l)_{\theta=1})
                                =(L_{g,l}+H_{g,l})/2 .
\]
Here and below the vectors in such an inner product are projected to the sector in question. The proofs by Fourier inversion on $Sw_g$, symmetry of $S$ and the twist moment of Section~\ref{sec:sixfixed} carry the factors $m_i$ since the trace of $g$ is $m_i\delta_i(g)$. For the weight identity use the Perron position of the Fourier sums. For an involution the $n_{i,g}$ are constant on Galois orbits since $Sw_g$ is rational and induction labels have positive Galois signs. Besides the Perron weights one can use signed spherical weights $\dim Z/E$ for the twist-one mass $1/2$ in either sector, by the same indicator calculation at the vacuum and the central sign. On induction these latter weights are $1/f_i$.

For an involution $g$ the $M_{\delta,g}$ give the multiplicities on the differences of two right module structures on $g$-fixed simples over $1+g$. We use the argument of \cite[Lemma 23.2]{R8}, also for $C_4$. The signed permutation construction needs only $g^2=1$, $gh=hg$ and centrality of $g$ in the ring. On a vertex $U$ also fixed by $h$ the coefficient of $h$ is $b_U(h,g)$, the left-right commutator. Thus $H_{h,g}$ is the sum of these signs over the common fixed points. To see the matrix convention, on maps from $FA_i$ to $1+g$ the invariant subspace on the unit part has dimension $m_i[\delta_i(g)=1]$, exactly the contribution from free modules. The $g$ part contributes $n_{i,g}$ since the action on maps to $g$ is the twist. Thus each of these copies contributes $m_i$ on restriction to the lines. The two lifts give the same action as in the cited lemma.

We also use the relative center at $g$ in the sphericalization. Take the sign $-1$ on the crossing line over the unit and the specified sector on the central sign. The trace is multiplied by four on this part. This leaves an algebra of dimension nine with the original simples as orthonormal representatives for the rescaled trace. Indeed each simple has two relative lifts since $g$ commutes with it and is cyclic. The positive crossing-free lifts of the lines give the usual group algebra. The left action of $h$ on a fixed vertex $U$ in this algebra is multiplication by $b_U(h,g)$ when $g,h$ fix it on both sides. This follows by moving the $g$-crossing past the left identification. A pair permuted by $h$ gives a signed interchange. Here $g$ itself acts centrally by the relative crossing.

Recall from \cite[Lemma 22.7 and \S23.3]{R8} that each label $Z$ in $w_g$ in the chosen sector gives a module in this algebra, with
\[
        \text{matrix size }[FZ:g],\qquad
        \text{codegree } E/\dim Z,\qquad
        \text{value of } g=\theta_Z .
\]
Indeed the center of the relative center is the old center times the reversed pointed double of $\langle g\rangle$. Pair $Z$ with the lift of $g$ matching its twist. The action on maps to $g$ is scalar by twist, so this choice uses the entire multiplicity. Orthogonality after the trace rescaling gives the stated codegree. In particular, a label of codegree four with multiplicity one requires that \emph{some} line character with that value on $g$ be absent from the nonlines. For its line idempotent has trace $1/4$, already used up by the scalar row. The converse observation will also be useful. If a whole central sign of $g$ is absent on nonlines, its part of this algebra is just the two corresponding line characters, both of codegree four.

\subsection{All fixed}
Only the Klein case requires attention by \cite[Theorem 3.9]{R7}. For each $g\ne1$ the overlap with $w_1$ is five. At most one copy of a nontrivial line character occurs there, since those characters extend by zero and each costs $1/4$. If none occurs the twist-one norm squared is seven. Removing the dimension orbit leaves at most four scalar rows or a single matrix row in the trivial line summand of dimension six. A single matrix row cannot supply an odd overlap. With scalars the multiplicities are $2,1,1,1$, exhausting the norm but of weight strictly below $2/4$ by the first identity above. Thus exactly one nontrivial copy occurs. It is a twist-one label of codegree four and multiplicity one in $w_g$.

The five commutator forms on the two-dimensional binary space therefore have altogether three nontrivial columns, exactly one at each $g\ne1$. A nonzero form contributes two or three. There is just one, nondegenerate and symmetric since duality transposes the forms. Choose a nonzero $g$ with $b_U(g,g)=1$ on this form by linearity of its diagonal. In the relative algebra at $g$, both characters trivial at $g$ occur among the nonlines. Indeed the other four forms give the trivial character, and the remaining form has nonzero column at $g$ which kills $g$ on the diagonal. This contradicts the shared codegree-four row with twist one.

\subsection{One exchanged pair}
Write $s$ for its stabilizing involution, $t,u$ for the remaining nonidentity lines. The line summands have dimensions $5,2,1,1$. Both orders are commutative since the first summand contains at least two scalar rows. Call the two rows negative on $s$ the $B$ rows, and those negative on $t$ but trivial on $s$ the $C$ rows. The $B$ rows extend by zero. Write $a,k$ for the numbers of copies of $B,C$ respectively over $s$. Then
\[
                     (a,k)=(0,1),\ (1,1),\ (0,2).
\]
Indeed at most one $B$ occurs at any nonidentity line, by twist-one mass and overlap at least three. For cyclic lines the two $B$ rows are dual and distinct, so neither occurs over $s$. At either generator the weight $1/4$ would exhaust twist one without the required overlap, so again no $B$ occurs. Then $H_{t,s}=5-2k=3$. In the Klein case let $x_i$ count the $B$ over $s$ with kernel generated by $i=t,u$. Symmetry of $H$ gives the numbers of $B$ over $t,u$ as $k+x_u-1,k+x_t-1$ respectively, proving the list.

If $a=1$, exactly one of the five fixed vertices of $s$ has negative $b_U(s,s)$. It cannot be on the pair by translation. In the relative algebra at $s$ the pair therefore supplies both line characters trivial at $s$, impossible by the shared $B$.

Suppose $(a,k)=(0,2)$. On all five vertices $b_U(s,s)=1$. In the relative algebra at $s$ the negative part thus consists just of the two line characters. The two positions of $w_s$ at twist minus one in either sector have codegree four and multiplicity one. Now
\[
             L_{s,t}=3,\qquad H_{s,t}=1 .
\]
Hence $w_t$ shares one negative-twist position with $w_s$. It also contains a $B$ at twist one. In the relative algebra at $t$, \emph{both} signs of $t$ therefore have a missing line character on the nonlines. But $t$ interchanges the two members of the pair, so both signs occur on the pair. The action of $s$ there is scalar since it fixes them and commutes with the interchange. Consequently the missing characters force $s$ to act by that same scalar on every nonline. This is impossible. Among the three full fixed points exactly one $b_U(t,s)$ is negative, since $H_{t,s}=1$ and the exchanged pair contributes zero to the trace. By duality the same count holds for $b_U(s,t)$. These are the three coefficients in the relative algebra at $t$.

\subsection{The last dyadic contradiction}
Suppose $(a,k)=(0,1)$. Then $H_{t,s}=3$, so every full fixed point $U$ has $s$ in the right radical of $b_U$, hence also in the left radical by duality. All pairings at $s,s$ are trivial. Write $e_i$ for the positive spherical dimensions of the chosen lifts. We claim that
\begin{equation}\label{eq:fourmod8}
                        E/4\equiv1\pmod2.
\end{equation}
Indeed on $U^*U$ the four insertion eigenspaces have dimension $e_U^2/4$ by the vanishing partial traces, as in \cite[Lemmas 12.5 and 23.4]{R8}. Thus each $e_U$ is divisible by two. On the pair one insertion eigenspace contains no line, so its dimension $p^2/2$, with $p$ the spherical dimension at the pair, belongs to $2\mathcal O+\Z p$ in the algebraic integers. At any dyadic place with $v(2)=1$, $v(p)<1$ would give $v(p^2/2)<\min(1,v(p))$. Hence $2\mid p$. Now at each full fixed point some insertion eigenspace has no line, since the line characters in the insertion differ by the degenerate form $b_U$. Thus $e_U^2/4$ is even, proving \eqref{eq:fourmod8}.

Use just the signed sector. At most three trivial-character rows remain after removing the dimension orbit. The overlap five and twist-one squared norm seven force the unique $C$ and multiplicities $2,1,1$ on these three rows, using the entire norm. The signed dimension field is quadratic. Both $C$ rows are rational by the uniqueness over $s$ and Galois invariance of the line type. Their two opposite values on the pair are real and have the form $z,-z$, where the two choices of $z$ solve $z^2=2+m z$ by projecting the square on this line type. The nonzero real values force the pair members self-dual. Hence the $C$ codegrees are six and twelve.

Let $b$ be the shared $C$ codegree, $h$ that of the double row and $f,f'$ the two others. The double row is rational. Moreover $h$ is even. Indeed the sum of the two $B$ entries at its column of $S$ is $-1/4$ since the line part contains the unit once and $s$ twice and the two characters cancel at $t,u$. Multiplying by $2h$ gives an algebraic integer by Verlinde. Now
\[
 2/h+1/f+1/f'=1/2-1/b,\qquad
 \Tr_K(1/E)=1/h+1/b-1/4>0 .
\]
At $b=12$ these require $24/5<h<6$. At $b=6$ one has $6<h<12$, so $h=8$ or ten. But $4\Tr_K(1/E)$ is even at two by \eqref{eq:fourmod8}, since both summands are congruent to one, whereas the proposed values give $1/6$ and $1/15$. This proves Theorem~\ref{thm:fourfixed}. \hfill$\square$
\section{Two moving pairs with four lines}\label{sec:fourtwo}
We treat separately the actions on the left and right, retaining irrational $D$. Write $Y$ for the full fixed point. The right action preserves the unique left singleton so $Y^*=Y$. In this section the letters $P,Q$ denote representatives of the pairs, $P',Q'$ their partners. We use all statements about one sector in Section~\ref{sec:fourfixed}. For lines not central in the ring use the character trace $\operatorname{tr}_i(g)$ instead of $m_i\delta_i(g)$ and compute $L_{g,l}$ by counting $gU=Ul$. The same adjunction and $S$ arguments prove these formulas. We use the relative center calculation only at central lines.

\subsection{A second obstruction from the two vacuum rows}
The following gives a short alternative to the exclusion in \cite{Front}. It will be useful when duality exchanges the two pairs.

\begin{lemma}\label{lem:1975}
The noncommutative based ring $\mathrm{R9}\_2\_1975$ has no complex categorification.
\end{lemma}
\begin{proof}
In census indices set
\[
 (1,s,t,z)=(0,7,6,5),\qquad (P,P',Q,Q',Y)=(1,3,2,4,8).
\]
The lines form a Klein group with $z=st$. The left stabilizers of the two pairs are generated by $s,t$ respectively, the right ones by $t,s$. We have $Q=P^*$ and $Q'=(P')^*$. Write $w=P+P'+Q+Q'$. The lines fix $Y$, whose square is their sum. The other products, up to translations, are
\[
 \begin{gathered}
 YP=PY=Q+Q',\qquad YQ=QY=P+P',\\
 P^2=Q^2=Y+2w,\quad PQ=1+s+2w,\quad QP=1+t+2w .
 \end{gathered}
\]
Use $d,D$ as in Section~\ref{sec:r137}. The same norm argument gives a positive conjugate. Indeed $Y$ again has dimension two in positive lifts, the products with $Y$ force equal dimensions on the two pairs and $PP^*$ gives the same signed quadratic equation with constant two.

The scalar rows are the two dimensions, the character $A$ with $s=t=-1$ extending by zero and two rows $C_\pm$ trivial on the lines with $Y=-2$ and $P=P'=-Q=-Q'=\pm i\sqrt2$. Their codegrees are $D,D',4,16,16$ respectively. The last block $M$ has size two and codegree four. In it
\[
 s=-t=\operatorname{diag}(1,-1),\quad Y=0,\quad
 P=-P'=\sqrt2 E_{12},\qquad Q=-Q'=\sqrt2 E_{21}.
\]
These representations follow by substitution. Use the same letters for their induction labels. Thus $M$ occurs twice in $I(1)$ and the others once \cite[(5.1)]{LI}.

Write $a+bd$ for the dimension of a central simple, with $a$ the dimension over the lines and $Y$. Conjugation by $s$ preserves its restriction and exchanges both pairs internally. Thus $b$ is even. The only integral simple in $I(1)$ is the unit by the dimensions $D/f$. Just as in Lemma~\ref{lem:137lines}, the integral central simples therefore restrict to distinct simples. Neither $s$ nor $t$ is central in the ring, so neither can lift. Nor can $Y$ lift, by its square. Consequently the number $L$ of integral columns is one or two, and all have $a=1$.

For the vacuum and its mate $B$ the entries $s_Z,t_Z$ are exactly those in Section~\ref{sec:r137}. They suffice for the pairing of the \emph{parameters} $(a,b)$ with $(a,4a-b)$ at $a>0$. Indeed the quadratic involution interchanges the two values, and the Galois sign must be positive since their sum is $a/8$. The Pell calculation and \eqref{eq:137nb} use only these two rows and $a=1$ on the integral columns. Thus
\[
             N_{BB}^B=L/2+\tfrac14\sum m^2
\]
over pairs of parameters $(2m,m),(2m,7m)$ counted with multiplicity. Now $m$ is even, so $L=2$. There is a central lift $Z$ of $z$, necessarily of order two.

Only $Y$ is fixed by $z$, so $(I(1),I(z))=1$. The restrictions of the dimension and $C_\pm$ labels have $a=1$, used by the unit. Since $M$ has multiplicity two, $z$ occurs once over $A$. Hence $ZA=A$. In fact $ZA$ belongs to $I(1)$, has dimension $D/4$ and contains the unit once on restriction, distinguishing it from $M$. The monodromy scalar of $Z$ with $A$ is $\chi_A(z)=1$, so $\theta_Z=1$ by balancing.

De-equivariantize by this central $\operatorname{Rep}(C_2)$ as in Lemma~\ref{lem:137lines}. Free induction $T$ gives two lines $1,h=T(s)=T(t)$, two more $g,gh$ from $T(Y)$ and a dual pair $U=T(P),V=T(Q)$. Indeed $T(Y)$ splits into two lines interchanged by the order-two action, since $Y$ was simple, and $h$ fixes neither by cancellation. The products with $T(Y)$ show that $g,gh$ interchange $U,V$ on either side. Moreover
\[
        UV=1+h+4(U+V),\qquad U^2=g+gh+4(U+V).
\]
This is $R'(4)$, necessarily with Klein group by \cite[Theorem 17.2]{R6}. In a positive conjugate the lines $g,gh$ have unique central lifts with distinct twists $i,-i$ by \cite[Theorem 42.1]{R6C}. A tensor autoequivalence preserves the unique positive pivotal structure and hence the twists of the induced central lifts. Transporting the action to that conjugate gives a contradiction. The checks of the initial table, the characters and the map to the rank-six table $(4,155)$ are in \sourcefile{verification/rank9/checks/r1975.py}{checks/r1975.py}.
\end{proof}

\subsection{Comparing the actions}
\begin{proposition}\label{prop:4nc}
The two partitions agree, duality preserves each pair, and the ring and the signed order are commutative. In particular a noncommutative rank-nine ring at irrational global dimension with at least four lines occurs only at $\mathrm{R9}\_2\_1848$.
\end{proposition}
\begin{proof}
First suppose the two partitions of the four moving objects are different. Each left pair meets each right pair once, and a right translation exchanges the left pairs. They therefore have a common stabilizer $\langle s\rangle$, the same on the right by duality. In the ordinary algebra the corner on the trivial line character has dimension three, counting double orbits, and the left ideal selected by left averaging has dimension four. There is one matrix block of size two, with trivial and sign line types, the latter with kernel $\langle s\rangle$. Indeed the left and right mutually transverse pair actions on the four positions give one copy of each of the four joint types. Apart from the block there remain two dimension rows, a rational sign row, and the two characters negative on $s$ extending by zero.

An extended character costs weight $1/4$. At most one such copy occurs over $s$ since the overlap is five. The commutator value at $s,s$ is constant on the four moving positions by translation. Thus all four have positive sign, by the signed action on differences at $s$ (use the trace of $s$ alone). The relative algebra at $s$ contains both types trivial on $s$ on the nonlines since an outside line interchanges a pair on the left. Hence no extended character occurs over $s$. In particular the common dimension $d$ of the moving points is divisible by two in the algebraic integers, by making such a simple a bimodule over $1+s$.

The rational sign row takes alternating values $\pm r$ on the grid. The matrix codegree $f$ satisfies
\[
       1/f+1/(4+4r^2)=1/4.
\]
Indeed these are the weights of a sign idempotent. Thus $r\ne0$ and $f=4+4/r^2$, so $|r|=1,2$. In a unitary basis for the two line types in the matrix block, the trivial diagonal entry is $\mu$ at $Y$ and constant $u$ on the grid, and the sign diagonal entry is zero at $Y$ and alternating $\pm v$ on the grid. Orthogonality gives
\[
        v=-1/r,\quad \mu^2+4u^2=4/r^2,\quad
        4+\mu d_Y+4u d=0.
\]
Here $\mu,u$ are real by duality, and $\mu,2u,u\pm v$ are rational integers by the matrix character. The square equation forces $u\mu=0$. If $\mu=0$, then $d=|r|=2$. The grid together with the lines gives an integral subcategory since $d_Y$ is irrational, excluded by Section~\ref{sec:corankend}. If $u=0$, then $|r|=1$ by integrality of $v$, and $d_Y=2$. Thus $Y^2$ is the sum of the lines. Multiplication by $Y$ on the two left orbit sums interchanges them with coefficient two. Indeed the trivial vector has eigenvalue two, and the difference has eigenvalue $\mu=-2$ since it has trivial left and sign right type. Thus $YP$ is the sum of the opposite pair. Taking $Q$ in that pair, $QP^*$ contains $Y$ once and no line. This gives $d^2=2+md$ for an integer $m$, impossible since $d$ is irrational and $d/2$ integral.

\paragraph{When duality exchanges the pairs.}
Assume now that the partitions agree. The common left and right averaging idempotent cuts out a commutative algebra of dimension four in both orders. If duality exchanges the pairs, two nonreal rows are required to separate them. Thus both dimension fields are quadratic, with the other two rows a complex conjugate pair. Their common codegree is rational. The proof of Lemma~\ref{lem:avg3} works with the sum over the two complementary conjugates, whose values on the forgotten Perron label have mean at least one. Work in a positive conjugate.

Put $e=d_Y,d=d_P=d_Q$, and on the trivial line summand write again $P,Q$ for the respective averaged classes, with $P^*=Q$. There are nonnegative integers $m,n,p,q$ and nonnegative half-integers $u,v$ with
\[
\begin{aligned}
 Y^2&=4+mY+2n(P+Q),&YP&=nY+2pP+2qQ,\\
 PQ&=2+pY+2u(P+Q),&P^2&=qY+2uP+2vQ.
\end{aligned}
\]
This follows by adjunction in the averaged basis, with squared lengths $1/4,1,1/2,1/2$. In particular the $Y$ row is constant across each pair on either side. If the stabilizers differ, $u,v$ are integers. Indeed $PP^*$ before averaging is fixed on both sides by the left stabilizer of $P$, so uses equal coefficients on each pair. For $P^2$ let $s,t$ generate the different left and right stabilizers of $P$. Then $tP=Ps$ and $(tP)P=P(sP)=P^2$. Thus both $s$ and $t$ fix $P^2$ on the left. These arguments give the unaveraged coefficients whenever the stabilizers differ.

Set $r=q-p,a=v-u$. A nonreal row takes $Y$ to $-2r$, by the action on $P-Q$, and takes $P,Q$ to conjugate numbers with real part $-a$, by subtracting their squares. Orthogonality to its conjugate gives squared modulus $1+r^2+2a^2$ and codegree $F=8(1+r^2+a^2)$. Evaluating $PQ$ and comparing $P^2$ and $PQ$ at positive dimension give
\[
          r(p+q)+2a(u+v)=1,\qquad re+2ad=2.
\]
The first forces $a$ integral since otherwise $2a(u+v)$ is strictly half-integral. Hence $r\ne0$.

Suppose $a\ne0$. Then $d$ is irrational, and
\[
 d^2=2q/r+(4u-2pa/r)d,\qquad n=-2a q/r,\qquad
 mr=2(1-r^2-na).
\]
Use $ed=ne+2(p+q)d$ and the square of $Y$ for the last two identities. In particular $q>0$ since the norm of $d$ cannot vanish. By \cite{BPS}, $d\mid D$ and hence $d\mid4(1+r^2)$ using $re+2ad=2$.

The same bounds as in Section~\ref{sec:fourregular} now give $F<800$. Indeed $x+x'=1/4-2/F$, $x\le1/F$ for $x=1/D$. Since the pairs have indicator zero, $|\delta-B\gamma|\le(1+\sqrt3)/\sqrt F$, $|\gamma|\ge1/4-4/F$, where $B$ is the number of self-dual lines. At $800$ these contradict all three conductor bounds there. The calculation \sourcefile{verification/rank9/checks/twodual.py}{checks/twodual.py} tries $r,a$ in this bound and $2q/|r|$ dividing $16(1+r^2)^2$, recovering the parameters by the displayed equations. Indeed $2q/r$ is the negative norm of $d$, $2pa/r=-n-2a$ and $ra<0$ by $n\ge0$. The cutoff uses $(1+\sqrt3)/\sqrt{800}<.097$ and $1/4-4/800=.245$. The calculation gives $98$ quadratic trials, fourteen with integral $D/F$ and none satisfying even the separate bounds on $\gamma,\delta$ together with $|4\gamma+\delta|\le3/\sqrt c$ for $c\equiv5\bmod8$.

\paragraph{The last exchanged-duality family.}
If $a=0$ we have $r=q=1$, $p=0$, $e=2$, $m=n=0$ and $d^2=2+4u d$, $u>0$. A common stabilizer $\langle s\rangle$ is impossible. Indeed at most one row negative at $s$ can occur over $s$ since both extend by zero and the overlap is five. Thus $b_P(s,s)=1$ on each pair by the difference action, giving integrality of $d/2$ by the bimodule construction. Its norm would be $-1/2$.

With distinct stabilizers $G$ is Klein, $u$ integral. Each central restriction has even total multiplicity of the four moving objects, since conjugation by lines is transitive on each pair. For either nonreal label the dimension is $D/16=1+u d$, so $u$ is even. Write $L=\sqrt{16u^2+8}$, $D=4Ld$. Here $\gamma=-u/(2L)$ and $\delta=(4+2\nu_2(Y))\gamma$. The bound at even conductor gives $c\le16+8/u^2$, so $c=8$ since $c=8\operatorname{sf}(2u^2+1)$. Put $y^2=2u^2+1$.

We spell out the change of variables for the quantization argument of Section~\ref{sec:eight}. One has $v_2(D)=4$. For restriction multiplicities let $a_0$ be the dimension on the Tambara--Yamagami subcategory, $b_0$ the total elsewhere. With $B_0$ the vacuum mate and $z=(e_0-e_{B_0})/\sqrt2$ we have
\[
 (S(e_0+e_{B_0}))_i=a_0/8,\qquad
 (8Sz)_i=(b_0-u a_0)/y .
\]
All twists with $a_0>0$ are dyadic by the indicator formula on the subcategory and the categorical Cauchy theorem, since it has dimension eight. Indeed its indicators at multiples of its exponent are the dimensions. Thus $V$ fixes the vacuum sum. A purely exterior position has dimension $b_0d$ of valuation at least $3/2$ by evenness. All hypotheses of the local parity calculation are unchanged. In particular $8PWz$ has integral entries with positive squared norm divisible by four and strictly below eight, since $\delta\ne0$. Its vacuum entry is even by the same cycle argument. Hence $PWz$ is orthogonal to $E_3z$ and
\[
            u/y=\frac{|\gamma|}{\|PWz\|\,\|E_3 z\|}\le2/3 .
\]
Thus $u=2$. These are exactly the rules of $\mathrm{R9}\_2\_1975$ with $Y=8$, $P=1$, $Q=2$ in census indices. Lemma~\ref{lem:1975} excludes this last table.

This leaves only pairs individually preserved by duality. Then the left and right actions coincide since each permutation of two letters is its own inverse and they commute with duality. In either order the line character summands have dimensions $4,3,1,1$ or $4,2,2,1$. The four-dimensional one contains two scalar rows. This proves the proposition.
\end{proof}

\subsection{A common involution}
Suppose the pairs have common stabilizer $\langle s\rangle$, and call the outside lines $t,u$. The four-dimensional trivial summand contains the dimension orbit. Denote its other rows by $T$, the three rows trivial on $s$ but negative on $t,u$ by $C$, and the two remaining rows by $B$. As before a $B$ extends by zero, with codegree four.

\begin{proposition}\label{prop:common}
Any example with common stabilizer has quadratic global field. In either sector the five copies over $s$ in induction are precisely the three $C$ rows and two $T$ rows, all distinct. The full fixed point has a nondegenerate commutator. Each pair has trivial commutator at $s,s$. Each of $t,u$ shares a $B$ with the unit. All nonline dimensions are divisible by two in the ordinary and signed orders, and $8\mid D,E$.
\end{proposition}
\begin{proof}
At most one $B$ can occur over $s$ by the overlap five. As in Section~\ref{sec:fourfixed}, a single one would give positive sign at $s,s$ on each pair and be impossible by the two characters in the relative algebra at $s$. Thus $b_U(s,s)=1$ throughout. The number $k$ of $C$ copies there satisfies $5-2k=\pm1$ by the unique overlap with $w_1$ at $t$. Hence $k=2$ or $3$. In the former case $b_Y(t,s)=1$, and in the latter $b_Y(t,s)=-1$, so the form at $Y$ is respectively degenerate or nondegenerate, for either line group. At $k=3$ the unique labels over $t,u$ are the $B$ rows. All spherical nonline dimensions are even as in \eqref{eq:fourmod8}. In particular the positive lift of $Y$ has squared dimension divided by four congruent to zero or one modulo two according to the two cases. For ordinary dimensions use the same argument as in \cite[proof of Lemma 23.4]{R8}. The two actions of $s$ give bimodules over $1+s$. If the form at $Y$ is degenerate, $s$ is in its radical. On the left one may then use the entire group with the action cocycle, and on the right $1+s$, giving $8\mid d_Y^2$ by \cite[Lemma 7.1]{R8} or the bimodule dimension formula. To see the nondegenerate case directly, translating the insertion characters in $Y^2$ makes $[Y^2:Y]$ a multiple of four and the individual pair coefficients even. This gives the congruence since both pair dimensions are divisible by two by the bimodule argument. Consequently in either order the dimension codegree is four modulo eight at $k=2$, zero modulo eight at $k=3$.

The squared norm at twist one over $s$ is seven. A repetition among the five shared rows therefore means just one double, three singles and no other twist-one positions. Work in either sector, writing $h$ for the codegree of the double. It is a rational integer by uniqueness under Galois. Neither $t$ nor $u$ can occur in its restriction by the unit overlap $(w_s,w_t)=(w_s,w_u)=1$. Thus its line count is three. In particular $E/h$ is odd in the algebraic integers, so $v_2(h)=v_2(E)$.

In the relative algebra at $s$ the positive part has two line idempotents for $t=\pm1$. The fixed point belongs to one of the two diagonal corners. Each pair contributes one position to each diagonal corner if the right and left actions of $t$ agree, or one to each off-diagonal corner if they differ. Indeed the lifts can be chosen as left translates and the right action is then the same or the negative, since the two interchanges commute. Two off-diagonal pairs would violate the dimension inequality for corners, $2^2>1\cdot2$, by Cauchy on the ranks of the two idempotents in each matrix block.

With one off-diagonal pair there is one matrix block, with an entry on each idempotent. The smaller diagonal corner has only one scalar besides the matrix entry. The two normalized codegrees there are
\[
                  4+2x^2,\qquad 4+2z^2,\qquad xz=-2 .
\]
Indeed the one remaining pair supplies the two nonline evaluations. These are rational integers since the idempotents are rational, the two modules distinguished by size and the matrix evaluation is a trace on the corresponding corner. Equivalently, the operator of a pair representative lies in the direct sum of the two diagonal corners, and its individual diagonal eigenvalues are algebraic integers. Thus the two codegrees are six and twelve.

If the off-diagonal corners vanish, the only possible matrix block consumes the entire larger corner, and has codegree eight by its trace. These arguments list all possibilities for a repetition, because its size in the relative algebra must be two.

At $k=2$ a repetition is forced by the three $T$ copies on at most two available rows. It is a $T$, and $h=12$ by its valuation. The single scalar in the smaller corner has codegree six and must be a $C$ since the two $T$ reciprocal weights have sum strictly below $1/4$. Let $j$ be the omitted $C$ codegree, $c$ the other shared one and $g$ the single $T$ codegree. They are rational by the multiplicities and the distinction of the relative corners. In particular $j,c$ are even, since a rational $C$ has codegree four plus twice a sum of two squares.

The six-row has pair values $(\pm1,0)$ up to exchange. The other two rational $C$ rows consequently have the same first value of absolute value two and second values of product $-6$, by orthogonality. Thus $c\in\{14,20,30,84\}$. But
\[
           1/g=1/4-1/12-1/c
\]
by the large relative corner, giving $21/2,60/7,15/2,84/13$ respectively for $g$, none integral.

At $k=3$, a repetition would require the entire larger diagonal corner to be a matrix block and $h=8$. It contains $Y$ and the two pair representatives, besides the line idempotent. In this block the other three representatives have trace zero by orthogonality to that idempotent, so each squares to a scalar. They also have adjoints proportional to themselves since duality preserves the pairs. In particular all nonline coefficients in the original pair squares and pair times dual are even. For the full fixed point this follows from its presence only in this corner. For the pair coefficients take the sum or difference of the two positions according to the line type. These parities are unchanged upon forgetting relative signs or sphericalization signs.

A rational doubled row of codegree eight now fails. If it has a nonzero pair value, it has an odd pair value and vanishes on $Y$ by its norm. Evaluating that pair square modulo two is impossible. Otherwise its value on $Y$ has absolute value two. Evaluating a pair times its dual requires an odd $Y$ coefficient, again impossible. Thus the only case has $k=3$ and no repetition, and the two distinct $T$ rows force degree two.
\end{proof}
\section{An exchange of two pairs and a conformal model}\label{sec:exchange}
The remaining two-pair problem has a natural subcase. Suppose $Y$ has dimension two, so $Y^2$ is the sum of the four lines. On pair averages its matrix is twice a symmetric nonnegative integral involution since the two entries in each pair agree. It either preserves both pairs or exchanges them.

\begin{theorem}\label{th:spin}
With four lines, two moving pairs, irrational $D$, trivial universal grading, $d_Y=2$ and $Y$ exchanging the pairs, there is exactly one Grothendieck ring. It has
\[
 G=C_2^2,\qquad d_P=d_Q=5+3\sqrt3,\qquad
 D=216+120\sqrt3,\qquad \max N_{ij}^k=4 .
\]
The two members of the first pair are self-dual. Those of the second pair are dual to one another. An involution of the conformal embedding $(A_3)_8\subset (D_{10})_1$ gives a model.
\end{theorem}
Here the constant term of $D$ follows from $D=8+4d_P^2$. See \sourcefile{verification/rank9/results/spin9.json}{results/spin9.json} for the table.

\subsection{Parameters and center rows}
Write $\overline P=P+P'$, $\overline Q=Q+Q'$, so $YP=\overline Q$, $YQ=\overline P$ and all four objects have the same dimension $d$. The product $PP^*$ has two lines and no $Y$, so $d^2=2+md$ for an integer $m$. Its norm rules out divisibility of $d$ by two. Proposition~\ref{prop:common} therefore gives distinct stabilizers generated by $h,j$ in the Klein group. In particular
\begin{align*}
 PQ&=Y+u\overline P+v\overline Q,\\
 PP^*&=1+h+(v+x)P+(v-x)P'+u\overline Q,\\
 QQ^*&=1+j+(u+y)Q+(u-y)Q'+v\overline P.
\end{align*}
Indeed $PQ$ is fixed by both lines. Use reciprocity and multiply by $Y$ to recover the sums of coefficients. Set $k=u+v$, $t=v-u$, choosing $v\ge u$. If $u=0$, the lines and the first pair are even, the second pair and $Y$ odd, impossible. We have
\[
 d=k+\sqrt{k^2+2},\quad L=2\sqrt{k^2+2},\quad D=4Ld,\quad
 \gamma=\frac1D-\frac1{D'}=-\frac{k}{4L},
\]
where $D'$ is the conjugate.
The left-right commutator of $h,h$ on $P$ is negative. Otherwise $P$ would admit a bimodule structure over $1+h$, again giving integrality of $d/2$. The same applies at $j,Q$. Thus the coefficients of the pair itself in either square with the dual are even by the determinant identity of \cite[Lemma 6.1]{R8}, so
\[
       x\equiv v,\quad y\equiv u\pmod 2 .
\]
A pair exchanged by duality has corresponding parameter zero by duality of $PP^*$ or $QQ^*$.

As in Section~\ref{sec:r137} one can take a positive spherical conjugate. The common signed dimension satisfies $e^2=2+2m'e$ with $|m'|\le k$. The norm of $8+4e^2$ in this quadratic algebra is $128(2+m'^2)$, using the square if rational. Integrality of the ratio to $D$ forces $|m'|=k$. Hence a conjugate is positive.

The two dimension rows, a character $B$ negative at both $h,j$ extending by zero, and three pairs of characters exhaust the irreducibles. We write $T,P,Q$ as row indices and $Z$ for the variable value. In the following table $\chi_P$ has kernel $\langle h\rangle$, $\chi_Q$ kernel $\langle j\rangle$.
\[
\begin{array}{c|c|r|c|c|c|c}
 i&G&Y&(P,P')&(Q,Q')&k_i&f\\\hline
 T&1&-2&(Z,Z)&(-Z,-Z)&t&4(2+|Z|^2)\\
 P&\chi_P&0&(Z,-Z)&(0,0)&x&2(2+|Z|^2)\\
 Q&\chi_Q&0&(0,0)&(Z,-Z)&y&2(2+|Z|^2)
\end{array}
\]
Here $Z^2=2+2k_i Z$ except when the indicated $P$ or $Q$ pair consists of nonself-duals, in which case $Z=\pm i\sqrt2$ in its own row. For $k_i\ne0$ the codegree belongs to the dimension field by \cite[Proposition 5.19]{LI}. Thus
\begin{equation}\label{eq:exchangefields}
 \Q(\sqrt{k_i^2+2})=\Q(\sqrt{k^2+2}),\qquad c=4\operatorname{sf}(k^2+2)
\end{equation}
with $c$ the conductor and $\operatorname{sf}$ the positive squarefree part. If $k_i=0$ the codegree is $16$ or $8$.

On a central simple let $a$ be the total dimension of lines and $Y$ in its restriction, $b$ the total multiplicity on the four others. The dimension is $a+bd$. At the vacuum, its mate $B'$, the $T$ rows, the $P,Q$ rows and $B$, the values of $a$ are respectively $1,1,1,2,4$, by $D/f$. For example if $Z=k_i+\rho\sqrt{k^2+2}$ with $\rho\in\Q^\times$ then in the $T$ case $D/f=d/(\rho Z)=1+(k-k_i/\rho)d/2$. For the other two types this expression doubles. The Gram matrix on the lines and $Y$ is \eqref{eq:137gram} in the order $1,hj,h,j,Y$, from the above products. In particular none of these induction labels contains $Y$. Each character pair has the same line content on both members since the $S$-transform of the induction of an involution is rational. The overlaps $1,3,3$ now force $B$ to contain all four lines. The negative commutator on $P$ contributes two negative signs at $h$ in the difference action of Section~\ref{sec:fourfixed}. Thus the $Q$ rows lie over $h$, and the $P$ rows over $j$.

\subsection{Fourier estimate and the odd case}
Write $\nu=\nu_2(Y)$, let $s$ be the sum of the four exterior indicators, $s_T$ the first pair sum minus the second, $s_P,s_Q$ the differences within pairs. Put $z=(e_0-e_{B'})/\sqrt2$. Its diagonal entries for $S,R=ST^2S$ are
\[
             \gamma,\qquad \delta=(4+2\nu)\gamma+s/(2L).
\]
For each $k_i\ne0$, order the two rows by decreasing $Z$ and take their normalized difference $z_i$. These vectors and $z$ are orthonormal in the twist-one space of the quadratic diagonal type of conductor $c$. The compression of $\sqrt c(2S+R)/2$ there is a contraction by \cite[Lemma 6.19]{LI}. Its corner $J$ on these vectors is real symmetric by the indicator formula and Galois transport. In particular
\begin{equation}\label{eq:exfour}
 \frac{((6+2\nu)k-2s)^2}{k^2+2}
 +\frac{((6-2\nu)t-2s_T)^2}{t^2+2}
 +\sum_{i=P,Q}\frac{16(k_i-s_i)^2}{k_i^2+2}
 \le \frac{256}{c},
\end{equation}
omitting terms with zero row parameter. Indeed this is the first-column estimate using differences of $1/f$ and $\chi(\boldsymbol\nu_2)/f$ as in \cite[Theorem 6.20]{LI}. Also if $k_i=0$ and $c\ne8$, the corresponding $s_i$ vanishes by membership of $\chi(\boldsymbol\nu_2)/f$ in the dimension field. For imaginary $Z$ this holds in any case.

The first term is at least $(4k-8)^2/(k^2+2)$. For $k\ge12$ this forces $c<24$. At $2\le k<12$ the same test leaves just $2,3,4,5$. At $2$ the parameters $|x|=|y|=1$ violate \eqref{eq:exchangefields}. At $3$ so does $t=1$. At $4$ one has $c=8$, forcing $t=x=y=0$. These are precisely $\mathrm{R9}\_2\_137$, $\mathrm{R9}\_2\_1607$, $\mathrm{R9}\_2\_1976$, according to the number of pairs exchanged internally by duality. Apply Theorem~\ref{thm:r137} and Corollary~\ref{cor:137dual}. The explicit identifications and the small inequalities can all be checked by \sourcefile{verification/rank9/checks/exchange.py}{checks/exchange.py}.

If $k$ is odd we have $c=12$, $k^2+2=3r^2$. Thus $k=5$ or $k\ge19$, by checking the intervening integers. The first term forces $\nu=-1$ since $(8k-8)^2/(k^2+2)>256/12$ for $k\ge5$. The second then forces $t=1$ since at $t\ge3$ it is at least $256/11$. One of $x,y$ is odd. For any nonzero such parameter its absolute value is one or at least five and $s_i$ is even. Its contribution is therefore at least $16/3$.

For $k\ge19$ we must have $s_T=4$. Indeed otherwise the first three contributing terms give at least
\[
             \frac{(4k-8)^2}{k^2+2}+\frac{32}3>\frac{256}{12}.
\]
At $k=5$ we have $u=2,v=3$, $|x|=1$, $y=0$ and $s_Q=0$. Then $s_T\le0$ fails already on the first two terms. If $s_T=2$ we must have $s=2$ by the same inequality with the third term. Thus the first pair has indicators $+1,+1$, the second $0,0$.

To exclude $s_T=4$ for any $k$, we have $s=s_P=s_Q=0$. The odd row parameter must be $\pm1$ by \eqref{eq:exfour}. Choose its sign positive by relabeling, and denote its index by $i$. Then $J_{zi}=-1/2$ and $J_{ii}$ is integral. To check the latter, let $A$ be the first induction label in that pair and $a',b'$ the $\chi_i$-weighted line sum and the corresponding pair difference of an inserted class. The $\sqrt{12}$-scaled difference of the two evaluations divided by their codegrees is $-a'/2+b'$. For $FA$ the line term vanishes, by the line contents above. For the second-indicator class with insertion $A$ it is $-2$, since on a line $g$ this class has coefficient $\chi_i(g)$ by $T^2 I(g)=I(g)$ in the rotation formula. The corresponding $b'$ is even since the pair has equal squares and the traces of the two involutions have the parity of those dimensions. Indeed $A$ has twist one, so the rotation operators on these two spaces are involutions. The dimensions agree by equality of the squares. This proves integrality including the factor $1/2$ on the indicator part. The contraction now gives $J_{ii}=0$. But $J_{zz}=-k/(2r)<-3/4$, contradicting the principal minor on $z,z_i$ of $1+J$.

\subsection{The even case and a second difference of characters}
The possible even conductor below $24$ for even $k$ is eight, since $k^2+2$ is twice an odd number. Write $k^2+2=2r^2$ with $r$ odd, $4\mid k$. Beyond the range checked already we have $k\ge24$. Inequality~\eqref{eq:exfour} gives $\nu=-1$ and $t=0$. Indeed a nonzero $t$ must be at least four, and the second term alone would be at least $32$.

Retain $W,V,P_2,E_3$ for the dyadic Weyl factor, odd Weyl factor, projection onto $T_2=1$, and projection to dyadic level at most eight as in Section~\ref{sec:eight}, using $P_2$ in place of $P$. In this subsection $T$ in a twist subscript always means the modular twist. The identities
\[
  (S(e_0+e_{B'}))_\ell=\frac{a_\ell}8,\qquad
  (8Sz)_\ell=\frac{b_\ell-k a_\ell/2}r
\]
give $V(e_0+e_{B'})=e_0+e_{B'}$. Indeed the support of the first transform has dyadic twist by the indicator formula on the subcategory of dimension eight. Also $v_2(D)=4$. As in Section~\ref{sec:eight}, the entries $j_\ell$ of $8Wz$ are integers. Here purely exterior labels need not have even $j_\ell$. Instead take the normalized difference $w$ of the two $T$ rows. Its codegree is sixteen so $Vw=w$ by \cite[Corollary 5.12]{LI}. We have $8Sw=\Delta_T$, the vector of pair totals on $P,P'$ minus those on $Q,Q'$. Since $V$ is integral at two, applying $V^{-1}$ to the congruence of the two transforms gives
\begin{equation}\label{eq:extrapar}
                j_\ell\equiv\Delta_T(\ell)\equiv b_\ell\pmod2 .
\end{equation}

Put $X=E_3z$, $U=\sqrt8 P_2Wz$, and $h_0=\|X\|^2=\|U\|^2=\sum_{T_2=1}j_\ell^2/8$. The second rotation bound gives
\[
      1-h_0\ \ge\ \sqrt2|\delta|
              \ \ge\ \frac{\sqrt2(k-4)}{4\sqrt{k^2+2}}>1/4.
\]
Hence $8h_0\le5$. The two opposite vacuum entries of $j$ are even by \eqref{eq:extrapar} and therefore zero since their squares sum to at most five. Thus $X\perp U$. For the odd compression $C$ on odd unipotent invariants of trivial odd diagonal type, the argument of Section~\ref{sec:eight} gives
\[
       \sqrt8|\gamma|=|\langle X,CU\rangle|\le 2h_0/3.
\]
The left side is greater than $1/3$, so $h_0=5/8$.

If $k_i\ne0$ for $i=P$ or $Q$, write $N=\|CU\|^2$, $b_0=\langle U,CU\rangle$. Projecting on $z,z_i$ gives
\[
   N=8\|\operatorname{pr}_{T=1}Sz\|^2
        \ge\frac{k^2}{8(k^2+2)}+\frac{k_i^2}{2(k_i^2+2)}
        >\frac{9}{16}
\]
since $|k_i|\ge4$. The spectrum $[-1/3,1]$ gives $N\le (2b_0+h_0)/3$ and $b_0>17/32$. By orthogonality this would give
\[
   \frac{3}{25}<8|\gamma|^2\le h_0N-b_0^2
       \le h_0(2b_0+h_0)/3-b_0^2<\frac1{12},
\]
impossible. Thus $x=y=0$.

For $i=P,Q$, let $\Delta_i$ be the difference of restriction multiplicities within that pair, and $w_i$ the normalized difference of its rows. We have $Vw_i=w_i$, $4Ww_i=4Sw_i=\epsilon_i\Delta_i$ with $\epsilon_i=1$ or $\mathrm i$. Each has primitive dyadic type of conductor eight (the odd sign at $-1$ is allowed for the imaginary case). The projection identity of \cite[Lemma 6.19]{LI} thus gives
\[
                  \sum_{T_2=1}\Delta_i^2\le 2.
\]
By \eqref{eq:extrapar} exactly one of the two sums is odd. That difference has singleton support there, on a self-dual label by duality, and is real. If the other difference has no entry at this position, $j$ is odd there. If it does, it too is real by self-duality of that position. It has two entries, and canceling the common entry leaves one position with odd $j$. Thus a real combination $w_*$ of differences of the same diagonal type as $z$ gives
\[
     U_*=\sqrt8 P_2Ww_*=\pm e_\ell/\sqrt2,\qquad |j_\ell|=1.
\]
This position is outside induction. Indeed the totals $b$ on its labels are $0,k,k/2,k,2k$ at the vacuum, its mate, the $T$ pair, the other pairs and $B$.

Now $U_*$ and $X_*=E_3w_*$ both have squared norm $1/2$, and both are fixed by $C$. They are orthogonal since $U_*$ has no induction entry and lies at level eight. On the relevant type the operator $\sqrt8 P_2 W$ compressed at $T_2=1$ is self-adjoint with square $E_3$. Consequently
\[
 \langle X,U_*\rangle=\langle U,X_*\rangle=0,\qquad
 |\langle X,X_*\rangle|=|\langle U,U_*\rangle|=1/4.
\]
Removing the components in their span decreases each squared norm of $X,U$ by $1/8$, preserves orthogonality and leaves $\langle X,CU\rangle$ unchanged. The bound on this pairing improves to $(2/3)(5/8-1/8)=1/3$, a contradiction.

\subsection{Constructing the survivor}\label{sec:spinmodel}
Take $u=2,v=3,x=1,y=0$ with $P,P'$ self-dual and $Q^*=Q'$. These are the only remaining data up to renaming the pairs and their members. To see existence, use the degree-zero category of modules of the conformal embedding
\[
                  (A_3)_8\subset (D_{10})_1
\]
as in the construction of $(6,345)$ in \cite[\S20.4]{R6}. Its four local lines are the unit, the vector and the two spinors. Its other objects are the free module on $101$ and its translate by a spinor, of dimension $d=5+3\sqrt3$. The lines form the Klein group, the vector fixing both nonlinear objects.

Identify the small Lie algebra with $\mathfrak{so}_6$. The embedding on the defining $20$-space is the traceless symmetric square of the defining $6$-space, of highest weight $020$. Indeed the vector of $\mathfrak{so}_6$ has weight $010$, and the $020$ at the lowest energy of the larger vector is given by the branching rule in \cite[p.~8]{CoqSch}. A reflection of the $6$-space gives an orthogonal involution of the $20$-space with precisely five negative eigenvalues, the five mixed tensors with one reflected factor. Thus conjugation gives compatible involutions of the two affine vertex algebras. On the extension this is an outer involution interchanging the two spinors. On the small algebra it preserves degree zero and fixes $101$.

This induces a coherent action of $C_2$ on the degree-zero module category. For detail, use the pullback construction in \cite[Theorem 59.17, second construction]{R8} for the other embedding $(A_3)_6\subset(A_9)_1$. The pullback comparison on the tensor product is the one from the universal intertwiner, since simultaneously pulling back all three modules preserves the intertwining operators. Applying it twice gives the original intertwiner. The large involution identifies the pulled-back extension algebra with the original one and squares to the identity. It transports the balanced products, hence gives the required action. The vector and both nonlinear objects are fixed as classes, since the free module is fixed and both spinors have the same translate on it.

Equivariantize. Each of the four fixed classes has two lifts because the stabilizer is cyclic. The two spinors give a single object $Y$ of dimension two. There are four lines, two pairs of dimension $d$, and multiplication by $Y$ exchanges the pairs, since the sign line fixes $Y$ and permutes the lifts. The grading is trivial. Indeed all four lines occur in $Y^2$, both pairs occur in the adjoint subcategory by forgetting the products with duals in $R(6,4)$, and then so does $Y$. Thus the necessity proof identifies the entire table, in particular the nontrivial duality without choosing signs of intertwiners. This proves Theorem~\ref{th:spin}.
\section{When the two-dimensional object preserves the pairs}\label{sec:ydiag}
\begin{theorem}\label{th:swap}
Suppose $D$ irrational with trivial grading, $Y^2=\sum_G g$ and $YP=P+P'$, $YQ=Q+Q'$. There is exactly one ring. It is the swap equivariantization of two half-$E_6$ factors, of dimension $96+48\sqrt3$ and multiplicity three.
\end{theorem}
\begin{proof}
Write $p=2d$, $q=2e$ for the dimensions on the two pairs. The coefficient of $Y$ in each of $PP^*,QQ^*$ is one, so both stabilizer commutators at the pairs are trivial by the determinant argument of \cite[Lemma 6.1(2)]{R8}. Thus $d,e$ are algebraic integers by passing to bimodules over the order-two stabilizers.

In the trivial line summand there is a row $T$ equal to $-2$ at $Y$ and zero on both pairs, of codegree eight. This also holds in the signed order, since the positive lift of $Y$ has dimension two and acts on the positive pairs with both signs positive. In either order two rows trivial on lines besides the dimension orbit are required. For common stabilizer this is Proposition~\ref{prop:common}. For distinct stabilizers $h,j$, the mixed form at $Y$ is nondegenerate by the Tambara--Yamagami rules. It is alternating since both diagonal values are trivial by the same determinant argument applied to $YP,YQ$. Thus the difference action over $h$ has two copies of the nontrivial character trivial on $h$ and one trivial copy. Over $j$ interchange $h,j$. Over $hj$ there is only the character negative on both. In particular the two trivial copies at $h,j$ cannot use the same label, since the twist-one overlap is $(1-1)/2=0$. The dimension orbit misses the other lines. The two rows are $T$ and a rational row $R$ with value $2$ on $Y$. Both orders are therefore quadratic. Lemma~\ref{lem:avg3} applies verbatim to the four-dimensional average with the two rational terms in place of one. Thus we take a positive conjugate.

Let $M,U$ be the total coefficients on the first and second pairs in $PP^*$, and $V,N$ those in $QQ^*$. The totals in $PQ$ are $U,V$ by rigidity and translation. On the three rows with $Y=2$ the halved values satisfy
\begin{equation}\label{eq:diagdim}
 2d^2=2+Md+Ue,\quad 2de=Ud+Ve,\quad 2e^2=2+Vd+Ne .
\end{equation}
The character $R$ has values $r,-s$ on the pairs, satisfying $rd-se=-2$ by orthogonality to the dimension.

\paragraph{A proper integral subcategory.}
Suppose one of $U,V$ vanishes, say $U=0$. Then $2d=V$, and $d=1$ or $2$ by integrality and the first equation. The rank-seven subcategory outside the second pair has dimension $8(1+d^2)$, so $d=1$ by \cite[Table 1]{R7}. Here $V=2,M=0$, $e^2=2+Be$ with positive integer $B=N/2$ by the trace. A common stabilizer is impossible. On the summand for its nontrivial quotient character the values $z,w$ on $P,Q$ satisfy $|z|^2=2$, $zw=nw$ with $n\in\Z$ by the products and the vanishing totals. Some $w$ is nonzero.

Now $D=8(2+e^2)$, $D/D'=e^2/2$. The vacuum mate $B_*$ has restriction
\[
              FB_*=1+\alpha Q+\beta Q',\qquad
              \alpha+\beta=B/4 .
\]
Indeed it contains the unit, which accounts for the whole rational part in the basis $1,e$. Put $B=2k$, so $k$ is positive and even, $r=\sqrt{k^2+2}$, $e=k+r$, $q=2e$ and $D=16re$. Since $QQ^*$ contains each of $P,P',Y$ once, their indicators are nonnegative and $\nu_2(Y)=1$ by \cite[Lemma 3.6]{R7}. Write $R_0$ for the dimension-weighted indicator sum on the integral subcategory, so $R_0\ge6$, and $s_Q$ for the sum of the two indicators on $Q,Q'$. On $z=(e_0-e_{B_*})/\sqrt2$ the two rotation entries are
\begin{equation}\label{eq:ydiagsmall}
       \gamma=-k/(16r),\qquad
       \delta=R_0\gamma+s_Q/(4r).
\end{equation}
In particular $1/D+1/D'=1/16$. For $c=4\operatorname{sf}(k^2+2)$ the even-conductor bound gives
\[
             c(k-1)^2\le16(k^2+2).
\]
At $k=6$ this fails, and for $k\ge8$ it gives $c<24$. As $k^2+2$ is twice an odd integer, we have $c=8$ except possibly at $k=2$.

\paragraph{A bound on the difference of the two coefficients.}
Put $w=\alpha-\beta$, so $|w|\le k/2$. The two rows of line type trivial on $j$ and negative on $h$ take values $Z,-Z$ on $Q,Q'$ and vanish on $Y,P,P'$. Their codegrees are $f=2(2+|Z|^2)$. For a lift $\sigma$ of the quadratic involution, symmetry of $S$ gives
\[
                    1+wZ=f/\sigma(f).
\]
If $w\ne0$ then $Q,Q'$ are self-dual since $FB_*$ is. Here $Z^2=2+nZ$ where $n$ is the coefficient at $Q$ minus that at $Q'$ in $QQ^*$. The two codegrees must be exchanged by $\sigma$. Thus $f/\sigma(f)=Z^2/2$, $n=2w$ and $\Q(\sqrt{w^2+2})=\Q(r)$. This excludes $k=2$, since then $|w|=1$.

We now have $r=\sqrt2\,u$ with $u$ odd, $4\mid k$, and $k=4$ or $k\ge24$ by the square test. At $k=4$ the field condition forces $w=0$. At $24$ it allows only $|w|=4$ if nonzero. But then $f f'=32(w^2+2)$ is divisible by three, whereas $N(D)=512(k^2+2)$ is not, contrary to integrality of $D/f$. In all cases $w=0$ implies $f=8$ on both rows. Indeed $n$ is even and the quadratic equation has irrational roots for any nonzero even $n$, giving irrational codegrees, which lie in $\Q(r)$ by \cite[Proposition 5.19]{LI}. A nonself-dual pair gives $Z=\pm\mathrm i\sqrt2$ and $f=8$ directly.

\paragraph{An integral dyadic projection.}
Use the local notation $W,V,P_2,E_3$ of Section~\ref{sec:exchange}. Write $a_i+b_iq$ for the dimension of a central simple, with $a_i$ the restriction dimension on the integral subcategory. Set $l=k/4$. Direct calculation gives
\[
 S(e_0+e_{B_*})=a/16,\qquad 8Sz=(b-la)/u .
\]
The integral subcategory has dimension sixteen. Its exponent is dyadic, so each column with $a_i>0$ has dyadic twist by the same positive indicator argument as in Section~\ref{sec:exchange}. Thus $V$ fixes $e_0+e_{B_*}$ and $a$. The entries of $8Wz$ are rational and integral away from two as in Section~\ref{sec:eight}, and integral at two by applying $V^{-1}$ to the second identity, since $u$ is odd. Put
\[
 J=8P_2Wz,\quad X=E_3z,\quad U=J/\sqrt8,\quad
 H=\|X\|^2=\|U\|^2=\|J\|^2/8 .
\]
By the local identities \cite[Lemma 6.19]{LI}, with $C$ the odd compression on upper invariants of trivial odd diagonal type,
\begin{equation}\label{eq:ydiaglocal}
 \sqrt8|\gamma|=|\langle X,CU\rangle|,\qquad
 1-H\ \ge\ \sqrt2|\delta|\ \ge\ \frac{6k-8}{16u}.
\end{equation}
In particular $H>0$, and $H\le2/3$ at four, $H\le1/2$ at $24$ and $H<1/2$ thereafter, using $(3k-4)^2-16u^2=k(k-24)$.

If $w\ne0$ we must have $k>24$, hence $H\le3/8$. But the normalized difference of the two $Q$ rows has inner product with $Sz$ equal up to sign to the difference of the two $1/f$. Since $|w|\ge4$,
\[
       H\ge\|CU\|^2
         =8\|\operatorname{pr}_{T=1}Sz\|^2
         \ge w^2/(2(w^2+2))\ge4/9,
\]
where $T$ denotes the twist. Here the two reciprocal codegrees differ in absolute value by $|w|/(4\sqrt{w^2+2})$. This proves $w=0$.

\paragraph{Parity and the position of the support.}
For the normalized difference $v$ of the $Q$ rows one has $4Sv=\epsilon\Delta$ with $\epsilon=1$ or $\mathrm i$ up to sign and $\Delta_i=[Fi:Q]-[Fi:Q']$ for the central label $i$. As the codegrees are eight, $Vv=v$ by \cite[Corollary 5.12]{LI}, and hence $V\Delta=\Delta$. The diagonal type of $v$ has dyadic conductor eight. As in \eqref{eq:extrapar},
\[
      \|P_2\Delta\|^2\le2,\qquad
      J\equiv P_2(\Delta-la)\pmod2 .
\]
For the congruence use $V^{-1}$ on $8Sz$ and $b\equiv\Delta$.

There are eight odd entries of $P_2a$. To check this, oddness comes entirely from the lines and their twists are $\pm1$. At twist one each of $h,j$ shares three distinct labels with the unit, namely its own pair of rows of codegree eight and one of $T,R$ in the notation of \eqref{eq:diagdim}. The two rows on the first pair also have codegree eight since $M=0$. The line $hj$ shares just the row negative on $h,j$. Thus precisely $0,B_*$ give odd counts on induction. Off induction the twist-one Gram matrix at $h,j,hj$ is
\[
                      \begin{pmatrix}3&0&1\\0&3&1\\1&1&4\end{pmatrix}.
\]
Indeed use $(L+H_{g,g'})/2$ from Section~\ref{sec:fourfixed} with the alternating form on $Y$ and the positive signs at the pairs, and subtract the shared labels. The first two rows have three disjoint single occurrences each. The third has four singles since it meets each other row once. Thus six more positions have odd counts.

If $l$ is odd then $\|J\|^2\ge8-2=6$, in contradiction to $H\le2/3$. Thus $l$ is even and $k\ge24$. Now $\|J\|^2\le4$ with at most two odd entries. Its two vacuum entries are opposite and even, hence zero. Therefore $X\perp U$ and \eqref{eq:ydiaglocal} gives
\[
                \frac{k}{8u}\le\frac23 H
\]
by the odd spectral bound of Section~\ref{sec:eight}. Since $k/(8u)>1/6$ for $k\ge24$, this forces $\|J\|^2=4$ and $k=24$. In particular $J=2\eta e_i$ at a single position, $\eta=\pm1$. We have $a_i=0$ since $a$ has trivial dyadic diagonal type and $J$ has nontrivial type. Equivalently use that $a$ is nonnegative and fixed by a signed diagonal permutation negating $J$.

\paragraph{The last local factor.}
Here $u=17$, $H=1/2$ and the only odd prime dividing $N(D)$ is $17$. Hence the spectrum of $C$ is in $[-1/17,1]$ by \cite[(6.17)]{LI}. Put $m=17\langle U,CU\rangle/H$. The vectors $X,U$ have the same diagonal entry for $C$, since the compressed dyadic operator $\sqrt8 P_2W$ on their type interchanges them and commutes with the odd action. Its square is $E_3$ by self-adjointness and the projection identity. Thus on the normalized pair the compression of $17C$ has diagonal $m$ and off-diagonal of magnitude $17\sqrt8|\gamma|/H=6$. In particular
\[
                      5\le m\le11.
\]
But $m=17 V_{ii}=\eta b_i/2$ by $VJ=P_2(b-la)/17$. Thus $\eta=1$ and $b_i=2m$.

Both bounds on $1-H$ in \eqref{eq:ydiaglocal} are equalities. Put $x=(1-E_3)z$. The dyadic second rotation is supported off $E_3$ with norm at most $1/\sqrt2$, and at the odd prime the second rotation has compression $C$ by the unit identity. Hence equality requires $\|Cx\|=\|x\|$, giving $Cx=x$ by the spectrum. Consequently
\[
          2V_{00}-1=\langle z,Vz\rangle
               =1-H+Hm/17,\qquad V_{00}=(51+m)/68.
\]
Integrality of $V_{00}$ at two gives $m\in\{5,9\}$, since $2m$ is an integer. Neither gives an integral $1/S_{0i}=68\sqrt2/m$, whose square must be a formal codegree of the center. This rules out the proper integral subcategory.
 The arithmetic and the Gram matrix are checked in \sourcefile{verification/rank9/checks/ydiag_local.py}{checks/ydiag\_local.py}.

\paragraph{A Fourier bound on the rational row.}
Suppose $UV>0$. Then $r,s$ are nonzero by \eqref{eq:diagdim}. $rd-se=-2$ rules out both values positive, and $-rs=Ur-Vs$ rules out both negative. Choose $r,s>0$ by exchange. Neither $d$ nor $e$ is rational.

Write $F=8+2r^2+2s^2$, $t=\Tr(1/D)=1/8-1/F$ and $B_0=|G[2]|$. As $R$ has two lines and the other dimensions are even, $D/(2F)$ is integral. Hence $D\ge 2t F^2$ by $N(D)\ge4F^2$. With $\gamma,\delta$ the two vacuum difference entries, $\nu_2(Y)=1$ by its multiplicity in $PP^*$. The remaining two indicator sums have magnitude at most two. Thus
\[
 |\gamma|=t-2/D,\quad
 |\delta-(B_0+2)\gamma|\le 4/\sqrt D+2/\sqrt F .
\]
Indeed $p/D+p'/D'=-r/F$ and $q/D+q'/D' =s/F$ by orthogonality. Apply Cauchy to the resulting pair terms. At $F\ge6400$ we have $D>10^7$ and $|\gamma|>.1248$, so these imply
$2|\gamma|+|\delta|>2/\sqrt8$ and $|\delta|>1/\sqrt5$, violating respectively the even and odd conductor bounds of \cite[Lemma 6.19]{LI}.

\paragraph{The finite arithmetic.}
With primes for conjugation, elimination using $rd-se=-2$ gives
{\small
\[
 -dd'=V/r=m,\qquad ee'=U/s=m-1,\qquad
 a=d+d'=(M+V-r)/2,\quad b=e+e'=(U+N+s)/2 .
\]}
Indeed for the traces take the traces of left multiplication by each averaged representative on the three-dimensional summand. For the first norm insert $e=(rd+2)/s$ in $2de=Ud+Ve$, and use the symmetric argument for the second. Hence $m$ is an integer at least two. Further
\[
 M=r+(sU-4)/r,\qquad N=(4+rV)/s-s .
\]
By \cite{BPS}, $D/(2d)$ and $D/(2e)$ are integral. Using $D=8(1+d^2+e^2)$ and the linear relation yields
\[
             m\mid16(s^2+4)^2,\qquad m-1\mid16(r^2+4)^2 .
\]
This bounds all parameters. The loops in \sourcefile{verification/rank9/checks/ydiag.py}{checks/ydiag.py} take $r,s$ with $F<6400$, these divisors and nonnegative integral $M,N$, integral $a,b$ with $a^2+4m$ nonsquare. Of $90$ such triples, $29$ have integral $D/(2F)$, using $\Tr D=8(4+a^2+b^2)$ and $N(D)=\Tr(D)/t$. One is $(r,s,m)=(2,1,5)$, where $D/F=(240+264d)/18$ is outside $\Z+\Z d$, contrary to $e=2d+2$ and restriction of the central label.

The others are $r=2k,s=2,m=2$ for $1\le k\le28$. Thus
\[
 d=k+\sqrt{k^2+2},\quad e=1+kd=d^2/2,\quad
 D=16(k^2+2)e,\qquad(M,U,V,N)=(2k,2,4k,4k^2).
\]
A common stabilizer is impossible. In the nontrivial quotient character summand the independent pair representatives $z,w$ satisfy $z^2=\pm 2+2az+2bw$, $zw=2cz+2fw$, $w^2=\pm2+2gz+2hw$ with integral coefficients after the factors of two, since the pair totals are even. In $(z^2)w=z(zw)$ the $w$ coefficients disagree modulo four. Thus $B_0=4$. In this new family, with $k$ as just defined, $q/D$ is rational, $\gamma=-k/(8\sqrt{k^2+2})$ and $p/D-p'/D'=1/(4\sqrt{k^2+2})$. The indicator sum at the first pair has magnitude at most two. Thus $2|\gamma|+|\delta|\ge(8k-4)/(8\sqrt{k^2+2})$ and $c(8k-4)^2\le256(k^2+2)$, for odd as well as even $k$. This leaves $k=1$ since $c\ge8$ and at $2,3$ the conductors are $24,44$.

The vacuum mate has dimension $7+4\sqrt3$. Evaluating its restriction at $T,R$ gives one at both, by the rational codegrees. Hence it contains no $Y$ and the two pair totals agree. Thus its restriction is $1+P+Q$ after choosing representatives, and all simples in the pairs are self-dual.

With distinct stabilizers, the two separate line character summands have $Z^2=2+nZ$ for the difference $n$ of coefficients on the corresponding pair. Here $n$ is even. The vacuum mate evaluates to $1+Z$ at this row, so the codegree is irrational. The other root $Z'$ must therefore give the conjugate codegree, and
\[
                1+Z=\frac{2+Z^2}{2+(Z')^2}=Z^2/2 .
\]
Both differences are two. This determines all products since the other pair has uniform coefficients and $PQ$ has uniform coefficients on both pairs.

Finally let the involution swap two copies of half-$E_6$, with simples $1,g,X$. The three diagonals each give two lifts and the three unordered distinct pairs each give one simple. The four lines are over $(1,1),(g,g)$. The orbit of $(1,g)$ gives $Y$, those of $(1,X),(g,X)$ give the first pair and the lifts of $(X,X)$ give the second. The sign interchanges these lifts, so $Y$ preserves both pairs as claimed. The squares with duals generate the whole ring by $X^2=1+g+2X$, first giving $Y$ and both lifts of $(X,X)$ from the latter square with dual, then the lines and remaining pair. This constructs the required ring.
\end{proof}
\section{Two distinct stabilizers with trivial pair commutators}\label{sec:distpos}
\begin{theorem}\label{th:distpos}
In the two-pair problem of Section~\ref{sec:fourtwo}, suppose $D$ is irrational, the universal grading is trivial, and the stabilizers are distinct. If both pairs have trivial mixed commutator on their stabilizer, the ring is the one in Theorem~\ref{th:swap}.
\end{theorem}

We prove $y=d_Y=2$. Throughout this proof assume $y>2$. Write $d=(y,p,q)$ with $p,q$ the dimensions of $P,Q$. The two pairs are fixed by $h,j$ respectively. Put $l=hj$. The other three characters of the Klein group are denoted by $\chi_P,\chi_Q,\chi_B$ with kernels generated by $h,j,l$ respectively. There is one row $B$ extending $\chi_B$ by zero, and two rows extending each of $\chi_P,\chi_Q$. These vanish outside the lines and their own pair, where they take values $Z,-Z$. On each pair these two choices solve $Z^2=2+n Z$ in the self-dual case, where $n$ is the difference of the two coefficients of the pair in the product with its dual, and $Z^2=-2$ in the other case. The codegree is $2(2+|Z|^2)$. If $n$ is odd, the rows are rational of codegrees six and twelve. Indeed for irrational roots $Z,Z'$ the quotient $Z^2/2$ of the codegrees would be a unit, impossible by its trace at odd $n$. For even $n$ the rows are conjugate. The same alternatives hold in the signed order, allowing a minus sign in the constant if the row values are purely imaginary, in which case the linear term vanishes.

\subsection{The incidences at two}
We use a simple block observation. In either order a row of codegree six on the first pair reduces at two to the character with pair values $(1,0)$ and zero on $Y$. Another row has the same reduction since the idempotent of this row alone has nonintegral unit coefficient. It cannot be any other nontrivial line type. It also cannot be from the dimension orbit. For the first pair this follows by integral divisibility of $p$ by two, using the bimodule over $1+h$, and in the signed order by the insertion calculation of \cite[\S23]{R8}. Even vanishing in residue suffices, which follows from the splitting of the insertion into two spaces of equal dimension. The second pair gives a disjoint requirement.

When both pairs have rational rows there must therefore be two distinct partners trivial on the lines. Only two places are available outside the dimension orbit in this four-dimensional summand, so each partner is unique. They are rational. Indeed the multiplicity of the trivial line type in the difference action is odd at some involution. As detailed below it is one plus the trivial-column contribution from $Y$ at $h,j$, and just this contribution at $l$. If both first columns are trivial so is the last. The dimension orbit misses these involutions, and a conjugate pair would contribute an even number everywhere by Section~\ref{sec:fourfixed}. In general, if the only candidate partners are two rational rows, both cannot reduce to the same six-row. Each partner has codegree twice an odd number from $4+y_0^2+2p_0^2+2q_0^2$ for its integral values on $Y,P,Q$, so three reciprocal weights cannot give an integral local trace. For the unique partner $A$ of a six-row $H$ of first-pair type we have, after passage to a positive conjugate,
\begin{equation}\label{eq:distloc}
                n_{H,g}+n_{A,g}=1+\chi_P(g),\qquad g=h,j,l .
\end{equation}
Indeed their decomposition column has two ones and is fixed by the dyadic factor by \cite[Theorem 5.11]{LI}. Take its inner product with $w_g$ and with $Sw_g$. The odd factors fix $w_g$ because its twists are dyadic and its transform has twist one. Before descent we use the following weaker statement on the sphericalization. For a residue character of the two quotient orders, the column consists of its lifts on both sectors. Consequently the argument first gives the sum of the two identities in \eqref{eq:distloc}. Each incidence vanishes at $j,l$ already by nonnegativity. At $h$ the six-row has odd multiplicity by the parity of its line count. Indeed the insertion argument gives $v_2(y)\ge1$, $v_2(p),v_2(q)\ge1/2$ for the spherical values, with $v_2(2)=1$. Thus $4\mid E$ and every nonline vanishes in residue. The six-row has dimension $E/6$ and contains the unit once. In the cases where this comparison is needed before descent there is only one first-pair row copy there. Thus it is the six-row copy. The same proof applies with pairs exchanged.

Here are the details determining the pattern. The form $b_Y$ is symmetric by duality. Think of its columns as characters. Over $h$ we count one trivial copy, one $\chi_P$ copy, and the column of $b_Y$ at $h$ in the difference action. Over $j$ the calculation uses $\chi_Q$, and over $l$ only the column of $b_Y$ occurs. No copy of $B$ can lie over $h$ or $j$. In the relative algebra the stabilized pair already supplies both left types positive on this involution, precluding a codegree-four row of twist one.

Thus in the basis $h,j$ the binary matrix of $b_Y$ is zero, diagonal of rank one, the exchange matrix, or the identity. For zero or diagonal of rank one, up to exchange take the first column zero. Both pairs of rows are rational since each line type occurs singly somewhere. Their two partners are the only available trivial-line rows. Hence by the two-sector sum of \eqref{eq:distloc} the trivial copies occur only at their respective involutions. At the zero form one of them would have to occur also at $l$. For the rank-one diagonal there are two trivial copies over $h$ in each sector, besides one $\chi_P$ copy, contradicting the two-sector sum four at $h$ since the $\chi_P$ copy is the six-row in each. This leaves
\[
       \mathrm A=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
       \mathrm I=\begin{pmatrix}1&0\\0&1\end{pmatrix}.
\]
In case $\mathrm A$ one trivial copy is required at each of $h,j$ and they are distinct since the twist-one overlap is zero. In case $\mathrm I$ the two pair types are rational and the preceding partner argument gives distinct trivial copies. Thus both orders have quadratic dimension orbit with two other rational rows $R,S$ on the trivial line summand. Apply Lemma~\ref{lem:avg3} with both rational terms to take a positive conjugate. Now \eqref{eq:distloc} applies directly whenever there is a six-row.

In both cases the line content is $1+l$ for $B$, $1+h$ for $R$ and $1+j$ for $S$, up to naming the latter two. In case $\mathrm A$ both first-pair rows lie over $h$, both second-pair rows over $j$. Indeed Galois symmetry gives this for conjugate rows, and in the rational case the odd multiplicity just proved uses one of two available places at the specified line. In case $\mathrm I$ the six-rows have this respective assignment and the twelve-rows the opposite one. In the last case each pair of rows has precisely one copy at each line by the difference action, and the six-row counts follow by \eqref{eq:distloc}.

\subsection{An estimate from the positive twist part of each line}
Use $R,S$ for the two rational rows and also for their triples of values. Write $\mathsf S$ for the modular matrix and $\mathcal R=\mathsf S T^2\mathsf S$. Let $F,G$ be the codegrees of $R,S$ with $F\le G$, renaming the lines if necessary. For $J=(\nu_2(Y),\nu_2(P)+\nu_2(P'),\nu_2(Q)+\nu_2(Q'))$, use the ordinary dot product in
\[
 b=(4+J\cdot R)/F,\qquad b'=(4+J\cdot S)/G,\qquad
 a=\mathcal R_{R,R}.
\]
For two rational induction rows these entries are real by the character formula for the inserted second rotation. The insertion has twist one, so the individual rotation traces are integers. At the two dimension positions the entries against a rational row agree by Galois symmetry. Elsewhere in the Gram estimate take real parts.

The operator $\mathcal R$ fixes $w_g$ and $\mathsf S w_g$ for all four lines by $\theta^2=1$ on the former and twist one on the latter, and self-duality of the lines. Thus it fixes each of the four sums by line type on induction. Its row at $R$ has entries $b,b$ on the two vacuum positions, zero at $B$, opposite entries within each nontrivial pair, and entries $a,1-2b-a$ at $R,S$. In particular
\[
            \mathcal R_{S,S}=a+2b-2b'\le1 .
\]
Outside induction, at twist $-1$, the entries of this row are purely imaginary. Indeed the inserted second rotation on such an object squares to minus one, and the character $R$ is rational. This permits the use of only the positive twist Gram matrix when taking real inner products with the $w_g$.

After deleting induction positions, the Gram matrix of the twist-one parts over $h,j,l$ is
\[
       M_A=\begin{pmatrix}3&0&1\\0&3&1\\1&1&4\end{pmatrix},
       \qquad M_I=\begin{pmatrix}2&1&1\\1&2&1\\1&1&4\end{pmatrix}
\]
by Section~\ref{sec:fourfixed}. In case $\mathrm I$ let $j_0$ be the real contribution to the overlap at $h$ from the two pair types. The cost in squared norm is at least $j_0^2$ by the opposite entries. In case $\mathrm A$ take $j_0=0$. With $d_0=1-2b-a$ and $v=(1-a-j_0,-d_0+j_0,0)^\top$, Bessel's inequality gives
\[
       1\ \ge\ 2b^2+a^2+d_0^2+j_0^2+v^\top M^{-1}v .
\]
Minimizing in $j_0$ in case $\mathrm I$, both cases give
\begin{equation}\label{eq:threegram}
        40a^2+80ab-50a+112b^2-80b+10\le0,\qquad
                  192b^2-80b-15\le0 .
\end{equation}
The last estimate, minimizing also over $a$, applies equally to $b'$.

\subsection{Explicit finite bounds}
Use the weighted form $\langle u,v\rangle=\sum w_i u_i v_i$, $w=(1,2,2)$. We have $F=4+\langle R,R\rangle$, $G=4+\langle S,S\rangle$, $\langle R,S\rangle=-4$. The dimensions $y,p,q$ are all divisible by two, the first by the full stabilizer, the others by the commuting pair actions. Here $p,q\ge2$ since the corresponding simple bimodules have dimensions $p/2,q/2$. Nondegeneracy of the form at $Y$ gives $4\mid[Y^2:Y]$ and even coefficients of each member of either pair in $Y^2$ by translation of insertion characters. Thus the rational values on $Y$ are even, and congruent to two modulo four if both pair values are even, by the $Y^2$ equation. In particular $F,G$ are even integers at least six.

Set $t=1/4-1/F-1/G=1/D+1/D'$ and $M=\operatorname{lcm}(4,F,G)$. The dimensions of the induction labels at $B,R,S$ are even by their two lines. Therefore $D/(2M)$ is integral and
\[
    D\ge 2t M^2,\qquad \gamma=2/D-t,\qquad
    \delta=-1+b+b'+2(4+J\cdot d)/D .
\]
The last identity follows by summing the second rotation at the vacuum over the trivial line type. Also $|4+J\cdot d|\le3\sqrt D$ and
$b\le(4+\sqrt{5(F-4)})/F$, with the analogous estimate on $b'$.

If $F\ge128$ we have $t\ge15/64$, $D\ge7680$ and $b,b'<.226$. Substitution gives $|\delta|>1/\sqrt5$, $2|\gamma|+|\delta|>2/\sqrt8$, impossible.

Suppose $G\ge4096$. Then $b'<.036$, $6/\sqrt D<.0036$ and $4/D<.000002$, using $t\ge1/4-1/6-1/4096$. We claim $b\le1/2$. First $b<.55$ by \eqref{eq:threegram} and $a\le1-2b+2b'$. Indeed at $b=.55+x$ with $x\ge0$ the upper bound $1.072-2b$ on $a$ is below the vertex $5/8-b$ of the quadratic. Its value at this upper bound is $112x^2+1436x/25+248/3125>0$. For $F\ge32$ use $(4+\sqrt{5(F-4)})/F<1/2$. For smaller even $F$ an even numerator strictly between $F/2$ and $.55 F$ requires $F=22,26,30$. In all three cases $4+|R_1|+2|R_2|+2|R_3|\le F/2$ by listing $R_1^2+2R_2^2+2R_3^2=F-4$ with even $R_1$. This proves the claim.

Also $b+2/F\le .75$, using the even numerator at $F=6$. Thus $|\delta|>1-.5-.036-.0036>1/\sqrt5$ and
\[
     2|\gamma|+|\delta|>1.5-.75-.036-.0036-2/4096-.000002>2/\sqrt8 .
\]
Hence
\[
                       6\le F<128,\quad F\le G<4096 .
\]
These bounds use only the two rational rows, the small line Gram matrices and \cite[Lemma 6.19]{LI}. The eliminations and scalar inequalities are checked in \sourcefile{verification/rank9/checks/dist_bounds.py}{checks/dist\_bounds.py}.

\subsection{The search on the averaged summand}
We give the arithmetic enumeration in \sourcefile{verification/rank9/checks/dist_again.py}{checks/dist\_again.py}. Take integral triples as above. Their two pair entries cannot both be odd, by $PQ$ at an even $Y$ value. Each pair has at most one odd evaluation in the two triples by the unique partner argument. If there is an odd evaluation, that pair is self-dual with an odd coefficient of one member in the product with its dual, so its indicator sum is nonnegative. In enumerating triples, use the lower bounds on the positive dimensions for the equations $\langle R,d\rangle=\langle S,d\rangle=-4$. Permute the pair positions so the first pair entry of $R$ is larger in lexicographic order on parity, absolute value and value.

Let $V$ be the primitive integral vector perpendicular to both triples, with sign chosen nonnegative throughout. This is necessary since $d-d'$ is nonnegative by Perron domination. This leaves $83\,675$ ordered pairs of triples. The dimension orbit, $R$ and $S$ are four orthogonal rows with weights $4,1,2,2$ on the averaged basis. Taking determinants shows that $N(D)FG$ lies in the squareclass of the field discriminant $c$.

Write $L=\langle V,V\rangle$ and
\[
 \beta=-(R/F+S/G)/t,\qquad d=\beta+\lambda V,\qquad
 \lambda\lambda'=-1/(Lt),\quad u=\lambda+\lambda'>0 .
\]
These follow by orthogonality and $D>D'$. In particular
\begin{align*}
 Z_i&=\Tr(d_i)=2\beta_i+uV_i,&
 N_i&=N(d_i)=\beta_i^2-V_i^2/(Lt)+u\beta_i V_i,\\
 A&=\Tr D=4/t+Lu^2,& N(D)&=A/t .
\end{align*}
A constant dimension is a positive even integer. If only $Y$ is nonconstant, all the other simples form a subcategory since $y$ is irrational. This contradicts Proposition~\ref{prop:delete} by the number of lines. If $\beta_i V_i\ne0$ choose such an index and take the positive and negative divisors
\begin{equation}\label{eq:rankfourdiv}
            N_i\mid \big[4(FG/w_i-GR_i^2-FS_i^2)\big]^2 .
\end{equation}
Indeed let $V_0$ be the vector with entries
$2(R_2S_3-R_3S_2),R_3S_1-R_1S_3,R_1S_2-R_2S_1$ using indices $1,2,3$. Its squared length is $L_0=FG-4F-4G$. Completing the square gives
\[
 (V_0)_i^2 D=L_0 d_i(d_i-2\beta_i)+4(FG/w_i-GR_i^2-FS_i^2).
\]
Here $L_0\beta_i$ is integral by its formula. Apply \cite{BPS}, then take norms. Thus \eqref{eq:rankfourdiv} directly determines finitely many trials for $u$. The one case without a usable index is handled below.

Require all $N_i$ divisible by four and satisfying \eqref{eq:rankfourdiv}. Also $4\mid Z_i$. Indeed $\mathsf S$ between $B$ and $R,S$ or either pair row is zero by line contents. Fourier inversion at $B$ therefore gives multiplicity $Z_i/4$ on each corresponding object from the two dimension rows. At the vacuum mate subtract the unit row before inversion. The total coefficient on orbit $i$ is $w_i(d_i-d_i^\prime)(1/D^\prime-1/D)=w_i t u V_i\in\Z$. Check the traces and norms of $D/(2M),D/d_i$ and the trace of $D/D'$. Here $\Tr(D/d_i)=A\beta_i/N_i$. Check also the nonsquare discriminant and the determinant squareclass above.

For the enumeration write $H=L_0$, $V_0=\pm zV$, $B_i=H\beta_i$, $\sigma=H\lambda$, $U=Hu$. Thus $\sigma^2=U\sigma+4FGz^2$. Put $h=\gcd(V_1,2V_2,2V_3)$. The vacuum mate condition and the norms give
\[
 U\in(4FG/h)\Z_{>0},\qquad H^2N_i=B_i^2+B_iV_iU-4FGz^2V_i^2 .
\]
Thus we can recover $U$ from one signed divisor in \eqref{eq:rankfourdiv} and test all coordinates by integer arithmetic. Apart from the separate family, $65$ choices pass the trace and norm conditions on the three simple dimensions, and $16$ remain after the global tests.

For each of these, solve for products on the averaged basis using the two rational rows and the two coordinates in $1,\sigma$ of the dimension row. Equivalently the ten symmetric moments are
\[
  \frac{R_iR_jR_k}F+\frac{S_iS_jS_k}G+t\beta_i\beta_j\beta_k
  +\frac{\beta_i V_j V_k+\beta_j V_i V_k+\beta_k V_i V_j+uV_iV_jV_k}L .
\]
This is just the sum of the four triple products divided by codegree. To get the total coefficient of orbit $k$ multiply by $w_k$. In lexicographic order the ten moments must be
\[
       m,n,\ell,a_1,b_1,c_1,M_P/2,u_1,v_1,M_Q/2 .
\]
All are nonnegative with integer named parameters. Here
\begin{align*}
 Y^2&=\textstyle\sum_g g+mY+n\overline P+\ell\overline Q,&
 YP&=nY+a_1\overline P+b_1\overline Q,\\
 YQ&=\ell Y+b_1\overline P+c_1\overline Q,&
 PQ&=b_1Y+u_1\overline P+v_1\overline Q .
\end{align*}
In $PP^*$ the $Y$ coefficient is $a_1$, first-pair total $M_P$, each second-pair coefficient $u_1$, and symmetrically for $QQ^*$. Use $4\mid m$, $2\mid n,\ell,b_1$, the last from $PQ$ since $y/2$ is a unit at two by $Y^2$. This leaves fourteen trials. Test the exact $\gamma,\delta$ with all the indicator choices including positivity on odd multiplicities in a product with its dual. Indeed
\[
  \gamma^2=(A^2-4N(D))/N(D)^2,\qquad
  \delta/\gamma=4+J\cdot\big(\beta-2V/(Ltu)\big).
\]
Use \cite[Lemma 6.19]{LI}, in particular $c(4\gamma+\delta)^2\le9$ when $c\equiv5\bmod8$, and the last inequality of \eqref{eq:threegram} on both rows. A second calculation in \sourcefile{verification/rank9/checks/trivial4.py}{checks/trivial4.py} applies conductor estimates first and evaluates the moments directly. Both give the following five ordered trials, displayed up to exchange of pairs and rational rows.
\[
\begin{array}{c|c|c|r|c|c}
 F,G&R&S&A&c&J\\\hline
 10,10&(-2,1,0)&(2,0,-1)&2080&104&(1,2,2)\\
 18,18&(-2,1,2)&(2,-2,1)&9360&13&(1,0,2)\\
 6,24&(0,-1,0)&(2,2,-2)&960&40&(1,2,0)
\end{array}
\]

\subsection{The three isolated cases}
At $F=10$ a pair has odd total and therefore gives a codegree six. But $N(D)=41600$ is prime to three. At $(6,24)$ we have
\[
 y=10+4\sqrt{10},\quad p=2,\quad q=8+2\sqrt{10},
 \qquad D/24=20+6\sqrt{10}.
\]
The row at $24$ has two lines, so its restriction has one $Y$, one member of the second pair and no first-pair member by the two coefficient equations. Yet $M_Q=6$. Any nonzero even difference with absolute value at most six gives codegrees outside $\Q(\sqrt{10})$ by the equations for $Z$. Thus the second pair rows have values $\pm\sqrt2$ or $\pm\mathrm i\sqrt2$ there. Their entries against this restriction are irrational, contradicting symmetry with the rational row at $24$.

At $F=18$ consider the first pair. Its two rows have codegrees six and twelve since $M_P=17$. Its objects are self-dual and the indicators are opposite. Denote the six-row label by $H$ and the twelve-row label by $H'$. At two $H$ is paired with $R$ by reduction. At three $H,H'$ give one decomposition column, since the nontrivial line type splits off integrally there and the two values of $Z$ coincide in residue. For the local Weyl factors $W$ at two and $V$ at three we have
\[
    W(e_H+e_R)=e_H+e_R,\qquad V(e_H+e_{H'})=e_H+e_{H'} .
\]
All three labels are rational. The entries of $2We_H,3Ve_H$ are integers by \cite[Lemma 2.6 and Theorem 3.2]{LI}, using the defects one at the corresponding primes. If the local Weyl transform of $e_H$ were supported on local twist one, the local factor would fix it, impossible by \cite[Corollary 5.12]{LI}. Thus $3V_{HH}$ is one or two since the two distinguished entries sum to three and the squared norm is nine. This makes $H$ a height-zero position of a block of defect one at three by \cite[Theorem 3.2]{LI}. In particular $V_{0H}=0$ since $v_3(D)=2$.

Likewise $2We_H$ has ones at $H,R$ and two more entries $\pm1$. Their local twists are opposite by $WT_2W=T_2^{-1}WT_2^{-1}$ at $H,H$ and symmetry. Thus their squared twists have a common value $\xi$. Since $W^2e_H=e_H$, the dyadic second rotation sends
\[
   e_H\ \longmapsto\ (1+\xi)e_H/2+(1-\xi)e_R/2 .
\]
It commutes with $V$ and is integral at three. But $Ve_R$ has minimum valuation $-2$ and $Ve_H$ minimum $-1$. Hence $\xi=1$, since a nonzero difference of these dyadic roots is a unit at three. At every prime other than three the local second rotation therefore fixes $e_H$, and at three the unit-parameter second rotation agrees with $V$ between upper-unipotent invariants of trivial diagonal type. Therefore $\mathcal R_{0,H}=V_{0H}=0$. The two opposite indicators require $\mathcal R_{0,H}=\pm1/3$, a contradiction.

\subsection{The last family and a lift forced by Verlinde}
The index selection fails only at $R=(0,-1,0)$, $S=(-2,2,0)$ after the constant and corank tests. Then $y=6$, $p=2$ and $q$ is irrational. The integral subcategory $\mathcal A$ has dimension $48$ and is row 26 in \cite[Table 1]{R7} by its Klein line group. Equivalently the product formulas give $PP^*=1+h+P$ up to naming the pair, $Y^2=\sum g+4Y+2\overline P$, $YP=2Y$ and
\[
       YQ=3\overline Q,\quad PQ=\overline Q,\quad
       QQ^*=1+j+3Y+\overline P+\text{second-pair terms}.
\]
The first-pair members and $Y$ have positive indicators by odd multiplicity in $QQ^*$. Put $q^2=24+Nq$. Then $D=48+2q^2$ and $D/D'=1+(N/24)q$. Thus $N=24k$ by restriction of the vacuum mate, with $k>0$. The conductor is $24\operatorname{sf}(6k^2+1)$. On the vacuum difference the entries are
\[
     \gamma=\frac{-k}{2\sqrt{576k^2+96}},\qquad
     \delta=18\gamma+\frac{\nu_2(Q)+\nu_2(Q')}{\sqrt{576k^2+96}} .
\]
Consequently $c(10k-2)^2\le4(576k^2+96)$, giving $k\le10$ and then only $k=2$ by substitution.

We use the first Verlinde coefficient of Section~\ref{sec:r137} with a different integral subcategory. Here $q=24+10\sqrt6$, $D=96(1+q)$. For each central simple write its dimension $a+bq$ with $a$ the restriction dimension on $\mathcal A$ and $b$ the total outside it. The vacuum and mate $U$ give entries
\[
 s=\frac{a+bq}{D}=\frac{a+(b-a)2\sqrt6/5}{96},\qquad t_1=s'.
\]
For $a>0$ modular Galois pairs $(a,b)$ with $(a,2a-b)$ in equal counts, since $s+t_1=a/48$ fixes the Galois sign. The positive norm-one unit $t_1/s$ lies between $D'/D$ and $D/D'=49+20\sqrt6$. Thus the shifted eigenvalue $C=1+t_1/s$ is $2$, $6\pm2\sqrt6$ or $50\pm20\sqrt6$ by the Pell equation. The middle pair occurs at $(6m,m),(6m,11m)$, the last at $b=0,2a$. At $a=0$ we have $C=0$.

Write $L$ for the sum of $a^2$ over $b=0$, and $J_0$ for the sum of $m^2$ over positions with $(a,b)=(6m,m)$. Orthogonality and Verlinde give
\[
        \sum a^2=2\cdot48^2,\qquad
        N_{UU}^U=\sum \frac{t_1^3}s
                   =\frac{\sum a^2 C}{48^2}-4
                   =\frac{L+3J_0}{24}.
\]
In particular $3\mid L$. The integral central objects form a fusion subcategory. Forgetting on it is fully faithful as in Lemma~\ref{lem:137lines}. Indeed only the unit of these objects lies in $I(1)$, since the two rational rows and the nontrivial line types have rational or at most quadratic codegrees, and none of their dimensions is integral. To check the last point for a possible irrational pair codegree, the $Q$ difference has absolute value at most $48$ and its codegrees are $f=2(2+Z^2)$. If $D/f$ is rational, comparison of the traces of the ratios $f/f'$ and $D/D'$ forces the difference to have square $192$. This is impossible.

Hence the image is a fusion subcategory of $\mathcal A$ whose dimension is divisible by three. It contains a nonline and therefore $h$ by the products with duals. Let $H$ lift $h$. Its twist is one. Indeed the six-row of first-pair type occurs over $h$ by \eqref{eq:distloc} and is positive on $h$. Its translate by $H$ lies over the unit and has twist one, and its double braiding with $H$ is trivial by the character formula. By full faithfulness $H$ has order two. Pass to modules over the central boson algebra $1+h$. The lines give two free images. The fixed $Y,P,P'$ each split into two simples, and the second pair gives just one further simple since $h$ interchanges it. The result has rank nine with a subcategory of rank eight and dimension $24$, the remaining object of dimension $q$. This contradicts Proposition~\ref{prop:delete} and proves Theorem~\ref{th:distpos}. \hfill$\square$
\section{Distinct stabilizers with exactly one negative sign}\label{sec:oneminus}
\begin{theorem}\label{th:oneminus}
Suppose the stabilizers are distinct in Section~\ref{sec:fourtwo} and precisely one pair has a negative commutator on its stabilizer. At irrational global dimension with trivial grading, the unique ring is that of half-$E_6$ times $\Rep(S_3)$, namely $\mathrm{R9}\_2\_79$.
\end{theorem}

Use the notation of Section~\ref{sec:distpos}, with the negative sign at $Q$. The determinant lemma of \cite[Lemma 6.1(2)]{R8} makes $c_1$ and both second-pair coefficients in $QQ^*$ even. The same holds in the signed order by reduction. In particular the two rows of type $\chi_Q$ are conjugate. Write $H,H'$ for the rows of type $\chi_P$ once their rationality is proved.

\subsection{Field and reduction at two}
Work in either order for now, using dimensions of positive lifts in the signed one. At any dyadic place,
\[
       v(y)\ge1,\qquad v(p)>0,\qquad v(q)=1/2.
\]
Indeed in spherical dimensions the four insertion eigenspaces for $Y^*Y$ have equal dimension by vanishing of partial traces. The same two-space argument for $P^*P$ suffices for $p$. In the ordinary category $P$ is a bimodule over $1+h$ since its actions commute. For $Y$, take on the left the algebra supported on its stabilizer with cocycle chosen by the stabilizer isomorphisms. The product of this module with its dual has dimension $y^2/4$ in the dual category. If an involution lies in the radical, the corresponding right action commutes with the entire left action. These give a simple bimodule with normalized dimension $y/\sqrt8$. With zero form use both entire stabilizers to get $y/4$. Integrality again follows by multiplying by the dual, since the product has dimension $y^2/8$ or $y^2/16$ in a fusion category. Finally use
\[
                 q^2=2+c_1y+2v_1p+M_Qq
\]
with the even coefficients just noted. First $q$ vanishes in residue and then $v(q)=1/2$.

In the difference action over $j$ there is already one $B$ and one $\chi_P$ from the second pair. A second $B$ is impossible. Over $h$ no $B$ occurs by the relative calculation with the first pair. Thus the form is zero, diagonal of rank one, $\mathrm A$ or $\mathrm I$ as before. A single $\chi_Q$ copy is impossible anywhere, so only the zero form and $\operatorname{diag}(0,1)$ survive. In each, the first pair type occurs singly over $h$, so its two rows are rational of codegrees six and twelve respectively. Use $H$ for the six-row. Choose $P$ so $H(P)=-1$. The first pair is self-dual. The dimension orbit has even size by the half valuation, and misses the two trivial-line copies at $h$. Thus it has size two in either order. Indeed it cannot use all four positions, and the occurrences over $h$ need not be assumed distinct for this conclusion. Here the ordinary dimension field is the global field by trivial grading. For the signed field use also the inclusion $\Q(D)\subseteq\Q(e)$ in the proof of \cite[Proposition 5.19]{LI}, for signed dimension character $e$.

The two remaining trivial-line rows will be called the residual rows. Any rational such row with even value at $Y$ must have even value at $Q$ and odd value at $P$, by $QQ^*$ modulo two and four respectively. It reduces with $H$, and its codegree has valuation one. As before, the six-row needs a partner, but two such rational partners are impossible by the sum of reciprocal codegrees.

\subsection{Zero form}
The trivial type occurs twice at $h$ and once each at $j,l$. Hence the residual rows are rational. As in Theorem~\ref{th:distpos} take a positive conjugate. Write $R$ for the row odd on $Y$ and $S$ for the partner of $H$. The row $R$ has odd codegree $F$, hence is fixed by the local factor at two. Pairing with the line vectors as in \eqref{eq:distloc} gives line content all four lines. The remaining line contents are $1+h$ for $S,H$, $1+j$ for $B,H'$, and just the unit for either $\chi_Q$ row. Write $G$ for the codegree of $S$. Thus $F\ge5$ is odd and $G\ge6$ is twice an odd number.

Use $b,b'$ as in Section~\ref{sec:distpos}, without ordering the codegrees. We have $b=1/F$ by \cite[Proposition 5.13]{LI} at the row $R$, since all twists on its transform have odd order. We claim $b'\le 7/13$. The residual positive twist Gram matrix at $h,j,l$ is
\[
                M=\begin{pmatrix}3&0&1\\0&1&1\\1&1&4\end{pmatrix}.
\]
As in the proof of \eqref{eq:threegram}, let $a=\mathcal R_{S,R}$ and $j_0=\mathcal R_{S,H}=-\mathcal R_{S,H'}$. Put $v=(2b'-j_0,-a+j_0,-a)^\top$. The $S$ row gives
\[
  1\ge 2(b')^2+a^2+(1-2b'-a)^2+2j_0^2+v^\top M^{-1}v
     \ge (117(b')^2-50b'+12)/19
\]
by minimization. This proves the claim. File \sourcefile{verification/rank9/checks/one_bounds.py}{checks/one\_bounds.py} checks the quadratic forms and the numerical bounds in this section.

Let $M_0=\operatorname{lcm}(12,F,G)$ and $t=1/4-1/F-1/G$. Integrality of $D/M_0$ gives $D\ge tM_0^2/2$. Since the conductor $c$ is even by the valuation of $q$, the rotation estimate gives
\[
   \frac32-\frac3F-b'-\frac2G
         \le \frac{2}{\sqrt c}+\frac4D+\frac6{\sqrt D}.
\]
If both codegrees are at least $100$ then $b'<.27$ by Cauchy and $D\ge1150$, impossible. If one is at least $1024$ then $t>.049$ and $D>25000$. For $F\ge1024$, use $b'+2/G\le.69$ by the Gram bound with even numerators at $G=6,10$ and $G\ge14$ otherwise. For $G\ge1024$ use $3/F\le.6$ and $b'<.075$. Both give contradictions.

File \sourcefile{verification/rank9/checks/oneminus.py}{checks/oneminus.py} performs the arithmetic of Section~\ref{sec:distpos} within these bounds. The differences in the filters are as follows. The $Q$ values are even. The $P$ indicator sum is $0$ or $2$ since $PP^*$ has odd first-pair total. Require $\beta_i$ a positive multiple of four or two for constant $y,p$ respectively. Require $v_2(N_q)=1$, $16\mid N_y$, $4\mid N_p$ and $\Tr(y)\in4\Z$. The last follows from $y/4$ integral. For the vacuum mate the totals are $w_i t u V_i$ as before, using trivial line summand and summing over members. Use $D/M_0$ and the divisibilities and moments above. Of ten row choices six pass the constant checks. No isolated trial survives, and the only case with no selectable index in \eqref{eq:rankfourdiv} gives $y=4,p=2$ with $q$ irrational. This requires an integral rank-seven subcategory of dimension $28$ with four lines, absent from \cite[Table 1]{R7}.

\subsection{Rank one and a trace measured at two primes}
Here the form is $\operatorname{diag}(0,1)$. In either order $[Y^2:Y]$ is even by the determinant lemma, so all trivial-line rows reduce to zero on $Y$, hence also on $Q$. At $P$ they reduce to zero or one by the odd first-pair total. Thus the residual rows $T,T'$ are conjugate, since two rational ones are impossible. Both reduce with $H$. Indeed at an unramified dyadic place reduction to zero on $P$ would force valuation $1/2$ on $Q$ as for the dimension rows. In the ramified case the reductions coincide and $H$ needs a partner. In fact the residual quadratic field is ramified at two. To see this, write the two evaluations on $Q$ as $q_T,q_{T'}$. If the field were unramified, both would be divisible by two, as would the evaluations on $Y$. Then the two codegrees are twice units with the same residue after dividing by two, since $P$ reduces to one. Their reciprocal sum plus $1/6$ could not be integral at two.

Consequently $H,T,T'$ form one decomposition column in both orders. Dyadic transfer \cite[Theorem 5.15]{LI} equates the sums of the two residual reciprocal codegrees. The trivial line weights total $1/4$, so the dimension pairs have equal reciprocal sums as well. By \cite[Proposition 5.19]{LI} pass to a positive conjugate. The trivial copies are now over $h$ only, one for each of $T,T'$. Put
\[
                       z=e_H+e_T+e_{T'} .
\]
As in \eqref{eq:distloc}, local invariance of $z$ gives line counts $(1,1,1)$ at $h,j,l$ for $H$. Thus $H'$ occurs only at $j$ besides the unit. The same is true of $B$. The $\chi_Q$ rows have only the unit.

Let $W$ and $V$ be the local Weyl matrices at two and three. The column $2We_H$ is integral rational of squared norm four, by \cite[Lemma 2.6 and Theorem 3.2]{LI}. The entries at $T,T'$ agree by dyadic inertia. Taking the inner product with $z$, they are both one with zero at $H$, since $e_H$ cannot be fixed. Two other entries are $\pm1$. Their local twists are both $-1$ by the $H,H$ entry of $WT_2W=T_2^{-1}WT_2^{-1}$. Hence with $P_2$ the projector on dyadic twist one,
\[
                  e_T+e_{T'}=2P_2 W e_H .
\]
Every local factor outside two and three thus fixes the sum since it fixes $e_H$. We obtain
\[
        3\mathsf S z=3Vz=(1+2P_2 W)\,3Ve_H .
\]
This vector is rational by Galois invariance of the source. It is integral away from three by the middle expression and integral at three by the last one, as $3Ve_H$ is integral. In the vacuum coordinate it equals
\[
       3(1/6+1/f_T+1/f_{T'})\ \in\ (1/2,5/4).
\]
Thus
\begin{equation}\label{eq:two3trace}
              \frac1{f_T}+\frac1{f_{T'}}=\frac16,\qquad
              \frac1D+\frac1{D'}=\frac1{12}.
\end{equation}
This step uses local invariance on one side and the denominator of a single small row on the other. No bound on $D$ was needed.

\subsection{A simultaneous Fourier cutoff}
Put $F=f_T\ge f_{T'}=G$. Then $F+G=6b$ and $FG=36b$ for an integer $b\ge4$, since $b=2+F/G+G/F$ by the $d$-number property. Suppose $b\ge120$. Then $D\ge F>6(b-2)\ge708$. In particular $F$ is irrational, and the residual field equals the dimension field by \cite[Proposition 5.19]{LI}. Apply \cite[Theorem 6.20]{LI} simultaneously on the two conjugate pairs to $2\mathsf S+\mathcal R$. For the two differences $x_1,x_2$ of
\[
               (6+J\cdot d)/D,\qquad (6+J\cdot T)/F
\]
from their respective conjugates, we have $x_1^2+x_2^2\le 4/c$, $c\ge8$. The four terms before differencing sum to $3/2$ by character orthogonality. Hence
\[
       1\ge |x_1+x_2|\ge
          3/2-4/D-6/\sqrt D-4/F-6/\sqrt F>1,
\]
a contradiction. This forces $b<120$.

Write $T=r+\sqrt{s}\,v$ on the three nonlinear orbits, where $s$ is squarefree and two or three modulo four by ramification. Thus $r,v$ are integral triples, and
\[
 \langle v,v\rangle=3b/(2s),\quad
 \langle r,r\rangle=3b/2-4,\quad
 h_0=2\langle r,v\rangle\ge0,\qquad s h_0^2=9b(b-4).
\]
We may orient $v$ either way if $h_0=0$. Require the residue triple $(0,1,0)$. In particular $b$ is even by the integral squared length of $r$. Take $R=T,S=T'$ in the arithmetic of Section~\ref{sec:distpos}. Its formulas hold by conjugation with
\[
 t=1/12,\qquad \beta=-2r+2h_0s\,v/(3b),
\]
and $V$ is now the primitive vector perpendicular to $r,v$. The norm divisor \eqref{eq:rankfourdiv} still applies, as the expressions in the square and $L_0\beta_i$ are rational algebraic integers, and $(V_0)_i^2$ is an algebraic integer. As previously, the divisors of any nonzero usable constant give finitely many trials. Take $8\mid N_y,4\mid N_p,v_2(N_q)=1$. The character $B$ contains $1+j$. By symmetry of $\mathsf S$, its entries against $H,H',T,T'$ vanish, using their line contents. Thus by inversion the total at $Y$ is $\Tr(y)/4$, each first-pair coefficient $\Tr(p)/4$ and the second-pair total $\Tr(q)/2$. Require these to be integers. For the determinant condition $s$ is the squarefree part of $(\Tr^2D-4N(D))N(D)b$, by taking determinants with both character pairs.

In \sourcefile{verification/rank9/checks/onequad.py}{checks/onequad.py}, of $102$ triples of row data, $21$ remain after the direction and constant tests. Of these $15$ give the same linear family below. In the rest only one set of moments survives. It gives
\[
 \begin{aligned}
  (y,p,q)&=(6+2\sqrt3,6+4\sqrt3,5+3\sqrt3),\\
        D&=324+180\sqrt3=2F,\qquad c_1=v_1=0 .
 \end{aligned}
\]

\subsection{An index-two central object}
The following argument removes this isolated case and will apply to the family. Suppose $D=2F$, $F>G$, and $QQ^*$ uses just the lines and the second pair. Then the central simple $A$ for $T$ forgets to $1+h$ by the line counts. Its tensor square with its dual forgets to $2+2h$. Besides the unit there is exactly one more copy of the unit downstairs, and hence one other simple above it. This must be $A$ itself. Indeed such a simple can have only $1,h$ as constituents, has unit multiplicity one and is on the induction list. The only alternative with line content $1+h$ is the conjugate, of dimension $D/G>2$. The only possibilities with just the unit are excluded by trivial grading. The remaining $h$ therefore lifts to a central line. It has order two by the trivial grading, fixes $A$ by the same dimension and line argument, and has trivial double braiding with $A$ by the value of $T$ on $h$. In both applications $F>G$, so the line has twist one by balancing. Passing to modules over the resulting central algebra $1+h$, the subcategory on the four lines and the second pair has image of rank three, with dimensions $1,1,q$. Indeed $h$ acts freely there and each orbit gives one simple image. Thus $q=1+\sqrt3$ by \cite{R3} and irrationality with $q^2\ne2$. This excludes the isolated case.

\subsection{The family}
The remaining data give $p=2,y=2q$, with $(T(Y),T(P),T(Q))=(-w,-1,w)$ and $w^2=2+2\lambda w$ for an integer $\lambda$ of absolute value at most seven. To see the constant term for $q$, the equations for $QQ^*$ first give $q^2=2+4v_1+Nq$ with $v_1$ the coefficient at $P$, since the two first-pair coefficients are equal. But $D=6(2+q^2)$ and \eqref{eq:two3trace} imply $(qq')^2=4$. Thus $v_1=0$. Comparing constant and irrational parts and using $H(P)=-1$, we obtain
\[
 P^2=1+h+P,\qquad PQ=Y,\qquad
 QQ^*=1+j+2aY+\text{second-pair terms of total }2n
\]
for $a,n\ge0$ integral. In the first formula the first-pair summand is distinguished by $H$. In $PQ$ the second-pair terms vanish by $v_1=0$ and reciprocity, leaving $Y$ by dimension. Hence
\[
 q=k+\sqrt{k^2+2},\quad k=n+2a>0,\quad
 \lambda=n-a=k-3a,\quad D=6(2+q^2).
\]
Both $P,P'$ occur once in $Y^2=P^2QQ^*$, hence their indicators are positive. With $L=2\sqrt{k^2+2}$ and $u=2\nu_2(Y)+\nu_2(Q)+\nu_2(Q')$ the two vacuum differences are
\[
       \gamma=-k/(6L),\qquad \delta=(-8k+2u)/(6L).
\]
Thus $c(10k-8)^2\le576(k^2+2)$, $c=4\operatorname{sf}(k^2+2)$. Already $k\ge7$ is impossible by $c\ge8$, and checking smaller $k$ gives $1,2,4$. For these values $0\le a\le k/2$. If $a>0$ the field of $f_T=3(2+w^2)$ is different from $\Q(q)$, impossible. Thus $a=0$, the larger codegree is $F=3(2+q^2)=D/2$, and the index-two argument applies again, giving $k=1$. Now the two self-coefficients on the second pair in $QQ^*$ are even with sum two, so the objects are self-dual. Choose the one with $Q^2=1+j+2Q$. Together with the first pair rule and $PQ=Y$ these are the product rules in the theorem. \hfill$\square$
\section{Two negative commutators and a proper subcategory}\label{sec:proper}
Consider two distinct stabilizers $\langle h\rangle,\langle j\rangle$ as in Section~\ref{sec:distpos}, both with negative commutator on the pair. Write $l=hj$. Suppose $D$ is irrational and the universal grading is trivial. We may take $y>2$ by Sections~\ref{sec:exchange} and \ref{sec:ydiag}.
\begin{proposition}\label{prop:properfour}
In this configuration the global field is quadratic or quartic. Suppose there is a proper nonpointed fusion subcategory.
\begin{enumerate}
\item In degree two the ring must be half-$E_6$ times half-$E_6$.
\item In degree four the field is biquadratic. For maximum coefficient at most $10^{18}$ the only possibilities are the three models $E60,E61,E96$ of Section~\ref{sec:lifts}. In particular the large associative table with maximum coefficient $2888$ is excluded in Section~\ref{sec:nineteen}.
\end{enumerate}
\end{proposition}
The large numerical bound concerns this proposition alone. Its cost comes from enumerating divisors of one coordinate of a quadratic unit. It gives no unconditional cutoff on fusion multiplicities.

\subsection{Orbit structure}
Use the calculation at two in Section~\ref{sec:oneminus} at both pairs. The two valuations are $1/2$. The global field contains both dimensions, so its degree is even and at most four. The two nontrivial character pairs are conjugate pairs by the even self-coefficients. Over $h$ the pair fixed by $h$ contributes one $B$ and one $\chi_Q$ to the difference action of Section~\ref{sec:fourfixed}. The remaining contribution from $Y$ must be another $\chi_Q$, by Galois symmetry. Thus the form at $Y$ is the identity in coordinates $h,j$, and the shared induction labels over $h,j,l$ are respectively
\[
                     B,Q_\pm\qquad B,P_\pm\qquad B .
\]
Here $P_\pm,Q_\pm$ name characters of the respective types. The labels of the trivial line type each have just one line. All these observations hold in either sector.

Adjoin all lines to the given subcategory. This still gives a proper subcategory since reaching all three nonline orbits requires already containing $Y$, hence all the lines. It cannot have only $Y$ missing since then all dimensions except $y$ are integral. It cannot have just one pair missing either. A representative of the included pair would act on the other pair by a matrix with equal entries, by translation with its stabilizer, giving an integral dimension. Thus it contains either $Y$ alone beyond the lines or just one moving pair.

\paragraph{Including a pair.}
Suppose this pair is $P,P'$. By the rank-six list \cite[Table 1]{R6}, $p=\sqrt2$ or $1+\sqrt3$. Write $p^2=2+2kp$ for $k=0,1$. In the second case $P$ can be chosen with $P^2=1+h+2P$ by the even coefficients. On $Y,Q,Q'$ write
\[
      PY=nY+b(Q+Q'),\qquad PQ=bY+v(Q+Q').
\]
Here $b>0$ as $p$ is irrational. The two-dimensional matrix on averages has the two conjugate eigenvalues, hence $n+2v=2k$ and $b^2=1+nv$. Thus $b=1$ and $nv=0$.
If $v=0$ then $y=pq$ and
\begin{equation}\label{eq:iq}
                  q^2=2+2(u+a p)q .
\end{equation}
Indeed $QQ^*$ misses the first pair, the coefficient at $Y$ is even and the second pair total is even. Call these cases I and H for $k=0,1$. If $v=1$, put $t=y/2$. Then $q=p t$ and
\begin{equation}\label{eq:hy}
            Y^2=\sum_G g+mY+d_1(Q+Q'),\qquad
            t^2=1+(m+d_1 p)t/2 .
\end{equation}
Here $4\mid m$ and $2\mid d_1$ by the nondegenerate form at $Y$ as in Section~\ref{sec:distpos}. Call this case HY.

\paragraph{Including just the fixed point.}
Now $y=2+2\sqrt2$ by \cite{R5}. Put $e=1+\sqrt2$. On the two pair averages, $Y/2$ acts by a symmetric integral matrix of trace two and determinant $-1$ with even diagonal by the determinant lemma. Thus the diagonal is $0,2$ in some order, with off-diagonal one. Hence $q=e p$ and
\[
                     p^2=2+2(a+u e)p .
\]
We call this case Y. All parameters above are nonnegative integers.

\paragraph{Degree two and vanishing parameters.}
In \eqref{eq:iq}, $q$ has norm $\pm2$ if it lies in the base quadratic field. Indeed it divides two and has dyadic valuation $1/2$. Thus $2(u+ap)=q-2/q$ is either rational or of trace zero. In type H a nonzero trace-zero outcome is impossible. In type I, $u=0$ would make the pairs odd and the lines and $Y$ even. Thus $a=0$. This gives two closed pairs, each of Ising dimension or half-$E_6$ dimension. An Ising pair here would give a grading by making that pair and $Y$ odd. The two half-$E_6$ factors and $PQ=Y$ give the product in the proposition. In case Y the same norm argument forces $u=0$, closing the first pair, already covered. In HY, $t$ is an integral unit in $\Q(\sqrt3)$, hence has norm one. The trace of $t-1/t$ must vanish, impossible for $y>2$.

In degree four the closed-pair argument still excludes a second closed pair. If $d_1=0$ in HY then $Y$ gives the rank-five subcategory, $y=2+2\sqrt2$. The rules of $QQ^*$ now have pair total four on $Q,Q'$. The difference is zero. Otherwise its absolute value would be four and the two codegrees on $\chi_Q$ would generate $\Q(\sqrt6)$. The field involution over $\Q(\sqrt3)$ would exchange these codegrees, whereas its simultaneous class has dimension $t^2=1+y$ and contains neither $Q$ nor $Q'$ by linear independence. Its evaluation on $\chi_Q$ is one. This leaves exactly the two dualities in $E60,E61$.

\subsection{A unit and a divisor equation}
For the remaining quartics put $F=\Q(\sqrt d)$, $V$ the dimension of the proper subcategory including the lines, $Z=A+B\sqrt d$ and $\Delta=Z^2+C$. Use the following dictionary. All $A,B$ are positive integers.
\[
\begin{array}{c|c|c|c|c|c}
 &d&C&Z&t&V\\\hline
 {\rm I}&2&2&u+a\sqrt2&q&8\\
 {\rm H}&3&2&u+a(1+\sqrt3)&q&12+4\sqrt3\\
 {\rm HY}&3&4&(m+d_1(1+\sqrt3))/2&y/2&12+4\sqrt3\\
 {\rm Y}&2&2&a+u(1+\sqrt2)&p&16+8\sqrt2
\end{array}
\]
For $C=2$ we have $t=Z+\sqrt\Delta$, $D=V(1+t^2/2)$. For $C=4$ use $t=(Z+\sqrt\Delta)/2$, $D=V(1+t^2)$. The norm of $D$ to $F$ is $2V^2\Delta$ for $C=2$ and $V^2\Delta$ for $C=4$. In either case
\[
              1/D=(1-Z/\sqrt{\Delta})/(2V).
\]
Let $\sigma$ be the involution over $F$ and use a bar on $F$ for its conjugation. Choose $\tau$ over the nontrivial automorphism of $F$ sending $\sqrt\Delta$ to the positive $\sqrt{\bar\Delta}$. Then
\[
                      r=\sqrt{\Delta/\bar\Delta}=m_0+n_0\sqrt d
\]
belongs to $F$ since $\sigma$ commutes with $\tau$. It is a unit by the norm formula and invariance of the ideal of $D$ and of $V$. The simultaneous classes of Section~\ref{sec:full} have dimensions
\begin{equation}\label{eq:towerU}
       U_\sigma=1+Zt,\qquad U_{\tau},U_{\sigma\tau}
          =\frac V{\bar V}\left(1+\frac{Z\mp r\bar Z}{2}\,t\right).
\end{equation}
Here and below the exterior coefficients can be read separately in the basis of exterior dimensions over $\Q$ since the four orbit dimensions form a basis of $K$. Each total on a pair is therefore integral. The difference on a pair is zero or $x$ up to sign, where $2x$ is the difference in its product with its dual. Indeed evaluate the simultaneous class on the two roots as at the end of Theorem~\ref{th:swap}. This works already in the ordinary projection of the sphericalization.

If $N(r)=-1$ then $d=2$ and the field is cyclic quartic. For a nonzero $x$ the quadratic field of $\sqrt{x^2+2}$ is then $F$, so $x$ is even. The exterior pair totals in \eqref{eq:towerU} are even. In particular in Y both $a,u$ are even. This is impossible since $N(r)=-1$ means $N(\Delta)$ is twice a square, forcing odd $v_2(\Delta)$ if normalized with $v_2(\sqrt2)=1$. Equivalently the valuation with $v_2(2)=1$ is half-integral. For $Z=A+B\sqrt2$, this requires $A\equiv2\bmod4$ and $B$ odd, by expanding $\Delta$. In I, $m_0,n_0$ are both odd and $m_0 A-2n_0 B$ is divisible by four. The other two $Q$ totals in \eqref{eq:towerU} are then odd, also impossible.

Thus $r$ has norm one, and
\[
 \Delta=k_0r,\quad k_0\in\Z_{>0},\qquad
 (n_0 A-(m_0-1)B)((m_0+1)B-n_0 A)= C n_0^2.
\]
Indeed $\Delta/r$ is fixed by the conjugation of $F$, and is integral since $r$ is a unit. In the norm-one case $\tau r=1/r$ and $\tau^2(\sqrt\Delta)=\sqrt\Delta$, proving biquadraticity. The product identity follows by comparing the rational and irrational coefficients. Both factors are positive since their sum is $2B$. The two other quadratic subfields are given by the square classes $q_0=2k_0(m_0+1)$ and $dq_0$ since $(1+r)^2=2(m_0+1)r$.

\subsection{Finite calculation for the four towers}
The bound $10^{18}$ on the individual fusion coefficients gives $A,B\le L=2\cdot10^{18}$ in all four cases. Then $n_0\le3L$ by $r^2\le\Delta/C$. File \sourcefile{verification/rank9/checks/subcategory.py}{checks/subcategory.py} runs over powers of $3+2\sqrt2$ or $2+\sqrt3$ and the indicated divisors. There is no sampling of units within the bound. Require nonnegative integral exterior totals in \eqref{eq:towerU}. In cases H, HY and Y require $A\ge B$ and in HY also $2\mid A-B$. Here are the counts through each further step.
\[
\begin{array}{c|r|r|r|r}
 &\text{divisor solutions}&\text{first Fourier tests}&
  \text{positive }S&\text{second rotation}\\\hline
 {\rm I}&4089&6&4&3\\
 {\rm H}&3893&5&4&0\\
 {\rm HY}&5112&5&3&1\\
 {\rm Y}&4089&7&6&2
\end{array}
\]
The first column only tests $A,B$ within the box and the divisor equation. The final column uses just the four trivial-line rows in the Fourier tests. We give details since an unwarranted assumption of positivity could shorten this calculation substantially.

\paragraph{First Fourier tests.}
For either character outside the base, with conductor $c$, the square of the Fourier coefficient of $1/D$ is
\[
 \Tr_{F/\Q}\frac{Z^2}{V^2\Delta}
                \ \pm\ \frac{2N_{F/\Q}(Z)}{k_0N_{F/\Q}(V)} .
\]
Use plus for the square class $q_0$. Use the slightly weaker consequence $\min(9/4,\gcd(c,4))/c$ of the two-order bound in Section~\ref{sec:scope} as an upper bound. The larger Fourier absolute value is at least $Z/(V\sqrt\Delta)>1/56$. Thus one conductor is below $7056$, so the squarefree part of $q_0$ is at most $21168$. This is the reason that even a squarefree-part test on a large integer in the loop only requires trial primes through $21168$ and an exact square test.

\paragraph{Signed comparison.}
The signed dimension field is again $K$ by trivial grading \cite[Proposition 5.20]{LI}. Choose a conjugate and a section on the proper subcategory giving positive dimensions there. This is possible by the rank-five and rank-six results for the small subcategories here. Choose exterior lifts respecting multiplication by the lines. In I and H, $PQ=Y$ lets us fix the two remaining signs compatibly. In HY the pair relation $PY=Q+Q'$ fixes the signs compatibly since the signs of the two summands agree by translation. In Y use the same argument on $YP=Q+Q'$. Thus $V$ and the linear expressions for exterior dimensions in terms of $t$ are unchanged. The signed parameter $Z_s$ is obtained by replacing the integer coefficients of the indicated square by signed coefficients bounded in absolute value by the originals and of the same parity. In particular $Z_s$ is integral. A simultaneous change of exterior signs permits its rational coordinate to be nonnegative.

Write $Z_s=A_s+B_s\sqrt d$. The calculation of $\Delta_s=Z_s^2+C$ gives $\Delta_s=k_s r_s$ as before since the field is biquadratic and $E$ is a $d$-number. Use the same divisor loop on $|A_s|,|B_s|$ through $A+B$, with the appropriate inversion of $r_s$ when the coordinates have opposite signs. Include both axes separately. Require the same quartic field, $k_0\mid k_s$ by integrality of $E/D$ and its norm, and require the signed exterior totals in \eqref{eq:towerU} to be bounded by the unsigned ones, with matching parity. Indeed these are sums and differences from the same restriction in the sphericalization. Try either choice of $\tau$ on the signed radical. File \sourcefile{verification/rank9/results/towers.json}{results/towers.json} records the parameters, both Fourier costs and any additional signed choices. All 23 cases give just $Z$ or its conjugate in I, and just $Z$ in the other types, up to global sign. In I the two base dimensions $V,\bar V$ agree. Consequently $E$ is conjugate to $D$ in all cases, and we take a positive conjugate.

\paragraph{Second rotation.}
Replace $9/4$ in the first bound by one. For $J=\nu_2(Y)y+s_Pp+s_Qq$, where $s_P,s_Q$ are the pair sums, apply the same Fourier test to
\[
                (l+m(4+J))/D
\]
on all three nontrivial characters. Require squared absolute value at most $1/c$ for $(l,m)=(1,\pm1/2)$ at even conductor and $(0,1),(4/3,-\eta(2)/3)$ at odd conductor by \cite[Lemma 6.19]{LI}. Write $l+m(4+J)=a_0+a_1t$. Its relative sum after dividing by $D$ is $a_0/V$, and the relative difference is $(2a_1-a_0 Z)/(V\sqrt\Delta)$, which gives the rational computations in the file.

Besides the three cases I in the next paragraph this leaves Y with $(A,B)=(4,3),(25,18)$ and HY with $(4,2)$. In HY the $Q$ totals of $U_{\tau},U_{\sigma\tau}$ are three and five, impossible since the self-coefficient total in $QQ^*$ is sixteen and its two individual coefficients are even. Their half-difference is even, so the two totals have to be even. In the two cases Y the first-pair self-coefficients sum to $2$ and $14$ respectively. Thus the half-difference $x$ is odd. It gives the field $\Q(\sqrt3)$ by the codegree test and $|x|=1$ or $5$. The additional contribution of the two rows to $c$ times the squared test at $c=12$, for $(1,\pm1/2)$, is
\[
                 \frac{12(x\mp(\nu_2(P)-\nu_2(P')))^2}{8(x^2+2)}
\]
by the calculation in Section~\ref{sec:exchange}. For $(4,3)$ the tests forced $s_P=0$ and the pair is self-dual by $x\ne0$, so one contribution alone exceeds one. For $(25,18)$ the signs agree and one of the two four-row tests already costs $81/100$.

\paragraph{The three Ising trials.}
The surviving parameters and the indicator possibilities are
\[
\begin{array}{c|c|c|l}
 (u,a)&(m_0,n_0)&k_0&(\nu_2(Y),s_P,s_Q)\\\hline
 (4,3)&(3,2)&12 &(1,-2,0),(1,-2,2),(-1,-2,-2)\\
 (40,27)&(17,12)&180 &(-1,-2,2)\\
 (1020,722)&(577,408)&3610 &(1,-2,-2).
\end{array}
\]
The conductor-eight tests both attain equality. Thus the first pair consists of self-duals and is Ising with either representative. The second half-difference $x$ is even since the coefficients are even and have even half-sum $u$. If nonzero it gives the field of $\sqrt2$ since $\sqrt{x^2+2}$ has even squarefree part and five cannot divide $x^2+2$. In the first case the only possible nonzero value is $|x|=4$, again giving this field. The additional contribution at eight is impossible, so $x=0$ in all cases. This leaves the choice of duality in the first row. Write $\bar Q_{\rm sum}=Q+Q'$. The full products apart from line translation are determined by
\[
    P^2=1+h,\qquad PQ=Y,\qquad
    QQ^*=1+j+u\bar Q_{\rm sum}+2aY .
\]
In particular $Y^2=\sum_G g+2u\bar Q_{\rm sum}+4aY$.

\subsection{A line calculation at \texorpdfstring{$(4,3)$}{(4,3)}}
We show that $l$ has a central lift of twist one. The Gram matrix of the four lines in $1,h,j,l$ order has diagonal nine, off-diagonal three for quotient $h$ or $j$ and one for quotient $l$. The shared labels determined above use up the entire positive-twist norm at $h,j$. Subtracting them leaves at positive twist a vector of squared norm four over $l$. At negative twist the residual Gram on $h,j,l$ is
\[
                         \begin{pmatrix}6&0&2\\0&6&2\\2&2&4\end{pmatrix}.
\]
In the relative algebra at $l$ the negative part has two line idempotents. Each pair gives one position, since $l$ interchanges its members. These positions need not be known individually. We justify that a double over $l$ at negative twist can be omitted in the enumeration. Such a double would be the whole negative part, a matrix block of size two. Its codegree is four by the weight $1/2$ and its central label has dimension $D/4$. It contains each of $h,j$ once by the Gram matrix, contradicting zero overlap. Thus four distinct labels occur in the negative part at $l$.

For a central label write $s=d_Z/D$ and its dimension as $A+B\sqrt2+(i+j_1\sqrt2)q$, with $A$ the number of lines, $B$ the first pair total. Then $s+\sigma s=(A+B\sqrt2)/8$. On applying $\tau$, Galois signs give a nonnegative or nonpositive translate with the same expression for the new multiplicities. Thus $A>0$ forces $B=0$ and positive sign. All four individual line counts are invariant by the $S$-rows summed by line character. For $A>0$ the transforms on $(i,j_1)$ are generated by
\[
          t_0\longmapsto AZ-t_0,\qquad
          t_0\longmapsto A(Z-r\bar Z)/2+r\bar t_0,\qquad
          t_0=i+j_1\sqrt2 .
\]
Both rational coordinates are nonnegative on all images.

To specify the possible negative overlap more precisely, the two overlaps with $l$ each use two distinct labels or one label of multiplicity two at $h$ or $j$. The latter would be fixed by Galois and have $A=3$, since the former line cannot occur three times and the other one is absent. But then $t_0=3Z/2$ is impossible at $a=3$. Thus the line contents outside the unit induction fall into five sets. The sets with only $h$, only $j$, only $l$ have squared norms four each. Those with $h+l$ or $j+l$ have two positions each.

The two negative-twist overlaps account for all four negative positions over $l$. Thus every remaining occurrence of $l$ alone has twist one. File \sourcefile{verification/rank9/checks/linefour.py}{checks/linefour.py} groups these contents under the two transformations, allowing arbitrary repeated copies of an orbit. Impose $D/(2d_Z)$ integral in relative norm, since one nontrivial line character takes the value $\pm A$ on the restriction and the corresponding sum of normalized rows is $\pm A/4$. More precisely for $A=1$ this gives integrality even with four in the denominator, and for $A=2$ two suffices. This test reads
\[
           32\Delta/(A^2+2t_0(AZ-t_0))\in\Z[\sqrt2].
\]
Forgetting to lines alone would force a simple line by the inner-product proof of Lemma~\ref{lem:137lines}, since the full field degree leaves only the unit above the unit with such a restriction.

There are $2,2,2,4,4$ choices respectively. Take seven central objects, the four vacuum translates and the three sums by nontrivial line character on induction. At any column with lines their $S$ entries are the four conjugates of $s$ and the three corresponding signed line counts divided by four. At columns missing the lines the latter three entries vanish since each pair sum cancels its two nonlinear evaluations. Omit triples involving the tensor unit, whose values follow from duality. Compute the other triples involving at least one of the latter three objects by multiplying their three entries, dividing by $s$ and summing, including the nine positions on induction. In the latter, the four vacuum translates have the first orbit above starting at $(0,0)$, and the other five have $s=1/4$ or $1/8$ and the previously specified lines. The triples are nonnegative integers by Verlinde (the seven objects are self-dual). Exactly one set of choices remains. Each singleton set is a copy of the $(0,0)$ orbit. In particular $l$ lifts at twist one. Trivial grading makes its order two, so Theorem~\ref{th:all6} gives $E96$ by the dimensions.

\subsection{A parity obstruction over Ising}\label{sec:isingpar}
We exclude $(40,27)$ using the relative center over $\mathcal I=\langle P\rangle$. Here are the details, taking account of the extra component beyond the calculation in \cite[\S38.1, Lemma 38.2]{R6C}.

Write $s_0=P$, $p=\sqrt2$, $A=Z(\mathcal I)=\mathcal I\boxtimes\mathcal I^{\rm rev,br}$, and $\epsilon=(h,h)$. There are three regular $\mathcal I$-bimodules, on the translates of $1,j,Q$. Indeed they are regular on the left by the products, and their right actions give tensor autoequivalences fixing the simple classes, isomorphic to the identity by \cite[Proposition 1]{Tambara}. In $Z_{\mathcal I}(\mathcal C)$ this gives three copies of the regular $A$-module. The classes of $A$ are central, via inverse relative crossings. There is a relative lift $T$ of $Q$. A relative lift $J$ of $j$ sends $T$ on the left to $T$ or $\epsilon T$. Choose it to fix $T$. Then $J^2=1$ by the regularity of the action. As $T^*=\kappa T$ with $\kappa=1$ or $\epsilon$, the same holds on the right. Thus the relative ring is commutative with
\[
          TT^*=1+J+LT,\qquad L\in K_0(A)_{\ge0},\qquad
          L=\kappa L,\qquad F L=u(1+h)+2a s_0 .
\]
Here the constant terms follow by reciprocity and $L=\kappa L$ by duality.

Write a central restriction to the relative ring as $v+Jv'+MT$, with $v,v',M\in K_0(A)_{\ge0}$. Let $b$ be any simple of $A$, $\chi_b$ its modular character, $\ell_b=\chi_b(L)$. By the relative induction argument of \cite[Lemma 38.2]{R6C} a label $i$ occurring over $b$ in $v$ has twist $\theta_b$. The pairs $(i,b^*)$ in unit induction on the relative category correspond with multiplicity one to the three characters over $b$. This uses the product of centers $Z(\mathcal C)\boxtimes A^{\rm rev,br}$ and evaluation on $(\mathbf1,c)$ to read the character on $A$. For $J=-1$ the value on $T$ is zero and $q_i=d_i/D=d_b/8$. For $J=1$ the values $w$ and the two weights are
\[
 |w|^2=2+\ell_b w,\qquad q_i=\frac{d_b}{4(2+|w|^2)} .
\]
The weights follow from the codegree $16(2+|w|^2)/d_b^2$ and the product of centers. When $\chi_b(\kappa)=-1$ one has $\ell_b=0$ and $w^2=-2$. Otherwise the real roots have product $-2$. For $J=1$ we have
\[
           S_{iZ}/q_i=\chi_b(v_Z+v'_Z)+w\chi_b(M_Z).
\]

The two $J=1$ weights sum to $d_b/8$ since the squared moduli of the roots have product four. For each one $q_i+\sigma q_i=\dim(v_i+v'_i)/8\ge d_b/8$. Equality follows by adding, so $v_i=b$, $v'_i=0$ and $\sigma$ exchanges the two weights, allowing equality. For $b=\mathbf1$, one of the $J=1$ weights is that of the vacuum. The other is therefore its distinct $\sigma$-translate by the relative sum. This identifies the relative restriction of the translate as $1+M_\sigma T$, using $v_i=b,v'_i=0$ just proved. By $S$ symmetry
\[
              1+w\chi_b(M_\sigma)=\sigma(q_i)/q_i=|w|^2/2 .
\]
Subtracting one and dividing by $w\ne0$ gives $\chi_b(M_\sigma)=\ell_b/2$ for every $b$. Thus $L=2M_\sigma$. This parity is stronger than evenness of the coefficients after forgetting to $\mathcal C$.

In the trial $(40,27)$ we have $K=\Q(\sqrt2,\sqrt5)$ and the absolute value of the second-rotation Fourier coefficient at conductor five is $1/\sqrt5$. The normalized vacuum vector of this type is fixed by the kernel of reduction at two to level four. Indeed in \cite[Lemma 6.19]{LI}, on trivial dyadic type the compression of the second rotation is supported at level at most four by the formula $(2E_1-E_2)$. Equality forces the source into this subspace, since the odd factors cost $1/\sqrt5$. Thus its $S$-transform is supported on twists with dyadic order at most four. In particular any $q_i$ over a single Ising symbol $s_0$ in $b$ has zero $\sqrt5$ component, since the twist has order sixteen by the Ising modular data \cite[Appendix B]{DGNO}. Here the $\sqrt5$ component is the coefficient of $\sqrt5$ in the basis $1,\sqrt2,\sqrt5,\sqrt{10}$.

Take $b=(s_0,1)$ or $(1,s_0)$. We have $d_b=\sqrt2$. Its two weights therefore have the form $\sqrt2(1\pm t\sqrt5)/16$, $t\in\Q$, since the relative sum is $\sqrt2/8$. Equivalently $\ell_b/\sqrt{\ell_b^2+8}$ is a rational multiple of $\sqrt5$. Write $\ell_b=2x+2y_0\sqrt2$ with integral $x,y_0$. If $y_0\ne0$, squaring shows $x=0$, and $y_0^2+1$ is five times an integer square. Thus $y_0$ is even by reduction modulo four. But $y_0$ for the two choices of $b$ is respectively the difference of the coefficients at $(1,s_0),(h,s_0)$ and at $(s_0,1),(s_0,h)$ in $M_\sigma$. These four coefficients sum to $a=27$, a contradiction.
\subsection{An unramified prime rules out the large table}\label{sec:nineteen}
The last table $\mathrm I(1020,722)$ is associative and has maximum coefficient $4\cdot722=2888$ from $Y^2$ (see \sourcefile{verification/rank9/checks/linefour.py}{checks/linefour.py}). We show that it cannot be the Grothendieck ring of a complex fusion category. We use the large unramified prime in its dimension. The argument is independent of the relative Ising calculation for $(40,27)$.

Write $x=\sqrt2$, $e=17+12x$, $Z=1020+722x$, $R=19e\sqrt{10}$. The nonline dimensions in pair order and then at the full fixed point are
\[
 x,x,q,q,xq,\qquad q=Z+R,\qquad R^2=Z^2+2,\qquad
 D=8qR,\qquad \frac1D=\frac{95-34\sqrt5-6\sqrt{10}}{1520}.
\]
We have already proved existence of a positive conjugate and forced the second indicators $-1,-1,-1,-1,1$ in this order. The four lines have indicator one. Put $\sigma(\sqrt5)=-\sqrt5$, $\sigma x=x$ and $\tau x=-x$, $\tau(\sqrt5)=\sqrt5$. Identify $0,\sigma,\tau,\sigma\tau$ with the four vacuum translates in the center, with $0$ the unit.

\paragraph{The local vacuum column.}
Use $W$ for the local Weyl matrix at 19 in the canonical representation of the center as in \cite[(2.4)--(2.5)]{LI}. Put $s_i=S_{0i}$ and $d_i=Ds_i$ for a central simple $i$. The entries
\[
                         a_i=19W_{i0}
\]
are rational integers. Indeed the local diagonal fixes the vacuum with positive sign since all normalized dimensions belong to $K=\Q(\sqrt2,\sqrt5)$, unramified at 19. Apply the local Galois formula \cite[Lemma 2.6]{LI} to get rationality and integrality away from 19. At 19 the valuation bound in \cite[Theorem 3.2]{LI} applies with $\delta_0=1$. The same theorem gives $19\nmid a_0$, and on the support of this column it gives
\begin{equation}\label{eq:nine19res}
                  a_i\equiv a_0 d_i \pmod{\mathfrak p}
\end{equation}
at a place over 19. In fact $W_{0i}/s_i$ and $W_{00}/s_0$ have the same reduction there. Multiply by $19s_i$ and use symmetry. Since $19$ is inert in $\Q(x)$, the residue of $d_i$ must be in $\F_{19}$. In particular neither $\tau$ nor $\sigma\tau$ is on this support. Their dimensions $D/\tau D,D/\sigma\tau D$ have residues $12+10x$ and $7+9x$ respectively. The residue notation here uses $R\equiv0$.

If $19$ divides the order of $\theta_i$, no line or member of the first pair occurs in $Fi$. For lines this follows by the second indicator. Each of $P,jP$ generates an Ising subcategory. Its center twists have orders dividing 16, so its sixteenth indicator equals its dimension. The indicator is unchanged in the ambient category. Positivity in the central indicator formula therefore forces twists of order dividing 16 on its induction. Consequently for such an $i$
\[
            d_i=tq,\qquad s_i=t/(8R),\qquad
            t\in\Z_{\ge0}+\Z_{\ge0}x .
\]
Thus $s_i+\sigma s_i=0$ there. The transform $S(e_0+e_\sigma)$ is fixed by the upper unipotents at 19. So the original sum is fixed by lower as well as upper unipotents there, hence by $W$. It follows that
\[
            a_0=19-b,\qquad a_\sigma=b,\qquad 1\le b\le18 .
\]
Here the range follows by the squared norm of the column and $19\nmid a_0$. The same calculation holds on the other pair of vacuum translates by the commuting prime-to-19 diagonal action. The two pairs have disjoint 19-blocks by the full support of the height-zero vacuum row \cite[Theorem 3.2]{LI}.

\paragraph{The size of the off-diagonal entry.}
Form the unit vector
\[
             z=(e_0-e_\sigma+e_\tau-e_{\sigma\tau})/2.
\]
It has diagonal character of conductor five, denoted by $\eta$. The previous calculation gives $\langle z,Wz\rangle=1-2b/19$. Write $h=\|E_0 z\|^2$ for the mass fixed by the full local group at 19. Since the compression there is $(20E_0-E_1)/19$ by \cite[Lemma 6.19]{LI},
\[
              1-2b/19\ \ge\ (20h-1)/19,\qquad h\le1-b/10.
\]
The point of the combined Fourier estimate is to detect $b$ to within two integers. Let $R_2=ST^2 S$. From \cite[proof of Theorem 6.20]{LI} the two scalars on $z$ times $\sqrt5$ are
\[
 \sqrt5\,\mathcal F_\eta(1/D)=-17/38,\qquad
 \sqrt5\,\mathcal F_\eta\big((4-2x+(x-2)q)/D\big)=-15/38 .
\]
At 19 the two local compressions for $S,R_2$ agree since two is a unit and the local type is trivial. On the orthogonal complement of the invariants their norm is at most $1/19$. On the product of the remaining factors the bound for $(4S+R_2)/3$ is $1/\sqrt5$ since $\eta(2)=-1$. More explicitly, factor each of the two global operators into the local and remaining factors, and compress to the upper-fixed space of the indicated diagonal type. The common local compression commutes with the remaining factors and has no cross term between $E_0$ and its complement. Applying the two operator bounds separately gives
\[
  \frac{83}{114}
    =\sqrt5\,\left|\left\langle z,\frac{4S+R_2}3z\right\rangle\right|
    \le h+(1-h)/19
    \le 1-\frac{9b}{95}.
\]
At $b=3$ the last expression is $68/95<83/114$. Thus $b=1$ or $2$.

\paragraph{The residue obstruction.}
Some $i$ with twist order divisible by 19 must have $a_i\ne0$. Otherwise $W e_0$ would be fixed by the upper unipotents there, so $e_0$ would be fixed by the local group, contrary to $19\nmid a_0$. Its local diagonal orbit has size at least nine by the squares of units acting on that twist. Throughout the orbit $|a_i|$ is constant, as is $s_i$ since $K$ is unramified there. Therefore
\[
          9a_i^2\le 19^2-(19-b)^2-b^2\le68,\qquad
                    1\le |a_i|\le2 .
\]
The congruence \eqref{eq:nine19res} now shows that $t$ is a unit at 19. Moreover $1/s_i$ is an algebraic integer by the central formal codegree. Write $t/e=m+n x$ in $\Z[x]$. Then
\[
 s_i=\frac{m+n x}{152\sqrt{10}},\qquad
 \left|m^2-2n^2\right|\in\{2^j:0\le j\le7\}.
\]
Indeed $t/e$ divides $152\sqrt{10}$. At five it lies in the unramified quadratic field so its valuation is at most $1/2$ and hence zero. At two it has valuation at most $7/2$. No other prime is possible. The conjugations at the other primes preserve the squared row norm by unitarity of Galois conjugates. The same nine occurrences appear after conjugation in a unit-length Galois conjugate of the vacuum row, so
\[
       |m|+|n|\sqrt2\ \le\ 152\sqrt{10}/3.
\]
Finally $d_i=(m+nx)e q\equiv(m+nx)(12+4x)$, giving $m+3n\equiv0\bmod19$. The only solutions with $m+n x>0$ are
\[
       (17,-12),\quad(34,-24),\quad(68,-48).
\]
For $b=1$ the centered residues of $a_i\equiv-b(12m+8n)$ are $6,-7,5$. For $b=2$ they are $-7,5,-9$. None has absolute value at most two. This excludes the last table and proves Proposition~\ref{prop:properfour}.\hfill$\square$

The elementary computation in \sourcefile{verification/rank9/checks/nineteen.py}{checks/nineteen.py} verifies the Fourier coefficients, the two small inequalities, all pairs in the rectangle $|m|\le160, |n|\le114$, and the residues. The rejected tensor is supplied in \sourcefile{verification/rank9/results/excluded-I1020.json}{results/excluded-I1020.json}.
\subsection{A finiteness principle without a cutoff}\label{sec:finiteunit}
The preceding quartic search has a qualitative complement. The key point is that one can use relative trace to eliminate the rational scale of $D$ before applying the unit equation.

\begin{proposition}\label{prop:finiteunit}
Fix a rank $r$, a totally real abelian field $F$ and a totally positive $d$-number $V\in F$. Consider complex fusion categories with trivial universal grading, $F\subset K=\Q(D)$ of index two, and
\[
               \Tr_{K/F}(1/D)=1/V .
\]
Let $\sigma$ be the nonidentity element over $F$. Suppose $F\ne\Q$ and $D/\sigma D$ generates $K$ over $\Q$. Then the possible Grothendieck rings form a finite set.
\end{proposition}
\begin{proof}
For bounded $D$ every multiplication coefficient is bounded by $D$ using $d_X d_Y\le D$ and $d_Z\ge1$. We may suppose $D>4V$ at the chosen real embedding. Then
\[
                |1/D-1/\sigma D|>1/(2V).
\]
Fourier inversion on $\Gal(K/\Q)$ therefore gives a character $\eta$ with $\eta(\sigma)=-1$ and $|\mathcal F_\eta(1/D)|>1/(2V)$. Indeed the left side is at most the maximum of the absolute values on these characters. The estimate in Section~\ref{sec:scope} gives $c_\eta<9V^2$. The field cut out by this character together with $F$ generates $K$, so only finitely many $K$ can occur.

In each fixed $K$ let $u=D/\sigma D$. It is a totally positive unit, and $D=V(1+u)$. Take a Galois automorphism $\tau$ nontrivial on $F$ and put $v=(D/\tau D)(\tau V/V)$, again a totally positive unit. Then
\[
                           v+v\,\tau u-u=1 .
\]
There is no vanishing subsum. By positivity the only options would be $v=u$ or $v\,\tau u=u$. The first forces $(\sigma\tau)u=u$ since $\sigma u=1/u$, and the second forces $\tau u=u$. Both contradict generation of $K$. Apply the finite-rank unit equation theorem \cite{ESS} in the cube of the unit group of $K$. Only finitely many triples occur, hence only finitely many $D$, giving the assertion.
\end{proof}

In the four towers in Section~\ref{sec:proper}, the index-two relative trace has precisely the required value. For $C=2$ we have $u=t^2/2$ and for $C=4$ we have $u=t^2$. In either case $u$ determines $Z^2$ from $t-2/t=2Z$ or $t-1/t=Z$, respectively. Since $A,B>0$, $Z^2$ generates $F$. Also $\sigma$ moves $u$. Thus $u$ generates $K$ and there are only finitely many rings in this branch without any coefficient bound. The unit equation theorem bounds the number of solutions. This argument supplies no explicit upper bound on their heights, so $10^{18}$ remains a search limit.
\unitpart{Three invertible objects}{Three invertible objects}{We reduce the ungraded problem with three lines to an order-three action in rank eleven. Relative centers separate the two possible orientations of a moving orbit.}
\section{Three invertibles acting freely}\label{sec:free3}
\begin{theorem}\label{th:free3}
In rank nine, if $D$ is irrational and the group of three lines acts freely, the universal grading is nontrivial.
\end{theorem}
Assume trivial grading. Right translation by a generator $g$ preserves each of the three left orbits, since it has order three and fixes the line orbit setwise. On each orbit $Ug=g^\epsilon U$, $\epsilon=\pm1$. The trivial line idempotent is central and has rank three. Setting $g=1$ gives a rank-three based order by freeness. It is commutative and all its rows real since at least two are dimension rows. Thus each orbit is closed under duality and admits a self-dual representative. Write $P,Q$ for such representatives on the nonline orbits. The quotient has rules
\[
 P^2=1+mP+nQ,\qquad PQ=nP+lQ,\qquad Q^2=1+lP+zQ,
 \qquad ml+nz+1=n^2+l^2.
\]
Here $n,l>0$, since a vanishing would give a further line. Put $p=d_P,q=d_Q,A=1+p^2+q^2$, so $D=3A$.

At the two nontrivial line characters, an inverted orbit supplies one copy of each off-diagonal space in the algebra. Thus both orbits cannot be inverted, since then the diagonal spaces have dimension one and the off-diagonal spaces dimension two. Indeed $\dim eRf$ is the dot product of the two multiplicity vectors of $e,f$ on the matrix blocks of the complex algebra $R$. If one orbit is inverted and the other central, the diagonal spaces each have dimension two. Thus there is one matrix block and one scalar at each nontrivial character. Write $V$ for the inverted representative and $X$ for the central one. In a nontrivial diagonal corner $V^2$ has the form $1+a X$ with $a\in\Z$, by self-duality. Since $V$ acts by zero on the scalar summand and the eigenvalue of $X$ is an algebraic integer, we have $a=\pm1$ and $X$ acts there by $-a$. On that corner $X^2=1+bX$, since the inverted orbit projects off-diagonally. Thus $b=0$. So the coefficients on the $X$ orbit in $X^2$ coincide. The coefficients on the $V$ orbit in $V^2$ coincide by conjugation by $g$. Hence $m,z$ are both divisible by three, and the two scalar codegrees are six. If neither orbit is inverted the ring is commutative since each line summand has dimension three.

\paragraph{Cubic degree.}
The induction units $D/\sigma(D)$ are units of the quotient order, which is identified with the dimension lattice. Lemma~\ref{lem:parity} applies to $A$, so the norm of $D$ is odd. In particular all codegrees are odd at two by the proof of \cite[Theorem 3.2]{R7}, already excluding the mixed case. The dyadic matching there preserves the trivial line type, since the average $(1+g+g^2)/3$ is integral at two and has the same reduction on both orders. Thus the signed dimension row matches a row of codegree conjugate to $D$, as the three Perron rows fill this summand. We have a positive conjugate. In it the second indicator class is the forgotten conjugate of the vacuum by \cite[Proposition 5.13]{LI} and the simultaneous induction formula, using odd norm. In particular all self-dual simples have indicator one. Its image in the quotient is
\[
 L=1+P+Q=A/\sigma(A)
\]
with $\sigma$ inverse Frobenius at two. Since $L\ne1$, $\sigma$ has order three on the field. Write $A=3+(m+l)P+(n+z)Q$ also in this order. Since $\Tr(1/A)=1$ we have
\[
 M=A/\sigma^2(A)=A-1-L=1+(m+l-1)P+(n+z-1)Q .
\]
For the unit coefficient $\tau(B)=\Tr(B/A)$ we have $\tau(L^{-1})=\tau(M^2)$ by cycling the embeddings. As $\det L=1$, the cofactor formula gives
\[
 3+m+z-n-l=(1+m+n)(1+l+z)-(n+l)^2
           =1+(m+l-1)^2+(n+z-1)^2 .
\]
Thus the sum of $u(u-1)$ at $u=m+l-1,n+z-1$ is $4-2(n+l)$. Hence $n=l=1$ and $m+z=1$. Neither orbit is inverted, so duality fixes the products of representatives. Each nonzero orbit coefficient in those products is one and therefore lies on its unique self-dual representative. The translates of $\{1,P,Q\}$ therefore give a grading by $C_3$.

\paragraph{Quadratic degree.}
Use Lemma~\ref{lem:avg3} for positivity. The remaining rational row in the trivial line summand has values $r,-s$ on $P,Q$, up to reordering, with $r,s$ positive integers. Indeed the determinants of multiplication by $P,Q$ are $-l,-n$, two negative values contradict the mixed product and two positive ones contradict orthogonality. The relation $rp-sq=-1$ implies $(r,s)=1$ by integrality. Write $F=1+r^2+s^2$. Then
\[
 rp-sq=-1,\quad 1/A+1/A'=1-1/F,\qquad A/F\text{ integral},\quad
 A\ge F(F-1)/2,
\]
where $A/F$ is the dimension of the corresponding central label. Indeed $N(A)=tF^2$ with integral $t\ge1$, so $\Tr(A)=tF(F-1)$ and $A>A'$. In the second-indicator bound of Section~\ref{sec:fourregular} take
\[
 \gamma=(1/A-1/A')/3,\quad
 \delta=\gamma+\tfrac13\bigl(i(p/A-p'/A')+j(q/A-q'/A')\bigr)
\]
where $|i|,|j|$ are one except on an inverted orbit where the three indicators coincide by conjugation. Hence
\[
 |\delta-\gamma|\le (2\sqrt{10/A}+\sqrt{10/F})/3 .
\]
Here one uses $p'^2+q'^2=A'-1$ and $1-1/A'=1/F+1/A$ for the second row. For $F\ge225$, $|\gamma|>0.331$ and $|\delta-\gamma|<0.084$, contradicting each of the three conductor bounds using the minima $8,5,17$, respectively.

Multiplication determinants give $a=-N(p)=l/r=1+n/s\ge2$ and $N(q)=a-1$. By \cite{BPS} we have $p,q\mid3A$. Reduce $3s^2A$ modulo $p$ and $3r^2 A$ modulo $q$, using $rp-sq=-1$. Taking norms gives $a\mid9(s^2+1)^2$, $a-1\mid9(r^2+1)^2$. In \sourcefile{verification/rank9/checks/threefree.py}{checks/threefree.py} take these divisors and
\[
       l=ra,\quad n=s(a-1),\quad m=r+(ns-1)/r,\quad z=(1+lr)/s-s.
\]
The 41 nonnegative choices with nonsquare discriminant give fourteen with integral $A/F$. Test the two dimension quotients by trace and norm. To check $A/F\in\Z+\Z p+\Z q$, reduce the coordinates $(3,m+l,n+z)$ modulo $F$ and require a multiple of $(1,r,-s)$, which spans the integral kernel. Applying also the three conductor bounds with the allowable signs gives only
\[
           (m,n,l,z)=(1,1,2,2),\qquad p=1+\sqrt3,\quad q=2+\sqrt3.
\]
Thus both orbits are central since $3\nmid m$. Project to a nontrivial line character. The four coefficients become $1,1,L,Z$ with $L,Z\in\{2,-1\}$ since the two off-center coefficients agree by duality. Associativity forces $Z=2$. If $L=2$ all products of representatives stay on the representatives, giving a grading. For $L=-1$ the projected Casimir divided by three has characteristic polynomial
$t^3-18t^2+81t-81$, irreducible modulo two, contradicting \cite[Proposition 5.19]{LI}. \hfill$\square$
\section{An inverted three-cycle in rank nine}\label{sec:inverted}
\begin{theorem}\label{th:inverted}
A rank-nine Grothendieck ring with irrational $D$ and three lines is commutative. At trivial grading the action must have one moving triple and three fixed points.
\end{theorem}

Use the graded classification, Section~\ref{sec:fixed} and Section~\ref{sec:free3}. With one moving triple the right and left moving sets either agree or are disjoint, since the actions commute. If disjoint, the trivial-trivial corner in the line decomposition has dimension three. Each nontrivial character has its own one-dimensional diagonal corner and off-diagonal spaces in both directions with the trivial type, but none with the other nontrivial character. This forces two matrix blocks, leaving at most one trivial scalar, impossible. Thus with $g$ a generating line and $V_i=g^i V$ moving, either $Vg=gV$ or $Vg=g^{-1}V$. In the first case the three summands have dimensions $5,2,2$ with at least two scalar rows in the first, forcing commutativity.

Suppose $Vg=g^{-1}V$. All $V_i$ are self-dual by applying duality twice. The three fixed objects $X_j$ are central, since the nontrivial line characters support one matrix block, on which the $X_j$ vanish, and the other summand is commutative. Write $v=d_V,x_j=d_{X_j}$,
\[
     V^2=1+\ell\sum_i V_i+\sum_j h_j X_j ,
\]
using commutation of $V^2$ with $g$. We extend the ternary argument of \cite[\S53]{R8}. The new difficulty is that the third supplementary scalar allows unbounded reciprocal denominators in the initial estimates.

\subsection{The calculation at three}
In both orders of the sphericalization the five scalars are over the trivial line character and the matrix label $M$ has codegree three. Use $m=I(1)$, $w=I(g)$ as in Section~\ref{sec:sixfixed}, with subscripts $o,s$ for ordinary and signed. We have
\[
 I(g^2)=w,\qquad Sw=m-3(M_o+M_s),\qquad S(M_o+M_s)=(m-w)/3 .
\]
These are the induced line formula and its inverse since the matrix trace at either generator is $-1$. In each sector $\|w\|^2=6$, $(w,m)=3$ by adjunction. The label $M$ cannot occur in $w$, since its $2S_{1,-}$ weight would use all the twist-one mass $1/3$ with overlap only two. As in \cite[\S53.1]{R8}, every twist on $w$ has total weight $1/3$ per sector for both the vacuum and the Perron row, and the individual $2S_{1,-}$ weights on this support are positive by their relative codegree interpretation below. The first twist moment in squared norm is therefore three, by pairing the preceding formulas with $w$ using $STw=T^{-1}w$ as in Section~\ref{sec:sixfixed}. The squared norms at $1,\omega,\omega^2$, $\omega=\exp(2\pi i/3)$, are $4,1,1$. The three shared copies at twist one are distinct since a repetition would require at least five squares. Call these scalar labels $H_1,H_2,H_3$, and write $Z$ for the extra label, $B,C$ for the two primitive labels. The missing two scalars are the dimension pair $A,A'$ in either order, since each dimension orbit misses $w$. Hence both fields are quadratic.

In the relative center for the three lines specialize the crossing character to $\omega$ as in \cite[\S53.1]{R8}. In either sign this gives the six representatives $1,g,g^2,X_1,X_2,X_3$, since the cycle disappears. The six labels over $g$ give scalar rows with rescaled codegrees $E/\dim Z_i$ by the pointed double pairing, with $E$ the spherical global dimension downstairs. Their eigenvalues at the trivially crossed $g$ are the twists up to common inversion. The three lines contribute one to each eigenspace, and the sign of the exponent on each fixed point measures the mixed commutator. Thus all commutators are trivial. In particular all $x_j$ are divisible by three by the bimodule formula. For the signed dimensions use the insertion on a fixed point times its dual, as in \cite[\S53.7]{R8}. The three eigenspaces have dimension $e_j^2/3$ for the signed dimension $e_j$, with all lines in one eigenspace, and moving contributions in multiples of three. At the minimum valuation $m_0$ of the fixed dimensions this gives $2m_0-1\ge\min(1,m_0)$ from a space without lines, hence $m_0\ge1$.

In both orders $v^2\equiv1\bmod3$ for the corresponding dimension, and $vv'\equiv-1\bmod3$ by orthogonality after dividing by three. Thus three splits and each dimension codegree divided by three reduces to two. Each $H_i$ contains all three lines once on forgetting, and equal coefficients on the moving orbit by centrality. Hence its codegree $f_i$ is a unit at three. In the ordinary order
\begin{equation}\label{eq:invmass}
 \frac1D+\frac1{D'}=\frac13-\sum_{i=1}^3\frac1{f_i}=\frac1{3n},
 \qquad n\in\Z_{>0}.
\end{equation}
Indeed the middle expression is the reciprocal of the relative codegree at $Z$, by the twist-one mass, and has valuation $-1$.

\paragraph{The ternary block and the rotation.}
We spell out why increasing the number of shared labels does not affect the third trace. The ternary block at $M$ is $M,A,A',Z,B,C$ in either sector. Its local Weyl operator $W$ satisfies
\[
 WM=(2M+A+A'-Z-B-C)/3 .
\]
We use the local calculation of \cite[\S\S53.3,53.7]{R8}. Indeed $S M_o=(1+J)(m-w)/6$ and $S M_s=(1-J)(m-w)/6$, by the sector projections. The sum of the matrix labels is fixed away from three because it and its transform have twists of order dividing three. The displayed $W$ formula follows by sector projection as in \cite[\S53.3]{R8}. The six entries have unit normalized evaluations at the two matrix labels since the relative codegrees on the primitive labels are three and the other four codegrees have valuation one. Off these supports the two evaluations vanish, or distinguish the sector and $J$-translate by their signs. Equivalently apply local block support to $WM$ and use the two evaluations for the converse. In particular every $H_i$ cancels from the calculation.

The local action factors through $A_4$ on this block. The level divides three by the twists and the diagonal of $-1$ fixes the labels by splitting and the displayed formula. The nontrivial Weyl action requires the three-dimensional simple representation, leaving only three trivial copies by the twist counts. The nontrivial direction at twist one is $M-A-A'+Z$, by projecting $(1-W)M$. Thus $(1-W)A=-(1-W)M$.
For the signed vacuum $A$, the column of $ST^3 S$ at twist-one targets equals that of the complementary Weyl operator $S_{\ne3}$ by Bruhat factorization and splitting of three. Its difference from $S$ is therefore $(S-S_{\ne3})M_s$, with $S_{\ne3}M_s=(1-J)(M_s+M_o)/2$. At ordinary induction positions the differences are $1/6,1/6$ on the dimension pair, zero on every $H_i$ and $-1/6$ on $M$. Insertion and addition of the two lifts give evaluations $1+D/3,1+D'/3,1,1,1,0$ in this order. Expansion on $V$ gives the trace $(v+v')/3$ of third rotation on the sum of the two cube spaces. Their total dimension is $\ell$. Since all eigenvalues are cube roots,
\begin{equation}\label{eq:invdef}
                       3\ell-v-v'\in9\Z_{\ge0} .
\end{equation}

\paragraph{Equality.}
Since $v>3\ell$, we have $v'<0$. At equality $3\ell=v+v'$ in \eqref{eq:invdef}, $\sum h_j x_j=-1-vv'$ is integral. Thus every summand with $h_j>0$ has integral dimension by Perron domination. If none occurs the six simples of the lines and cycle form a subcategory. On the other three, the integral matrix of $V$ satisfies $N^2=I+3\ell N$ with $\ell>0$, impossible in odd dimension since the polynomial is irreducible. If one occurs the integral subcategory has rank four or five by the lower classifications (there is no rank-six integral ring with three lines). These are the rings of $A_4$ or of the nonabelian group of order $21$. In either case all integral nonlines are in the support by duality, have dimension three and satisfy $X_j V=\sum V_i$. Hence adjoining the cycle gives a rank-seven or rank-eight subcategory. The former would require a noncommutative rank-seven ring with irrational $V$ and three lines, absent by \cite{R7}, and the latter contradicts Proposition~\ref{prop:delete}.

\subsection{The gap from the two dimension weights}
Now $3\ell-v-v'\ge9$. Let $L=-v'>9$, $u=D/D'>1$ and let $w_i$ be the real value of $V$ at $H_i$. Since the quadratic field splits at three the trace of a totally positive unit larger than one is at least eleven (check discriminants $t^2-4$ for $3\le t\le10$). Thus $1+1/u<1.093$. Write
\[
     A=\frac{3v^2}{D},\quad B=\frac{3L^2}{D'},\quad C_i=\frac{3w_i^2}{f_i}.
\]
The weights sum to one by evaluating $V^2$ in the unit trace, since the matrix block contributes $2/3$. Here $V$ acts by an off-diagonal involution on that block. The matrix trace at $V^3$ vanishes. Thus
\begin{equation}\label{eq:vinv}
  3\ell=Av-BL+\sum C_i w_i,\qquad
  L-9\ge v-3\ell=B(v+L)+\sum C_i(v-w_i).
\end{equation}
All summands in the difference are nonnegative. Since $D'=3n(1+1/u)$ and $v\ge L$,
\begin{equation}\label{eq:vn}
  n(1+1/u)\ge\frac{2L^3}{L-9}\ge1093.5,\qquad
  \frac{v+L}{n}\le\frac{1+1/u}{36}.
\end{equation}
For the two inequalities minimize $2L^3/(L-9)$ at $L=27/2$ and maximize $(L-9)/L^2$ at $L=18$. In particular $n\ge1000$.

By \cite[Proposition 5.19]{LI} all three remaining codegrees lie in the quadratic field. For rational $f_1\le f_2\le f_3$, all are at least four since $V^2$ prevents simultaneous vanishing on all nonlines. From \eqref{eq:invmass}, $f_1\le9,f_2\le24$. Set $s=1/3-1/f_1-1/f_2>0$ and take $1/s<f_3\le1/(s-1/3000)$. Excluding multiples of three and retaining integral $n$ gives eleven triples, all with distinct entries, by \sourcefile{verification/rank9/checks/inverted.py}{checks/inverted.py}. Hence the $w_i$ are rational integers. The sum of $\lfloor\sqrt{(f_i-3)/3}\rfloor$ over the three entries is always at most eight. But the trace of $V$ on the trivial line summand, taken on orbit averages, gives
\[
             \sum w_i =3\ell-v-v'+\sum_j [V X_j:X_j]\ge9.
\]

\paragraph{Two irrational codegrees.}
Write the remaining possibility as $a,f,f'$ with $a$ integral, $f>f'$, and let $c$ be the discriminant of the field. Set
\[
   h=f/f',\quad t=h+1/h,\qquad b=\frac1f+\frac1{f'}=
       \frac13-\frac1a-\frac1{3n}=\frac pq
\]
in lowest terms. Here $u\ge h$ by \cite[Proposition 5.20]{LI}. We have
\[
    ff'=(t+2)/b^2,\qquad p^2\mid t+2,\qquad
       c b^2\frac{t-2}{t+2}\le\gcd(c,2)
\]
by the ordinary difference bound of \cite[Theorem 6.20]{LI} as in \cite[\S53.7]{R8}. The smallest odd and even conductors are $13,28$ respectively.

The following short arithmetic checks are also in \sourcefile{verification/rank9/checks/inverted.py}{checks/inverted.py}.
\begin{enumerate}
\item At $11\le t\le120$, take $p^2\mid t+2$, $3p<q\le13p$, $13 b^2(t-2)\le t+2$ and put $s=1/3-b$. No integer $a$ prime to three with $1/s<a\le1/(s-1/3000)$ gives integral $n$. Thus $t>120$, $1+1/u<1.01$, and $a\le20$ by the bound with $(t-2)/(t+2)\ge119/123$.
\item The five scalar rows have weights $3,3,1,1,1$ on the orbit representatives. They are real since each codegree distinguishes its row by the line type and Galois orbit (the largest dimension codegree occurs once by trivial grading). In fact the two quadratic orbits are disjoint since their reciprocal sums differ. Their determinant is rational since the two pairs are exchanged simultaneously. Hence $a(u+1/u+2)(t+2)$ is a square. In particular the squarefree part of $a$ divides $c$, since $u+1/u+2$ and $t+2$ are in the squareclasses of $N(D)$ and $N(f)$ respectively, and norms of invariant ideals have even valuation at unramified primes.
\item For $a>4$ list the fundamental discriminants $c\equiv1\bmod3$ with this support and $119c(1/3-1/a-1/3000)^2\le123\gcd(c,2)$. The pairs $(a,c)$ are
\[
(5,40),(7,28),(8,28),(8,40),(13,13),(14,28),(16,13),(16,28).
\]
At $13,28,40$ the least traces $t_0$ of nontrivial totally positive units are $11,16,38$ by the norm equation. Traces plus two are squares for even powers, or in the squareclass of $t_0+2$ for odd powers. This follows by taking the norm of one plus the unit. Thus only $(8,28),(13,13),(16,13),(16,28)$ remain.
\end{enumerate}

Put $p_0=((a-3)n-a)/(3a^2)$. Then $p$ is an integral multiple of $p_0$, since $\gcd((a-3)n-a,3an)$ divides $3a^2$. We claim that
\[
         t+2\ge m_a p_0^2,\qquad
   (m_4,m_8,m_{13},m_{16})=(1,1,2,3).
\]
Only $p=p_0$ requires discussion. Then $q=n/a=(3ap+1)/(a-3)$ and $ff'=m q^2$ with $m=(t+2)/p^2$. Every odd ramified prime must divide $ff'$ by \cite[Corollary 5.12]{LI}, since otherwise its inertia would fix the label. For $a=13,m=1$, $q=(39p+1)/10$ is prime to thirteen. For $a=16,c=13$, $m=1,2$ would require $13\mid 48p+1$ and $mp^2\equiv0,4\bmod13$, since $t$ is a power trace of the unit of trace eleven, which reduces to $-1$ as a unit at thirteen. More precisely $t+2$ reduces to zero or four. The required $p$ is nonzero and neither value of $m$ works. At $a=16,c=28$ we need $7\mid q$, hence $p\equiv1\bmod7$, whereas $mp^2\equiv4\bmod7$ since the generator has trace sixteen. This proves the claim.

\paragraph{Contradiction.}
Let $\alpha=A+C_f$ with $C_f$ the weight of the larger irrational codegree, and put $z=L/v$. Since $1+u\ge1+h>t+1$ and $f=(1+h)/b$,
\[
         \alpha\le \frac{v^2}{n^2}
                  \frac{n+(1-3/a)n^2}{m_a p_0^2-1}
                    \le1024\,\frac{v^2}{n^2}.
\]
For the last bound divide by $n^2$ on top and bottom and substitute $n=1000$ in the four cases. The other two values of $V$ have absolute value at most three by their norms, since $a\le16$ and $f'=(1+1/h)/b<13$. Equation~\eqref{eq:vinv} now gives
\[
  1-z+Bz+6/v\ \le\ \alpha\ \le\
              \frac{1024(1.01)^2}{36^2(1+z)^2}
              <\frac{0.81}{(1+z)^2} .
\]
Hence $z>0.7$ by minimizing $(1-z)(1+z)^2$ on $[0,0.7]$. As $1-z+Bz\ge B$, this yields
\[
       \frac{0.49v^2}{1.01 n}<B<\alpha\le1024 v^2/n^2 .
\]
Thus $n<2111$ and $v<35$ by \eqref{eq:vn}. Finally
\[
 \frac6{35}<\alpha-B
 <\left(1024-\frac{490}{1.01}\right)
       \left(\frac{1.01}{36\cdot1.7}\right)^2<\frac6{35}.
\]
This finishes Theorem~\ref{th:inverted}. \hfill$\square$
\section{A commuting three-cycle in rank nine}\label{sec:grid}
\begin{theorem}\label{th:grid}
At irrational $D$, trivial grading and three lines, the line subgroup has an order-three Tannakian lift to the center. The de-equivariantization has rank eleven with an order-three symmetry fixing just the unit and one other object. Its dimension field is quadratic, split at three or $\Q(\sqrt5)$, and its global Perron dimension is a unit at three.
\end{theorem}

We use the calculation of \cite[\S\S54,56]{R8}, with three fixed points. By Theorem~\ref{th:inverted} write $gV=Vg=V_1$, $V_2=g^2V$, $V=V^*$ and $X,Y,Z$ for the three fixed points. Use $w_j=I(g^j)$ in the sphericalization. In either sector each has squared norm nine and two different ones have overlap three.

\paragraph{The four directions.}
We recall the local Fourier rule to specify all its uses. Choose the relative center with respect to the lines. The positive lifts admit three relative structures each since conjugation fixes all classes. There are two commuting lines in the relative algebra, the trivially crossed $g$ and the character generator $z$. At the characters $(a,b)$ with values $(\omega^a,\omega^b)$ on them, $a,b\in\F_3$, there is a representative of the unit and of $V$, and one of each fixed point $U$ for which $a=\lambda_U b$. Here $\omega^{\lambda_U}$ is the mixed commutator at $(g,g)$ up to common inversion. The character rows correspond to the labels of $w_b$ at twist $\omega^{\pm ab}$ with a fixed sign for the pairing. This follows from relative Morita equivalence with the product with the reversed pointed double as in \cite[\S\S54.1--54.2]{R8}. Multiplicities are module dimensions and codegrees are rescaled to $E/\dim B$ for the first label $B$. The squared norms in each twist are therefore the dimensions of the respective summands. At $b=0$ these are the quotient orders. The shared positions with $w_j$, $j=1,2$, counted by the $g$-character, have the three types $\omega^{\pm j\lambda_U}$ with common sign by the wrapping argument there. Indeed each of the three fixed points gives a cyclic orbit of three right module structures. In a nontrivial Fourier space on these three structures, $g$ acts through the mixed commutator. On induction this space counts maps to the corresponding line, which have trivial wrapping since induction labels have twist one.

Use the self-dual relative representative of $V$. If there are only two representatives the values $r$ there and codegrees satisfy
\[
       r^2=1+m_{ab}r,\qquad f_r=3(1+r^2).
\]
The parameters $m_{ab}$ are Fourier coefficients of the multiplicities on the nine translates of the chosen relative lift of $V$ in its square. They are real by duality, hence integral in $\Z[\omega]\cap\R=\Z$, and agree modulo three by reduction at $1-\omega$. Write $m=m_{10}$, the difference of the two types of coefficients on $V,V_1,V_2$ in $V^2$. Write $A$ for rows over $(0,0)$ and $C$ for those over $(\pm1,0)$. All normalized codegrees belong to $K$ by \cite[Proposition 5.19]{LI} applied also to the relative center.

For each of the two simple roots (since $3\nmid m^2+4$) of $r^2=1+mr$ in residue at three take the decomposition columns $W_{ab}$ in the nine summands at that root, setting $X,Y,Z$ to zero. This residue character exists by reduction at $(1,0)$. In $W_{ab}$ put the multiplicity in each reduced row at its first induction label. Suppress the second (pointed double) label. For the local Weyl operator $S_3$ and any twist-one $Q$ we have
\begin{equation}\label{eq:grid9}
 S_3 W_{ab}=\tfrac13\sum_{i,j}\omega^{\pm(aj+bi)} W_{ij},
 \qquad q_{ab}=q_{a0}+q_{0b}-q_{00},\qquad
 q_{ab}=2 W_{ab}^{\mathsf t}S e_Q .
\end{equation}
The first identity is \cite[Theorem 5.11]{LI} on the decomposition column with the double factors retained, whose Weyl action is the inverse Fourier matrix. The second follows since the complementary Weyl column is locally twist-fixed, so the transform of $q$ is supported on the axes. These arguments apply separately to both signs.

\subsection{Exclusion of nontrivial commutators}
If $m\ne0$, an overlap on a $C$-row requires its whole pair, by Galois symmetry over $\Q(\omega)$. This exhausts the twist-one mass $1/3$, giving only two shared copies. If $m=0$ each copy costs $1/6$. Thus at most one commutator is nontrivial. Suppose it is at $X$, so $m=0$ in both sectors. The twist-one norm squared in $w_1$ is four with overlap three. There are four distinct labels, one $C_0$ over a specified nontrivial line character, two shared $A$-labels, and one additional label. Thus there are at most three dimension rows among the five $A$-labels.

\paragraph{The field must ramify.}
For ordinary dimensions put $(x,y,z_0,v)=(d_X,d_Y,d_Z,d_V)$. The simple $X$ is self-dual by transposition of the forms. Both $y,z_0$ are divisible by three by taking bimodules over the line algebra, as in Section~\ref{sec:inverted}. Put $p=[VX:X]$. Products of fixed points involving $X$ have all fixed coefficients divisible by three by \cite[Lemma 6.1]{R8}. Thus $x$ has valuation at least $1/2$, $v^2\equiv1$ in residue, and
\[
        x^2/3\equiv 1+pv .
\]
The coefficients of $V$ in $XY,XZ$ are divisible by three, by evaluating dimensions since $xy,xz_0$ have valuation greater than one. Comparing the $X$ coefficient in $V^2X=V(VX)$ gives $p^2\equiv1\bmod3$.
Unless the field is quadratic ramified at three, all conjugates of $x$ have valuation strictly greater than $1/2$, since a quadratic unramified place has integral valuations and a cubic place has denominators dividing three. All conjugates of $v$ then reduce to $-p$, impossible by orthogonality divided by three. Thus three ramifies and $v\equiv p$ in residue. Indeed, in the ramified quadratic case both $v$-values have the same residue. If that residue were $-p$, then $x^2/3$ would vanish in residue, again contradicting orthogonality. At $v\equiv p$ we have $D/3\equiv1+v^2+(1+pv)\equiv1$.

For the signed dimensions the valuation of $x$ is again at least $1/2$. The insertion argument on the other two fixed points gives $2m_0-1\ge\min(m_0,1/2)$ at their minimum valuation. Thus $m_0\ge3/4$, hence $m_0\ge1$ by quadratic ramification. The signed dimension field is the same by trivial grading and \cite[Propositions 5.19--5.20]{LI}. The same calculations now work in this order, with its own $p$. The two members of the dimension pair in either sector belong to the same column $W_{00}$ at root $p$.

\paragraph{Locating this pair.}
Take the direction $(s,1)$ with $s\ne0,\lambda_X$. Its parameter is a multiple of three and must be zero. Otherwise its two codegrees give a quadratic field split at three inside $K$. In the array for root $p$ write $U=W_{s1}$, a singleton, $e=(U,W_{-s,-1})\in\{0,1\}$. The twist of $U$ lets it meet only the opposite index besides its own, as the other index at that twist is uniquely specified by the value of $b$. Pair $S_3 W_{00}$ with $U$ in \eqref{eq:grid9}. Taking imaginary and real parts gives
\[
       (W_{00},W_{01})=(W_{00},W_{02}),\qquad
       \|W_{00}\|^2-(W_{00},W_{01})=1+e .
\]
The two dimension labels miss both overlaps, so $e=1$. Pair $S_3 W_{10}$ with $U$. The terms from the two singletons themselves agree on the two sides, while the opposite index of $U$ contributes a nonzero root of unity. Thus the label of $W_{10}$ must occur at $W_{01}$ or $W_{02}$ in this array, necessarily $C_0$ or its dual. Here one may use either sign of the index $10$. Duality preserves the residue $p$.

Choose the lifts of $Y,Z$ to be self-dual or dual to each other, as appropriate. At $(0,1)$ the relative row $C_0$ has a rational integer value on $V$ and values in $\Q(\omega)$ on $Y,Z$, by uniqueness over $\Q(\omega)$. The squared norm off the lines is three with weight three on $V$. Thus its $V$-value is $\pm1$ and both other values vanish. Indeed three is not a sum of two integer squares or twice a norm in the Eisenstein integers. Orthogonality makes every other $V$-value in this summand the opposite sign. Thus $W_{01}$ contains just $C_0$. We obtain precisely the dimension pair at $W_{00}$. For $Q$ the vacuum, $q_{s1}=q_{s0}=1/6$ by the zero parameters. Formula~\eqref{eq:grid9} now gives
\[
             1/D+1/D'=1/E+1/E'=1/6 .
\]
There is a positive conjugate by \cite[Proposition 5.19]{LI}.

\paragraph{The three residual codegrees.}
The three remaining $A$-codegrees have reciprocal sum $1/6$. If they are rational let $L_0$ be their least common multiple with six. For $T=D/D'+D'/D$ we have
\[
                  L_0\mid T-2,\qquad (L_0/6)^2\mid T+2.
\]
Indeed the second follows from integrality of $D/L_0$. For the first write the dimension vector $d=b+\xi u$ in the simple basis with $b$ integral, $\xi$ the second basis element of the quadratic dimension order, $u$ primitive integral. The forgotten conjugate of the vacuum equals $1+l u$ by the simultaneous formula, since it acts by one on the complement and its unit coefficient is one. For $\beta=\langle d,u\rangle$ one has $D/D'=1+l\beta$. Thus
\[
      T-2=l(\beta+\beta'),\qquad
      \beta+\beta'=2\langle b,u\rangle+(\xi+\xi')\|u\|^2 .
\]
The last integer is the coefficient of $\xi$ in $D$. It is divisible by $L_0$ by the dimensions of forgotten induction labels. For clarity, $N(D)=36(T+2)$ by the reciprocal sum. Writing $L_0=6q$ we get $\gcd(6q,q^2)\mid4$. Hence $q\mid4$ and $q\ne4$. This gives $L_0\le12$, impossible for three reciprocals summing to $1/6$.

Otherwise the codegrees are $a,f,f'$ with $a$ rational, $f$ irrational. The two shared $A$-labels are precisely the pair by Galois symmetry over $\Q(\omega)$. Indeed a single rational row cannot occupy two distinct positions. The rational row has integral values by uniqueness within the $A$-summand. Its $X$-value vanishes in residue by the equation for $X^2$. If either $Y$ or $Z$ has nonzero value in residue, use its residue representation for the decomposition columns in \eqref{eq:grid9}. All columns with $a$-index nonzero vanish, since there both fixed points act as zero. The Weyl formula at $(\pm1,0)$ forces the three remaining columns equal, contradicting that this row is unshared. Thus at the rational row all fixed values are multiples of three, and $a/3\equiv2\bmod3$.

On the irrational pair all row values belong to $K$ by uniqueness. Neither of the codegrees can coincide with a dimension codegree, since the largest ordinary codegree has just one occurrence and the orbits are conjugation-stable. The codegrees are divisible at three by inertia \cite[Corollary 5.12]{LI}. The values on $X$ vanish in residue, as does $3+3v^2$. Since $Y,Z$ have real values and the residue field is $\F_3$, their two squares can sum to zero only if both vanish. Hence $f,f'$ have valuation at least one, and exactly one since they divide $D$. Now
\[
                  \tfrac12=3/a+3/f+3/f'
\]
is impossible in residue, since the first term already reduces to $1/2$ and the other two reduce to the same nonzero number.

\subsection{Lifting the three lines}
All commutators are trivial. The overlap of $w_1$ with induction now consists of three $A$-copies, in squared twist-one norm five. A double and a single would exhaust it. The double cannot be self-dual by the overlap three with $w_2$, and the single cannot be its dual by the same overlap. Thus the double, its dual and the single would exhaust the reciprocal mass $1/3$ above the trivial line character, leaving no room for the dimension pair. Hence the three labels are distinct and both dimension fields are quadratic. The same three occur in $w_2$, using all the mutual overlap.

Here the proof of \cite[\S54.3]{R8} works with three shared labels. We give the changes and the bounds. All three fixed dimensions in either order are divisible by three. The product of the two $V$-values reduces to $-1$ by orthogonality, so their residues are the two distinct roots. Three is unramified and splits precisely when $3\mid m$. In each array $W_{00}$ consists of one dimension label and a subset of the three shared ones. All indices with $a\ne0$ give singletons disjoint from the others. Pair $S_3 W_{00}$ with $W_{11}$ as above. It gives $\|W_{00}\|^2-(W_{00},W_{01})=1$ and equality of the two overlaps. Pair $S_3 W_{01}$ with $W_{10}$. The resulting root-of-unity equation says $(W_{01},W_{00})=(W_{01},W_{02})=\|W_{01}\|^2-1$. Specifically, with $\xi=\omega$ or $\omega^{-1}$, one gets
\[
  (W_{01},W_{00})+\xi\|W_{01}\|^2+\xi^2(W_{01},W_{02})=\xi.
\]
Thus $W_{01}$ is the same subset and one extra position.

Write $m_i=m_{ab}$ for $(1,0),(1,1),(1,-1)$. The difference projection of \cite[\S54.3]{R8} retains six disjoint positions, two directions of each parameter, giving
\[
       2c\sum_i \frac{m_i^2}{9(m_i^2+4)}
        \le\begin{cases}\gcd(c,2)&\text{ordinary},\\
                          \gcd(c,4)&\text{signed}.\end{cases}
\]
Indeed the twists divide three, prime to the conductor, and each difference is a difference of reciprocals of $3(1+r^2)$. If three splits, even one nonzero parameter would have magnitude at least three, impossible with $c\ge13$ odd or $28$ even. Otherwise all are nonzero. For even conductor they are even, violating the ordinary bound. For odd conductor the bound gives $c\le7.5$, hence $c=5$, and in both sectors all parameters are $\pm1$ of the same sign within a sector by congruence. To see the last assertion, a magnitude two gives a different field, and three is divisible by three. Already one of magnitude four and two of magnitude one violate the bound.

Take $Q$ the ordinary Perron label and use the signed array at the signed vacuum residue. At $a\ne0$ the values are
\[
          q_{ab}=(1+r s_{ab})/[3(1+r^2)]
\]
where the $s_{ab}$ are integral Fourier coefficients, congruent modulo three, on the translates of the relative lift of $V$ in the central pair $(Q,1)$, as in \cite[\S54.3]{R8}. Indeed the only line there is the unit by adjunction. Positivity on both roots forces $s_{ab}=0$ for zero parameter and $s_{ab}\in\{0,m_i\}$ otherwise. Thus $q_{10}=q_{11}$. Formula~\eqref{eq:grid9} gives $q_{00}=q_{01}$. Cancelling the shared subset gives a twist-one central line over $g$. It descends since the signed sector has trivial crossing with the kernel sign. In detail, monodromy with $J$, whose dimension is $-1$, makes the two crossings for the two lifts of any given simple agree on forgetting. Trivial grading gives uniqueness, hence order three. The twist is one, so this odd-order pointed subgroup is Tannakian.

Upon de-equivariantization the lines give the unit, the three-cycle gives one fixed $V$, and each fixed point gives a triple. The dimension $N=D/3$ is a unit at three since $1+v^2$ does not vanish in residue. This proves Theorem~\ref{th:grid}. \hfill$\square$
\unitpart{Involutions and equivariantizations}{Involutions and equivariantizations}{A central lift of an invertible object of order two can give a way to recover the category by equivariantization. In particular the transposition problem from rank six can be treated uniformly across all realizations of the source rings.}
\section{All transpositions from rank six}\label{sec:lifts}
A central Tannakian lift of a line $p$ of order two in a rank-nine category gives a category of rank
\[
                         n=(9-t)/2+2t,\qquad
      t=\#\{X:pX=X\}.
\]
Indeed each fixed point splits in two and each free orbit gives one simple. The dual involution has $(9-t)/2$ fixed classes. Conversely $n+3r=18$ if $r$ is its number of fixed classes. Thus $n=6,9,12,15$. The case $n=6$ admits a complete answer here. By a tensor involution we mean a coherent action of $C_2$. A permutation alone gives only necessary tests.

\begin{theorem}\label{th:all6}
Among the rank-nine Grothendieck rings with trivial universal grading and irrational global Frobenius--Perron dimension exactly ten admit a realization with a central boson of order two fixing just one simple. Equivalently these are the rings of the indicated equivariantizations of rank-six categories by transpositions.
\end{theorem}

We first give the short enumeration. The two sections that follow prove the exceptional exclusions. The column $M$ gives the maximum multiplicity.
\begin{center}
\begin{tabular}{@{}lllrl@{}}
\toprule
Identifier & Model or Atlas identifier & Lines & $M$ & Self-duals\\\midrule
$E1$ & Near-group on $C_4\times C_2$ & 8&8&5\\
$E2$ & Near-group on $C_8$ & 8&8&3\\
$E10$ & $\mathrm{R9}\_2\_1983$ &4&2&3\\
$E11$ & half-$E_6$ times half-$E_6$ &4&4&9\\
$E19$ & $\operatorname{Ad}(\mathrm{SU}(2)_{16})$ &2&1&9\\
$E47$ & Swap9 &4&3&9\\
$E60$ & Diagonal fermion, self-dual case &4&4&9\\
$E61$ & Diagonal fermion, dual case &4&4&7\\
$E82$ & Spin9 &4&4&7\\
$E96$ & Quartic Ising involution &4&12&7\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Reconstructing the signed products}
Use the rank-six list of \cite{R6}, with no choice of realization. The input must have irrational global Perron dimension, since equivariantization doubles it. For each permutation interchanging two classes and preserving the tensor there is one equivariant simple for the exchanged pair and two lifts of each fixed class $i$. Choose one lift $L_i$, with $L_0=1$, the other being $pL_i$. In the summand $p=1$ the forgetful map identifies the algebra with the fixed algebra downstairs. In the quotient $p=-1$ we get a signed algebra on the four fixed classes. With $L_i^*=e_iL_{i^*}$ in this quotient, $e_i=e_{i^*}=\pm1$, the coefficient of the unit in $L_iL_jL_k$ is cyclically invariant and reverses under duality with factor $e_i e_j e_k$. It lies between the positive and negative downstairs coefficient with that parity. These coefficients determine the table up to the unit rules. Enumerate them and test associativity. No commutativity is required. For the noncommutative search use that the only possibility in size four is $M_2(\C)$, in which the nonunit classes have trace zero by the based trace, so their squares are scalar. Recombine the two summands by half sums and differences. A product involving the exchanged orbit has equal multiplicities on each output pair.

File \sourcefile{verification/rank9/tools/involutions.py}{tools/involutions.py} verifies the resulting tensors and tests the grading and every proper subring against the lower lists. Isomorphic tensors are identified with the whole multiplication table. This leaves 112 tensors in \sourcefile{verification/rank9/results/equiv6.json}{results/equiv6.json}, indexed by $E1$ through $E112$. In \sourcefile{verification/rank9/checks/action_tables.py}{checks/action\_tables.py} a second enumeration lists the transpositions directly, imposes both reciprocity identities on the signed structure constants and tests associativity without the matrix-block shortcut. The 34 permutations give $37\,384$ assignments, 928 associative ones and 680 after the grading and subring tests. They give exactly the same 140 incidences of a source permutation with one of the 112 rings. We use, successively, the following tests in \sourcefile{verification/rank9/checks/equivf.py}{checks/equivf.py} on the commutative ones.
\begin{enumerate}
\item All codegrees lie in $K=\Q(D)$, by \cite[Proposition 5.19]{LI} at trivial grading. This removes 45.
\item After transport to a positive conjugate, $D/F$ is integral for every codegree $F$. Four fail. The rank-six exception $(2,124)$ gives no input here and $(2,40),(2,97)$ occur only for $E9,E10,E11,E16$. Of these $E9,E16$ fail already at the field test and $E10,E11$ are retained independently of positivity. For all other rows use \cite[Theorem 13.1]{R6} and equivariantize in the positive conjugate.
\item For each $\sigma\in\operatorname{Gal}(K/\Q)$ the central element with value $F/\sigma F$ at the rows of codegree $F$ has nonnegative integral coordinates. This is the restriction of the vacuum conjugate by \cite[Lemma 2.1]{R7} in the positive conjugate. As above, neither surviving exceptional source is eliminated by this test. Use the orthogonal spectral projectors of the Casimir to compute it. This removes 35.
\end{enumerate}
All remaining commutative cases pass the supplementary elementary Gram test. No conclusion uses success in this test.
The six noncommutative rows $12,14,15,41,43,45$ have at least four lines and are excluded by the results through Proposition~\ref{prop:4nc}. Among the 22 commutative rows, the eight-line test excludes $13,42,44$. The regular orbit case excludes $24$ and Theorem~\ref{th:spin} excludes $75$. Besides the ten models this leaves
\[
                     E64,\ E93,\ E95,\ E99,\ E101,\ E102,\ E110 .
\]
We handle these without an assumption on the tensor kernel of autoequivalences. In each of these seven tables and in $E96$, the distinguished line $p$ is the \emph{unique} order-two line with one fixed object, checked in \sourcefile{verification/rank9/checks/action_tables.py}{checks/action\_tables.py}. Thus passage to unmarked isomorphism classes cannot identify distinct choices of sign in these arguments. The other lifts used in the calculation can be exchanged within each pair. The dimensions distinguish the fixed classes downstairs.

\subsection{Realizing the bosons}\label{sec:diagonalmodels}
For $E1,E2$ use the unitary models of \cite[Proposition 6 and Table 2]{EvG}. Each line has a central lift, with self-braiding given by the diagonal of a bicharacter by \cite[\S4.4, (4.48)--(4.49)]{EvG}. Take an order-two element twice an element of order four. Its self-braiding is one. The only fixed point is the nonline. For $E10$ use the ordinary swap of Section~\ref{sec:fermions}. The nontrivial involution is a transposition, so take its sign. For $E11$ the product of the two central fermions is a boson, fixing only the pair of nonlines. For $E19$ the standard level-sixteen line has twist one, and fixes only label eight.

For $E47$ use the swap construction of Section~\ref{sec:ydiag}. Here the sign itself fixes three objects. Instead lift the pair of central fermions on the diagonal. Both choices are central bosons. They fix the unordered pair of distinct lines, interchange the two other unordered pairs, and interchange the first two diagonal types. On the two lifts of the diagonal pair of nonlines choose the one acting without fixed points. Thus the required rank-six description exists in addition to the rank-nine one. For $E82$ use Section~\ref{sec:exchange}. For $E96$ use \cite[Proposition 41.1]{R6C} as in Section~\ref{sec:quartic9}.

\paragraph{Two diagonal-fermion rings.}
Let $\mathcal H$ be half-$E_6$ with central fermion $h$ and nonline $X$. Use the Klein near-group category $\mathcal B$ with central fermion $f$ constructed in Section~\ref{sec:gradedQ}. Denote its nonline by $Z$. Take all modules of the central algebra
\[
                  1+(h,f)\quad\text{in }\mathcal H\boxtimes\mathcal B .
\]
There are four lines, two simples of dimension $1+\sqrt3$, one of dimension $2+2\sqrt2$ and two resolutions of the fixed point $(X,Z)$ of dimension $(1+\sqrt3)(1+\sqrt2)$ each. This is also an equivariantization of the same construction with $\mathcal P=\operatorname{Ad}(\mathrm{SU}(2)_6)$ in place of $\mathcal B$ and $g$ in place of $f$. Indeed the algebra is equivariant and the conditions on equivariant modules in the two descriptions agree. Downstairs the four lines give two, $X$ paired with a line gives one, and a line paired with a nonline of $\mathcal P$ gives two. Pairing $X$ with a nonline gives one. Thus the rank is six and the action exchanges just the pair coming from the two nonlines of $\mathcal P$. The rank-six tensor is $(4,322)$ by the dimensions. It has trivial grading. The same holds upstairs since the sign fixes a simple and grades would descend.

We justify both dualities at the split point. For a self-dual fixed simple $V$ and an order-two line $a$ use an action map $t:aV\to V$ normalized for the algebra. The dual module character differs by the scalar in $t^{\mathsf t}c_{a,V}=\delta_V t$, using transpose with respect to the self-duality. This is the fixed-point rotation computation of \cite[Chapter 6, fixed-point rotation and fermionic products]{R6old}. In a product the two scalars multiply, by taking the two transposes and crossings separately. For the boson this product is a sign, equal to $+1$ exactly when the resolutions are self-dual. For the half-$E_6$ factor the two conjugate choices have phases $-i,+i$ by the same calculation. Keeping the other factor fixed therefore gives both signs. All other objects are self-dual by the free-orbit description. The computation in Section~\ref{sec:split} gives $E60,E61$ for the two signs. It is independent of the remaining exclusions.
\section{Involutions of the exceptional quartic pair}\label{sec:quartic9}
\begin{theorem}\label{th:quartic9}
Suppose a tensor action of $C_2$ on a complex fusion category of type $(8,1660)$ or $(16,\text{--})$ in rank six exchanges the two exterior classes of equal dimension. On the half-$E_6$ side no such action exists. On the Ising side every such equivariantization has the ring of the Clifford construction in \cite{R6C}. In particular the maximum coefficient is twelve.
\end{theorem}
The rank-six companion \cite[Proposition 41.1]{R6C} supplies existence on the Ising side. Its determination of the ring uses the module category of that particular action. Here the input about the action is just the permutation. We allow an arbitrary kernel on simple classes for the action of the tensor autoequivalence group.

\subsection{Data and conventions}
Pass to a positive conjugate by \cite[Theorem 9.1]{R6}. The action preserves the unique positive spherical structure, so its equivariantization $\mathcal E$ is positive. Its sign $p$ has a canonical central boson lift denoted by the same letter. There are four free $p$-pairs and one fixed label $Y$. The sign belongs to the adjoint category. Triviality of the grading downstairs implies triviality upstairs. Indeed the grades on the two lifts of a given object coincide, so the grading descends by the forgetful tensor functor.

Write $B$ for the rank-forty center downstairs. We use the common modular datum of \cite[Theorem 38.1]{R6C} and the numbering in \sourcefile{verification/rank9/input/quartic.json}{input/quartic.json}. The file \sourcefile{verification/rank9/checks/exceptional.py}{checks/exceptional.py} compares this datum with the compressed table of that proof, verifies both restrictions, and checks the character and dimension calculations here and in the next two sections. Write $\zeta=\exp(2\pi i/48)$, changing orientation by complex conjugation when necessary. Set
\[
   c=3+2\sqrt2+2\sqrt3+\sqrt6,\quad
   D=8(1+c^2)=\dim\mathcal E,\quad K=\Q(\sqrt2,\sqrt3).
\]
The unique nontrivial central line downstairs, label $6$, is a fermion denoted by $f$. It has two equivariant lifts, above the two lifts of the nontrivial line downstairs. Here are precisely the facts used from the datum.
\begin{itemize}
\item The vacuum orbit $A=(0,1,8,9)$ has twist one. These labels correspond to changing neither sign, the sign of $\sqrt3$, the sign of $\sqrt2$, and both signs, respectively. Their translates by $f$ are $(6,7,2,3)$ with twist $-1$. For $V\in A$ the ratio $S^B_{1,V}/S^B_{0,V}$ is the corresponding conjugate of $c^2$. The ratio is unchanged on $fV$.
\item On the Ising side exactly the labels $4,5,10,11,12,13,14,15$ restrict with an Ising constituent. The multiplicity is one, alongside three copies of the larger fixed exterior simple and no lines. On these eight labels $S^B_{1,V}/S^B_{0,V}=1$. The twists, in consecutive pairs, have exponents $39,15,9,33$. Duality interchanges the members of each pair. Multiplication by $f$ has cycles
$(4,11),(5,10),(12,13),(14,15)$.
\item On the half-$E_6$ side $30,31,32,33$ restrict with one copy of the base nonline, respectively $1,1,5,5$ copies of the fixed exterior simple and no lines. Their twists are $\omega,-\omega,\omega,-\omega$, $\omega=\zeta^{8}$. Each is fixed by the action since its dimension and twist together distinguish it.
\end{itemize}

\subsection{A test using just the neutral part of the center}
Choose one representative of each free $p$-pair in $\mathcal E$, ordered as $1,b,s,t$, with $b$ a line, $s$ a lift of the base nonline and $t$ a lift of the remaining fixed object. Work modulo $p=-1$, killing $Y$. Let $C$ be the matrix in this basis for the ordinary Casimir $\sum_X XX^*$ of $\mathcal E$. Write $U_i$ for the four induction labels with $p=-1$, $\chi_i$ for their characters, $F_i$ for their formal codegrees. The signed basis has character rows of squared norm $F_i/2$.

The centralizer of $p$ in $Z(\mathcal E)$ is $B^{C_2}$. Indeed use the Morita dual crossed product, whose grading sign corresponds to $p$ as in \cite[proof of Proposition 41.1]{R6C}. By \cite[Theorem 3.5]{GNN} its center is the equivariantization of the relative center, and trivial monodromy with the sign selects the neutral component. Call it the even part. For each fixed $V\in B$ let $x_V$ be the signed restriction of one lift to the four representatives. Its other choice gives $-x_V$. An exchanged orbit has zero signed restriction. Its underlying restriction is invariant under $p$. For the normalized modular matrix upstairs we have
\[
 S_{U_i,V^+}=\frac{\chi_i(x_V)}{F_i},\qquad
 S_{U_i,pV^+}=-S_{U_i,V^+},\qquad
                    \sum_V x_V x_V^{\mathsf t}=C/2 .
\]
Here $\chi_i(x_V)$ means evaluation after forgetting. The first two equations are the induction character formula. For the third, $\chi_i(p)=-1$ gives negative monodromy, so $pU_i$ has twist $-1$, so is orthogonal to every $U_j$. Restriction of the $S$ rows to the even part has Gram matrix $I/2$, giving the identity by diagonalizing in the signed character basis. Indeed the two lifts contribute equally, so the Hermitian form $\sum_V x_V x_V^{\mathsf t}$ has value $F_i^2/4$ on a signed character row of squared length $F_i/2$, with different rows orthogonal. In particular for $V\in A$ take the vacuum conjugate upstairs. Then
\begin{equation}\label{eq:quarticg}
      \chi_i(x_V)/F_i=1/\sigma_V(F_i).
\end{equation}
Indeed the four vacuum conjugates are twist-one constituents over the unit, of dimensions $\sigma_V(2/D)D/2$ determined by the vacuum row. In the neutral center their underlying objects are the four indicated labels. More explicitly, the Galois permutation on the even vacuum column identifies the object of $B$ by the eigenvalues of the induced pairs of labels of $B$. These distinguish the orbits since they span the invariant algebra. The four labels in $A$ are individually fixed, and the lift over the unit has positive Galois sign by the induction formula. This also follows by applying Galois symmetry to the vacuum column with entry $1/D$.

Two formulas will be useful. First, for $Z\in B$, the multiplicity of the induced object from $Z$ against $U_iU_i^*$ is
\begin{equation}\label{eq:qN}
       4\sum_{V\ \mathrm{fixed}}\frac{S^B_{Z,V}}{S^B_{0,V}}
                       \frac{|\chi_i(x_V)|^2}{F_i^2}
             \ \in\ \Z_{\ge0}.
\end{equation}
Indeed induction here gives a $p$-invariant object, so all odd columns in Verlinde vanish. At a lift of $V$ its eigenvalue is twice the displayed ratio by forgetting equivariance in the double braiding. Second, in $STS=T^{-1}ST^{-1}$, odd contributions to the $(U_i,U_j)$ entry cancel in pairs, by the opposite twists of translates by $p$. Thus
\begin{equation}\label{eq:qS}
      S_{U_i,U_j}=2\sum_{V\ \mathrm{fixed}}\theta_V
           \frac{\chi_i(x_V)\chi_j(x_V)}{F_iF_j}.
\end{equation}
These two tests only require modular data downstairs, even when the category of defects is unknown.

\subsection{The half-\texorpdfstring{$E_6$}{E6} obstruction}
In the notation of the transposition search this is $E110$. In the signed quotient the two pairs of characters have $(s,t)$ values $(r,0),(0,r)$ with $r=-1\pm\sqrt3$, and opposite values on $b$. Their codegrees are $4+2r^2$. The $s,t$ diagonal entries of $C/2$ are both eight. Each column at $A$ and $fA$ is determined by \eqref{eq:quarticg}, up to the choices of lift. Four of these eight columns have absolute value one on each of $s,t$ and the rest zero there. This follows also from $F_i/F_i'=1-r$ for conjugate codegrees. The four positions $30$ through $33$ must each have odd entries for $s,t$, so exhaust both budgets with absolute values one. All entries elsewhere vanish, since no further unit or $b$ can occur. For instance the unit coordinate already has squared norm four from $A$ alone.

Choose two rows supported on different nonline coordinates with the same $r=-1-\sqrt3$. Apply \eqref{eq:qS}. The $f$ translates of $A$ double its contribution, since the two characters have opposite values at the lift of $f$. The remaining contribution is a real multiple of $\omega$. But the left side is real, so that multiple must vanish. We obtain
\[
       S_{U_i,U_j}=4\Tr_{K/\Q}\big((12+4\sqrt3)^{-2}\big)=1/3.
\]
The central eigenvalue $(12+4\sqrt3)/3$ is not an algebraic integer. This excludes the action, without a uniqueness assumption on categorifications of the quartic ring.

\subsection{The Ising obstruction and the surviving duality}
Choose $b$ fixing $s$. It interchanges $t,pt$. The signed table has
\[
    s^2=(-1)^\eta(1+b),\quad st=0,\quad
    t^2=(-1)^\epsilon(1-b)-k t ,
\]
where a one in $\eta$ or $\epsilon$ means that the corresponding pair is exchanged by duality. The remaining tables have $k=4$ with $\epsilon=0$ ($E93,E99$), or $k=0$ with all four choices of signs ($E95,E96,E101,E102$).

Exactly four of the eight labels with an Ising constituent are fixed. Indeed $(C/2)_{ss}=4$, and each fixed such label contributes one. This set $J$ is invariant under duality and translation by $f$. Thus it is $\{4,5,10,11\}$ or $\{12,13,14,15\}$. For $k=4$ the $t$ budget is twenty. The $A,fA$ contributions use sixteen by \eqref{eq:quarticg}, since at $t=z=-2\pm\sqrt6$ we have $F/F'=1-2z$. For $k=0$ the budget is four and $A,fA$ use none. In either case $J$ uses all four remaining squares, with both coordinates of absolute value one. As before there are no other nonzero columns.

Suppose $k=4$. Use $t=z=-2-\sqrt6$, $F=24+8\sqrt6$. At label $Z=1$ of $B$ in the zero-based numbering, \eqref{eq:qN} gives
\[
       8\Tr_{K/\Q}(c^2/F^2)+16z^2/F^2=4/3 .
\]
This excludes both tables.

Now $k=0$. Take a row from each pair. At $V\in J$ write $r_V=x_V(s)x_V(t)$ for the product of the two coordinate signs. We have $r_{fV}=-r_V$ and $r_{V^*}=(-1)^{\eta+\epsilon}r_V$. If the two signs of duality agree, the second choice of $J$ is impossible since $f$ acts there as duality. In the first choice the two signs at $4,5$ agree. Thus \eqref{eq:qS} gives
\[
                   S_{U_i,U_j}=1/4\pm\zeta^{39}/4 .
\]
This is impossible, since $8 S_{U_i,U_j}$ belongs to $\Q(\sqrt{2(-1)^\eta})$ by the character formula, whereas $\zeta^{39}$ has degree eight.

It remains to distinguish the two ways of having opposite dualities. Let $u$ be the difference of the two $U$ labels for the $s$-rows, and $v=u-pu$ in the vector representation. We have $T^2v=v$, $S^2v=(-1)^\eta v$. The support of $Sv$ consists of the two lifts of each member of $J$. Their squared twists have a common value $\alpha$. The modular identities give
\[
 TSTv=S^{-1}T^{-1}Sv
       =\alpha^{-1} S^{-1}TSv
       =(-1)^\eta\alpha^{-1}T^{-1}STv .
\]
Hence the squared twist is $(-1)^\eta/\alpha$ on the odd labels with unequal restriction multiplicities on $s,ps$. Indeed $Tv=u+pu$ selects the odd part of $Su$. Interchanging the roles of $s,t$ gives the opposite squared twist. Their two differences therefore have disjoint supports on the odd labels.

Suppose $s^*=ps$, so $\eta=1$. For an odd central simple $Z$ write $n_Z$ for its restriction and let $\Delta_Z=n_Z(s)-n_Z(ps)$. The full sum of $\Delta_Z^2$ is sixteen by the induction Gram matrix, with eight in the even part. Across odd pairs modulo $p$ this leaves four. Each such pair with nonzero difference has a distinct dual pair. Indeed $Z^*\simeq pZ$ is impossible by twists, and a self-dual object has zero difference. Thus there are four pairs with absolute difference one. Moreover
\[
 \sum_{Z\ {\rm odd}}n_Z(s)n_Z(ps)=4-2=2 .
\]
Here even exchange orbits account for two, since four of the eight labels lie outside $J$. A pair with difference one cannot use two positive multiplicities. There are no lines in these restrictions since the induction Gram between $s$ or $ps$ and each line is zero. Write $b_0,m$ for the total multiplicity on $t,pt$ and the multiplicity on $Y$. By disjointness $b_0$ is even. The positive normalized dimension is
\[
 q=S_{0Z}=\frac{\sqrt2+b_0\sqrt2\,c+2mc}{D}
   =\frac{3\sqrt2+(-1-b_0+2m)\sqrt3+(-1+b_0-m)\sqrt6}{48}.
\]
All absolute conjugates occur on these same four pairs by Galois symmetry. Indeed oddness is preserved, and the difference of the $s$-rows at any label is a fixed nonzero multiple of $\Delta_Z$. Galois action on a column preserves its absolute difference here. Dual pairs have equal dimension, so at most two absolute conjugates occur.

The expansion of $q$ can therefore have at most two nonzero radical coefficients. For three, no nonidentity automorphism fixes it even up to sign. The $\sqrt3$ coefficient is odd, so $m=b_0-1$. Conjugation fixing $\sqrt2$ and reversing $\sqrt3$ must give a positive conjugate since every allowed $\sqrt2$ coefficient is positive. Consequently the partner has $b_0'=6-b_0$, $m'=b_0'-1$. This leaves only $b_0=2,4$. But
\[
                 q^{-1}=\frac{48}{3\sqrt2\pm\sqrt3}
\]
is not integral (its norm has denominator divisible by five), contradicting the formal codegree $q^{-2}$ of the center.

Thus $\eta=0,\epsilon=1$. The tensor is $E96$, realized by the involution constructed in \cite[Proposition 41.1]{R6C}. This proves Theorem~\ref{th:quartic9}. \hfill$\square$
\section{An odd-order twist obstruction at \texorpdfstring{$(4,629)$}{(4,629)}}\label{sec:trace64}
\begin{proposition}\label{prop:trace64}
No complex categorification of the rank-six ring $(4,629)$ admits a tensor action of $C_2$ transposing its two equidimensional simples.
\end{proposition}
\begin{proof}
Use the remaining tensor $E64$ and the notation of Section~\ref{sec:quartic9} for a hypothetical equivariantization. In particular $p$ is its sign and $B$ the center downstairs. Work in a positive conjugate by \cite[Theorem 9.1]{R6}. The dimension downstairs has polynomial
\[
 x^4-360x^3+5850x^2-30375x+50625 ,
\]
of odd constant term, so by categorical Cauchy the twists of $B$ have odd order \cite{Cauchy}. This applies to the even labels of the center upstairs since twists are preserved upon forgetting equivariance there.

Write $A$ now for the four-by-four matrix of signed character values in the order $1,X,Y,Z$ on the chosen lifts (positions $0,1,2,3$ in the tensor). These rows are real. Put $H=\operatorname{diag}(1/F_i)A$. Write $L$ for the four-by-four matrix whose columns are the signed restrictions of the four odd induction labels $U_i$. The rows of $A$ are an orbit, and $2H^{\mathsf t}A=I$. Thus \eqref{eq:qS} and the induction character identity give
\[
  HL=2H M H^{\mathsf t},\qquad
  M=\sum_{V\ \mathrm{fixed}}\theta_V x_V x_V^{\mathsf t}=LA .
\]
In particular $M$ is real. Here and below a letter denoting a coordinate in this signed algebra is independent of any stabilizer notation in earlier sections.

Here is the entire field calculation used. Put $t=\chi_i(X)$. Its four conjugates have polynomial
\[
 t^4+t^3-4t^2-4t+1 ,
\]
and the other two nontrivial entries are $1-3t-t^2+t^3$ and $3t-t^3$. The codegree is $F=2+4t+6t^2-2t^3$. This follows by taking powers of $X$ in the signed table. The conjugates of $t$ are
\[
 t,\quad t^3-4t-1,\quad 2-t^2,\quad -2+3t+t^2-t^3 .
\]
They generate the cyclic quartic field of the rank-six dimension. For verification, substitution in $F/\sigma F$ using these four substitutions gives, in some order, the four rows
\[
 W=\begin{pmatrix}
 1&0&0&0\\
 1&1&-1&-1\\
 1&-1&-2&0\\
 1&-1&0&-1
 \end{pmatrix}
\]
as coefficient vectors in the displayed character basis. These are exactly the signed restrictions of the four vacuum conjugates, by \eqref{eq:quarticg}. The fifth even induction label has codegree five. Its translate by $p$ is itself. Indeed the overlap of induction of the unit with induction of $p$ is one, as $p$ has one fixed point. The four odd labels have translates of twist $-1$ and the dimension orbit misses $I(p)$ by \cite[Lemma 3.8]{R7}. This leaves only the fifth even label for that overlap. Its signed restriction is therefore zero.

The signed restriction of the whole induction of the unit has $X$ coordinate $-2$, by subtracting the two traces of multiplication at $X,pX$. Since the $X$ column sum of $W$ is $-1$, the $X$ row sum of $L$ is $-1$ too. The average of $M_{XX}$ over all field conjugates is therefore $1/4$, since the trace of $t$ is $-1$. On the other hand the total of $x_V(X)^2$ is nine by $C/2$ (or by the sum of squares of the four signed multiplication matrices). The four rows of $W$ use three of these squares at twist one. In particular the four lifts used here have distinct underlying objects since $p$ cannot translate one dimension label to another.

Consequently $M_{XX}-3$ is a real sum of six roots of unity of odd order, counted with repetitions, whose mean over cyclotomic conjugates is $-11/4$. For odd order $n$ the mean of a primitive root is $\mu(n)/\varphi(n)$. It is at least $-1/2$, with equality only at three, and otherwise at least $-1/4$, with equality only at five. Thus five summands have order three and one order five. Their sum cannot be real, since $\Q(\zeta_3)\cap\Q(\zeta_5)=\Q$ and the unique fifth root has nonzero imaginary part.
\end{proof}
This completes the transposition classification of Theorem~\ref{th:all6}.
\section{Involutions over rank nine and a modular obstruction}\label{sec:gaugenine}
We now test the rank-nine input case of Section~\ref{sec:lifts}. This gives both a check on the catalogue and a restriction on any missing example. The input list in this section is the \emph{known} rank-nine list in \sourcefile{verification/rank9/results/rank9.json}{results/rank9.json}. This step does not impose a completeness hypothesis on that list.

\begin{proposition}\label{prop:lift9}
A tensor involution with exactly three fixed classes on any of the irrational rings in the catalogue, giving trivial universal grading after equivariantization, gives one of four rank-nine rings. They are $\mathrm{R9}\_2\_79,\ \mathrm{R9}\_1\_35$, SwapP and Swap9. On the ramified-three rank-nine ring no tensor involution with this fixed count exists.
\end{proposition}
\begin{proof}
For an action with three fixed classes, there are three free pairs for $p$ and three fixed points upstairs. The grading must in fact be trivial if it was trivial downstairs, by the descent in Section~\ref{sec:quartic9}. Repeat the enumeration of Section~\ref{sec:lifts}, now with three-dimensional signed quotient, necessarily commutative. Denote the rows of \sourcefile{verification/rank9/results/equiv9.json}{results/equiv9.json} by $J1,\ldots,J34$ (the file itself uses prefix E with its own numbering). The counts by source, assigning each row only to its first source, are
\[
\begin{array}{c|rrrrrrrr}
\text{source}&\mathrm C1&\mathrm C2&1,45&2,1848&2,1983&
               \mathrm{NG8}&\mathrm{A29}&\mathrm{HH}\\\hline
 \text{rows}&1&1&1&3&3&12&10&3 .
\end{array}
\]
The pairs are Atlas numbers in rank nine. The program \sourcefile{verification/rank9/checks/action_tables.py}{checks/action\_tables.py} recovers all 61 incidences from 13 permutations, $2\,808$ signed assignments, 220 associative ones and 216 passing the grading and subring tests. Rows $1,2,3,7$ are precisely the four rings claimed. Existence follows by inversion of the $C_3$ factor in the two products with $\mathrm{Vec}(C_3)$, and swapping the two equal factors of the products of $\operatorname{Ad}(\mathrm{SU}(2)_5)$ or half-$E_6$. The last action has its own source $\mathrm{HH}$ as well as the occurrence of its resulting ring in row $7$. Rows $4$--$6$ fail the field or codegree divisibility tests after the positive reduction of Theorem~\ref{thm:six}. Rows $8$--$21$ and $32$--$34$ have four lines with the unique fully fixed nonline of dimension two. They have two moving pairs, since the sign fixes three simples. Theorems~\ref{th:spin} and~\ref{th:swap} leave no such table here, by the complete tensor comparisons with Spin9 and Swap9.

We exclude $J22$--$J31$, with source $\mathrm{A29}$, by an argument independent of the enumeration. Suppose a tensor action fixes only $1,X,Y$ of Section~\ref{sec:three}, necessarily fixed by their dimensions. Take a positive conjugate and its modular braiding by Theorem~\ref{th:three}. There are no nontrivial proper fusion subcategories, as is immediate from the tensor. A braiding gives a section into the center, identified with the product of the category and its reverse. A simple tensor mapping to a simple of dimension $w=3+2\sqrt3$ must have a unit factor, since the minimum nontrivial dimension is $w$. It generates, giving one of the two coordinate sections. These braidings cannot be interchanged since the unique $Y$ has primitive cube-root twist and tensor equivalences preserve the positive pivotal structure. Thus the action is braided.

Gauge the action. For the nondegenerate braided category the obstructions are in $H^3(C_2,\mathrm{Inv})$ and $H^4(C_2,\C^\times)$, both zero here since the group of lines is trivial and the complex scalars are divisible. The choice in $H^2(C_2,\mathrm{Inv})$ is unique. Thus a faithful braided crossed extension exists with the given action by \cite[Theorems 5.2 and 7.12]{ENOHomotopy}, as in \cite[\S3]{Gauge}. Its equivariantization is nondegenerate by \cite[Remark 2.13]{GNN}, with the given equivariantization of the original category as the even part for the sign.

For positivity, both the Frobenius--Perron and the intrinsic dimension multiply by two in the extension. For the latter, lift the grading to the sphericalization. The squared spherical dimensions sum to the same number in both components, since multiplication by an odd simple carries each component of the spherical regular vector to the other times its nonzero dimension. Dividing by two recovers the component sums of squared norms downstairs. The extension is therefore pseudo-unitary. Equivariantization preserves its positive structure by uniqueness. Hence we have a modular category.

In the complexified even ring set $p=-1$. This kills the three fixed points of $p$, leaving $1,x,y$ with $x,y$ lifts of $X,Y$. Duality acts by signs on these lifts. Both signs are positive. Indeed the coefficient of $y$ in each of $y^2,xy$ is odd by the downstairs products. Applying duality gives first $y^*=y$, then $x^*=x$. Thus
\[
 x^2=1+a x+b y,\qquad xy=b x+c y,\qquad y^2=1+c x+d y ,
 \qquad ac+bd+1=b^2+c^2 .
\]
The product coefficients follow by reciprocity and the equality by associativity. Here $c,d$ are odd. Choose the lift of $X$ with $c>0$.

Odd simples occur in free $p$-pairs with opposite twists, by negative monodromy. If there are $l$ pairs, the $p$-anti-invariant subspace has dimension $3+l$ and is spanned by the $2l$ odd columns of $S$. Hence $l=3$. Each pair restricts to a single character $(1,x_i,y_i)$ on the signed quotient. In fact the columns of $i,pi$ agree on even rows and differ by sign on odd rows. By orthogonality their even parts have squared norm $1/2$, mutually orthogonal across distinct pairs. Thus we get all three characters and $S_{0i}=1/\sqrt{2F_i}$ for $F_i=2(1+x_i^2+y_i^2)$. These characters are real by self-duality of $x,y$.

If $b=0$, associativity forces $c=1,a=0$. The two characters with $x_i=1$ have $y_i$ the roots of $t^2-dt-2$. Their codegrees satisfy $F_1F_2=8(d^2+8)$. The gauged dimension is $4D_0$ with $D_0=336+192\sqrt3$ downstairs. The two odd simples have product of dimensions
\[
             \frac{2D_0}{\sqrt{F_1F_2}}=\frac{D_0}{\sqrt{2(d^2+8)}}.
\]
This cannot lie in $\Q(\sqrt3)$, since $2(d^2+8)$ has odd valuation at two and is neither a rational square nor three times one. Yet the product is even, and every even dimension belongs to $\Q(\sqrt3)$ by forgetting equivariance.

If $b\ne0$, no $y_i$ vanishes by the first two products. Every odd simple is self-dual since duality preserves the real character and cannot interchange opposite twists. Put $\eta=\theta_Y$ and let $\xi$ be the modular central charge. For odd representatives $i,j$, cancellation of odd pairs in $STS$ gives
\[
 S_{ij}=\xi^{-1}\theta_i\theta_j
      \frac{1+x_i x_j+\eta y_i y_j}{\sqrt{F_i F_j}} .
\]
Both lifts of each fixed class contribute equally, since $\theta_X=1$ and twists are inherited on the even part. The other even labels contribute zero. For $i\ne j$ the numerator is $(\eta-1)y_i y_j\ne0$ by orthogonality. Reality of $S$ on these labels forces the three twists to agree up to sign, by comparing pairs with a common index. Thus $\xi^{-1}\theta_i^2(\eta-1)$ is real. On the diagonal the extra term $F_i/2$ contradicts reality since $\eta-1$ is nonreal.

The two cases give respectively $J29$--$J31$ and $J22$--$J28$, as checked in \sourcefile{verification/rank9/checks/gauging.py}{checks/gauging.py}.
\end{proof}
\unitpart{Subcategories in degrees five and six}{Subcategories in degrees five and six}{The orbit of the dimension character occupies most of the rank. Restriction to a smaller ring often determines its entire Perron projection. This leads to an obstruction in the quintic case and a relative trace equation in the sextic case.}
\section{Subcategories in degree five}\label{sec:five}
\begin{theorem}\label{th:five}
Suppose the rank is nine and $[K:\Q]=5$. Either the ring is simple or its only proper nontrivial fusion subring is the group ring of $C_2$. In the latter case the line of order two fixes one or three simples.
\end{theorem}
\begin{proof}
By the results on gradings and Theorem~\ref{thm:nc5}, the ring is commutative with trivial universal grading. A proper subcategory $\mathcal B$ of rank $b$ has its simple Perron field inside the cyclic quintic $K$. Its degree is at most $\min(b,9-b)$, hence it is integral. The kernel of the Perron map on its rational algebra has dimension $b-1\le4$, so $b\le5$. By the line restrictions in Sections~\ref{sec:eight}--\ref{sec:grid}, the number of lines is at most two. In particular Theorem~\ref{th:grid} forces a quadratic field at three lines and Proposition~\ref{prop:properfour} allows only degrees two and four in the last four-line case. The integral lower-rank lists leave the following possibilities beyond the group of lines.
\[
 \begin{array}{c|c|c}
 b&\text{table}&N=\FPdim\mathcal B\\\hline
 5&10,11,12,17&14,24,24,60\\
 4&5&10\\
 3&\Rep(S_3)&6 .
 \end{array}
\]
Only rank five includes a perfect possibility. The indexing in ranks four and five is that of the respective Table~1. See also \sourcefile{verification/rank9/checks/summary.py}{checks/summary.py}.

Use the projection onto the dimension character of $\mathcal B$ as in Section~\ref{sec:fold}, allowing irrational exterior dimensions. Its image contains the full quintic summand. Thus at least four indecomposable exterior components are required. On each, write the dimensions as a primitive positive integral vector times $p_i\in K$. This is possible since the Perron projection is rational of rank one there. Put $w_i$ equal to the squared length of the integral vector. Then $w_i\mid N$, and $w_i p_i^2/N$ is integral by \cite[Lemma 7.1]{R8} at the identity of the dual. Also $p_i$ is integral by primitivity.

When there are exactly four exterior components the projected algebra is $K$, and
\begin{equation}\label{eq:5mass}
 n=D/N=1+\sum_i w_i p_i^2/N,\qquad
                       \Tr_{K/\Q}(1/n)=1 .
\end{equation}
Indeed the unit coefficient of the projector is $1/N$ and it acts by one on precisely the five dimension positions. If a prime $l$ unramified in $K$ divides $N$ exactly once and divides no $w_i$, each $p_i$ is divisible by $l$ at every place above it. Thus $n$ is one in residue at every such place, giving $5\equiv1\bmod l$. Thus such an $l$ cannot be three or seven. Both are unramified in any cyclic quintic field, since tame ramification of order five would require $5\mid l-1$ in this abelian extension.

In rank five the exterior components are singletons. This excludes all four tables by $l=7$ or $3$, respectively. In rank four the line $g$ fixes both nonlines inside $\mathcal B$. It must move some exterior simple by Proposition~\ref{prop:free3}. Hence we have one two-point component with equal dimensions and three singletons. Now $l=5$ need not be unramified, but each ramification index is odd. In normalized integral valuation, $2v(p_i)\ge v(5)$ implies $2v(p_i)>v(5)$. Thus the same congruence gives $5\equiv1\bmod5$, again impossible.

\paragraph{The rank-three subring.}
Write $1,g,T$ for its basis with $T^2=1+g+T$. The character $\lambda$ with $\lambda(g)=1,\lambda(T)=-1$ must occur in the exterior action. Otherwise its primitive idempotent annihilates the exterior, so the character extends by zero with codegree three, contrary to \cite[Theorem 6.13]{LI}. The other nondimension character, negative on $g$, must occur as well, since otherwise $g$ would fix all nonlines, contrary to Proposition~\ref{prop:free3}. This uses both remaining positions in the exterior, giving exactly four components.

Two pairs and two singletons are impossible. Each pair has weight two since its primitive vector has squared length dividing six. This contradicts \eqref{eq:5mass} at three. Thus there is one triple and three singletons. On the triple the action is the sum of the three different characters. Name the orbit $X,gX,Y$ with $Y$ fixed by $g$. Its primitive dimensions are $1,1,2$. Indeed the only other candidate is $1,1,1$, for which the action of $1+g+2T$ would be twice the all-ones matrix, impossible at the $X$ diagonal. It follows that $TX=Y$ and $TY=X+gX+Y$. Write $p=d_X$ and $d_j$ for the three singleton dimensions, all divisible by three.

Exactly two ordinary characters restrict to $\lambda$. Their values are $z,z,-z$ on $X,gX,Y$ and zero on the singletons. Duality preserves the unique three-point component and its moving pair, so $z$ is real. The product $XX^*$ contains just the unit in $\mathcal B$ by reciprocity. Let its multiplicities at $X,gX,Y$ be $a,b_0,c$. Then
\[
       z^2=1+(a+b_0-c)z,\qquad f=3(1+z^2).
\]
The codegree lies in $K$ and has at most two conjugates, so $z^2$ is rational. If the linear coefficient is nonzero, both roots are rational algebraic integers with product $-1$, hence opposite, a contradiction. Thus $a+b_0=c$. Taking dimensions gives $p^2\equiv1\bmod3$ since $a+b_0+2c=3c$. Consequently $n=1+p^2+\sum_j d_j^2/6$ is a unit at every place above three.

Finally the trace pairing $\Tr_{K/\Q}(uv/n)$ on $1,p,d_1,d_2,d_3$ has Gram matrix
\[
                         \operatorname{diag}(1,1,6,6,6).
\]
Indeed the orthogonal projector onto the quintic summand in the based algebra is the dimension projector of $\mathcal B$. Its entries on the chosen coordinates are respectively $1/6,1/6,1,1,1$, by the primitive vectors on the components. Multiply by six to obtain the displayed form. Its determinant has valuation three at three. On the other hand the determinant in any rational basis is the field discriminant times $N_{K/\Q}(1/n)$ times a rational square, so has even valuation. This excludes the last possible subcategory.

\paragraph{Number of fixed simples.}
This last restriction holds for any rank-nine ring with two lines, trivial universal grading and $k\ge5$. Seven fixed points are impossible by Proposition~\ref{prop:free3}. Suppose there are five. In the ordinary sector the two negative character rows are the negative eigenspace of multiplication by $g$. At most two further rows besides the dimension orbit are positive. No label of the ordinary Perron orbit contains the positive lift of $g$ on forgetting by \cite[Lemma 3.8]{R7} applied upstairs. Thus the five shared occurrences over $g$ are distributed among at most four labels. Write $m$ for the total on the two negative rows. By the two-line version of the Gram and twist identities in Section~\ref{sec:fourfixed}, the squared norm at positive twist over $g$ is
\[
                    \tfrac12(9+5-2m)=7-m.
\]
Indeed the overlap weighted by the $g$-character is $5-2m$, giving the first twist moment. Five occurrences in at most four positions cost at least seven squares. This forces $m=0$, and five occurrences on two positions cost at least thirteen. Thus five is impossible. The number is odd, proving the assertion.
\end{proof}
\section{Finiteness in degree six with a nonpointed subcategory}\label{sec:sixdeg}
\begin{theorem}\label{th:sixdeg}
There are only finitely many rank-nine Grothendieck rings with $[K:\Q]=6$ and a proper nonpointed fusion subcategory. This includes all such rings with two lines and a proper subring strictly larger than the pointed one. The proof gives no height bound. More precisely, take a proper nonpointed subcategory containing all lines and let $F$ be its simple Perron field. For $L\subset K$ of degree $6/[F:\Q]$, if $D/\sigma D$ lies in $L\setminus\Q$ for some $\sigma\in\Gal(K/\Q)$, the ring is the product of half-$E_6$ with $P=\mathrm{PSU}(2)_5$.
\end{theorem}
The argument uses the unit equation theorem \cite{ESS}. A second ingredient, needed for the exceptional rank-three subcategory, is an inequality in the ordinary order before spherical descent.

\subsection{The subcategory and the trace}
The ring is commutative, ungraded and has one or two lines by the preceding results. Let $\mathcal B$ be a proper nonpointed subcategory. In the two-line case include the nontrivial line $g$ in $\mathcal B$. Indeed if $g$ was absent, adjoining it doubles the rank, since any overlap with the translate would put $g$ in the original subcategory, so the result is still proper. Write
\[
 b=\operatorname{rank}\mathcal B,\qquad F=\Q(d_X:X\in\Irr\mathcal B),
 \qquad t=[F:\Q],\qquad V=\FPdim\mathcal B .
\]
Then $t\mid6$, $t\le\min(b,9-b)$ and $b-t\le3$ by the dimension kernels. If there are two lines, $g$ fixes one or three classes by the argument at the end of Theorem~\ref{th:five}. One fixed class would give a $+1$ space of dimension five, too small for the six conjugates of the Perron character. Thus there are three. The $+1$ space of $g$ is thus precisely the six-dimensional field summand $K$. In $\mathcal B$ this space must have dimension $t$ since the Perron character is injective on it over $\Q$. In particular $t=1$ is impossible. With just one line, $t=1$ would require a perfect integral table of ranks two through four and none exists.

Thus $t=2$ or $3$ and $p=[K:F]=6/t$ is prime. In the two-line case the Perron idempotent of $\mathcal B$ has rank $p$ on the full algebra, since only characters from the field summand can restrict to it. For one line the same conclusion holds whenever $b\ge4$. Indeed every indecomposable exterior component has size at least $t$ since it contains the Perron character of $\mathcal B$ and its conjugates. Each contributes exactly one copy of the Perron character. The rank of the idempotent is therefore at most $1+\lfloor(9-b)/t\rfloor\le p$ and at least $p$. Here $b,t$ refer to the chosen subcategory, enlarged if necessary. A rank-two Fibonacci subring is impossible because a field of degree two cannot act unitally on a rational algebra of dimension nine. Thus the only exception to the argument is one line with $\mathcal B=P$. Outside this exception the unit coefficient of the idempotent gives
\begin{equation}\label{eq:sixtrace}
                 \Tr_{K/F}(1/D)=1/V .
\end{equation}

\paragraph{Recognizing the product.}
Write $L$ for the field of degree $p$ in $K$. For either proper field $M=F,L$ consider all objects with simple dimensions in $M$. These form a fusion subcategory. Indeed under every automorphism over $M$, Perron domination forces all summand dimensions in a fixed product to be fixed as well. The same argument applies to the constituents of any positive sum whose dimension belongs to $M$.

Suppose a ratio $D/\sigma D$ lies in $L\smallsetminus\Q$ for some $\sigma$. The simultaneous induction unit is a nonnegative class on projecting to the ordinary ring, so the $L$-subcategory has full simple field $L$. We already have the full field $F$ on the other side. The two subcategories intersect precisely in the lines. To see this, an integral subcategory containing the lines would have rank at most four and, with two lines, its $+1$ space has dimension one. With one line use the integral table test above.

With a single line a full quadratic subcategory has rank at least four, since Fibonacci is impossible and the only perfect rank-three ring is cubic. The other subcategory has rank at least three. Simple products from two subcategories with trivial intersection are simple and distinct by rigidity, contradicting rank nine.

With two lines the cubic subcategory has $+1$ dimension three, rank at most six and contains both lines. Inspecting the lower tables with these conditions gives only $(1,23)$ in rank six, with ring $P\boxtimes\mathrm{Vec}(C_2)$, as can also be checked in \sourcefile{verification/rank9/checks/summary.py}{checks/summary.py}. Its $P$ factor has trivial intersection with the quadratic subcategory. The latter therefore has rank exactly three. The nine products give a based isomorphism to a tensor product. Of the two quadratic choices Ising and half-$E_6$, the former would give a grading. This proves the product assertion. The ordinary tensor product realizes $\mathrm{R9}\_2\_499$. Its two field factors are $\Q(\sqrt3)$ and the real cubic field of conductor seven, so a nontrivial automorphism fixing either factor gives the required ratio in the other one.

\subsection{The case of the exact trace}
Put $x=V/D$. If $x$ does not generate $K$, it lies in $L$ since it cannot be in $F$. Then $D/\sigma D=\sigma(x)/x$ for $\sigma$ generating $\Gal(K/F)$ lies in $L\smallsetminus\Q$, using positivity and finite order. Hence we may assume $x$ primitive.

Pass to fixed subcategory data, possible by the lower classifications. Equation~\eqref{eq:sixtrace} bounds the fields as in Proposition~\ref{prop:finiteunit}. For if $D$ tends to infinity some translate over $F$ of $1/D$ is at least $1/(pV)$, so a Fourier coefficient nontrivial on $\Gal(K/F)$ stays bounded away from zero. Its conductor is bounded, and its field together with $F$ generates $K$ by primality of $p$.

In each fixed field the numbers $\sigma^i x$ and $\tau\sigma^i x$, $0\le i<p$, with $\tau$ nontrivial on $F$, have pairwise ratios that are units because $D,V$ are $d$-numbers. The sums over the two families are both one. Partition the resulting signed equation into minimal vanishing subsums. Within such a subsum all ratios have only finitely many possibilities by \cite{ESS}, dividing by one term. No subsum can have length two by primitivity. Thus one subsum contains two distinct members of the same family, so some $\sigma^i x/\sigma^j x$, $i\ne j$, has only finitely many possibilities, after transport if needed. Since $p$ is prime, all ratios inside the first family are then determined. Its sum fixes $x$ and hence $D$. This proves finiteness under \eqref{eq:sixtrace}.

\subsection{The exceptional cubic subring}
Now there is only one line and $\mathcal B=P$. The three-dimensional rational algebra of $P$ is the real cubic field of conductor seven. Every $P$-component has size three since its Perron multiplicity is one and all three conjugate multiplicities agree. Each is regular on the basis. Indeed for the generator of dimension $2\cos(\pi/7)$, the matrix is symmetric with polynomial
$X^3-X^2-2X+1$. Its trace is one, the trace of the square is five and the determinant is $-1$. This requires two edges and a loop at the end of the three-vertex path. This matrix determines the other one by squaring and subtracting the identity.

Besides the sextic positions there are three scalar rows restricting bijectively to the three characters of $P$. They are Galois conjugate. Let $f$ be the codegree of the one restricting to Perron dimension. It lies in $F$, and $f/V$ is integral. Indeed on each component the character vector is the dimension vector of $P$ times the entry at the vertex corresponding to the unit in the regular labelling. The latter is an algebraic integer. Summing absolute squares gives the assertion.

Write $K=FL$ with $[L:\Q]=2$, $\sigma$ the involution over $F$, and $\gamma$ a generator over $L$. Put $x=V/D$, $y=V/f$. Then
\begin{equation}\label{eq:sexticexception}
                     x+\sigma x+y=1 .
\end{equation}
All three terms are totally positive and $1/x,1/y$ are integral, using divisibility by the dimension of a subcategory. Conjugate ratios of each term are units. Also $x/\sigma x\notin L$. Otherwise $D/\sigma D$ would give the complementary subcategory already excluded in the one-line case. In particular $x$ generates $K$.

\paragraph{A uniform field bound from seven.}
Suppose there were infinitely many fields. Pass to a sequence with $D\to\infty$. The Fourier estimates show $x-\sigma x\to0$, since all characters nontrivial on $\sigma$ have conductors tending to infinity after passing to a subsequence. Thus $y\to1$ at the Perron embedding. Write $\rho_i$ for the conjugates of $1/V$ in increasing order and $c_i$ for the corresponding conjugates of $1/f$. Then $0<c_i<\rho_i$ and $c_0\to\rho_0$. At least one other $c_j$ must tend to zero after passing to a subsequence, since otherwise the three conjugates of the algebraic integer $f$ are bounded in a fixed field. Take limits of all three.

Let $\omega$ be a primitive cube root and $H(a)=\sum_{i=0}^2 a_i\omega^i$. The conductor-seven character inflated to $K$ gives, by \cite[Theorem 6.20, (6.21)]{LI},
\[
       |H(\rho-c)|^2+2|H(c)|^2\le1/7=|H(\rho)|^2.
\]
The first term is the sextic contribution by \eqref{eq:sexticexception}. The factor two is from the three remaining rows. Each gives a Fourier sum of absolute value $2|H(c)|$, so their contribution after normalization is $3\cdot4|H(c)|^2/6$. The ordinary bound uses $\gcd(7,4)=1$ and requires no sphericality. The $\rho_i$ are $(2-2\cos(2\pi j/7))/7$, $1\le j\le3$, or equivalently the roots of $49z^3-49z^2+14z-1$. In particular $1/10<\rho_0<.11$ and $\rho_2<.55$.

But for $c_0=a=\rho_0$, with just one possible further nonzero coordinate $c_i=b$, the excess of the left side over the right side is
\[
         a+3b^2-(3a+3\rho_i-1)b
           \ \ge\ a-(3a+3\rho_i-1)^2/12>0 .
\]
Indeed $-1<3a+3\rho_i-1<1$ and $a>1/10$. This proves the field bound.

\paragraph{A fixed field.}
We give the unit argument in detail, since directly treating the three summands in \eqref{eq:sexticexception} as units would be invalid. Suppose there are infinitely many distinct solutions satisfying the conditions just obtained. We may pass to infinite subsequences and choose a new reference solution $(x_*,y_*)$ at each step. Put $r=x/x_*$, $s=y/y_*$. Ratios of conjugates of $r$, and separately of $s$, remain units. In a zero sum of finitely many terms with fixed nonzero coefficients and pairwise ratios of the variable factors in the unit group, choose a minimal vanishing subsum, fixing its index set on an infinite subsequence. After passage to a subsequence its terms are proportional to the corresponding reference terms by \cite{ESS}. With positive terms on each side one may always compare a term on the left with one on the right.

We first record a few scale observations.
\begin{enumerate}
\item If $r$ is rational throughout, there are only finitely many solutions. Indeed $1/x$ integral implies $r=c/m$ for a fixed positive integer $c$ and positive integers $m$. Now $y=1-c(1-y_*)/m$. Integrality of $1/y$ bounds $m$, since $m-c(1-y_*)$ must divide a fixed nonzero number after clearing denominators, and its norm tends to infinity. The same proof works for rational $s$ if $r$ lies in $F$, using $x=x_*(1-y)/(1-y_*)$.
\item If $r/s$ is rational throughout, write $r/s=u$. Dividing \eqref{eq:sexticexception} by $y$ gives
\[
          1/y=1+u(1/y_*-1),\qquad
          1/x=(y_*/x_*)(1/u+1/y_*-1).
\]
Thus $u$ and $1/u$ both have bounded rational denominators, which gives finiteness.
\item If $r\in L$ and $s$ is rational, set $s=c/m$ as above. The vectors of the three $\gamma$-conjugates of $x_*$ and of $\sigma x_*$ are linearly independent since $x_*/\sigma x_*\notin L$. The three equations say that $r,\sigma r$ are affine in $1/m$. Write $r=a+b/m$. Its constant term cannot vanish, since the conjugate equation would then leave the constant vector one equal to zero. If the slope vanishes, $r$ is fixed. Otherwise integrality of $1/x=m/(x_*(ma+b))$ bounds $m$ by the same norm argument. This last reasoning is used when $y_*$ is nonrational, but the algebra does not require it.
\end{enumerate}

If $y$ is rational on infinitely many solutions, compare $x+\sigma x$ to its $\gamma$ translate. The four-term equation is nondegenerate by primitivity of $x$, so all conjugate ratios are fixed on a subsequence by \cite{ESS}, giving rational $r$. We can henceforth assume $y$ nonrational.

Write $A_i=\gamma^i x$, $B_i=\gamma^i\sigma x$, $Y_i=\gamma^i y$ with indices modulo three. The determinant identity
\begin{equation}\label{eq:sixdet}
               \sum_i(A_i+B_i)(Y_{i+1}-Y_{i-1})=0
\end{equation}
follows from $A_i+B_i=1-Y_i$. In the twelve-term expansion compare opposite sides as above. Translating the reference equality by an automorphism gives, for fixed $e=0,1$ and $j=0,1,2$,
\[
                 r\,\gamma s=\sigma^e\gamma^j r\,\gamma^{j-1}s .
\]
At $j=0$, either $\gamma s=\gamma^2s$ or $r/\sigma r\in F$. The first gives rational $s$. In the second the ratio is fixed and inverted by $\sigma$, hence one by positivity, giving $r\in F$. At $j=1$ the element $r/s$ is fixed by $\sigma^e\gamma$, and at $j=2$ the element $r$ is fixed by $\sigma^e\gamma^2$. Both automorphisms generate groups containing $\gamma$, so the indicated element lies in $L$. We finish each alternative.
\begin{itemize}
\item If $s$ is rational, substitute in \eqref{eq:sixdet} and cancel the common scalar. This gives six $x$-terms with nonzero fixed coefficients since the conjugates of $y_*$ differ. A fixed ratio of two distinct $x$-conjugates gives $r\in F$ or $r\in L$ after changing the reference. The scale observations apply.
\item If $r\in F$, replace $A_i+B_i$ by $\gamma^i r$ times its reference value in \eqref{eq:sixdet}. Comparing opposite terms in this six-term equation gives the same displayed relation with $e=0$. This forces $s$, $r/s$ or $r$ rational.
\item If $r\in L$, use the fixed vectors $A_i^*,B_i^*$ of the reference in \eqref{eq:sixdet}. Collect by $Y_i$ to obtain a six-term equation in $rY_i,(\sigma r)Y_i$. The coefficients are nonzero differences since $\gamma x_*\ne x_*$. A comparison in the same group gives $s$ rational. A comparison between groups gives $r/\sigma r\in F$ after resetting the reference, hence $r$ rational by positivity. In either case the scale observations apply.
\item Finally let $r/s\in L$. Apply the previous determinant argument to $x/y$, $\sigma x/y$ and $1/y$ using $(x/y)+(\sigma x/y)=1/y-1$. The differences of the fixed coefficients are again nonzero. Otherwise $x_*/y_*\in L$ and $x_*/\sigma x_*\in L$. Thus $r/s$ is rational or $s$ is rational on a subsequence. The latter brings us back to $r\in L$.
\end{itemize}
Each comparison concerns a fixed finite set of terms, so the indicated changes of reference preserve the preceding subfield conditions. This contradiction gives finiteness in the last case and proves Theorem~\ref{th:sixdeg}.\hfill$\square$
\unitpart{Open problems and verification}{Open problems and verification}{We collect the restrictions from the different parts of the proof and describe how to check the tables.}
\section{The remaining classification problem}\label{sec:open}
We justify the boundary in Table~\ref{tab:remaining}. Write $g$ for the number of lines. By the preceding results we may assume $D$ irrational, trivial universal grading and $k\in\{2,3,4,5,6,8\}$. For the degree restrictions use Theorems~\ref{th:full} and~\ref{th:septic}. A further ring has no corank-one subcategory by Theorem~\ref{th:corank}. Exactly thirteen rings in Table~\ref{tab:catalogue} have such a subcategory, six in I, five in W and two in A, counting the ambient ring just once.

\paragraph{The number of lines.}
Nine lines imply integrality. Eight give a near-group ring covered by Theorem~\ref{thm:8lines}. Theorems~\ref{thm:sixfixed} and~\ref{thm:six} dispose of five, six and seven lines. The two six-line rings at irrational dimension are rows~\hyperlink{K9-C1}{64} and~\hyperlink{K9-Orb18}{73}. Only the second is ungraded.

For four lines, Theorems~\ref{thm:fourreg} and~\ref{thm:fourfixed} leave left orbits of lengths $2,2,1$ outside the lines. Proposition~\ref{prop:4nc} identifies the left and right partitions. Let $Y$ be the fixed nonline. The four lines occur in $YY^*$, so $d_Y\ge2$. At equality Theorems~\ref{th:spin} and~\ref{th:swap} settle the two possible actions. For $d_Y>2$ there are two remaining possibilities.
\begin{enumerate}
\item The two moving pairs have the same stabilizer. In this case $k=2$ and the incidence and commutator restrictions of Proposition~\ref{prop:common} apply.
\item The stabilizers are distinct. Both commutators must be negative by Theorems~\ref{th:distpos} and~\ref{th:oneminus}. Proposition~\ref{prop:properfour} gives $k=2$ or $4$. With a proper nonpointed subcategory the quadratic case gives $H\boxtimes H$. The quartic case with such a subcategory gives just $E60,E61,E96$ for $M\le10^{18}$, using also Section~\ref{sec:nineteen}. Proposition~\ref{prop:finiteunit} gives finiteness for this quartic case beyond the search limit. These two bounds concern this particular subcase.
\end{enumerate}
With three lines Theorem~\ref{th:grid} gives $k=2$ and reduces the problem to an order-three action in rank eleven. It leaves the realization of such an action open.

With two lines let $f$ count the fixed objects for multiplication by the nontrivial line. It is odd, at most seven, and $f=7$ contradicts Proposition~\ref{prop:free3}. The $+1$ space contains all $k$ Perron translates, so
\[
                       k\le(9+f)/2\le7 .
\]
For $k\ge5$ the last argument of Theorem~\ref{th:five} also excludes $f=5$. Hence $k=6$ requires $f=3$. The lifting results of Sections~\ref{sec:lifts}--\ref{sec:gaugenine} apply when the line has the indicated central lift. They leave other possible lifts and sources to consider.

\paragraph{Proper subcategories.}
For a proper subcategory of rank $b$ let $t$ be the degree of its simple Perron field. In the rational algebra the dimension homomorphism has image $K$ and restricts to the subfield of degree $t$. The kernel on the subalgebra lies in the kernel on the whole algebra. The Perron character occurs both on the subalgebra and in its action on the complement, by the corresponding positive dimension vectors. Thus
\[
                  t\mid k,\qquad t\le\min(b,9-b),\qquad b-t\le9-k .
\]
In degree eight we have seen that $g=1$. The inequalities force $b\le5$. The lower tables leave only Fibonacci and row~14 of \cite[Table 1]{R4}, as one can check in \sourcefile{verification/rank9/checks/summary.py}{checks/summary.py}. Both have $b=t$. The entire rational subalgebra would then be a field of degree two or four acting unitally on a space of dimension nine. This rules out both, so the octic case is simple. Its rational algebra is $K\times\Q$. By Theorems~\ref{thm:octicodd} and~\ref{th:octfields} the remaining question concerns even norm in the specified $115$ fields.

In degree six $t=1,2,3$ give $b\le4,5,6$ respectively. Theorem~\ref{th:sixdeg} gives finiteness in the presence of a proper nonpointed subcategory. It leaves the enumeration of those rings, the simple case and the case with just the order-two pointed subcategory. In degree five Theorem~\ref{th:five} rules out every proper nonpointed subcategory.

\paragraph{Noncommutativity.}
The known noncommutative examples comprise ten in I, four in W and $\mathcal{AH}_2$, $\mathcal{AH}_3$, $\mathrm{R9}\_2\_1848$ in A. For a further one Theorem~\ref{thm:nc5} forces $k\le4$, and Theorems~\ref{thm:six} and~\ref{th:inverted}, Proposition~\ref{prop:4nc} and the three-line analysis give $g\le2$. Its complexified algebra has five scalar factors and one matrix block of size two, since at least two scalar factors are already needed for the Perron orbit.

\paragraph{Open questions.}
Is the even-norm octic case possible? Can one bound heights in the quadratic and quartic cases, including the four-line case with no proper nonpointed subcategory? Which two-line rings occur without a Tannakian lift of the nontrivial line? Even with a lift, Section~\ref{sec:lifts} leads to rank twelve for five fixed objects. These questions are part of the more general problem of proving finiteness in rank nine. A uniform bound for $M$ would be equivalent to finiteness of the set of based rings, since there are only finitely many integral tensors within any fixed bound.
\section{Checking the computations}\label{sec:replay}
The \supplement{} \cite{R9data} provides an \fileindex{}, a \proofguide{} and \sourcefile{verification/rank9/PROVENANCE.md}{PROVENANCE.md} for input sources. Paths are relative to the root of the \reproduction{}. A bare program name refers to \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/tree/22d3a919580b1078780dec85a152053abb3dbb00/manuscripts/revised/verification/rank9/tools}{\texttt{\small tools/}} unless specified otherwise. See \sourcefile{verification/rank9/README.md}{README.md} for dependencies. After extraction run \sourcefile{verification/rank9/run.py}{run.py} as follows, using a new directory for the last command.
\begin{verbatim}
python3 run.py --quick
python3 run.py --check census three
python3 run.py --full ../rank9-new
\end{verbatim}
The first uses only standard Python. It verifies the manifest, runs the six tests of Section~\ref{sec:direct} and eleven other calculations, then rebuilds the public tables. A separate reader checks products, dimensions, duals, universal gradings, proper subrings, distinctness and census maps. The second selects the multiplicity-two and ramified-three checks. The last regenerates the calculations of this paper in a new directory and compares all $92$ derived files and the seven publication files byte for byte. It requires the software listed in the supplement, including SageMath and GAP with HAP. All runs require assertions.

\paragraph{Basis maps.}
In \sourcefile{catalogues/rank9.json}{catalogues/rank9.json}, $\texttt{N}[i][j][h]=N_{ij}^h$ and index zero is the unit. A permutation $p$ from the paper to a profile means
\[
                  N_{ij}^h=N'_{p(i)p(j)}{}^{p(h)}
\]
in the profile tensor $N'$. The inverse is supplied separately. Of the $76$ maps, $65$ are nonidentity and using the same array in the reverse direction would fail for $59$. The program \sourcefile{verification/rank9/checks/reader.py}{checks/reader.py} tests all $55\,404$ coefficients in both directions. It also checks a set of deliberately corrupted examples. Neither an approximate dimension nor a hash is used to infer a based isomorphism.

\paragraph{Exact dimensions.}
By reciprocity $L=\sum_i L_i$ is symmetric and strictly positive, since each product $X_k X_j^*$ is nonzero. Its Perron root is $t=\sum_i d_i$. Write $F$ for its characteristic polynomial and $f$ for the minimal polynomial of $t$. Since the unit pairs nontrivially with the Perron vector, $v=(F/f)(L)e_0$ is nonzero. Thus $v,Lv,\ldots,L^{\deg f-1}v$ give a rational basis for this summand. The program \sourcefile{verification/rank9/checks/dimensions.py}{checks/dimensions.py} verifies invariance under each $L_i$ and expresses its restriction as a polynomial in $L$. Evaluation at $t$ gives $d_i$, so $t$ generates the field of the simple dimensions. This field may exceed $\Q(D)$. The test on $D/(|U|d_i)$ uses the characteristic polynomial of each restriction.

The catalogue gives the $999$ dimensions, their squares and each $D$ with minimal polynomials, rational isolating intervals and decimal approximations. Coordinates and polynomials use ascending powers. For these records and the witnesses in Section~\ref{sec:direct}, \sourcefile{verification/rank9/checks/real_roots.py}{checks/real\_roots.py} proves irreducibility. Isolate all roots by sign changes and translate by an integer to make them nonnegative. A proper factorization would give a monic integral factor of at most half the degree. For each such subset of roots, evaluation at the interval endpoints puts some elementary symmetric function strictly between consecutive integers.

\paragraph{Finite reductions.}
From the $267$ lower-rank rings the complete run derives the lists of smaller neutral components. The files \sourcefile{verification/rank9/results/graded-raw.tsv}{results/graded-raw.tsv}, \sourcefile{verification/rank9/results/weak-dispositions.tsv}{results/weak-dispositions.tsv} and \sourcefile{verification/rank9/results/irr-dispositions.tsv}{results/irr-dispositions.tsv} account for the marked extensions, including the $137$ strictly weakly integral and $66$ irrational inputs. The program \sourcefile{verification/rank9/checks/action_tables.py}{checks/action\_tables.py} independently enumerates signed products for involutions in ranks six and nine. The programs \sourcefile{verification/rank9/checks/octic.py}{checks/octic.py} and \sourcefile{verification/rank9/checks/octic_polynomials.py}{checks/octic\_polynomials.py} recover the octic fields from characters and check defining polynomials by fixed fields. In \sourcefile{verification/rank9/results/octic-polynomials.json}{results/octic-polynomials.json} coefficients descend.

For an independent Gram calculation in Sections~\ref{sec:simple} and~\ref{sec:fold} put $W=\operatorname{diag}(q,w_1,\ldots,w_b)$, $r=(m,y)^t$ on each packet and $H=W^{-1}-\sum_r rr^t/(m_rf_r)$ for the rows already chosen. The matrix $W^{1/2}HW^{1/2}$ projects orthogonally onto the remaining space. Thus a new row $v=(m,z)^t$ is allowed by the Gram equations precisely when $\left(\begin{smallmatrix}H&v\\ v^t&mf\end{smallmatrix}\right)$ is positive semidefinite of rank $\operatorname{rank}H$. In \sourcefile{verification/rank9/checks/gram_again.cpp}{checks/gram\_again.cpp} successive Schur complements give intervals or forced values for the coordinates of $z$, with equality at the last nonzero pivot. All four lists of surviving packet systems agree.

The program \sourcefile{verification/rank9/checks/induction_again.py}{checks/induction\_again.py} checks Section~\ref{sec:induction} and the graded inputs of Sections~\ref{sec:gradeI} and~\ref{sec:weak}. Recover rational central idempotents by projecting the unit onto the kernels of the irreducible factors of a separating central element. Solve the integer equations in both coordinate systems together, eliminating the widest ranges first. Both calculations give $719+304+35$ pairs $(A,R)$ for the ungraded lists, $284$ for the integral graded inputs and $215$ for the strictly weakly integral inputs. They agree on all $257$ decisions, with $94$ failures at induction and $163$ inputs reaching the rotations.

\paragraph{Scope.}
The offline run recovers the census tensors and checks their identifiers and earlier decisions. From reciprocity and associativity, \sourcefile{verification/rank9/checks/census_systems.py}{checks/census\_systems.py} regenerates the five rank-nine systems of \cite{Census}, their coordinate maps and the weighted rank-eight system. It recovers all $2\,225$ parameter vectors. Both proofs of Corollary~\ref{cor:bounded} use exhaustiveness of the census. Section~\ref{sec:direct} avoids the earlier decisions. See \sourcefile{verification/rank9/PROVENANCE.md}{PROVENANCE.md} for the separate search replay and comparisons with \cite{Atlas9,Front}. The computations require the mathematical reductions in the text. No formal verification of the new theorems is claimed.
\section*{Acknowledgments}
The National Natural Science Foundation of China supported this work (Grant~12471031).
\clearpage
\renewcommand{\topic}{References}
\phantomsection
\end{document}